\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[margin=1.05in]{geometry}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{paperlink}{RGB}{0,0,114}
\makeatletter
\def\@part[#1]#2{{\parindent\z@\raggedright\interlinepenalty\@M\normalfont
  \Large\bfseries\leavevmode\refstepcounter{part}\addcontentsline{toc}{part}{\thepart\hspace{1em}#1}\partname\nobreakspace\thepart\par\nobreak
  \huge\bfseries#2\markboth{}{}\par}\nobreak\vskip 3ex\@afterheading}
\makeatother
\usepackage{hyperref}
\hypersetup{colorlinks=true,linktoc=all,linkcolor=paperlink,citecolor=paperlink,urlcolor=paperlink,pdfstartview=Fit,
  pdftitle={Quantitative homogenization of a diffusion in a small random drift in two dimensions},
  pdfauthor={Scott Armstrong, Ahmed Bou-Rabee, Tuomo Kuusi}}
\usepackage{enumitem}
\usepackage{tikz}
\setlist[itemize]{leftmargin=2em,itemsep=0.25em,topsep=0.35em}
\setlist[enumerate]{leftmargin=2.25em,itemsep=0.25em,topsep=0.35em}
\makeatletter\g@addto@macro\normalsize{\setlength\abovedisplayshortskip{4pt plus 2pt minus 2pt}}\makeatother
\usepackage{fancyhdr}
\numberwithin{equation}{section}
\makeatletter\patchcmd{\l@section}{1.5em}{1.9em}{}{}\makeatother
\date{}
\usepackage{mathtools}
\usepackage{nicefrac}
\usepackage{dsfont}
\usepackage{upgreek}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\E}{\mathbb{E}}
\renewcommand{\P}{\mathbb{P}}

\newcommand{\indc}{\mathds{1}}

\renewcommand{\a}{\mathbf{a}}   
\renewcommand{\b}{\mathbf{b}}   
\newcommand{\ee}{\mathbf{e}}    
\newcommand{\bfA}{\mathbf{A}}   
\newcommand{\ahom}{\bar{\mathbf{a}}}
\newcommand{\Id}{\mathrm{I}_2}

\newcommand{\cu}{\square}
\renewcommand{\L}{\underline{L}}

\def\Xint#1{\mathchoice
	{\XXint\displaystyle\textstyle{#1}}%
	{\XXint\textstyle\scriptstyle{#1}}%
	{\XXint\scriptstyle\scriptscriptstyle{#1}}%
	{\XXint\scriptscriptstyle\scriptscriptstyle{#1}}%
	\!\int}
\def\XXint#1#2#3{{\setbox0=\hbox{$#1{#2#3}{\int}$}\vcenter{\hbox{$#2#3$}}\kern-.5\wd0}}
\def\fint{\Xint-}

\newcommand{\eps}{\varepsilon}
\newcommand{\nf}{\nicefrac}
\newcommand{\qand}{\quad \mbox{and} \quad}
\newcommand{\qqand}{\qquad \mbox{and} \qquad}
\DeclareMathOperator{\cov}{cov}
\DeclareMathOperator{\dist}{dist}

\DeclareMathOperator*{\osc}{osc}
\newcommand*{\supp}{\ensuremath{\mathrm{supp\,}}}

\newcommand{\cL}{\mathcal{L}}   
\newcommand{\cS}{\mathcal{S}}   
\DeclareMathOperator{\var}{var}
\newcommand{\cE}{\mathcal{E}}   
\newcommand{\cP}{\mathcal{P}}   
\DeclareMathOperator{\curl}{curl}
\newcommand{\bfP}{\mathbf{P}}   
\newcommand{\bfE}{\mathbf{E}}   
\newcommand{\sfP}{\mathsf{P}}   

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{theoremA}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title{\vspace{-3\baselineskip}Quantitative homogenization of a diffusion in a small random drift in two dimensions}
\author{Scott Armstrong \and Ahmed Bou-Rabee \and Tuomo Kuusi}

\begin{document}
\maketitle
\begin{abstract}
We study a diffusion in the plane with a small random drift which is isotropic, has a finite range of dependence, and is neither a gradient nor divergence free. Two dimensions are critical: up to logarithms, the drift has the same strength at every scale. We prove that the generator homogenizes to a multiple of the Laplacian. For almost every realization of the drift, the error in the Dirichlet problem in a domain of size~$R$ is at most of order~$(\log\log R/\log R)^{\nf12}$ for all~$R$ above a random scale, and this rate is sharp. The drift becomes weaker at larger scales. The integral of its covariance at the scale~$r$, divided by the square of the diffusivity, is asymptotic to~$4\pi/\log r$, and the relative distance of the diffusivity at the scale~$r$ from its limit is asymptotic to~$2/\log r$, whatever the law of the drift. The proof renormalizes the generator one scale at a time. An explicit density puts it in divergence form up to a small drift, and the coarse-grained matrices of the resulting operator are compared with those of the Laplacian.
\end{abstract}
\tableofcontents
\part{The theorems and the strategy}
\section{Introduction}
\label{s.intro}

\subsection{Diffusion in a random drift}
\label{ss.intro.problem}

We study the large-scale behavior of a particle in the plane which diffuses in a weak random force field. Its position~$X_t$ solves the stochastic differential equation
\begin{equation*}
dX_t=-\eta\,\b(X_t)\,dt+\sqrt2\,dW_t\,,
\end{equation*}
where~$W$ is a standard Brownian motion, $\eta>0$ is small and~$\b$ is a random vector field which does not depend on time. The field has a finite range of dependence and is isotropic in law. It is in general neither a gradient nor divergence free, so that no invariant measure of the diffusion is known in advance.

In dimensions larger than two, a small drift of this kind is averaged out at large scales, and the particle behaves like a Brownian motion. Two is the critical dimension. The average of~$\b$ over a disk of radius~$r$ has size of order~$r^{-1}$, which is also the speed at which a diffusion crosses the disk, so to a first approximation the drift has the same strength at every scale. Corrections which are logarithmic in the scale decide whether it grows or decays.

Two effects compete. A gradient drift traps the particle in the wells of a potential and slows it down. A divergence-free drift carries it along and speeds it up. If the drift is isotropic and has a finite range of dependence, then its gradient part and its divergence-free part are equally strong at large scales. We prove that the two effects cancel to leading order, that the generator homogenizes to a multiple of the Laplacian, and that the size of the drift relative to the diffusion decays like~$(\log r)^{-\nf12}$ at the scale~$r$.

\smallskip

Let~$\b:\R^2\to\R^2$ be a random vector field with~$|\b|\leq1$, whose law has the following properties.
\begin{enumerate}
\item[\textup{(P1)}] \emph{Stationarity}: $\b(\cdot+z)$ has the law of~$\b$ for every~$z\in\Z^2$.
\item[\textup{(P2)}] \emph{Finite range}: the restrictions of~$\b$ to two sets at distance at least one are independent.
\item[\textup{(P3)}] \emph{Isotropy}: $O^t\b(O\,\cdot)$ has the law of~$\b$ for every symmetry~$O$ of the square~$(-1,1)^2$.
\item[\textup{(P4)}] \emph{Nondegeneracy}: the constant~$Q$ defined by
\begin{equation}
\label{e.Q}
\int_{\R^2}\int_{[0,1)^2}\cov\bigl[\b(y),\b(y+z)\bigr]\,dy\,dz=Q\,\Id
\end{equation}
is positive.
\end{enumerate}
For~$\eta>0$ we consider the operator
\begin{equation*}
\cL=-\Delta+\eta\,\b\cdot\nabla\,.
\end{equation*}

The simplest example is~$\b=\sum_{z\in\Z^2}\xi_z\varphi(\cdot-z)$, where the~$\xi_z$ are independent and uniformly distributed on the unit circle, and~$\varphi$ is a radial function with values in~$[0,1]$, not identically zero, supported in a disk of diameter less than one. In this case~$Q$ is half the square of the integral of~$\varphi$. In general, \textup{(P1)} and~\textup{(P3)} imply that the expectation of~$\b$ has average zero over a unit square, and that the left side of~\eqref{e.Q} is a multiple of the identity. So~\textup{(P4)} is a condition on one number.

By induction, \textup{(P2)} extends to finitely many sets with mutual distances at least one.

\subsection{Homogenization}
\label{ss.intro.homogenization}

Our first theorem compares the Dirichlet problem for~$\cL$ in a large domain with that for a multiple of the Laplacian.

\begin{theoremA}[Homogenization]
\label{t.A}
There are~$\eta_0>0$ and~$C_0<\infty$, depending on the law of~$\b$, and for every~$\eta\in(0,\eta_0]$ a number~$\ahom=\ahom(\eta)\in[\nf34,\nf43]$ and a random length~$\mathcal X\geq4$ with
\begin{equation*}
\P\bigl[\mathcal X>R\bigr]\leq C_0(\log R)^{-100}\qquad\mbox{for every}\ R\geq4\,,
\end{equation*}
such that the following holds. Let~$U$ be a bounded Lipschitz domain. There is~$C<\infty$, depending on~$U$ and the law of~$\b$, but not on~$\eta$, such that for every~$R\geq\mathcal X$, $f\in H^1(U)$ and~$h\in H^2(U)$, the solutions of
\begin{equation*}
\left\{
\begin{aligned}
& -\Delta u_R+\eta R\,\b(R\,\cdot)\cdot\nabla u_R=f & \mbox{in} & \ U\,,\\
& u_R=h & \mbox{on} & \ \partial U\,,
\end{aligned}
\right.
\qquad\mbox{and}\qquad
\left\{
\begin{aligned}
& -\ahom\Delta\bar u=f & \mbox{in} & \ U\,,\\
& \bar u=h & \mbox{on} & \ \partial U\,,
\end{aligned}
\right.
\end{equation*}
satisfy
\begin{equation}
\label{e.quenched.rate}
\|u_R-\bar u\|_{L^2(U)}\leq C\Bigl(\frac{\log\log R}{\log R}\Bigr)^{\!\nf12}\bigl(\|f\|_{H^1(U)}+\|h\|_{H^2(U)}\bigr)\,.
\end{equation}
\end{theoremA}

Together with the interior estimates of Section~\ref{s.elliptic}, this theorem implies, by classical arguments which we do not reproduce, the quenched invariance principle: for almost every realization of the drift, the process~$t\mapsto R^{-1}X_{R^2t}$ with~$X_0=0$ converges in law, as~$R\to\infty$, to a Brownian motion with generator~$\ahom\Delta$.

The first problem is the Dirichlet problem for~$\cL$ in the large domain~$RU$, written in the variable~$x/R$. Its drift has size~$\eta R$ and varies at the scale~$1/R$. In the limit this large and rapidly varying drift leaves only the factor~$\ahom$.

The solution~$u_R$ is also an expectation over the trajectories of the particle in a fixed environment. If~$\tau$ is the exit time from~$RU$ and~$\bfE^x$ is the expectation for the starting point~$x$, then, for~$x\in U$,
\begin{equation*}
u_R(x)=\bfE^{Rx}\biggl[h\Bigl(\frac{X_\tau}R\Bigr)+\frac1{R^2}\int_0^\tau f\Bigl(\frac{X_t}R\Bigr)\,dt\biggr]\,.
\end{equation*}
With~$f=0$ this is the average of the boundary data with respect to the distribution of the exit point. With~$h=0$ and~$f=1$ it is the mean exit time, divided by~$R^2$. The theorem says that these expectations are close to those of a Brownian motion with generator~$\ahom\Delta$, in mean square over the starting points.

The theorem is quenched. For almost every realization of the drift the length~$\mathcal X$ is finite, and above it the estimate holds at all scales, in all domains and for all data. The exponent~$100$ can be replaced by any other number, if~$\eta_0$ and the constants are chosen accordingly. Since the constants do not depend on~$\eta$, the estimate does not deteriorate as~$\eta\to0$, although the logarithms become visible only at scales which tend to infinity.

The double logarithm is the price for an estimate at all scales at once, and by Theorem~\ref{t.C} below it cannot be removed. At a single scale it is not needed: for every~$R\geq2$ and~$\eps>0$ the solutions satisfy, with probability at least~$1-\eps$,
\begin{equation}
\label{e.single.scale}
\|u_R-\bar u\|_{L^2(U)}\leq C(\log R)^{-\nf12}\bigl(\|f\|_{H^1(U)}+\|h\|_{H^2(U)}\bigr)
\end{equation}
for all~$f\in H^1(U)$ and~$h\in H^2(U)$, where~$C$ depends on~$U$, $\eps$ and the law of~$\b$.

\subsection{The renormalization group argument}
\label{ss.intro.rg}

A short heuristic argument predicts the behavior of~$\cL$ at large scales, including the constants. We give it in terms of the equation and its coefficients. It goes from one length to a larger one, like the elimination of a shell of scales in the physics literature~\cite{Fisher84,BG90}, but it uses the objects of the proof. The computations are in Section~\ref{s.picture}.

The argument begins with an exact identity, which we call the gauge (Lemma~\ref{l.gauge}). At each length~$r$ there are an explicit density~$\rho_r>0$ and an explicit vector field~$\ee_r$, the \emph{residual}, such that
\begin{equation*}
\eta\rho_r\b=\ee_r-\nabla\rho_r-J\nabla k_r\,,
\qquad
\rho_r-1=r^2\,\nabla\cdot\ee_r
\qqand
k_r=r^2\curl\ee_r\,.
\end{equation*}
Here~$J$ is the counterclockwise rotation by a quarter turn, and~$\curl\ee=\partial_1\ee_2-\partial_2\ee_1$. If the starting point of the particle is distributed according to Lebesgue measure, then~$\rho_r$ is the density of its position after an independent exponential time with mean~$r^2$. The residual is an average of the field~$\eta\rho_r\b$ over distances of order~$r$. It follows that
\begin{equation*}
\rho_r\,\cL u=-\nabla\cdot(\a_r\nabla u)+\ee_r\cdot\nabla u\,,
\qquad
\a_r=\rho_r\Id-k_rJ\,,
\end{equation*}
for every smooth function~$u$. The drift at scales smaller than~$r$ has thus become a coefficient. Its gradient part, which traps the particle, is a fluctuation of the conductivity, and its divergence-free part, which carries the particle along, is a skew-symmetric matrix. The two are given by the divergence and by the curl of the residual.

We pass from a length~$s$ to a larger length~$r$. Suppose that at large distances the field~$\a_s$ acts like~$\ahom_s\Id$ for a number~$\ahom_s$, and that the residual~$\ee_s$ is small. By isotropy the integral of its covariance is a multiple of the identity, which we write as~$\eta^2Q_s\,\Id$. The exact definitions of these numbers are~\eqref{e.running} and~\eqref{e.running.Q} below. We compare the two gauges and write
\begin{equation*}
\rho_r=(1+\varphi)\,\rho_s
\qqand
k_r=(1+\varphi)\,k_s+\ahom_s\kappa\,.
\end{equation*}
Then
\begin{equation*}
\a_r=(1+\varphi)\,\a_s-\ahom_s\kappa J
\qqand
\ee_r=(1+\varphi)\,\ee_s+\a_s^t\nabla\varphi+\ahom_sJ\nabla\kappa\,.
\end{equation*}
Since~$\a_s$ acts like~$\ahom_s\Id$, the field~$\a_r$ acts like~$\ahom_s\bigl((1+\varphi)\Id-\kappa J\bigr)$, and to first order
\begin{equation*}
\ee_s-\ee_r=-\ahom_s\bigl(\nabla\varphi+J\nabla\kappa\bigr)\,.
\end{equation*}
So~$\varphi$ and~$\kappa$ describe the gradient part and the divergence-free part of the drift between the two scales.

The new diffusivity is the homogenized matrix of~$\a_r$. To second order,
\begin{equation}
\label{e.intro.cancel}
\ahom_r=\ahom_s\Bigl(1-\frac12\,\E[\varphi^2]+\frac12\,\E[\kappa^2]\Bigr)\,.
\end{equation}
Fluctuations of the conductivity lower the effective diffusivity, and a skew-symmetric part raises it. The two parts are equally strong. Indeed, to first order~$-\ahom_s\Delta\varphi$ and~$-\ahom_s\Delta\kappa$ are the divergence and the curl of~$\ee_s-\ee_r$, and~$\ee_r$ is an average of~$\ee_s$. We test the divergence and the curl of~$\ee_s$ with a function~$\psi$ which varies at a scale much larger than~$s$. Up to the sign, this gives
\begin{equation*}
\int_{\R^2}\ee_s\cdot\nabla\psi
\qqand
\int_{\R^2}\ee_s\cdot J\nabla\psi\,.
\end{equation*}
Since the integral of the covariance of~$\ee_s$ is a multiple of the identity, both integrals have a variance close to~$\eta^2Q_s\int|\nabla\psi|^2$. Hence~$\E[\varphi^2]$ and~$\E[\kappa^2]$ are equal to leading order, and the two effects cancel.

It remains to find the strength of~$\ee_r$. Since~$\a_s$ acts like~$\ahom_s\Id$, the averages of~$\a_s^t\nabla\varphi$ and~$J\nabla\kappa$ over large regions are small. So the averages of~$\ee_r$ over distances much larger than~$r$ are close to those of~$(1+\varphi)\,\ee_s$, and the factor~$1+\varphi$ changes the strength in two ways. The first is a \emph{screening}: the part of the drift at scales larger than~$r$ changes the density, and the average of this change times~$\ee_s$ points against this part and weakens it. The second is a \emph{new noise}: the product of~$\varphi$ and~$J\nabla\kappa$ has a component at large scales, and this is a new random drift. We measure the strength relative to the diffusivity, by
\begin{equation}
\label{e.running.g}
\hat g_r=\frac{\eta^2Q_r}{4\pi\ahom_r^2}\,.
\end{equation}
Per unit of~$\log r$, the screening multiplies the strength by~$1-2\hat g_r$, and the new noise by~$1+\hat g_r$, see Subsection~\ref{ss.pairings}. Since the diffusivity does not change to this order,
\begin{equation*}
r\frac{d\hat g_r}{dr}=-\hat g_r^2\,.
\end{equation*}
To leading order the inverse of~$\hat g_r$ thus increases by~$\log2$ from~$r$ to~$2r$, whatever its value and the law of~$\b$ are. Therefore~$\hat g_r$ is close to~$1/\log r$ at very large scales.

The cancellation in~\eqref{e.intro.cancel} is not exact at the next order. The computation in Subsection~\ref{ss.structure} gives
\begin{equation*}
r\frac{d\ahom_r}{dr}=-2\,\ahom_r\,\hat g_r^2\,.
\end{equation*}
Since~$\hat g_r^2$ is integrable with respect to~$dr/r$, the diffusivity converges to a limit~$\ahom$. By the equation for~$\hat g_r$, the integral of~$\hat g_t^2$ from~$r$ to infinity is~$\hat g_r$. Hence~$\ahom_r-\ahom$ is close to~$2\ahom\hat g_r$, and at very large scales to~$2\ahom/\log r$.

\subsection{The flow of the coupling}
\label{ss.intro.flow}

Our second theorem says that these predictions are correct. We compare the running coupling~$\hat g_r$ with the solution of the ideal equation
\begin{equation}
\label{e.ideal.flow}
r\frac{d}{dr}g_r=-g_r^2
\end{equation}
which has the value~$g_0=\eta^2Q/(4\pi)$ at~$r=1$, that is, with
\begin{equation}
\label{e.g}
g_r=\bigl(g_0^{-1}+\log r\bigr)^{-1}\,,\qquad r\geq1\,.
\end{equation}
For~$0<r<1$ we write~$g_r=g_0$. The numbers~$\ahom_r$ and~$Q_r$ are defined in terms of the particle.

Let~$X$ be the diffusion process with generator~$-\cL$, let~$\bfP^x$ be its law with~$X_0=x$ for a given~$\b$, and let~$T_r$ be an exponential random variable with mean~$r^2$, independent of~$X$ and~$\b$. We write
\begin{equation}
\label{e.resolvent}
\sfP_rf(x)=\bfE^x\bigl[f(X_{T_r})\bigr]=(1+r^2\cL)^{-1}f(x)\,.
\end{equation}
Since the drift is bounded, the law of~$X$ is determined by~$\cL$~\cite[Theorem~7.2.1]{SV06}. The second equality in~\eqref{e.resolvent} follows from It\^o's formula for functions in~$W^{2,p}_{\mathrm{loc}}(\R^2)$ with~$p>2$. It holds for functions of at most polynomial growth, for which the first one defines the last expression. The \emph{running diffusivity}~$\ahom_r$ is defined by
\begin{equation}
\label{e.running}
\E\biggl[\int_{[0,1)^2}\bfE^x\bigl[|X_{T_r}-x|^2\bigr]\,dx\biggr]=4r^2\,\ahom_r\,,
\end{equation}
and the \emph{running strength}~$Q_r$ of the drift by
\begin{equation}
\label{e.running.Q}
\int_{\R^2}\int_{[0,1)^2}\cov\bigl[\sfP_r\b(y),\sfP_r\b(y+z)\bigr]\,dy\,dz=Q_r\,\Id\,.
\end{equation}
The \emph{running coupling}~$\hat g_r$ is defined by~\eqref{e.running.g} with these two numbers.

A planar Brownian motion with generator~$\ahom\Delta$ has mean square displacement~$4\ahom t$ at the time~$t$, so~$\ahom_r$ is the diffusivity which one reads off from the second moment of the displacement after a time of order~$r^2$. This second moment is annealed, that is, averaged over the trajectories and over the drift. It is the sum of the variance of~$X_{T_r}$ in a given drift and of the square of the mean displacement in this drift, both averaged over the drift. The field~$\sfP_r\b$ is the drift averaged over the positions which the particle, started at a given point, reaches in this time. It replaces the average of~$\b$ over a square of side~$r$, and~$Q_r$ replaces~$Q$ in~\eqref{e.Q}. The running coupling is the square of the relative size of drift and diffusion at the scale~$r$, up to a numerical factor. The normalization is that of the physics literature~\cite[(4.43)]{BG90}.

\begin{theoremA}[The flow]
\label{t.B}
There are~$\eta_0>0$ and~$C<\infty$, depending on the law of~$\b$, such that for every~$\eta\in(0,\eta_0]$ and~$r\geq1$, with~$\ahom$ as in Theorem~\ref{t.A},
\begin{equation*}
|\ahom_r-\ahom|\leq C g_r
\qquad\mbox{and}\qquad
\Bigl|\frac{\hat g_r}{g_r}-1\Bigr|\leq Cg_r^{\nf1{10}}\,.
\end{equation*}
If~$r\geq g_r^{-\nf1{16}}$, then
\begin{equation*}
\bigl|\ahom_r-\ahom-2\ahom\,g_r\bigr|\leq Cg_r^{\nf{11}{10}}\,.
\end{equation*}
In particular, $\hat g_r\log r\to1$ and~$(\ahom_r-\ahom)\log r\to2\ahom$ as~$r\to\infty$.
\end{theoremA}

The strength of the drift thus satisfies~$\eta^2Q_r\log r\to4\pi\ahom^2$. The function~$g_r$ has two regimes, which are separated by the scale at which
\begin{equation*}
\log r=g_0^{-1}=\frac{4\pi}{\eta^2Q}\,.
\end{equation*}
At much smaller scales the coupling is close to its initial value~$g_0$, and the logarithms are not visible. At much larger scales it is close to~$1/\log r$, whatever~$\eta$ and the law of~$\b$ are.

The exponents~$\nf1{10}$, $\nf{11}{10}$ and~$\nf1{16}$ are those which the proof gives.

The number~$2$ in the last limit of Theorem~\ref{t.B} belongs to the annealed second moment. In a given drift the particle has the mean displacement~$\bfE^x[X_{T_r}]-x$, and the average of its square is close to~$2\ahom r^2g_r$. This is of the same order as the correction to~$4r^2\ahom$. By subtracting it we find that the variance of~$X_{T_r}$ in a given drift, averaged over the drift and over~$x\in[0,1)^2$, is close to~$4r^2\ahom(1+\frac32g_r)$. For large~$r$ this means
\begin{equation*}
4r^2\,\ahom\Bigl(1+\frac3{2\log r}\Bigr)
\qquad\mbox{in place of}\qquad
4r^2\,\ahom\Bigl(1+\frac2{\log r}\Bigr)
\end{equation*}
for the second moment. This is proved in Proposition~\ref{p.variance}. The limit~$\ahom$ is the same. The formal computation in Subsection~\ref{ss.structure} predicts that the number~$2$ does not depend on the law of the time, but that the number~$\nf32$ does.

Theorem~\ref{t.B} also explains the rate in Theorem~\ref{t.A}. At the scale~$R$ the drift has a size of order~$g_R^{\nf12}$ relative to the diffusion. A constant drift of this size changes the solution of the Dirichlet problem by an amount of the same order, so we do not expect a better exponent in~\eqref{e.single.scale}. At scales which are far apart the drifts are almost independent and almost Gaussian, and there are of order~$\log R$ such scales between~$R^{\nf12}$ and~$R$. As in the law of the iterated logarithm, the largest of these drifts exceeds the typical one by a factor of order~$(\log\log R)^{\nf12}$. This is visible for the simplest boundary values, and Theorem~\ref{t.B} determines the constant.

\begin{theoremA}[Sharpness]
\label{t.C}
Let~$U$ be a bounded Lipschitz domain, let~$\lambda_1(U)$ be the first eigenvalue of~$-\Delta$ in~$U$ with zero boundary values, and let~$\eta\in(0,\eta_0]$. Almost surely, the solutions~$u_R$ of Theorem~\ref{t.A} for~$f=0$ and~$h(x)=x_1$ satisfy
\begin{equation*}
\limsup_{R\to\infty}\Bigl(\frac{\log R}{\log\log R}\Bigr)^{\!\nf12}\|u_R-x_1\|_{L^2(U)}=\frac{\sqrt{8\pi}}{\lambda_1(U)}\,.
\end{equation*}
\end{theoremA}

Here~$\bar u=x_1$, and the limit depends neither on the law of~$\b$ nor on~$\eta$. To see where it comes from, let~$F\in L^2(U)$ and let~$\psi\in H^1_0(U)$ solve~$-\Delta\psi=F$. By Theorem~\ref{t.B} the drift at the scale~$R$, divided by~$\ahom$, acts like a noise whose covariance has the integral~$4\pi/\log R$. To first order, the integral of~$(u_R-x_1)F$ is, up to the sign, the integral of~$\psi$ times one component of this noise, and its variance is~$4\pi\|\psi\|_{L^2(U)}^2/\log R$. The law of the iterated logarithm contributes the factor~$(2\log\log R)^{\nf12}$, and the largest value of~$\|\psi\|_{L^2(U)}$ for~$\|F\|_{L^2(U)}=1$ is~$\lambda_1(U)^{-1}$. The proof is in Section~\ref{s.sharp}.

\subsection{The critical dimension}
\label{ss.critical}

The weak-disorder expansion of Derrida and Luck~\cite{DerridaLuck83} and the renormalization group calculations of Luck~\cite{Luck83} and Fisher~\cite{Fisher84} identified two as the critical dimension for diffusion in a random drift with short-range correlations. Fisher predicted a mean square displacement linear in the time~$t$ for~$d\geq2$, with a universal correction of relative order~$1/\log t$ if~$d=2$, and subdiffusion in dimension~$2-\eps$.

In two dimensions the prediction depends on the structure of the drift. For an isotropic drift, the Fourier transform of the covariance, averaged over a cell, has at low frequencies~$\xi$ the form
\begin{equation}
\label{e.spectrum}
Q_L\,\frac{\xi\otimes\xi}{|\xi|^2}+Q_T\Bigl(\Id-\frac{\xi\otimes\xi}{|\xi|^2}\Bigr)\,,
\end{equation}
with~$Q_T=0$ for a gradient and~$Q_L=0$ for a divergence-free field. For divergence-free drifts, the predicted mean square displacement grows like~$t(\log t)^{\nf12}$~\cite{FFQSS85}. For gradients it grows like a power of~$t$ with an exponent smaller than one, which depends on the strength of the disorder, and the beta function of the coupling vanishes at every order of perturbation theory~\cite{BCGLD87,HPV88}; see also~\cite{KLY85,KLY86}. If both parts are present, then they are predicted to become equally strong at large scales, and only logarithmic corrections to diffusion are expected~\cite{FFQSS85,BG90}. If~$Q_L=Q_T$, for instance if the two components of the drift are independent and have the same law, then the predicted mean square displacement is~$4\ahom t(1+4/\log t)$ for large~$t$~\cite[(4.47)]{BG90}.

This is the case of our drift. If the range of dependence is finite, then the Fourier transform is continuous at~$\xi=0$, and its value there is the integral~$Q\,\Id$ of the covariance in~\eqref{e.Q}. Hence~$Q_L=Q_T=Q$, and Theorem~\ref{t.B} gives the predicted correction, with the exponential time~$T_r$ in place of the fixed time~$t=r^2$. The assumption~$Q>0$ says that the two parts do not vanish. Isotropic drifts with two different positive numbers~$Q_L$ and~$Q_T$ have correlations of long range, and our theorems do not cover them. The predictions concern averages over the environment, as does Theorem~\ref{t.B}, whereas Theorem~\ref{t.A} holds in almost every fixed environment.

\smallskip

The rigorous theory of diffusion in small isotropic random drifts was begun by Bricmont and Kupiainen~\cite{BK91} for random walks and by Sznitman and Zeitouni~\cite{SZ06} for diffusions. It concerns dimensions~$d\geq3$, where a small disorder is irrelevant on large scales. Later work treated exit laws~\cite{BZ88,BB,FehrmanEJP}, exit times~\cite{FehrmanAIHP}, invariant measures~\cite{Fehrman} and quantitative homogenization~\cite{ABFKL}. For small isotropic perturbations of the simple random walk on~$\Z^2$, Baur~\cite{Baur13} observed that the disorder does not contract at leading order, and listed the proof of the expected diffusive behavior as an open problem. Bolthausen's lecture notes~\cite{Bolthausen15} call two dimensions the difficult borderline case. We know of no earlier proof of homogenization, or of the logarithmic decay of the coupling, for two-dimensional drifts under our assumptions.

More is known in the critical case if the structure of the drift gives the invariant measure. For the curl of a Gaussian free field which is smoothed on the unit scale, bounds were proved for the annealed second moment of the displacement, in which one averages over the trajectories and over the drift. T\'oth and Valk\'o~\cite{TV12} proved that it grows faster than~$t$, and Cannizzaro, Haunschmid-Sibitz and Toninelli~\cite{CHT22} that it grows like~$t(\log t)^{\nf12}$, up to double logarithms, both in the sense of the Laplace transform. Chatzigeorgiou, Morfe, Otto and Wang~\cite{CMOW25} proved the growth like~$t(\log t)^{\nf12}$ without these restrictions, by means of the effective diffusivity with an infrared cutoff. The annealed second moment contains, besides the variance of the position of the particle in a given drift, the square of its mean displacement. Superdiffusion is a statement about this variance. It was proved in~\cite{ABK.SD}, with the asymptotics of the quenched variance and a quenched invariance principle. For the gradient of a log-correlated Gaussian potential, the anomalous scaling limit was found in~\cite{ABK.log}, with the predicted exponent in two dimensions. For our drift no invariant density is known, and there may be none. Perrel and Sabot~\cite{PS25} proved for centered, recurrent random walks in planar Dirichlet environments that no invariant measure for the environment seen from the particle is absolutely continuous with respect to the law of the environment.

Marginal couplings which decay like the inverse of the logarithm of the scale have been treated rigorously in statistical field theory, for instance for the lattice~$\varphi^4$ model~\cite{GK85} and for the weakly self-avoiding walk~\cite{BBS15} in four dimensions.

\subsection{From the argument to a proof}
\label{ss.method}

The argument of Subsection~\ref{ss.intro.rg} is not a proof, for four reasons.

First, it does not say in which sense the field~$\a_r$ acts like~$\ahom_r\Id$. This field contains the contributions of all smaller scales. The factors~$1+\varphi$ of all these scales multiply, and the same heuristics predict that the logarithm of the product has a variance close to
\begin{equation*}
2\log\frac{g_0}{g_r}\,,
\end{equation*}
which tends to infinity. While the homogenized matrix converges, the coefficients become unbounded, and there is no bound for their ellipticity which holds at all scales.

Second, nothing decreases by a power of the scale. In dimensions~$d\geq3$ a proof may lose a constant factor at each scale, because the drift gains more. Here the product of these factors would be a power of~$r$, and the coupling decreases only by a factor of about~$1-g_r\log2$ at each dyadic scale.

Third, the right side of~\eqref{e.ideal.flow} is of fourth order in the drift. It has to be separated from the terms of second order, which are much larger, and from the terms of all higher orders.

Fourth, there are regions in which the drift is not small. We can bound their probability only by a power of~$1/\log r$, so we cannot exclude them at any scale.

\smallskip

The gauge is explicit at every length, and the integral of the covariance of the residual is exactly~$\eta^2Q_r\,\Id$ (Lemma~\ref{l.covariance}). In the companion paper~\cite{ABFKL}, in dimensions~$d\geq3$, the density is built by successive corrections. This is possible because the residual decreases by a power of the scale.

The coarse-grained matrices of quantitative homogenization~\cite{AS,AKM,AK25} say in which sense~$-\nabla\cdot\a_r\nabla$ is close to~$-\ahom_r\Delta$. They are defined by a variational problem in a square, and they need no uniform ellipticity. If the matrix of a square and those of its subsquares are close to the matrix of~$\ahom_r\Id$, then the flux of every solution is close to~$\ahom_r$ times its gradient, in a weak norm. We call the distance the \emph{excess}. 

The renormalization of these matrices follows~\cite{ABK}, where the drift is divergence free. If the excess is small in most squares of one scale, then subadditivity, concentration and the comparison with harmonic functions make it still smaller at a larger scale. The drift at the scales between the two enters the coefficient field and increases the excess, and this gain compensates for the increase.

\smallskip

The proof is an induction on the scale, and it carries two quantities: the size of the residual, and the excess. At each scale it goes through the following steps. The flow answers the third objection, the residual the second, and the density and the excess the first and the fourth.
\begin{itemize}
\item \emph{The flow.} We express the resolvent~$\sfP_r$ through that at a slightly shorter length~$s$, and expand it around the resolvent of~$-\ahom_s\Delta$. The terms up to fourth order give~\eqref{e.ideal.flow}, and the others are smaller by a power of~$g_r$.
\item \emph{The density.} Its logarithm changes by a small and almost independent increment on every dyadic scale. This bounds the moments of~$\rho_r$ and~$\rho_r^{-1}$ by powers of~$\log r$. The bounds are derived at each scale from the increments at all smaller scales, and they are not part of the induction hypothesis.
\item \emph{The residual.} At the new scale it is an average of the old one. Lemma~\ref{l.covariance} and the flow determine its variance to leading order, so the constant in its bound does not grow with the scale.
\item \emph{The excess.} In essence, it is at most half the excess at a shorter length plus a constant times the new residual, see~\eqref{e.toy}. In the few squares in which the drift is not small, only the moments of the density are used.
\end{itemize}
The bound for the excess is the precise form of the statement that~$\a_r$ acts like~$\ahom_r\Id$ at the scale~$r$. The equation for~$\hat g_r$ and the convergence of~$\ahom_r$ are proved in the first step, where the bounds for the residual and the excess at a shorter length justify the expansion.

The hypotheses enter as follows. Independence, \textup{(P2)}, is used at every scale, to show that averages of centered quantities are small. The isotropy~\textup{(P3)} centers these quantities and makes the running constants scalars. The nondegeneracy~\textup{(P4)} says that the coupling is positive at the scale one. The dimension enters twice, through the critical scaling and through a proof of Harnack's inequality which uses that a large connected subset of the plane has a large projection to one of the axes.

The gauge, the coarse-grained matrices and the induction work with distances and not with frequencies. Fourier analysis enters only in individual estimates. Its main use is in the expansion for the flow. There the mean of the random corrections is included in the operator around which we expand, so this operator commutes only with the translations in~$\Z^2$. The Floquet--Bloch decomposition reduces it to operators on periodic functions, and the behavior of its kernel at large distances is determined to leading order by a scalar function of the frequency (Subsections~\ref{ss.FL.mean}, \ref{ss.FL.clusters}, \ref{ss.FL.coupling} and~\ref{ss.FL.variance}). Elsewhere Fourier series and Plancherel's identity prove properties of fractional norms (Subsections~\ref{ss.TK.dual}, \ref{ss.TK.interior} and~\ref{ss.FL.square}), and they are applied to the mean of the drift, which is periodic (Subsection~\ref{ss.FL.limit}), to the restrictions of a function to circles (Subsection~\ref{ss.EX.ratios}) and to test functions (Subsection~\ref{ss.CU.leading}).

\subsection{Use of AI}
\label{ss.ai}

The high-level proof outline, and the idea to make it rigorous using the coarse-graining theory~\cite{AK25}, are due to the authors. The detailed proof was developed, and this paper was written, by AI agents. They started from the method of~\cite{ABK}, from that of the companion paper~\cite{ABFKL}, and from a detailed outline which other AI agents had written, and from which the proof departs in several places. Every statement and every proof was checked by agents other than those which wrote it. Theorems~\ref{t.A}, \ref{t.B} and~\ref{t.C}, the estimate~\eqref{e.single.scale} at a single scale and Proposition~\ref{p.variance}, with everything they use, have been proved in Lean from the standard library Mathlib. The Lean code was also written by AI agents. It is available at
\begin{center}
\url{https://github.com/scottnarmstrong/drift-problem-2d}\,.
\end{center}

\subsection{Organization and conventions}
\label{ss.organization}

Section~\ref{s.picture} explains Theorems~\ref{t.A} and~\ref{t.B} by formal computations. Section~\ref{s.gauge} introduces the gauge, which puts the operator in divergence form, and the induction statement. Section~\ref{s.outline} states the principal propositions, explains their proofs, and deduces Theorems~\ref{t.A} and~\ref{t.B} from them.

Part~II proves the propositions. Section~\ref{s.small} treats the small scales, where the induction begins. Section~\ref{s.elliptic} contains the elliptic estimates for operators in the gauge, Section~\ref{s.flow} the flow, and Section~\ref{s.harnack} the Dirichlet problem and Harnack's inequality. The density is estimated in Sections~\ref{s.density} and~\ref{s.moments}. Sections~\ref{s.residual} and~\ref{s.excess} carry the two quantities of the induction from one scale to the next. Section~\ref{s.sharp} proves Theorem~\ref{t.C}.

\smallskip

We use the following conventions.
\begin{itemize}
\item The letters~$C$ and~$c$ denote positive constants which depend only on the law of~$\b$. Any other dependence is written, as in~$C(p)$.

\item Squares are open, with sides parallel to the coordinate axes, and~$\cu$ always denotes a square. We write~$t\cu$ for the square with the same center and~$t$ times the side, and~$\cu_r(x)$ for the square with center~$x$ and side~$r$. The disk of radius~$r$ and center~$x$ is~$B_r(x)$, and~$\fint_V$ is the average over the set~$V$. An underline marks a normalized norm, as in~$\|f\|_{\L^p(V)}=\bigl(\fint_V|f|^p\bigr)^{\nf1p}$.

\item An estimate holds in units of a length~$r$ if it holds after the change of variables~$x\mapsto rx$.

\item The theorems depend only on the law of~$\b$. So we may take as probability space the set of the vector fields~$\b$ with~$|\b|\leq1$, with the weak topology of~$L^2_{\mathrm{loc}}(\R^2)$, which is compact and metrizable. The solutions of our equations depend continuously on~$\b$, locally uniformly, and by Harnack's inequality the normalized positive solutions form a compact set. Therefore suprema over solutions are measurable. The conditional law of the drift, given its restriction to an open set, exists and is almost surely carried by the drifts with the same restriction. Expectations of operators are defined weakly.

\item Equations and inequalities between random fields hold almost everywhere and almost surely.
\end{itemize}
\section{Heuristics}
\label{s.picture}

The computations of this section are formal. They carry out the argument of Subsection~\ref{ss.intro.rg}, and they show where the logarithms come from, why they make the drift weaker, why the diffusivity converges, and why one cannot expect the density to be bounded. The rigorous counterparts are the propositions of Section~\ref{s.outline}.

\subsection{Criticality and the first logarithm}
\label{ss.critical.scaling}

Consider for a moment a drift with a finite range of dependence in~$\R^d$. By the central limit theorem, its average over a cube of side~$r$ has size of order~$r^{-\nf d2}$. In units in which the cube has side one, a drift is multiplied by~$r$, while the Laplacian does not change. Relative to the diffusion, the drift at the scale~$r$ has therefore a size of order
\begin{equation*}
\eta\,r\cdot r^{-\nf d2}=\eta\,r^{1-\nf d2}\,.
\end{equation*}
In dimensions~$d\geq3$ this is a negative power of~$r$. In dimension one the drift grows. In dimension two its size does not depend on~$r$, and one has to look at the next order.

The average over a cube is only a first approximation to the drift which acts at the scale~$r$. The equation weights the points of the cube by a density, which depends on the drift itself. This is the reason for the resolvent~$\sfP_r$ in the definition~\eqref{e.running.Q} of the running strength. The influence of the drift on the density is linear in~$\eta\b$ to leading order, and in the covariance it produces a term of the fourth order which grows with~$r$. The next subsections compute this term and find
\begin{equation}
\label{e.first.log}
\eta^2Q_r=\eta^2Q-\frac{(\eta^2Q)^2}{4\pi}\log r+\cdots\,.
\end{equation}

The correction in~\eqref{e.first.log} is small at first, since it is quadratic in~$\eta^2Q$. But every dyadic scale contributes the same amount, and when~$\log r$ is comparable to~$\eta^{-2}$ the correction is as large as the main term. The terms of higher order are then equally large, and the expansion says nothing.

The renormalization group avoids this difficulty by never expanding over many scales at once. Suppose that we know the diffusivity~$\ahom_s$ and the strength~$Q_s$ of the drift at a length~$s$. We consider a length~$r$ which is larger, but not very much larger, and we expand around~$-\ahom_s\Delta$ instead of the Laplacian. The computation which leads to~\eqref{e.first.log} then gives, for the running coupling,
\begin{equation}
\label{e.step}
\hat g_r=\hat g_s-\hat g_s^2\log\frac rs+\cdots\,.
\end{equation}
The correction is small as long as~$\hat g_s\log(r/s)$ is small, and the terms left out are smaller by a power of~$\hat g_s$. Passing to a differential equation, we obtain~\eqref{e.ideal.flow} for~$\hat g_r$, up to terms of higher order. In terms of the inverse coupling, this says that
\begin{equation*}
r\frac{d}{dr}\,\frac1{\hat g_r}=1+\cdots\,,
\end{equation*}
with an error which is a power of~$\hat g_r$. This is why the initial value is forgotten, and why the errors, although there are infinitely many of them, are of lower order than the sum of the main terms.
\subsection{The cancellation}
\label{ss.onestep}

We compute the effect of one step on the diffusivity to first order in~$\hat g_s$. Let~$\sigma=\ahom_s$, and let~$\varphi$ and~$\kappa$ be the functions of Subsection~\ref{ss.intro.rg}, which compare the gauges at the lengths~$s$ and~$r$. To first order
\begin{equation}
\label{e.potentials}
-\sigma\Delta\varphi=\nabla\cdot(\ee_s-\ee_r)
\qqand
-\sigma\Delta\kappa=\curl(\ee_s-\ee_r)\,.
\end{equation}
Let~$\Gamma(x)=-(2\pi\sigma)^{-1}\log|x|$ be the fundamental solution of~$-\sigma\Delta$. To this order~$\ee_r$ is an average of~$\ee_s$ over distances of order~$r$, so that the contributions of~$\ee_s$ and~$\ee_r$ to a potential cancel at larger distances. Up to terms which do not grow with~$r/s$, therefore,
\begin{equation*}
\varphi(x)=\int_{s<|x-y|<r}\nabla\Gamma(x-y)\cdot\ee_s(y)\,dy
\qqand
\kappa(x)=\int_{s<|x-y|<r}J\nabla\Gamma(x-y)\cdot\ee_s(y)\,dy\,.
\end{equation*}
The covariance of~$\ee_s$ has a range of order~$s$ and the integral~$\eta^2Q_s\,\Id$. The two kernels are orthogonal to each other and have the same length~$(2\pi\sigma|x|)^{-1}$ at every point. Hence~$\varphi$ and~$\kappa$ are uncorrelated to leading order, and they have the same variance
\begin{equation}
\label{e.octave.variance}
\E[\varphi^2]=\E[\kappa^2]=\eta^2Q_s\int_{s<|x|<r}\frac{dx}{(2\pi\sigma|x|)^2}=2\hat g_s\log\frac rs\,.
\end{equation}

The field~$\a_r$ acts like~$\sigma(\Id+B)$ with the centered field~$B=\varphi\Id-\kappa J$. Let~$\Pi$ be the projection of~$L^2$ onto the gradients. The corrector for the slope~$p$ has the gradient~$-\Pi(Bp)$ to first order, and so the homogenized matrix is~$\sigma(\Id-\E[B\,\Pi B])$ to second order. By isotropy~$\Pi$ acts on the average like the factor~$\nf12$. Since~$J^2=-\Id$, and since~$\varphi$ and~$\kappa$ are uncorrelated, we find~$\E[B\,\Pi B]=\nf12\,(\E[\varphi^2]-\E[\kappa^2])\,\Id$. This is~\eqref{e.intro.cancel}, and by~\eqref{e.octave.variance} the two terms cancel.

\subsection{Four pairings}
\label{ss.pairings}

We turn to the strength of the drift, and compute the correction in~\eqref{e.step} in the same way as the proof. We expand the resolvent at the length~$r$ around the length~$s$, and the logarithm comes from pairs of points at all distances between~$s$ and~$r$. The unit of length is now~$s$, and~$\theta=(s/r)^2$. Suppose that at the length~$s$ the operator is
\begin{equation*}
-\ahom_s\Delta+\mathbf v\cdot\nabla\,,
\end{equation*}
where~$\mathbf v=(v_1,v_2)$ is a small centered random field which is stationary, isotropic in law and independent at distances larger than one. Its covariance has the integral~$\eta^2Q_s\,\Id$. By~\eqref{e.resolvent}, the drift observed at the length~$r$ is
\begin{equation*}
\theta\,\bigl(\theta-\ahom_s\Delta+\mathbf v\cdot\nabla\bigr)^{-1}\mathbf v\,.
\end{equation*}
Let~$G=(\theta-\ahom_s\Delta)^{-1}$. We use the same letter for the kernel of this operator, which is a radial function. The expansion in powers of~$\mathbf v$ is, with summation over repeated indices,
\begin{equation}
\label{e.chains}
\theta\,\bigl(\theta-\ahom_s\Delta+\mathbf v\cdot\nabla\bigr)^{-1}v_i
=\theta\,G\,\bigl(v_i-v_j\,\partial_jG\,v_i+v_j\,\partial_jG\,v_k\,\partial_kG\,v_i-\cdots\bigr)\,,
\end{equation}
where each operator acts on everything to its right. The second term, for instance, is the function
\begin{equation*}
x\mapsto-v_j(x)\int_{\R^2}\partial_jG(x-y)\,v_i(y)\,dy\,.
\end{equation*}
It is the drift at~$y$, weighted by the change of the density at~$y$ which is due to the drift at~$x$. We call the terms in the parentheses \emph{chains}. Since~$\theta\int G=1$, the operator~$\theta G$ does not change the integral of a covariance. Therefore~$\eta^2Q_r$ is the integral of the covariance of the sum of the chains.

The product of two chains contains several factors~$\mathbf v$, taken at different points. Consecutive points of a chain are joined by a kernel~$\partial_jG$, which has size~$|x|^{-1}$ up to the distance~$r/s$ and decays exponentially beyond. Since~$\mathbf v$ is centered and has a short range of dependence, the expectation of such a product vanishes unless every point has another one near it. At second order both factors lie at the same place, and the result is~$\eta^2Q_s$. The terms of third order involve no long distance, and they contribute nothing to the logarithm.

At the fourth order the four points may lie close together, which gives no logarithm, or they form two pairs~$A$ and~$B$ at any distance up to~$r/s$. We write the letters of the two chains in their order and separate the chains by a bar. The covariance of the second chain in~\eqref{e.chains} with itself gives
\begin{equation*}
AB|AB\qquad\mbox{and}\qquad AB|BA\,,
\end{equation*}
since the pairing~$AA|BB$ is the product of the expectations, which is subtracted in a covariance. The covariance of the first chain with the third gives
\begin{equation*}
A|BAB\,,\qquad A|ABB\,,\qquad A|BBA\,,
\end{equation*}
and that of the third with the first gives the mirror images of these. In~$A|ABB$ and~$A|BBA$ the two points of the pair~$B$ are neighbors in the chain, and the integral over the position of this pair vanishes. In the first case the expectation of~$v_k\partial_kGv_i$ is zero by the symmetry~$x\mapsto-x$, and in the second case the integral of~$\partial_kG$ is zero. Four pairings remain (Figure~\ref{f.pairings}).

\begin{figure}[!h]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
  A/.style={circle,draw,fill=black,inner sep=1.7pt},
  B/.style={circle,draw,fill=white,inner sep=1.7pt},
  bond/.style={thick,->,shorten >=2pt,shorten <=1pt},
  pair/.style={dashed,shorten >=1.5pt,shorten <=1.5pt},
  every label/.style={font=\footnotesize,label distance=1pt}]
\begin{scope}[shift={(0,0)}]
\node[A,label=above:$A$] (a1) at (0,1.1) {}; \node[B,label=above:$B$] (b1) at (1.5,1.1) {};
\node[A,label=below:$A$] (a2) at (0,0) {}; \node[B,label=below:$B$] (b2) at (1.5,0) {};
\draw[bond] (a1)--(b1); \draw[bond] (a2)--(b2);
\draw[pair] (a1)--(a2); \draw[pair] (b1)--(b2);
\node at (.75,-1) {$AB|AB$}; \node at (.75,-1.5) {$+2$};
\end{scope}
\begin{scope}[shift={(3.6,0)}]
\node[A,label=above:$A$] (a1) at (0,1.1) {}; \node[B,label=above:$B$] (b1) at (1.5,1.1) {};
\node[B,label=below:$B$] (b2) at (0,0) {}; \node[A,label=below:$A$] (a2) at (1.5,0) {};
\draw[bond] (a1)--(b1); \draw[bond] (b2)--(a2);
\draw[pair] (a1)--(a2); \draw[pair] (b1)--(b2);
\node at (.75,-1) {$AB|BA$}; \node at (.75,-1.5) {$-1$};
\end{scope}
\begin{scope}[shift={(7.2,0)}]
\node[A,label=above:$A$] (a1) at (1.1,1.1) {};
\node[B,label=left:$B$] (b1) at (0,0) {}; \node[A,label=above right:$A$] (a2) at (1.1,0) {}; \node[B,label=right:$B$] (b2) at (2.2,0) {};
\draw[bond] (b1)--(a2); \draw[bond] (a2)--(b2);
\draw[pair] (a1)--(a2); \draw[pair] (b1) to[out=-45,in=-135] (b2);
\node at (1.1,-1) {$A|BAB$}; \node at (1.1,-1.5) {$-1$};
\end{scope}
\begin{scope}[shift={(11.4,0)}]
\node[B,label=left:$B$] (b1) at (0,1.1) {}; \node[A,label=below right:$A$] (a1) at (1.1,1.1) {}; \node[B,label=right:$B$] (b2) at (2.2,1.1) {};
\node[A,label=below:$A$] (a2) at (1.1,0) {};
\draw[bond] (b1)--(a1); \draw[bond] (a1)--(b2);
\draw[pair] (a1)--(a2); \draw[pair] (b1) to[out=45,in=135] (b2);
\node at (1.1,-1) {$BAB|A$}; \node at (1.1,-1.5) {$-1$};
\end{scope}
\end{tikzpicture}
\caption{The four pairings. The chain to the left of the bar is drawn above the other. An arrow is a kernel~$\partial_jG$ over a long distance and leads from a point to the next one in its chain. A dashed line joins two factors~$\mathbf v$ which are close to each other. The number is the weight of the pairing, in multiples of~$(\eta^2Q_s)^2\int_{|x|\geq1}(\partial_1G)^2$.}
\label{f.pairings}
\end{figure}

Let~$x$ be the position of the pair~$A$ relative to the pair~$B$. Each pair contributes the integral~$\eta^2Q_s\,\delta_{jk}$ of the covariance, where~$j$ and~$k$ are the indices of its two factors. We compute the case~$i=1$. In~$AB|AB$ the two factors at~$B$ have the index~$1$, and those at~$A$ have the index of the kernel which follows them. Both kernels are taken at the point~$x$, and the pairing gives
\begin{equation*}
(\eta^2Q_s)^2\sum_{j=1}^2\bigl(\partial_jG(x)\bigr)^2\,.
\end{equation*}
In~$AB|BA$ the last factor of each chain has the index~$1$, and it is paired with the first factor of the other chain. Both kernels are therefore~$\partial_1G$. One of them runs from~$A$ to~$B$ and the other from~$B$ to~$A$, so the pairing gives
\begin{equation*}
(\eta^2Q_s)^2\,\partial_1G(x)\,\partial_1G(-x)=-(\eta^2Q_s)^2\bigl(\partial_1G(x)\bigr)^2\,.
\end{equation*}
In~$A|BAB$ the third chain contributes~$v_j\,\partial_jG\,v_k\,\partial_kG\,v_1$. The pair~$A$ forces~$k=1$, the pair~$B$ forces~$j=1$, and the two kernels again run in opposite directions. The result is the same as for~$AB|BA$, and it is also the same for~$BAB|A$. The signs in~\eqref{e.chains} play no role, because the second chain is multiplied by itself, and the first and the third chain have the same sign.

The integrals of~$(\partial_1G)^2$ and~$(\partial_2G)^2$ are equal, so the four pairings contribute to~$\eta^2Q_r$ the sum
\begin{equation}
\label{e.count}
(2-1-1-1)\,(\eta^2Q_s)^2\int_{|x|\geq1}\bigl(\partial_1G(x)\bigr)^2\,dx\,.
\end{equation}
Since~$\partial_1G$ has size~$|x|^{-1}$ up to the distance~$r/s$, the integral grows like~$\log(r/s)$. To find the coefficient we differentiate in~$r$, with~$s$ fixed. Since~$G$ is a function of~$s|x|/r$, the derivative of~$|\nabla G|^2$ in~$\log r$ is~$-\nabla\cdot(x|\nabla G|^2)$. By the symmetry between~$\partial_1G$ and~$\partial_2G$ and the divergence theorem, the derivative of the integral is an integral over the unit circle. For large~$r/s$ the gradient of~$G$ is there close to~$-x/(2\pi\ahom_s)$. Hence, as~$r/s\to\infty$,
\begin{equation}
\label{e.integral}
r\frac{d}{dr}\int_{|x|\geq1}\bigl(\partial_1G\bigr)^2
=\frac12\int_{\partial B_1}|\nabla G|^2
\longrightarrow\frac1{4\pi\ahom_s^2}\,.
\end{equation}
Only the singularity of~$G$ at the origin enters, and not the way in which the resolvent cuts off the long distances. We insert~\eqref{e.integral} in~\eqref{e.count}. As long as~$\hat g_s\log(r/s)$ is small, the numbers~$Q_s$ and~$\ahom_s$ differ from~$Q_r$ and~$\ahom_r$ only by terms of higher order. To leading order, therefore,
\begin{equation*}
r\frac{d}{dr}\bigl(\eta^2Q_r\bigr)=-\frac{(\eta^2Q_r)^2}{4\pi\ahom_r^2}\,.
\end{equation*}
The diffusivity is constant to this order, as we have seen in Subsection~\ref{ss.onestep}. After division by~$4\pi\ahom_r^2$ this is the equation~\eqref{e.ideal.flow} for~$\hat g_r$. The factor~$4\pi$ in the definition of the coupling was chosen to make the coefficient equal to~$-1$.

\smallskip

The pairings~$AB|AB$ and~$AB|BA$ are the new noise of Subsection~\ref{ss.intro.rg}. With the weights~$2$ and~$-1$ they contribute~$1$. The pairing~$A|BAB$ and its mirror image are the screening, and they contribute~$-2$.

\subsection{The diffusivity at second order}
\label{ss.structure}

The cancellation of Subsection~\ref{ss.onestep} can also be seen in the expansion. The first correction to the diffusivity comes from two factors~$\mathbf v$, joined by one kernel. If the covariance of~$\mathbf v$ has a short range, the two factors lie at the same place, and the kernel is evaluated only at short distances, where it hardly depends on~$r$. To leading order there is therefore no term of first order in~$\hat g_r$ in the derivative of~$\ahom_r$. The next terms have two pairs at a long distance. Their contribution to the derivative of~$\ahom_r$ in~$\log r$ is of order~$g_r^2$. This is why the diffusivity converges, although the drift is only logarithmically small:
\begin{equation}
\label{e.ahom.formal}
\int_r^\infty g_t^2\,\frac{dt}{t}=g_r\,,
\qquad\mbox{while}\qquad
\int_r^\infty g_t\,\frac{dt}{t}=\infty\,.
\end{equation}
For the convergence the exponent~$\nf85$ in place of~$2$ is enough, and this is what the induction uses.

The first integral in~\eqref{e.ahom.formal} also gives the size of the correction to the limit, once the coefficient of~$g_r^2$ is known. The diffusivity is an expectation, so its expansion consists of single chains, and two pairs can be arranged as~$ABAB$, $ABBA$ or~$AABB$.

In~$ABBA$ the pair~$B$ acts, to leading order, only through its mean, which vanishes by symmetry. In~$AABB$ the two pairs contribute separately, at short distances, and there is no logarithm. In~$ABAB$ the kernels and the indices give~$|\nabla G(x)|^2\,\partial_kG(x)\,\partial_ku(x)$, where~$u$ is the function on which the operator acts. We expand~$\partial_ku$ to first order at the origin and average over the rotations. The pairing contributes to~$\ahom_r$
\begin{equation*}
\frac12\,(\eta^2Q_s)^2\int_{|x|\geq1}|\nabla G(x)|^2\,x\cdot\nabla G(x)\,dx\,.
\end{equation*}
Up to the distance~$r/s$ the gradient of~$G$ is close to~$-x/(2\pi\ahom_s|x|^2)$. So the integral is negative, and it is close to~$-\log(r/s)/(4\pi^2\ahom_s^3)$. Hence, to leading order,
\begin{equation}
\label{e.ahom.second}
r\frac{d\ahom_r}{dr}=-\frac{(\eta^2Q_r)^2}{8\pi^2\ahom_r^3}=-2\ahom_r\hat g_r^2\,.
\end{equation}
With~\eqref{e.ahom.formal} we find that~$\ahom_r-\ahom$ is close to~$2\ahom g_r$, and hence to~$2\ahom/\log r$ at very large scales. This is the last part of Theorem~\ref{t.B}, and it agrees with the predicted displacement~$4\ahom t(1+4/\log t)$, since~$r^2$ is a time. Fisher~\cite{Fisher84} had found a correction of relative order~$1/\log t$.

This second moment contains the square of the mean displacement in a given drift. By It\^o's formula and~\eqref{e.resolvent},
\begin{equation*}
\bfE^x[X_{T_r}]-x=-\eta\,r^2\,\sfP_r\b(x)\,.
\end{equation*}
To leading order~$\eta\,\sfP_r\b$ is the average of a drift of short range, whose covariance has the integral~$\eta^2Q_r\,\Id$, with the kernel of~$(1-r^2\ahom_r\Delta)^{-1}$. The average of the square of the mean displacement is therefore close to
\begin{equation}
\label{e.mean.displacement}
2\eta^2Q_r\int_{\R^2}\frac{r^4}{(1+r^2\ahom_r|\xi|^2)^2}\,\frac{d\xi}{(2\pi)^2}
=\frac{\eta^2Q_r\,r^2}{2\pi\ahom_r}
=2\,\ahom_r\,\hat g_r\,r^2\,.
\end{equation}
We subtract it from~$4r^2\ahom_r$, which is close to~$4r^2\ahom(1+2g_r)$. The variance in a given drift, averaged over the drift, is thus close to~$4r^2\ahom(1+\frac32g_r)$. Proposition~\ref{p.variance} makes this precise.

Here the law of the time matters. At a fixed time~$t=r^2$ we have to replace~$r^2(1+r^2\ahom_r|\xi|^2)^{-1}$ in~\eqref{e.mean.displacement} by~$(1-e^{-t\ahom_r|\xi|^2})/(\ahom_r|\xi|^2)$, and the result is~$4\log2\,\ahom_r\hat g_r\,t$. With the predicted second moment~$4\ahom t(1+4/\log t)$, the averaged variance is then close to
\begin{equation*}
4\ahom t\,\Bigl(1+\frac{4-2\log2}{\log t}\Bigr)\,.
\end{equation*}

\subsection{Parts of different strength}
\label{ss.elimination}

Bouchaud and Georges~\cite{BG90} consider isotropic drifts whose gradient part and divergence-free part may have different strengths. We compare their equations with the computation above. The equations are not used in the proof.

If the two strengths are different, then the correlations of the drift have a long range, and we use frequencies in place of distances. We assume that the covariance has the Fourier transform~\eqref{e.spectrum} at low frequencies. Let~$g_L$ and~$g_T$ be the couplings at the length~$s$, defined like~$\hat g_s$ with the strengths~$Q_L$ and~$Q_T$ of the two parts. We eliminate the part~$\mathbf v$ of the drift with frequencies between~$1/r$ and~$1/s$, and let~$\mathbf w$ be the part with lower frequencies. Let~$\sigma=\ahom_s$, and let~$\varphi$ and~$\kappa$ solve~\eqref{e.potentials} with~$\mathbf v$ in place of~$\ee_s-\ee_r$, so that~$\mathbf v=-\sigma(\nabla\varphi+J\nabla\kappa)$. In this model we take~$\varphi$, $\kappa$ and~$\mathbf w$ to be independent. Since~$\sigma^2|\xi|^2$ times the Fourier transform of the covariance of~$\varphi$ is~$\eta^2Q_L$, and similarly for~$\kappa$,
\begin{equation*}
\E[\varphi^2]=\int_{\nf1r<|\xi|<\nf1s}\frac{\eta^2Q_L}{\sigma^2|\xi|^2}\,\frac{d\xi}{(2\pi)^2}
=2g_L\log\frac rs
\qqand
\E[\kappa^2]=2g_T\log\frac rs\,.
\end{equation*}
By~\eqref{e.intro.cancel} the logarithm of the diffusivity changes by~$(g_T-g_L)\log(r/s)$.

\emph{Screening.} In the presence of the slow drift~$\mathbf w$, which we regard as constant, the density contains, besides~$1+\varphi$, a term~$\psi$ which is linear in both~$\mathbf v$ and~$\mathbf w$. It solves~$-\sigma\Delta\psi=\mathbf w\cdot\nabla\varphi$. Only the gradient part of~$\mathbf v$ is correlated with~$\psi$, and
\begin{equation*}
\E[\psi\,\mathbf v]=-\frac12\,\E[\varphi^2]\,\mathbf w=-g_L\log\frac rs\;\mathbf w\,.
\end{equation*}
The average of density times drift is therefore smaller than~$\mathbf w$ by the factor~$1-g_L\log(r/s)$. Both strengths are multiplied by the square of this factor.

\emph{New noise.} The product~$\varphi\mathbf v$ has a component at low frequencies. The part~$-\sigma\varphi\nabla\varphi$ is a gradient of a square, and its spectrum vanishes at the frequency zero. The part~$-\sigma\varphi J\nabla\kappa$ is a random drift whose covariance has the integral
\begin{equation*}
\frac{\sigma^2}2\int_{\nf1r<|\xi|<\nf1s}\frac{\eta^2Q_L}{\sigma^2|\xi|^2}\,\frac{\eta^2Q_T}{\sigma^2|\xi|^2}\,|\xi|^2\,\frac{d\xi}{(2\pi)^2}\,\Id
=\eta^2Q_L\,g_T\log\frac rs\,\Id=\eta^2Q_T\,g_L\log\frac rs\,\Id\,.
\end{equation*}
It adds the same amount to both strengths.

\smallskip

Per unit of~$\log r$, the logarithms of~$Q_L$, $Q_T$ and~$\ahom_r$ therefore change by~$-2g_L+g_T$, by~$-g_L$ and by~$g_T-g_L$. In terms of the couplings at the length~$r$ these are the renormalization group equations~\cite[(4.45)]{BG90}
\begin{equation*}
r\frac{d}{dr}g_L=-g_Lg_T\,,
\qquad
r\frac{d}{dr}g_T=g_Lg_T-2g_T^2\,,
\qquad
r\frac{d}{dr}\log\ahom_r=g_T-g_L\,.
\end{equation*}
Three special cases show the mechanism.
\begin{itemize}
\item \emph{Gradients}, $g_T=0$. There is no new noise. The diffusivity decreases, and by the screening the drift decreases by the same factor, so that the coupling is constant. The diffusivity decays like a power of~$r$.
\item \emph{Divergence-free drifts}, $g_L=0$. The density is constant, and there is neither screening nor new noise. The strength of the drift does not change, but the diffusivity increases, and the coupling is proportional to its inverse square. This gives~$g_T\sim1/(2\log r)$, and the diffusivity grows like~$(\log r)^{\nf12}$.
\item \emph{Equal parts}, $g_L=g_T$. The diffusivity is constant to leading order. The screening is twice as strong as the new noise, and both couplings follow the equation~\eqref{e.ideal.flow}.
\end{itemize}
These are the predictions quoted in Subsection~\ref{ss.critical}. In general, the derivative of~$\log(g_L/g_T)$ with respect to~$\log r$ is~$g_T-g_L$, so that the ratio of the couplings tends to one if neither vanishes. Under our assumptions it is one from the beginning.

\subsection{The logarithm of the density}
\label{ss.density.picture}

The gauge of Section~\ref{s.gauge} multiplies the operator by a positive function which, at distances much smaller than~$r$, is close to a solution of the adjoint equation
\begin{equation*}
\cL^*w=-\Delta w-\eta\,\nabla\cdot(\b w)=0\,.
\end{equation*}
By Subsection~\ref{ss.intro.rg} the density is the product of the factors~$1+\varphi$ of all scales, so that the fluctuations of its logarithm are, to leading order, those of the sum of the fields~$\varphi$. By~\eqref{e.octave.variance} the variance of this sum has the derivative~$2\hat g_r$ in~$\log r$. We give a second derivation, which is the one that the proof makes rigorous. Let~$w$ be a positive solution in a large disk around the origin. Let~$\psi$ be a smooth radial probability density supported in the annulus~$\{\nf12<|x|<1\}$. For~$t\geq1$ let~$\psi_t=t^{-2}\psi(\cdot/t)$, and let~$\varphi_t$ be the solution of
\begin{equation*}
-\ahom_t\Delta\varphi_t=\psi_t-\psi_{2t}
\end{equation*}
which vanishes for~$|x|\geq2t$. It is constant for~$|x|\leq\nf t2$, so its gradient is supported in an annulus. We test the adjoint equation with~$\varphi_t$. At the scale~$t$ the operator~$\cL$ acts like~$-\ahom_t\Delta+\ee\cdot\nabla$, where~$\ee$ is the drift which remains at a length slightly shorter than~$t$. If~$w$ is nearly constant at this scale, we obtain
\begin{equation}
\label{e.octave}
\log\frac{\int w\,\psi_t}{\int w\,\psi_{2t}}\approx-\int\ee\cdot\nabla\varphi_t\,.
\end{equation}

We call the passage from~$t$ to~$2t$ an \emph{octave}. The right side is linear in~$\ee$, and its mean is much smaller than its standard deviation. It does not depend on~$w$, so all positive solutions fluctuate together. Up to lower order, its variance is~$\eta^2Q_t\int|\nabla\varphi_t|^2$. The integral depends on~$t$ only through the factor~$\ahom_t^{-2}$, and the variance is therefore a constant times~$\hat g_t$. The right sides for distant scales~$t$ depend on the environment in different annuli, and are almost independent. We sum over the dyadic scales and find
\begin{equation}
\label{e.loglog}
\var\Bigl[\log\frac{\int w\,\psi_1}{\int w\,\psi_r}\Bigr]
\approx C\sum_{2^j\leq r}g_{2^j}
\approx C\int_1^r g_t\,\frac{dt}{t}
=C\log\frac{g_0}{g_r}\,.
\end{equation}
If the covariances of neighboring scales are included, the last constant is~$2$, as in Subsection~\ref{ss.method}. The last expression grows like~$\log\log r$. The logarithm of the density is a sum of many small and almost independent increments. If it is nearly Gaussian, then the moment of order~$p$ of the density, normalized at the scale~$r$, is at most of order
\begin{equation}
\label{e.lognormal}
\exp\Bigl(Cp^2\log\frac{g_0}{g_r}\Bigr)=\Bigl(\frac{g_0}{g_r}\Bigr)^{Cp^2}\,.
\end{equation}
These are powers of~$\log r$. So one cannot expect that the density is bounded from above or from below uniformly in~$r$. The proof gives upper bounds for its moments which are powers of~$g_r^{-1}$. In dimensions~$d\geq3$ the corresponding sum over the scales converges, and the moments of the density are bounded uniformly in the scale.

\smallskip

The density and the stream function of the gauge together have a geometric description. A matrix~$\alpha\Id-kJ$ with~$\alpha>0$ corresponds to the point~$k+i\alpha$ of the upper half plane, with the hyperbolic metric~$\alpha^{-2}(d\alpha^2+dk^2)$. If the law of the coefficients is isotropic, then homogenization in the plane commutes with every isometry of this metric which is applied at all points at once, by the duality for conductivities, by scaling, and by its invariance under constant skew-symmetric shifts~\cite[Chapters~3 and~4]{Milton}. The passage from the length~$s$ to the length~$r$ acts at each point~$x$ by the isometry~$z\mapsto\chi(x)z+\kappa(x)$, see~\eqref{e.twogauges}. This~$\kappa$ is~$\ahom_s$ times that of Subsection~\ref{ss.intro.rg}, and~$\chi=1+\varphi$. By~\eqref{e.octave.variance}, therefore, the point~$i\ahom_s$ is moved by a small random amount with the same variance in the two directions.

If we regard the steps at different scales as independent and isotropic, then the coefficient at a given point performs a Brownian motion in the hyperbolic plane, started at~$i$, up to the time~$2\log(g_0/g_r)$. This time tends to infinity. The process leaves every bounded set, and~$\alpha$ tends to zero almost surely, although its expectation is one. The homogenized matrix, on the other hand, stays close to the starting point, by the cancellation in every step. So the coefficients become unbounded, and the homogenized matrix converges.

\subsection{Consequences for the coarse-graining argument}
\label{ss.consequences}

We renormalize an operator in divergence form whose coefficients contain the density as a factor, so that no uniform bounds are available for them. This has two consequences.

First, bad squares cannot be avoided. The quantities which we estimate at the scale~$r$ have size~$g_r^{\nf12}$, and their tails are Gaussian up to a polynomially small probability. For a large number~$P$, the probability that one of them exceeds
\begin{equation*}
\bigl(Pg_r\log g_r^{-1}\bigr)^{\nf12}
\end{equation*}
is at most of order~$g_r^{cP}$. We call a square bad if one of these bounds fails in it. Our bound for its probability is a power of~$1/\log r$, and not of~$1/r$. If a square of side~$r$ is divided into squares which are smaller by more than a power of~$\log r$, then we have to expect that some of these are bad. We subdivide the bad squares, and then again the bad ones among their parts. What remains after several subdivisions has a small area, and there we use only the moments~\eqref{e.lognormal}. They are at most~$g_r^{-B}$, with an exponent~$B$ which does not depend on~$P$. The contribution of the bad squares is then of order~$g_r^{cP-B}$, and it is as small as we like if~$P$ is chosen after~$B$.

Second, the moments of the density cannot be carried along from one scale to the next. If the bound at one scale is used for the bound at the next, then a constant factor is lost at each step. After~$\log r$ steps the loss is a power of~$r$, while the moments are only powers of~$\log r$. The moments have to be derived at every scale from the beginning, from~\eqref{e.octave} and the independence of the increments. The induction hypothesis should therefore contain only what enters the right side of~\eqref{e.octave} and its errors. These are the size of the remaining drift, and the distance of the operator from a multiple of the Laplacian.
\section{The gauge and the induction}
\label{s.gauge}

At each length~$r$ we multiply the operator by a density, and obtain an operator in divergence form with a small remaining drift. The induction statement bounds this drift and the excess, which measures the distance of the new operator from a multiple of the Laplacian at the scale~$r$.

\subsection{The gauge}
\label{ss.gauge}

For~$r>0$ let
\begin{equation*}
\rho_r=(1+r^2\cL^*)^{-1}1\,.
\end{equation*}
Thus~$\rho_r>0$, and~$\int\rho_rf=\int\sfP_rf$ for every bounded function~$f$ with compact support. In other words, if the starting point of the diffusion is distributed according to Lebesgue measure, then~$\rho_r\,dx$ is the distribution of~$X_{T_r}$. We call~$\rho_r$ the \emph{density} at the length~$r$.

When~$\cL$ is multiplied by~$\rho_r$ and the second-order term is written in divergence form, the first-order term contains the vector field~$\nabla\rho_r+\eta\rho_r\b$. We call this field the \emph{current}, and we split it into a field which varies at the scale~$r$ and a rotated gradient. Let
\begin{equation}
\label{e.gauge.def}
\ee_r=(1-r^2\Delta)^{-1}(\eta\rho_r\b)\,,\qquad
k_r=r^2\curl\ee_r
\qquad\mbox{and}\qquad
\a_r=\rho_r\Id-k_rJ\,,
\end{equation}
where~$J$ is the counterclockwise rotation by a quarter turn and~$\curl\ee=\partial_1\ee_2-\partial_2\ee_1$. We shall see that the current is~$\ee_r-J\nabla k_r$. We call~$\ee_r$ the \emph{residual}, $k_r$ the \emph{stream function}, $\a_r$ the \emph{gauged coefficient field} and the pair~$(\rho_r,k_r)$ the \emph{gauge} at the length~$r$.

\begin{lemma}[The gauge]
\label{l.gauge}
For every~$r>0$ and every smooth function~$u$,
\begin{equation}
\label{e.gauge}
\rho_r\,\cL u=-\nabla\cdot(\a_r\nabla u)+\ee_r\cdot\nabla u\,,
\end{equation}
and
\begin{equation}
\label{e.divergence}
r^2\,\nabla\cdot\ee_r=\rho_r-1\,.
\end{equation}
\end{lemma}

\begin{proof}
Since~$\cL^*w=-\Delta w-\eta\nabla\cdot(\b w)$, the definition of~$\rho_r$ says that
\begin{equation*}
r^2\,\nabla\cdot(\eta\rho_r\b)=\rho_r-1-r^2\Delta\rho_r=(1-r^2\Delta)(\rho_r-1)\,.
\end{equation*}
By the definition of~$\ee_r$, the left side is~$(1-r^2\Delta)(r^2\,\nabla\cdot\ee_r)$. This proves~\eqref{e.divergence}. For~\eqref{e.gauge} we use that~$\Delta\ee_r=\nabla(\nabla\cdot\ee_r)+J\nabla\curl\ee_r$. Together with~\eqref{e.divergence} and the definition of~$k_r$ it gives
\begin{equation}
\label{e.current}
\eta\rho_r\b=\ee_r-r^2\Delta\ee_r=\ee_r-\nabla\rho_r-J\nabla k_r\,.
\end{equation}
Hence
\begin{equation*}
\rho_r\,\cL u=-\nabla\cdot(\rho_r\nabla u)+\nabla\rho_r\cdot\nabla u+\eta\rho_r\b\cdot\nabla u
=-\nabla\cdot(\rho_r\nabla u)+\ee_r\cdot\nabla u-J\nabla k_r\cdot\nabla u\,.
\end{equation*}
Since~$J$ is skew-symmetric and~$\nabla\cdot(J\nabla u)=0$, the last term is~$\nabla k_r\cdot J\nabla u=\nabla\cdot(k_rJ\nabla u)$.
\end{proof}

By duality, the expectation of~$\rho_r$ has average one over a unit square. At distances much smaller than~$r$ the density is almost a solution of~$\cL^*w=0$, since~$\cL^*\rho_r=r^{-2}(1-\rho_r)$.

The residual is the part of the drift which remains visible at the scale~$r$. In~$\cL$ the drift~$\eta\b$ varies at the scale one, and relative to the scale~$r$ it has the large size~$r\eta$. In~\eqref{e.gauge} its place is taken by~$\ee_r$, which is an average over distances of order~$r$. We shall see that~$r\ee_r$ has size~$g_r^{\nf12}$. The fluctuations at smaller scales have been moved into the coefficient field~$\a_r$, whose skew-symmetric part represents the rotated gradient in the current. No approximation is involved in this, and the identity holds at every length.

The identity~\eqref{e.divergence} says that the fluctuations of the density are the divergence of a small field. We integrate it over a square~$\cu$ of side~$r$ and find
\begin{equation}
\label{e.density.average}
\Bigl|\fint_{\cu}(\rho_r-1)\Bigr|\leq4\sup_{\cu}|r\ee_r|\,.
\end{equation}
The density may be large at some points, but its averages over squares of side~$r$ are close to one wherever the residual is small.

The running strength of the drift is also the strength of the residual.

\begin{lemma}[Covariance of the residual]
\label{l.covariance}
For every~$r>0$,
\begin{equation*}
\int_{\R^2}\int_{[0,1)^2}\cov\bigl[\ee_r(y),\ee_r(y+z)\bigr]\,dy\,dz=\eta^2Q_r\,\Id\,,
\end{equation*}
and the integral converges absolutely.
\end{lemma}

The reason is a duality. The operator~$(1-r^2\Delta)^{-1}$ preserves integrals, so formally~$\int\ee_r=\int\eta\rho_r\b=\int\eta\,\sfP_r\b$, and the integral of the covariance of a field is the variance of its integral per unit area. The proof is given in Section~\ref{s.small}. The flow determines~$Q_r$, and through the lemma it determines the integral of the covariance of the residual, whatever was known about the residual at shorter lengths. The residual at the length~$r$ depends on the drift at much larger distances only very weakly. Up to small errors, the lemma therefore gives the variance of the averages of~$\ee_r$ over distances much larger than~$r$.

\subsection{Two gauges}
\label{ss.twogauges}

In~\cite{ABFKL} the gauge at one scale is constructed from that at the previous scale. Here the gauges at different lengths are defined independently of each other, and the proof compares them. Let~$s<r$, and let~$\chi=\rho_r/\rho_s$ and~$\kappa=k_r-\chi k_s$. (In Subsection~\ref{ss.intro.rg} this~$\kappa$ is divided by~$\ahom_s$.) We multiply~\eqref{e.gauge} at the length~$s$ by~$\chi$, and compare it with the same identity at the length~$r$. Since both hold for every~$u$,
\begin{equation}
\label{e.twogauges}
\a_r=\chi\,\a_s-\kappa J
\qquad\mbox{and}\qquad
\ee_r=\a_s^t\nabla\chi+\chi\,\ee_s+J\nabla\kappa\,.
\end{equation}
We take the divergence of the second equation and use~\eqref{e.divergence}. This gives an equation for the quotient of the densities,
\begin{equation}
\label{e.quotient}
-\nabla\cdot\bigl(\a_s^t\nabla\chi+\chi\,\ee_s\bigr)=r^{-2}(1-\rho_r)\,.
\end{equation}

At the scale~$s$ the coefficient field in~\eqref{e.quotient} is close to a multiple of the identity, in the weak sense of Subsection~\ref{ss.excess}. The first-order term is small, and so is the right side if~$s$ is much smaller than~$r$. By an interior estimate in a larger square, the quotient~$\chi$, divided by a suitable constant, is therefore close to one in most squares of side~$s$. In the same way, if~$w$ is a positive solution of~$\cL^*w=0$, then the quotient~$\zeta=w/\rho_s$ satisfies
\begin{equation}
\label{e.adjoint.quotient}
-\nabla\cdot\bigl(\a_s^t\nabla\zeta+\zeta\,\ee_s\bigr)=0\,.
\end{equation}

This is how we obtain information on the functions~$\rho_r$ and~$w$, which are irregular and unbounded. Each of them is the product of~$\rho_s$, whose irregularity is contained in the coefficient field, and of a quotient which is regular at the scale~$s$.

\subsection{Coarse-grained matrices and the excess}
\label{ss.excess}

At the scale~$r$ we want to see errors of size~$g_r^{\nf12}$, but the coefficients in~$\a_r$ fluctuate by more than this at small scales. They can therefore be estimated only after averaging. The coarse-grained matrices of~\cite{ABK} are suited to this situation; see also~\cite[Chapter~10]{AKM} and~\cite{AK25}. They give estimates of averages of gradients and fluxes on all subsquares, hence of weak norms, and they do not involve the ellipticity of the coefficients. For a field~$\a=\rho\,\Id-kJ$, where~$\rho>0$ and~$\rho$, $\rho^{-1}$ and~$k$ are bounded, and a square~$V$, the \emph{coarse-grained matrix}~$\bfA(V;\a)$ is the symmetric~$4\times4$ matrix given, for~$p,q\in\R^2$, by
\begin{equation}
\label{e.A}
\begin{aligned}
\binom pq\cdot\bfA(V;\a)\binom pq=\min\Bigl\{\fint_V\Bigl(\rho|F|^2+\frac1\rho\,|G+kJF|^2\Bigr)\,:\,{}&F\in p+\nabla H_0^1(V)\,,\\
&G\in q+(\nabla H^1(V))^\perp\Bigr\}\,.
\end{aligned}
\end{equation}
Here the orthogonal complement is taken in~$L^2(V;\R^2)$. The competitor~$F$ is the gradient of a function with the boundary values~$p\cdot x$, and~$G$ is a divergence-free field with the normal component of the constant field~$q$ on the boundary.

The minimum measures how far~$V$ is from having a solution with these data. Since~$J$ is skew-symmetric and~$\a=\rho\,\Id-kJ$, the integrand is
\begin{equation*}
\rho|F|^2+\frac1\rho\,|G+kJF|^2=\frac1\rho\,|G-\a F|^2+2F\cdot G=\frac1\rho\,|G+\a^tF|^2-2F\cdot G\,,
\end{equation*}
and the average of~$F\cdot G$ over~$V$ is~$p\cdot q$. Therefore
\begin{equation}
\label{e.square}
\binom pq\cdot\bfA(V;\a)\binom pq-2p\cdot q=\min_{F,G}\fint_V\frac1\rho\,|G-\a F|^2\geq0\,.
\end{equation}
The left side vanishes if there is a solution of~$\nabla\cdot(\a\nabla u)=0$ in~$V$ which has the affine boundary values~$p\cdot x$ and, at the same time, the constant flux~$q$ through the boundary. For the operator~$-\sigma\Delta$ this is so if~$q=\sigma p$. The second form of the integrand gives the same statement for~$\a^t$ and the data~$p$ and~$-q$.

\begin{definition}[Excess]
\label{d.excess}
Let~$\sigma>0$. The \emph{defect} of a square~$V$ is
\begin{equation*}
\cE_0(V;\a,\sigma)=\max_{p,q}\,\biggl(\binom pq\cdot\bfA(V;\a)\binom pq-2\biggr)^{\!\nf12}\,,
\end{equation*}
where the maximum is over the pairs~$p=\sigma^{-\nf12}e$ and~$q=\pm\sigma^{\nf12}e$ with~$|e|=1$. The \emph{excess} of~$\a$ in~$V$ relative to~$\sigma$ is
\begin{equation*}
\cE(V;\a,\sigma)=\sup_{i\geq0}\,3^{-\nf i{96}}\max_{V'}\,\cE_0(V';\a,\sigma)\,,
\end{equation*}
where~$V'$ ranges over the~$9^i$ squares of side~$3^{-i}$ times that of~$V$ which partition~$V$.
\end{definition}

If~$q=\sigma p$, then~$2p\cdot q=2$, and the number in the parentheses is the left side of~\eqref{e.square} for the data of an affine solution of~$-\sigma\Delta u=0$. If~$q=-\sigma p$, it is the same quantity for the field~$\a^t$ and the data~$p$ and~$-q$. For a constant field~$\a=\alpha\Id-kJ$ the minimizers are constant, and
\begin{equation*}
\cE_0(V;\a,\sigma)^2=\frac{(\alpha-\sigma)^2+k^2}{\alpha\sigma}=4\sinh^2\frac d2\,,
\end{equation*}
where~$d$ is the distance of the points~$k+i\alpha$ and~$i\sigma$ in the hyperbolic plane.

The defect bounds the difference between flux and gradient of every solution. Let~$\nabla\cdot(\a\nabla v)=0$ in~$V$, and let~$F$ and~$G$ be the minimizers in~\eqref{e.A} for~$p=\sigma^{-\nf12}e$ and~$q=-\sigma p$. Then~$\a\nabla v$ is orthogonal to~$F-p$, and~$\nabla v$ is orthogonal to~$G-q$. Hence
\begin{equation*}
p\cdot\fint_V(\a-\sigma)\nabla v=\fint_V\bigl(F\cdot\a\nabla v+G\cdot\nabla v\bigr)=\fint_V\bigl(G+\a^tF\bigr)\cdot\nabla v\,.
\end{equation*}
We apply the Cauchy--Schwarz inequality with the weight~$\rho$ and maximize over~$e$. This gives
\begin{equation}
\label{e.fluxgradient}
\Bigl|\fint_V(\a-\sigma)\nabla v\Bigr|\leq\sigma^{\nf12}\,\cE_0(V;\a,\sigma)\Bigl(\fint_V\rho|\nabla v|^2\Bigr)^{\nf12}\,.
\end{equation}
The same holds for~$\a^t$ and its solutions. Neither an upper nor a lower bound for the coefficients enters this inequality.

The excess collects the defects of all subsquares of~$V$. The squares of the~$i$th generation are allowed to have a defect which is larger by the factor~$3^{\nf i{96}}$. By~\eqref{e.fluxgradient}, for every solution~$v$ in~$V$ and every such square~$V'$,
\begin{equation*}
\Bigl|\fint_{V'}(\a-\sigma)\nabla v\Bigr|\leq\sigma^{\nf12}\,3^{\nf i{96}}\,\cE(V;\a,\sigma)\Bigl(\fint_{V'}\rho|\nabla v|^2\Bigr)^{\nf12}\,.
\end{equation*}
The averages of a field over all subsquares determine its weak norms. For~$0<s<1$, the space~$H^s(U)$ has the Gagliardo norm, $H^s_0(U)$ is the closure of~$C_c^\infty(U)$ in it, and~$H^{-s}(U)$ is the dual space of~$H^s_0(U)$. If~$s<\nf12$ and~$U$ is a Lipschitz domain, then~$H^s_0(U)=H^s(U)$, so that the norm of~$H^{-s}(U)$ is a supremum over test functions without a boundary condition.

A function in~$H^{\nf1{10}}$ oscillates on the squares of the~$i$th generation by an amount of order~$3^{-\nf i{10}}$ in mean square. This beats the factor~$3^{\nf i{96}}$, and by summing over~$i$ we obtain, in units in which~$V$ has side one,
\begin{equation}
\label{e.weaknorm}
\bigl\|(\a-\sigma)\nabla v\bigr\|_{H^{-\nf1{10}}(V)}\leq C\sigma^{\nf12}\,\cE(V;\a,\sigma)\Bigl(\int_V\rho|\nabla v|^2\Bigr)^{\nf12}\,.
\end{equation}
This is the form in which the excess is used. If it is small, then the flux of every solution is close to~$\sigma$ times its gradient, in a weak norm and relative to the energy. Section~\ref{s.elliptic} extends the estimate to equations with a right side. The exponent~$\nf1{96}$ has to be larger than~$\nf1{100}$, see Subsection~\ref{ss.induction}, and in Section~\ref{s.elliptic} it has to be smaller than half the exponent~$\nf1{10}$ in~\eqref{e.weaknorm}. Apart from this, the values of these exponents have no significance.

The defects do not increase from small squares to larger ones. If~$V$ is partitioned into squares, then the minimizers in the parts, glued together, are admissible in~$V$. Hence~$\bfA(V;\a)$ is at most the average of the matrices of the parts, in the sense of quadratic forms. This is the subadditivity of the coarse-grained matrices. The proof has to show that the defects decrease.

\subsection{The induction statement}
\label{ss.induction}

For a square~$\cu$ of side~$r$ we write~$\cE_r(\cu)=\cE(\cu;\a_r,\ahom_r)$. The normalized H\"older norm in a square~$\cu$ of side~$S$ is
\begin{equation*}
\|f\|_{\underline{C}^{\alpha}(\cu)}=\sup_{\cu}|f|+S^{\alpha}\sup_{x\neq y\in\cu}\frac{|f(x)-f(y)|}{|x-y|^{\alpha}}\,,\qquad 0<\alpha<1\,.
\end{equation*}

\begin{definition}[Induction statement]
\label{d.induction}
Let~$C_*,P\geq1$. For~$R\geq1$ we denote by~$\cS(R)$ the statement that the following two bounds hold for every~$r\in[1,R]$ and every square~$\cu$ of side~$r$.
\begin{enumerate}
\item[\textup{(R)}] \emph{Residual}.
\begin{equation*}
\P\Bigl[\|r\ee_r\|_{\underline{C}^{.99}(\cu)}>C_*(qg_r)^{\nf12}\Bigr]\leq e^{-q}
\qquad\mbox{for every}\ 1\leq q\leq2P\log g_r^{-1}\,,
\end{equation*}
and
\begin{equation*}
\E\Bigl[\|r\ee_r\|_{\underline{C}^{.99}(\cu)}^2\Bigr]\leq C_*g_r\,.
\end{equation*}
\item[\textup{(E)}] \emph{Excess}.
\begin{equation*}
\P\Bigl[\cE_r(\cu)>C_*(Pg_r)^{\nf12}\log g_r^{-1}\Bigr]\leq g_r^P\,.
\end{equation*}
\end{enumerate}
\end{definition}

Clause~(R) says that the residual at the scale~$r$ has the size~$g_r^{\nf12}$ predicted in Section~\ref{s.picture}, with Gaussian tails. The Gaussian bound is required only down to the probability~$g_r^{2P}$. Beyond this level the residual is governed by rare configurations of the drift, for which there is no such bound. The second moment is stated separately, because the bound for the tail does not exclude that these configurations contribute to it.

Clause~(E) is the analogue of the bound for the homogenization error in the induction hypothesis of~\cite{ABK}. It says that at the scale~$r$ the operator~$-\nabla\cdot\a_r\nabla$ is close to~$-\ahom_r\Delta$, in the sense of~\eqref{e.weaknorm} and with an error of size~$g_r^{\nf12}$ up to a logarithm. The logarithm does no harm, because the excess enters the later estimates only through error terms which are smaller than the main terms by a power of~$g_r$.

The exponent~$.99$ is related to the weight in Definition~\ref{d.excess}. For a subsquare~$\cu'\subset\cu$ of side~$3^{-i}r$ the argument for~\eqref{e.density.average} gives
\begin{equation*}
\Bigl|\fint_{\cu'}(\rho_r-1)\Bigr|\leq C\,3^{\nf i{100}}\,\|r\ee_r\|_{\underline{C}^{.99}(\cu)}\,.
\end{equation*}
Averages of this kind are a part of the defect of~$\cu'$, and the weight~$3^{-\nf i{96}}$ has to absorb the factor~$3^{\nf i{100}}$.

\smallskip

The induction statement contains no information about the running coupling and the density. The estimates for both follow from it at each scale. The two clauses can be propagated, for the following reason. Let~$\cE_r$, without a square, and~$\beta_r$ be the typical sizes of the excess and of~$r\ee_r$ in a square of side~$r$. If we disregard exceptional events and factors which are small powers of~$g_r^{-1}$, then the estimates of Section~\ref{s.outline} have the form
\begin{equation}
\label{e.toy}
\beta_r\leq C\hat g_s^{\nf12}+C(\cE_s+\beta_s)^2
\qquad\mbox{and}\qquad
\cE_r\leq\frac12\,\cE_s+C\beta_r+C(\cE_s+\beta_s)^2\,,
\end{equation}
where~$s$ is shorter than~$r$ by a power of~$g_r$. The first inequality contains no term which is linear in~$\beta_s$. The linear part of the residual at the length~$r$ is an average of the residual at the length~$s$ over a much larger distance. By Lemma~\ref{l.covariance} its variance is determined by~$Q_s$, up to small errors, and~$Q_s$ is known from the flow. The second inequality is a contraction, with the new residual as its source.

Suppose that~$\cE_s$ and~$\beta_s$ are at most~$Kg_r^{\nf12}$. The quadratic terms are then of order~$K^2g_r$, and if~$K$ is large and~$g_r$ is small, both~$\cE_r$ and~$\beta_r$ are again at most~$Kg_r^{\nf12}$, with the same~$K$. In dimensions~$d\geq3$ the first inequality may contain a term like~$\nf12\,\beta_s$, because averaging makes the residual smaller at every step. In two dimensions it does not, and the variance given by the flow takes the place of the small factor.

\subsection{Good squares}
\label{ss.good}

The analysis of the operator in a square is deterministic once the residual and the excess are small there.

\begin{definition}[Good squares]
\label{d.good}
Let~$r\geq1$ be a length with~$\ahom_r\in[\nf12,2]$, let~$\delta\in(0,1]$, and let~$\cu$ be a square of side~$S\geq r$ with center~$x$. We say that~$\cu$ is \emph{$\delta$-good at the length~$r$} if
\begin{equation*}
S\,\|\ee_r\|_{\underline{C}^{\nf18}(\cu)}\leq\delta
\qquad\mbox{and}\qquad
\cE_r(\cu')\leq\delta
\end{equation*}
for each of the squares~$\cu'=x+rz+(-\nf r2,\nf r2)^2$, $z\in\Z^2$, which intersect~$\cu$.
\end{definition}

Most often~$S=r$, and then~$\cu$ is the only square~$\cu'$ in the definition. If~$\cS(R)$ holds and~$r\leq R$, then~$\ahom_r\in[\nf12,2]$ by Proposition~\ref{p.flow} below, and a square of side~$r$ is~$\delta$-good at the length~$r$ with probability at least~$1-2g_r^P$, where
\begin{equation*}
\delta=C\,C_*\,(Pg_r)^{\nf12}\log g_r^{-1}\,.
\end{equation*}
In a larger square the gauge at the shorter length~$r$ can still be used. The number~$\delta$ is then multiplied by~$C(S/r)^{\nf98}$, and the exceptional probability by~$C(S/r)^2$, which is acceptable as long as~$S/r$ is a small negative power of~$g_r$.

The exponent~$\nf18$ is larger than~$\nf1{10}$, so that the multiplication by~$\ee_r$ is a bounded operator on~$H^{\nf1{10}}$. This makes the drift term in~\eqref{e.gauge} a small perturbation in the weak norms of~\eqref{e.weaknorm}. We regard the equation~$\cL u=0$ as an equation for~$\a_r$ with the right side~$-\ee_r\cdot\nabla u$, and use the extension of~\eqref{e.weaknorm} to such equations. For a solution~$u$ in a~$\delta$-good square, both
\begin{equation*}
(\a_r-\ahom_r)\nabla u
\qquad\mbox{and}\qquad
\ee_r\cdot\nabla u
\end{equation*}
are then of order~$\delta$ in~$H^{-\nf1{10}}$ in a smaller square, in units of its side and relative to the size of~$u$.
\section{Outline of the proof}
\label{s.outline}

Theorems~\ref{t.A} and~\ref{t.B} follow from one statement, which is proved by induction on the scale: at every length~$r$, the residual and the excess of the gauge have the size~$g_r^{\nf12}$ up to a logarithm, with constants which do not depend on~$r$. This section states the propositions which make up one step of the induction, explains their proofs, and deduces the theorems.

\subsection{The induction}
\label{ss.outline.induction}

\begin{theorem}[Induction]
\label{t.induction}
There are~$C_*$ and~$P_0$, depending on the law of~$\b$, and for every~$P\geq P_0$ a number~$\eta_0>0$, such that for every~$\eta\in(0,\eta_0]$ the statement~$\cS(R)$ with the constants~$C_*$ and~$P$ holds for every~$R\geq1$.
\end{theorem}

One step of the induction assumes~$\cS(R)$ and proves~$\cS(2R)$, in the following order:
\begin{equation*}
\cS(R)\,\Rightarrow
\begin{array}{c}\mbox{flow, displacement,}\\ \mbox{good squares}\end{array}
\Rightarrow\,\mbox{density}
\,\Rightarrow\,\mbox{moments}
\,\Rightarrow\,\mbox{residual}
\,\Rightarrow\,\mbox{excess}
\,\Rightarrow\,\cS(2R)\,.
\end{equation*}
Most of the propositions hold at lengths~$r$ somewhat larger than~$R$. To reach them, the proofs compare the length~$r$ with a shorter length~$s\leq R$ for which~$r/s$ is at most a power of~$g_r^{-1}$. Then~$g_r\leq g_s\leq2g_r$, and the bounds of~$\cS(R)$ at the length~$s$ are bounds in terms of~$g_r$. The density is an exception. Its bound uses~$\cS(R)$ at lengths larger than~$r$, and for large~$R$ it stops at~$r=g_R^5R$.

The constants are chosen in the following order. The number~$C_*$ depends on the law of~$\b$, and it is fixed first. The proofs use moments of the density of finitely many orders. They are fixed next, and they determine the exponents~$B$ of Proposition~\ref{p.moments}. Then~$P$ is chosen large, and finally~$\eta_0$ small. Both may depend on~$C_*$.

In this section and in Part~II we assume that~$P\geq P_0$ and~$0<\eta\leq\eta_0(P)$, where~$\eta_0(P)$ depends also on the parameters of the statement in question. Unless we say otherwise, the constants~$C$ and~$c$ depend neither on~$P$ nor on~$C_*$.

\smallskip

The induction begins at the length~$\eta^{-\nf25}$, up to which the drift is a perturbation.

\begin{proposition}[Small scales]
\label{p.small}
There are~$C<\infty$ and~$\eta_0>0$, depending on the law of~$\b$, such that~$\cS(\eta^{-\nf25})$ holds for every~$\eta\in(0,\eta_0]$, $P\geq1$ and~$C_*\geq C$.
\end{proposition}

At lengths~$r$ much smaller than~$\eta^{-1}$ the drift is a small perturbation of the Laplacian for every realization of~$\b$. The expansion of~$\rho_r$ in powers of~$\eta$ converges, and
\begin{equation*}
r\ee_r=r\,(1-r^2\Delta)^{-1}(\eta\b)+O\bigl((\eta r)^2\bigr)\,.
\end{equation*}
The first term is a sum of contributions of the unit squares, which are independent for squares at distance at least one. Its expectation is at most of order~$\eta$, because the expectation of~$\b$ is periodic and has average zero. So the first term has size~$\eta$, hence~$g_0^{\nf12}$, and Gaussian tails by Hoeffding's inequality~\cite{Hoeffding}. The second term is bounded for every realization, and it is at most of order~$\eta$ if~$r\leq\eta^{-\nf12}$. The exponent~$\nf25$ leaves some room. The same expansion bounds~$\a_r-\Id$, and with it the excess. The term of first order in~$\ahom_r-1$ vanishes, because~$\ahom_r$ is an average over the starting points. The proof is in Section~\ref{s.small}.

\subsection{The flow and the displacement}
\label{ss.outline.flow}

The next proposition is the rigorous form of the computation in Subsection~\ref{ss.pairings}. The running coupling satisfies~\eqref{e.ideal.flow} up to an error of higher order, the diffusivity changes by a summable amount, and both remain close to their ideal values. The length~$r$ may be larger than~$R$ by a power of~$g_R^{-1}$, because the proof uses the induction statement only at one shorter length~$s$, which is about~$g_r^{\nf13}r$. The bounds for the derivatives hold as soon as this length is at least two.

\begin{proposition}[Flow]
\label{p.flow}
Assume~$\cS(R)$. For~$1\leq s\leq r\leq g_R^{-\nf14}R$,
\begin{equation}
\label{e.flow.values}
\Bigl|\frac1{\hat g_r}-\frac1{g_r}\Bigr|\leq Cg_r^{-\nf9{10}}
\end{equation}
and
\begin{equation}
\label{e.flow.diffusivity}
|\ahom_r-\ahom_s|\leq Cg_s^{\nf35}
\qquad\mbox{and}\qquad
|\ahom_r-1|\leq Cg_0^{\nf35}\,.
\end{equation}
If moreover~$r\geq2g_r^{-\nf13}$, then
\begin{equation}
\label{e.flow.derivatives}
\Bigl|r\frac{d\hat g_r}{dr}+\hat g_r^2\Bigr|\leq g_r^{\nf{21}{10}}
\qquad\mbox{and}\qquad
\Bigl|r\frac{d\ahom_r}{dr}\Bigr|\leq g_r^{\nf85}\,.
\end{equation}
\end{proposition}

Let~$r\geq2g_r^{-\nf13}$, and let~$s$ be the integer part of~$g_r^{\nf13}r$. By the two clauses of the induction statement at the length~$s$, the operator~$\sfP_s$ is close to the resolvent of~$-\ahom_s\Delta$. After localization the difference is a sum over the squares of side~$s$,
\begin{equation}
\label{e.rows}
\sfP_s=(1-s^2\ahom_s\Delta)^{-1}+\sum_z\mathsf D_z\,,
\qquad \mathsf D_z1=0\,,
\end{equation}
up to an error which is smaller than every power of~$g_r$ that we need. The operator~$\mathsf D_z$ is determined by the drift in a square of side~$Cs\log g_r^{-1}$ around~$z$. If this square consists of good squares of side~$s$, then the norm of~$\mathsf D_z$ is of order~$g_r^{\nf12}$, up to logarithms. If the norm is larger, we replace~$\mathsf D_z$ by zero. This changes~$\ahom_r$ and~$Q_r$ by less than any power of~$g_r$ which we need, and from now on we expand the modified operators. This is where the proof of the flow uses homogenization. The operators~$\mathsf D_z$ play the role of the random field~$\mathbf v$ of Subsection~\ref{ss.pairings}.

The resolvent at the length~$r$ is a function of the one at the length~$s$,
\begin{equation*}
\sfP_r=\theta\,\sfP_s\bigl(1-(1-\theta)\sfP_s\bigr)^{-1}\,,
\qquad\theta=\Bigl(\frac sr\Bigr)^{\!2}\,.
\end{equation*}
We insert~\eqref{e.rows} and expand in powers of the~$\mathsf D_z$. Since~$\mathsf D_z1=0$, consecutive factors are joined by a gradient of the Green function, whose sum over the positions up to the distance~$r/s$ is of order~$r/s$. Each additional factor thus contributes at most
\begin{equation*}
g_r^{\nf12}\cdot\frac rs\leq Cg_r^{\nf16}\,,
\end{equation*}
up to logarithms, and the series converges in norm for every realization. We then move the expectation of the~$\mathsf D_z$ into the unperturbed operator. After this every factor is centered, so in a covariance no factor stands alone, and there are at most half as many free positions as factors.

With two or three factors there is no long distance, and the derivative in~$r$ gains the factor~$(s/r)^2$, which is at most~$g_r^{\nf23}$. The four factors give the four pairings. The terms with five factors or more are of order
\begin{equation*}
g_r^{\nf52}\cdot\frac rs\leq Cg_r^{\nf{13}6}\,,
\end{equation*}
up to a small negative power of~$g_r$, which is much smaller than~$g_r^2$. The exponent~$\nf13$ in the choice of~$s$ has to be smaller than~$\nf25$, because the last bound has to be smaller than~$g_r^{\nf{21}{10}}$. It has to be larger than~$\nf3{10}$, because the terms with two factors contribute~$g_r(s/r)^2$ to the derivative of~$\ahom_r$. In particular it is larger than~$\nf14$, so that~$s\leq R$.

The estimates~\eqref{e.flow.values} and~\eqref{e.flow.diffusivity} follow by integration. For the coupling we use that~$1/\hat g_r$ has a derivative close to one with respect to~$\log r$. As long as~$\hat g_r$ is comparable with~$g_r$, the estimate for its derivative gives
\begin{equation*}
\Bigl|r\frac{d}{dr}\Bigl(\frac1{\hat g_r}-\frac1{g_r}\Bigr)\Bigr|\leq Cg_r^{\nf1{10}}\,.
\end{equation*}
The sum of these errors over the scales is at most a constant times
\begin{equation*}
\int_1^rg_t^{\nf1{10}}\,\frac{dt}t\leq\frac{10}9\,g_r^{-\nf9{10}}\,.
\end{equation*}
It tends to infinity, but more slowly than~$1/g_r$ itself, and so the two couplings remain comparable. For smaller~$r$ the same expansion starts from~$s=1$. The proof is in Section~\ref{s.flow}.

\smallskip

If~$\cS(R)$ holds for every~$R\geq1$, then by~\eqref{e.flow.diffusivity} the limit~$\ahom$ of~$\ahom_r$ as~$r\to\infty$ exists. The next proposition, which is not used in the induction, gives the first correction to this limit.

\begin{proposition}[Approach to the limit]
\label{p.limit}
Assume that~$\cS(R)$ holds for every~$R\geq1$. Then~$|\ahom_r-\ahom|\leq Cg_r$ for every~$r\geq1$, and
\begin{equation}
\label{e.limit}
\bigl|\ahom_r-\ahom-2\ahom\,g_r\bigr|\leq Cg_r^{\nf{11}{10}}
\qquad\mbox{if}\quad r\geq g_r^{-\nf1{16}}\,.
\end{equation}
\end{proposition}

Formally, the proposition follows by integration from the equation~\eqref{e.ahom.second}, whose right side comes from the pairing~$ABAB$. The difficulty is that the terms with two factors contribute more, namely~$g_r(s/r)^2$ up to logarithms. They come from distances of order one, where~$G$ depends on~$r$ in a simple way: up to a constant and a smaller error, its derivative in~$\log r$ is a combination of~$(s/r)^2$ and~$(s/r)^2\log(r/s)$ whose coefficients do not depend on~$r$.

We take the derivatives of the diffusivity at the lengths~$r$, $\nf r2$ and~$\nf r4$, with the same~$s$, and combine them with the weights~$1$, $-\nf12$ and~$\nf1{16}$. In this combination both terms vanish. The leading term is multiplied by the sum~$\nf9{16}$ of the weights, and so is~$\ahom_r-\ahom$ after the integration, up to a smaller error, because~$\ahom_r$ changes by at most~$Cg_r^{\nf85}$ between the three lengths. The proof is in Subsection~\ref{ss.FL.limit}.

\smallskip

The same section proves that the particle rarely travels much farther than~$r$ in the time~$T_r$.

\begin{proposition}[Displacement]
\label{p.displacement}
Assume~$\cS(R)$. For~$1\leq r\leq2R$, every real~$n\geq1$ and every square~$\cu$ of side~$r$,
\begin{equation*}
\E\Bigl[\,\sup_{x\in\cu}\bfP^x\Bigl[\max_{0\leq t\leq T_r}|X_t-x|\geq nr\Bigr]\Bigr]\leq Ce^{-cn}\,.
\end{equation*}
\end{proposition}

We describe the case~$r\leq R$. We divide the plane into squares of side~$mr$, with a large fixed number~$m$. For each of them let~$\lambda<1$ be the supremum, over the starting points in the square, of the expectation of~$\exp(-r^{-2}\tau)$, where~$\tau$ is the time at which the particle leaves the square and its neighbors. If these consist of good squares, then~$\lambda$ is small, because in good squares the solutions of~$(1+r^2\cL)w=0$ decay exponentially at the scale~$r$. So the expectation of~$\lambda$ is as small as we like.

We fix a disk of radius~$nr$. For each square of side~$mr$ we consider the supremum, over the starting points in this square, of the probability that the particle leaves the disk before the time~$T_r$. As long as the square and its neighbors lie in the disk, the strong Markov property shows that it is at most~$\lambda$ times the largest of these suprema for the squares which the particle can enter when it leaves the neighborhood. We start at the center of the disk and always pass to the square with the largest supremum. Since~$\lambda<1$, the suprema increase along this sequence, so that no square occurs twice. The sequence has at least~$cn$ squares before it comes close to the boundary of the disk, and the numbers~$\lambda$ multiply.

We keep only the first~$\lceil cn\rceil$ squares, for which there are at most~$C^n$ possibilities. The number~$\lambda$ is determined by the drift near its square and does not involve the gauge, so that it is independent of the numbers for distant squares. A fixed fraction of the squares of a sequence are far apart from each other. The expectation of the product along one sequence is therefore smaller than~$C^{-n}e^{-cn}$, and we can sum over all sequences.

The gauge at the length~$r$ depends on the drift everywhere, but by this proposition the influence of the drift at distances much larger than~$r$ is very small. This suffices for the averages in Subsection~\ref{ss.outline.renewal}.

\subsection{Solutions in good squares}
\label{ss.outline.harnack}

The next result is deterministic. It compares the Dirichlet problems for~$\cL$ and for~$-\ahom_r\Delta$ in a good square, and it is the last step in the proof of Theorem~\ref{t.A}.

\begin{proposition}[Dirichlet problem]
\label{p.dirichlet}
Let~$U$ be a Lipschitz domain contained in the unit square with center~$0$. There are~$\delta_0>0$ and~$C<\infty$, depending on~$U$, with the following property. Let~$1\leq r\leq S$, and let the square with center~$0$ and side~$S$ be~$\delta$-good at the length~$r$, with~$\delta\leq\delta_0$. For~$f\in H^1(U)$ and~$h\in H^2(U)$ let~$u$ and~$\bar u$ be the solutions of
\begin{equation*}
-\Delta u+\eta S\,\b(S\,\cdot)\cdot\nabla u=f
\qquad\mbox{and}\qquad
-\ahom_r\Delta\bar u=f
\qquad\mbox{in}\ U
\end{equation*}
with~$u=\bar u=h$ on~$\partial U$. Then
\begin{equation*}
\|u-\bar u\|_{H^{\nf34}(U)}\leq C\delta\bigl(\|f\|_{H^1(U)}+\|h\|_{H^2(U)}\bigr)\,.
\end{equation*}
\end{proposition}

We describe the case~$S=r$. The first equation is~$r^2\cL u=f$ in units of~$r$. We write~$\a$, $\ee$ and~$\rho$ for~$\a_r$, $r\ee_r$ and~$\rho_r$ in these units. By~\eqref{e.gauge}, the difference vanishes on~$\partial U$ and solves
\begin{equation*}
-\ahom_r\Delta(u-\bar u)=\nabla\cdot\bigl((\a-\ahom_r)\nabla u\bigr)-\ee\cdot\nabla u+(\rho-1)f\,.
\end{equation*}
The first term is the divergence of a field which is of order~$\delta$ in~$H^{-\nf1{10}}(U)$. This is the estimate~\eqref{e.weaknorm}, extended to equations with a right side and to Lipschitz domains by a decomposition into squares. The other two terms are of order~$\delta$ in~$H^{-\nf9{10}}(U)$. For the second one we use the regularity of~$\ee$, and for the third one that~$\rho-1=\nabla\cdot\ee$.

The bound for the first term is weaker than a bound in~$H^{-1}(U)$, for which the energy estimate would suffice. By duality we have to show that the solution~$\psi\in H^1_0(U)$ of~$-\Delta\psi=\phi$ has a gradient in~$H^{\nf1{10}}(U)$ if~$\phi$ is bounded in~$H^{-\nf34}(U)$. For this we compare~$\psi$ with its translates. Near a point of the boundary we can move~$\psi$ into the domain by a small distance~$h$, and with a cutoff function we obtain a competitor in the variational problem for~$\psi$. Its energy, including the term with~$\phi$, exceeds the minimum at most by a power of~$h$. The difference of the two energies is half the square of the~$L^2$ norm of the difference of the gradients. Hence~$\nabla\psi$ has a fraction of a derivative.

It is essential that~$\a-\ahom_r$ acts on the gradient of~$u$, the solution of the equation with the rough coefficients. Its product with~$\nabla\bar u$ is not small, since~$\rho_r-\ahom_r$ has the mean~$1-\ahom_r$.

\smallskip

In a good square all positive solutions of the adjoint equation are comparable with the density. For an open set~$V$ let~$\cP(V)$ be the set of positive solutions of~$\cL^*w=0$ in~$V$.

\begin{proposition}[Harnack inequality]
\label{p.harnack}
There are universal constants~$\delta_0>0$ and~$C<\infty$ such that, if a square~$\cu$ of side~$r$ is~$\delta_0$-good at the length~$r$, then
\begin{equation}
\label{e.Harnack}
\sup_{\nf14\,\cu}\frac w{\rho_r}\leq C\inf_{\nf14\,\cu}\frac w{\rho_r}
\qquad\mbox{for every }w\in\cP(\cu)\,.
\end{equation}
\end{proposition}

The usual proofs of Harnack's inequality rely on the ellipticity of the coefficients, which we do not have. The argument here uses the plane.

In units of~$r$, the quotient~$\zeta=w/\rho_r$ solves~\eqref{e.adjoint.quotient} with~$r$ in place of~$s$. This equation has a solution~$\zeta_0$ which is close to one. Suppose that~$\zeta/\zeta_0$ has the value~$M$ at a point of~$\nf14\,\cu$. By the maximum principle, the connected component of~$\{\zeta>\nf12\,M\zeta_0\}$ which contains this point reaches the boundary of a larger square. Its projection to one of the axes therefore contains an interval of a fixed length, and the component carries a measure~$\nu$ whose projection is Lebesgue measure on this interval. On almost every line, the maximum of a function in~$H^{\nf9{10}}$ is bounded by its norm on the line. Hence the norm of~$\nu$ in~$H^{-\nf9{10}}$ is bounded, however irregular the component is.

Let~$z$ solve the equation for~$\zeta$ with the right side~$\nu$ and with zero boundary values. By comparison with the solution in a larger square and an interior estimate, $z$ is bounded from above. The solution of the same problem for~$-\ahom_r\Delta$ is bounded from below by a positive constant near~$\nf14\,\cu$, and as in Proposition~\ref{p.dirichlet} the difference of the two solutions is small in~$H^{\nf34}$. This gives no bound at a given point, but the difference is small on most lines. We choose four lines on which~$z$ is bounded from below and which bound a rectangle containing~$\nf14\,\cu$. By the maximum principle, applied to~$z$ and a multiple of~$\zeta_0$, the lower bound holds in the rectangle.

On the support of~$\nu$ we thus have~$\zeta\geq cMz$, and on the boundary~$z$ vanishes. Elsewhere~$z$ and~$\zeta$ solve the same equation. The maximum principle gives~$\zeta\geq cMz$ everywhere, and in particular~$\zeta\geq cM$ in~$\nf14\,\cu$. The proofs of both propositions are in Section~\ref{s.harnack}.

\subsection{The density}
\label{ss.outline.density}

The next proposition is the rigorous form of~\eqref{e.loglog} and~\eqref{e.lognormal}, as an upper bound. For~$r>0$ and~$|x-y|\leq r$ let
\begin{equation}
\label{e.Harnack.ratio}
H_r(x,y)=\sup\Bigl\{\max\Bigl(\frac{w(x)}{w(y)},\frac{w(y)}{w(x)}\Bigr)\,:\,w\in\cP(B_{3r}(x))\Bigr\}\,.
\end{equation}
It is useful that the supremum is over all positive solutions, because in a disk of radius~$r$ the densities at all much larger lengths are close to such solutions.

\begin{proposition}[Oscillation of the density]
\label{p.density}
Assume~$\cS(R)$ and let~$p_0<\infty$. If~$P$ is large enough, depending on~$p_0$, then for every~$1\leq p\leq p_0$, $r>0$ with~$r\leq\max(\eta^{-1},g_R^5R)$ and~$|x-y|\leq r$,
\begin{equation*}
\E\bigl[H_r(x,y)^p\bigr]\leq Cg_r^{-Cp^2}\,.
\end{equation*}
\end{proposition}

We stop at the length~$g_R^5R$ because the proof uses~$\cS(R)$ at lengths which exceed~$r$ by a power of~$g_r^{-1}$. For~$r\leq\eta^{-1}$ the bound is the classical Harnack inequality for a bounded drift. At larger lengths the proof begins with the identity~\eqref{e.octave}. We use the gauge at a length~$\ell$ which is shorter than~$t$ by a small power of~$g_t$, and the notation of Subsection~\ref{ss.density.picture}, with~$\ahom_\ell$ in place of~$\ahom_t$ in the definition of~$\varphi_t$. We test~\eqref{e.adjoint.quotient} at the length~$\ell$ with~$\varphi_t$. If the squares involved are good, we find
\begin{equation*}
\log\frac{\int w\,\psi_t}{\int w\,\psi_{2t}}=-\int\ee_\ell\cdot\nabla\varphi_t+O\bigl(g_t^{\nf12+c}\bigr)\,.
\end{equation*}
The error is a sum of products of two small factors, because~$w/\rho_\ell$ is almost constant in a good square. By Lemma~\ref{l.covariance} and Proposition~\ref{p.flow}, the variance of the main term is at most~$Cg_t$.

To obtain independence we use quantities which do not involve the gauge, namely the increments of~$\log w$ for all positive solutions~$w$ at once. We divide the disk into shells, each of which consists of several octaves, and add a buffer on both sides of each shell. In the enlarged shell we take, for each of the two signs, the supremum of the increment with this sign over all positive solutions with \emph{zero flux}. These are the solutions for which the flux of~$\nabla w+\eta w\b$ through a circle around the origin vanishes, as it does for every solution in a disk. The supremum is determined by the drift in the enlarged shell. The enlarged shells of even number have distance at least one from each other, and so do those of odd number. In each of the two classes the suprema are therefore independent. If the increments have mean zero, up to a small error, then the exponential moment of order~$p$ for one shell is at most~$\exp(Cp^2\sum g_{2^j})$, where the sum is over the octaves of the shell. By H\"older's inequality for the two classes, the exponential moment for all shells together is at most
\begin{equation*}
\exp\Bigl(Cp^2\sum_{2^j\leq r}g_{2^j}\Bigr)\leq g_r^{-Cp^2}\,.
\end{equation*}

The crux is the mean. The errors of size~$g_t^{\nf12+c}$ cannot be summed over the scales, and so this expansion does not determine the mean of the increment. Since~$e^x\leq1+x+x^2$ for~$x\leq1$, we need only the mean and the second moment. In the second moment the errors do no harm, because their squares are smaller than our bound for the variance. The mean is computed with the help of one particular solution. The increments of any two positive solutions with zero flux are almost equal, because far from the boundary their ratio is almost constant. This follows from~\eqref{e.Harnack} at many scales and from the vanishing flux. We can therefore take for~$w$ the density~$\rho_{t'}$ at a length~$t'$ much larger than~$t$, which is almost a solution. Its law does not change under translations in~$\Z^2$, and so the averages of~$\log\rho_{t'}$ over two annuli have the same mean, up to a very small error. These are averages of a logarithm, while the identity concerns the logarithm of an average. The difference is not small, but its expectation is a periodic function of the position, with almost equal averages over the two annuli. So it disappears from the increments, and its fluctuations average out.

The identity fails in bad squares. There we use an a priori bound for averages of~$\log w$, which is proved by induction on the size of the square. The proof is in Section~\ref{s.density}.

\smallskip

In bad squares we use only the moments of the gauge, which are bounded by powers of~$g_r^{-1}$.

\begin{proposition}[Moments]
\label{p.moments}
Assume~$\cS(R)$ and let~$1\leq p<\infty$. There is~$B$, depending on~$p$ and the law of~$\b$, such that, if~$P$ is large enough depending on~$p$, for every~$1\leq r\leq2R$, $x\in\R^2$ and every square~$\cu$ of side~$r$,
\begin{equation*}
\E\Bigl[\rho_r(x)^p+\rho_r(x)^{-p}+|k_r(x)|^p+\|r\ee_r\|_{\underline{C}^{.99}(\cu)}^p\Bigr]\leq g_r^{-B}\,.
\end{equation*}
\end{proposition}

For the upper bound we compare~$\rho_r$ with the positive solution of~$\cL^*w=0$ which has the same values on the boundary of a disk of radius at most~$r$. Since~$\cL^*\rho_r=r^{-2}(1-\rho_r)$, the difference is a potential of the right side, which we can estimate. The value of the solution at~$x$ is bounded by its average, with constants which have moments by Proposition~\ref{p.density}. It remains to bound the integral of~$\rho_r$ over a disk of radius~$r$. By duality it is the integral over the starting point of the probability that~$X_{T_r}$ lies in the disk, and Proposition~\ref{p.displacement} applies.

For the lower bound we look for a distance~$d$ from which the particle reaches the neighborhood of~$x$. It does so unless the drift is atypical in a rectangle at a distance of order~$d$ from~$x$. If moreover the Harnack ratio at the distance~$d$ is not too large, then~$\rho_r(x)$ is at least a power of~$d/r$. Otherwise we try a distance which is smaller by a fixed factor. The rectangles are at a distance of at least one from each other, so their events are independent, and a large Harnack ratio is rare by Proposition~\ref{p.density}. Each failure weakens the bound by a constant factor, but the probability that all of the first~$i$ trials fail decreases faster in~$i$. At distances which are a small multiple of~$\eta^{-1}$ the drift is a small perturbation, and there the trial succeeds for every realization.

Finally, $k_r$ and~$r\ee_r$ are sums over the dyadic scales of averages of~$\eta\rho_r\b$. In a good square the gauge at the scale of the average bounds it by norms of the density. A bad square is subdivided, and we use the independence of quantities which depend on the drift in distant subsquares. In units of~$r$, the divergence and the curl of~$r\ee_r$ are~$\rho_r-1$ and~$k_r$. By elliptic regularity and Morrey's inequality the norms of these two functions and of~$r\ee_r$ itself in~$L^{200}$ bound the norm of~$r\ee_r$ in~$C^{.99}$, because~$1-\nf2{200}=.99$. The proof is in Section~\ref{s.moments}.

\subsection{The residual and the excess at the next scale}
\label{ss.outline.renewal}

The last two propositions are the rigorous form of the two inequalities in~\eqref{e.toy}. They extend the two clauses of the induction statement to larger lengths. The induction closes because their constants do not depend on~$C_*$. By Proposition~\ref{p.small} they are needed only for~$R\geq\eta^{-\nf25}$.

\begin{proposition}[The residual at the next scale]
\label{p.residual}
There are~$C<\infty$ and~$c>0$, which depend only on the law of~$\b$, and neither on~$P$ nor on~$C_*$, with the following property. Assume~$\cS(R)$ with~$R\geq\eta^{-\nf25}$. Then, for every~$R\leq r\leq2R$, every square~$\cu$ of side~$r$ and every~$T\geq0$,
\begin{equation*}
\P\Bigl[\|r\ee_r\|_{\underline{C}^{.99}(\cu)}>Tg_r^{\nf12}\Bigr]\leq Ce^{-cT^2}+g_r^{3P}\,.
\end{equation*}
\end{proposition}

We compare the gauges at the lengths~$r$ and~$s$, where~$s$ is shorter than~$r$ by a small power of~$g_r$. By~\eqref{e.current} and~\eqref{e.divergence} the residual solves an equation with constant coefficients,
\begin{equation*}
\ee_r-r^2\Delta\ee_r-(\ahom_s-1)r^2\nabla(\nabla\cdot\ee_r)=\eta\rho_r\b-(\ahom_s-1)\nabla\rho_r\,.
\end{equation*}
So~$\ee_r$ is an average of the right side over distances of order~$r$. We insert~\eqref{e.current} at the length~$s$. With~$\chi=\rho_r/\rho_s$, as in~\eqref{e.twogauges}, the right side is equal to
\begin{equation}
\label{e.flux}
\chi\,\ee_s+(\a_s^t-\ahom_s)\nabla\chi-\ahom_s\nabla\bigl(\chi(\rho_s-1)\bigr)-J\nabla(\chi k_s)\,.
\end{equation}
In a good square of side~$s$ the quotient~$\chi$ is almost constant, and the constant is close to one if the average of~$\rho_r-1$ in the square is small. These averages are determined by the residual at the length~$r$, which is the unknown. In the resulting estimate the unknown therefore appears on both sides, but on the right with a small factor. So~$\chi$ is close to one, and the first term is close to~$\ee_s$. The second term is the product of two small factors, the excess and the gradient of~$\chi$. This is the reason for the choice of the constant~$\ahom_s$. The last two terms are derivatives of fields which have small averages at the scale~$s$, and they disappear in the average over the much larger distance~$r$.

Up to errors which are smaller by a power of~$g_r$, the residual~$\ee_r$ is thus the average of the first term in~\eqref{e.flux}, that is, of~$\ee_s$. We set~$\ee_s$ equal to zero on the bad squares and replace it by its conditional expectation given the drift nearby. On the good squares this changes it very little. The average is then a sum of about~$(r/s)^2$ terms which are centered, up to a small error, and independent if the squares are far apart. By Lemma~\ref{l.covariance} and Proposition~\ref{p.flow}, the variance of~$r\ee_r$ is at most of order
\begin{equation*}
\eta^2Q_s=4\pi\ahom_s^2\,\hat g_s\leq Cg_r\,,
\end{equation*}
whatever the constant in clause~(R) is at the length~$s$. This is why the constants in the proposition do not depend on~$C_*$. Bernstein's inequality gives the Gaussian tail.

It remains to treat the bad squares of side~$s$, each of which has a probability of at most~$2g_r^{\nf{9P}{10}}$. We define them by a condition which depends only on the drift nearby, so that squares which are far apart are bad independently of each other. With probability at least~$1-g_r^{3P}$, the number of bad squares is therefore at most a power of~$\log g_r^{-1}$. We subdivide these few squares and use the gauge at a shorter length in the parts. Again only few of the parts are bad, and they are much smaller. In a bound for all scales at once they therefore contribute a small multiple of the quantity which we want to bound, and this multiple is absorbed. At the scales below~$g_r^{\nf P4}r$ Proposition~\ref{p.moments} suffices, since~$P$ is much larger than~$B$. The proof is in Section~\ref{s.residual}.

\begin{proposition}[The excess at the next scale]
\label{p.excess}
There are~$C<\infty$ and~$c>0$, which depend only on the law of~$\b$, and neither on~$P$ nor on~$C_*$, with the following property. Assume~$\cS(R)$ with~$R\geq\eta^{-\nf25}$. Then, for every~$R\leq r\leq2R$, every square~$\cu$ of side~$r$ and every~$T\geq0$,
\begin{equation*}
\P\Bigl[\cE_r(\cu)>C(1+T)g_r^{\nf12}\Bigr]\leq Ce^{-cT^2}+2g_r^{P+1}\,.
\end{equation*}
\end{proposition}

This is the renormalization step of~\cite{ABK}, in a square~$\cu$ of side~$r$ which is divided into squares of side~$s\approx g_rr$. We show that, with probability at least~$1-g_r^{P+1}$,
\begin{equation*}
\cE_r(\cu)\leq C\Bigl(g_r^{\nf12}+\|r\ee_r\|_{\underline{C}^{.99}(\cu)}\Bigr)\,,
\end{equation*}
and we apply Proposition~\ref{p.residual}. The proof has three parts. The first is a change of gauge. The quotient~$\rho_r/\rho_s$ solves the equation~\eqref{e.quotient}, and the averages of~$\rho_r-1$ are bounded by the residual at the length~$r$. Outside a rare event, it follows that in a good square of side~$s$ the quotient is close to one, with an error which is almost of order~$g_r^{\nf12}$. The bound for the defect of this square with respect to~$\a_s$, which is known from~$\cS(R)$, therefore passes to~$\a_r$.

The second part is an average over the small squares. The defects themselves do not become smaller by averaging, since they are not negative. We therefore use the \emph{flux defect}, which can have both signs. It is a matrix. Applied to~$p$, it gives the difference between the average flux and~$\ahom_r$ times the average gradient for the solution with the boundary values~$p\cdot x$, up to a quadratic error. It is of the order of the defect, and by subadditivity it is additive, up to an error which is quadratic in the defects. At first order it depends on the gauge only through the averages of the density and of the stream function~$k_r$ over the square. If these averages are subtracted, we can compute it with the gauge at the length~$s$, and for this gauge its mean is almost zero by the choice of~$\ahom_s$ in~\eqref{e.running}.

As we did for the residual, we set this corrected flux defect equal to zero on the bad squares and replace it by its conditional expectation given the drift nearby. These random matrices are independent if the squares are far apart, and in the average over the~$g_r^{-2}$ small squares they contribute much less than~$g_r^{\nf12}$. If~$r$ is at most a certain power of~$g_r^{-1}$, then we take small squares of side at most one, and the estimates of Section~\ref{s.small} replace the average. What does not average out are the averages of~$\rho_r-1$ and of~$k_r$ over the large square. These functions are the divergence and the curl of~$r^2\ee_r$, so their averages are boundary integrals of this field, as in~\eqref{e.density.average}. This is the contribution of the new residual.

The third part returns to the excess. A solution in the large square is close to a harmonic function, and at small scales a harmonic function is close to an affine one. Therefore the defect of the large square is at most a small multiple of the largest defect of the small squares, plus the flux defects of the squares in between. This contraction removes the logarithm. The proof is in Section~\ref{s.excess}.

\subsection{Proofs of the theorems}
\label{ss.outline.proofs}

\begin{proof}[Proof of Theorem~\ref{t.induction}]
The constants in Propositions~\ref{p.residual} and~\ref{p.excess} do not depend on~$C_*$, and we choose~$C_*$ so large that the two bounds imply the two clauses of~$\cS(2R)$. For the second moment in clause~(R) we also use Proposition~\ref{p.moments}.

Let~$C\geq1$ and~$c\in(0,1]$ be the constants in Proposition~\ref{p.residual}. We fix~$C_*$, depending on the law of~$\b$, so large that Proposition~\ref{p.small} applies and
\begin{equation}
\label{e.BC.Cstar}
c\,C_*^2\geq1+\log(2C)
\qqand
C_*\geq\frac Cc+2\,.
\end{equation}
Let~$B$ be the exponent in Proposition~\ref{p.moments} for~$p=4$, and let~$P_0\geq B+2$ be so large that the propositions of this section, with the finitely many orders of moments used in their proofs, hold for~$P\geq P_0$. We fix~$P\geq P_0$ and take~$\eta_0$ small, depending on~$P$ and~$C_*$. By Proposition~\ref{p.small} and since~$\cS(R)$ contains~$\cS(R')$ for~$R'\leq R$, it suffices to prove that~$\cS(R)$ implies~$\cS(2R)$ for every~$R\geq\eta^{-\nf25}$.

Let~$R<r\leq2R$ and let~$\cu$ be a square of side~$r$. We write~$g=g_r$ and~$Y=\|r\ee_r\|_{\underline{C}^{.99}(\cu)}$. Let~$1\leq q\leq2P\log g^{-1}$, so that~$g^{2P}\leq e^{-q}$. By Proposition~\ref{p.residual} with~$T=C_*q^{\nf12}$ and the first condition in~\eqref{e.BC.Cstar},
\begin{equation*}
\P\bigl[Y>C_*(qg)^{\nf12}\bigr]
\leq Ce^{-cC_*^2q}+g^{3P}
\leq\frac12e^{-q}+g^Pe^{-q}
\leq e^{-q}\,.
\end{equation*}
For the second moment let~$T_0^2=3Pc^{-1}\log g^{-1}$. By the same proposition,
\begin{equation*}
\E\Bigl[Y^2\,\indc_{\{Y\leq T_0g^{\nf12}\}}\Bigr]
\leq g\int_0^{T_0^2}\P\bigl[Y>(tg)^{\nf12}\bigr]\,dt
\leq g\Bigl(\frac Cc+T_0^2g^{3P}\Bigr)
\leq\Bigl(\frac Cc+1\Bigr)g\,,
\end{equation*}
and~$\P[Y>T_0g^{\nf12}]\leq(C+1)g^{3P}$. By the Cauchy--Schwarz inequality and Proposition~\ref{p.moments}, and since~$P\geq B+2$,
\begin{equation*}
\E\Bigl[Y^2\,\indc_{\{Y>T_0g^{\nf12}\}}\Bigr]
\leq\E\bigl[Y^4\bigr]^{\nf12}\,\P\bigl[Y>T_0g^{\nf12}\bigr]^{\nf12}
\leq(C+1)^{\nf12}\,g^{\nf{(3P-B)}2}
\leq g\,.
\end{equation*}
By the second condition in~\eqref{e.BC.Cstar} the sum of the last two bounds is at most~$C_*g$. This proves clause~(R) at the length~$r$.

For clause~(E) let now~$C\geq1$ and~$c$ be the constants in Proposition~\ref{p.excess}, and define~$T$ by~$2CT=C_*P^{\nf12}\log g^{-1}$. If~$\eta_0$ is small, then~$T\geq1$ and~$cT^2\geq2P\log g^{-1}$. Since~$C(1+T)\leq2CT$, the proposition gives
\begin{equation*}
\P\bigl[\cE_r(\cu)>C_*(Pg)^{\nf12}\log g^{-1}\bigr]
\leq Ce^{-cT^2}+2g^{P+1}
\leq(C+2)\,g^{P+1}
\leq g^P\,.
\end{equation*}
This is clause~(E) at the length~$r$. Hence~$\cS(2R)$ holds.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t.B}]
We apply Theorem~\ref{t.induction} with~$P=P_0$. Then~$\eta_0$ depends only on the law of~$\b$, and for~$\eta\leq\eta_0$ the statement~$\cS(R)$ holds for every~$R\geq1$. Therefore~\eqref{e.flow.values} and~\eqref{e.flow.diffusivity} hold for all~$1\leq s\leq r$. Since~$g_s\to0$ as~$s\to\infty$, the first bound in~\eqref{e.flow.diffusivity} shows that the limit
\begin{equation*}
\ahom=\lim_{r\to\infty}\ahom_r
\end{equation*}
exists. By the second bound in~\eqref{e.flow.diffusivity}, $\ahom\in[\nf34,\nf43]$. This is the number~$\ahom$ in Theorem~\ref{t.A}. The two estimates for~$\ahom_r-\ahom$ are Proposition~\ref{p.limit}.

By~\eqref{e.flow.values} we have~$g_r/\hat g_r\geq1-Cg_r^{\nf1{10}}\geq\nf12$, and hence
\begin{equation*}
\Bigl|\frac{\hat g_r}{g_r}-1\Bigr|
=\hat g_r\,\Bigl|\frac1{\hat g_r}-\frac1{g_r}\Bigr|
\leq2g_r\cdot Cg_r^{-\nf9{10}}
=2Cg_r^{\nf1{10}}\,.
\end{equation*}
By~\eqref{e.g} we have~$g_r\log r\to1$, and therefore~$\hat g_r\log r\to1$ and~$(\ahom_r-\ahom)\log r\to2\ahom$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t.A}]
We fix~$P=\max(P_0,101)$ and take~$\eta\leq\eta_0$. Then~$\cS(r)$ holds for every~$r\geq1$, and~$\ahom_r\in[\nf12,2]$ by~\eqref{e.flow.diffusivity}, since~$\eta_0$ is small. In this proof the constants~$C$ may depend on~$U$ as well, but not on~$\eta$ and~$R$. We write
\begin{equation*}
\mathsf N=\|f\|_{H^1(U)}+\|h\|_{H^2(U)}\,.
\end{equation*}

\smallskip

\emph{Step 1.} We consider one scale. For~$r\geq4$ let~$Y_r$ be the largest of the numbers
\begin{equation*}
\|r\ee_r\|_{\underline{C}^{.99}(\cu')}+\cE_r(\cu')
\end{equation*}
for the squares~$\cu'$ of side~$r$ with centers in~$\frac r2\Z^2$ which intersect the square with center~$0$ and side~$2r$. We show that, for every~$T\geq0$,
\begin{equation}
\label{e.one.scale}
\P\bigl[Y_r>C(1+T)(\log r)^{-\nf12}\bigr]\leq Ce^{-cT^2}+C(\log r)^{-101}\,.
\end{equation}
The number of these squares is fixed, and~$g_r\leq(\log r)^{-1}$. If~$r\geq2\eta^{-\nf25}$, then~\eqref{e.one.scale} follows from Propositions~\ref{p.residual} and~\ref{p.excess} with~$\nf r2$ in place of~$R$. If~$r<2\eta^{-\nf25}$, then~$\log r\leq C\log g_0^{-1}$, and we use clause~(R) with~$q=P\log g_r^{-1}$ and clause~(E). With probability at least~$1-Cg_r^P$,
\begin{equation*}
Y_r\leq Cg_r^{\nf12}\log g_r^{-1}\leq Cg_r^{\nf14}\leq Cg_0^{\nf14}\leq C(\log r)^{-\nf12}\,.
\end{equation*}

\smallskip

\emph{Step 2.} We define~$\mathcal X$. By~\eqref{e.one.scale}, with~$T^2$ equal to a large multiple of~$\log\log r$, there is~$C_1$, depending on the law of~$\b$, such that for every~$r\geq4$
\begin{equation}
\label{e.bad.scale}
\P\Bigl[Y_r>C_1\Bigl(\frac{\log\log r}{\log r}\Bigr)^{\!\nf12}\Bigr]\leq C_1(\log r)^{-101}\,.
\end{equation}
Let~$\mathcal X$ be the maximum of~$4$ and of the numbers~$2r$, where~$r$ runs through the lengths~$2^n$, $n\geq2$, for which the event in~\eqref{e.bad.scale} occurs. If~$\mathcal X>R\geq4$, then it occurs for some~$2^n>\nf R2$, and hence
\begin{equation*}
\P[\mathcal X>R]\leq C\sum_{n\geq2,\,2^n>R/2}n^{-101}\leq C(\log R)^{-100}\,.
\end{equation*}

\smallskip

\emph{Step 3.} We prove~\eqref{e.quenched.rate}. Let~$K\geq1$ be such that~$V=K^{-1}U$ is contained in the unit square with center~$0$, let~$R\geq\mathcal X$ and~$S=KR$, and let~$r=2^n$ be such that~$r\leq S<2r$. Then~$r\geq4$ and~$2r>\mathcal X$, so that the event in~\eqref{e.bad.scale} does not occur. The squares~$\cu'$ of Step~1 cover the square~$\cu$ with center~$0$ and side~$S$, and two points of~$\cu$ whose distance is less than~$\nf r2$ lie in one of them. Hence~$\cu$ is~$\delta$-good at the length~$r$, in the sense of Definition~\ref{d.good}, with
\begin{equation*}
\delta=C\Bigl(\frac{\log\log r}{\log r}\Bigr)^{\!\nf12}\leq C\Bigl(\frac{\log\log R}{\log R}\Bigr)^{\!\nf12}\,,
\end{equation*}
provided that this number is at most one.

The function~$v=u_R(K\,\cdot)$ solves
\begin{equation*}
-\Delta v+\eta S\,\b(S\,\cdot)\cdot\nabla v=K^2f(K\,\cdot)\quad\mbox{in }V\,,
\qquad
v=h(K\,\cdot)\quad\mbox{on }\partial V\,.
\end{equation*}
Suppose that~$\delta$ is at most the constant~$\delta_0\leq1$ of Proposition~\ref{p.dirichlet} for the domain~$V$. Let~$\bar v$ be the solution of the same problem for~$-\ahom_r\Delta$. The proposition gives~$\|v-\bar v\|_{H^{\nf34}(V)}\leq C\delta\,\mathsf N$. The difference~$\bar v-\bar u(K\,\cdot)$ vanishes on~$\partial V$ and satisfies
\begin{equation*}
-\Delta\bigl(\bar v-\bar u(K\,\cdot)\bigr)=\Bigl(\frac1{\ahom_r}-\frac1{\ahom}\Bigr)K^2f(K\,\cdot)\,.
\end{equation*}
By Theorem~\ref{t.B} its norm in~$H^1(V)$ is at most~$Cg_r\mathsf N$. Hence
\begin{equation}
\label{e.goodrate}
\|u_R-\bar u\|_{H^{\nf34}(U)}\leq C\bigl(\delta+g_r\bigr)\mathsf N\,,
\end{equation}
and since~$g_r\leq(\log r)^{-1}\leq C\delta$, this proves~\eqref{e.quenched.rate}.

If~$\delta>\delta_0$, then~$\log R\leq C$, and the drift in the equation for~$v$ is bounded by~$C$. By the maximum principle~\cite[Theorem~8.16]{GilbargTrudinger} and the embedding of~$H^2(V)$ into the continuous functions, for every realization,
\begin{equation*}
\sup_V|v|\leq\sup_{\partial V}|h(K\,\cdot)|+C\|f(K\,\cdot)\|_{L^2(V)}\leq C\mathsf N\,.
\end{equation*}
The same bound holds for~$\bar u$. Since~$\log R\leq C$, this implies~\eqref{e.quenched.rate}.

\smallskip

\emph{Step 4.} The estimate~\eqref{e.single.scale} at a single scale~$R$ follows in the same way. In place of~\eqref{e.bad.scale} we use~\eqref{e.one.scale} for the length~$r$ of Step~3, with a number~$T$ which depends on~$\eps$. If~$R$ is large, depending on~$\eps$, then the exceptional probability is at most~$\eps$. For the other~$R$ the estimate holds for every realization, by the maximum principle.
\end{proof}
\part{Proofs}
\section{Small scales}
\label{s.small}

This section proves Proposition~\ref{p.small}, with which the induction begins, and Lemma~\ref{l.covariance} on the integral of the covariance of the residual. We use only the hypotheses and definitions of Part~I and Lemma~\ref{l.gauge}. Sections~\ref{s.flow}, \ref{s.residual} and~\ref{s.excess} use Lemma~\ref{l.BC.series} below at bounded lengths.

The proposition concerns lengths much smaller than~$\eta^{-1}$, where the expansion to first order in the drift is sufficient. The lemma holds at every length, and its proof is an exact computation. Both~$\eta\,\sfP_r\b$ and~$\ee_r$ are averages of the drift which the particle meets at the time~$T_r$. The first attributes this drift to the starting point, and the second to a neighborhood of the place where it is met.

\subsection{The start of the induction}
\label{ss.small.start}

Let~$G$ be the kernel of~$(1-\Delta)^{-1}$ in the plane. It is positive with integral one, and
\begin{equation}
\label{e.BC.G}
|\nabla G(x)|\leq\frac C{|x|}\,e^{-\nf{|x|}2}\,.
\end{equation}
In this subsection we work in units of~$r$. We write~$\ee=r\ee_r(r\,\cdot)$, $\rho=\rho_r(r\,\cdot)$ and~$k=k_r(r\,\cdot)$, and we denote the drift by~$\beta=\eta r\,\b(r\,\cdot)$, so that~$|\beta|\leq\eta r$. By~\eqref{e.gauge.def} and~\eqref{e.divergence},
\begin{equation}
\label{e.BC.units}
\ee=G*(\beta\rho)\,,\qquad\rho-1=\nabla\cdot\ee\qquad\mbox{and}\qquad k=\curl\ee\,.
\end{equation}
In these units the diffusion has the generator~$\Delta-\beta\cdot\nabla$, and the time~$T=r^{-2}T_r$ is exponential with mean one.

The bounds of the following lemma hold for every realization of the drift. The gauged coefficient field differs from the identity by a term of first order in~$\eta r$, but the running diffusivity, which is an average over the starting points, differs from one only by a term of second order.

\begin{lemma}[Small amplitude]
\label{l.BC.series}
There are universal constants~$C$ and~$c>0$ such that the following holds for~$0<r\leq c\,\eta^{-1}$. For every square~$\cu$ of side~$r$,
\begin{equation*}
\|\rho_r-1\|_{L^\infty(\R^2)}+\|k_r\|_{L^\infty(\R^2)}+\|r\ee_r\|_{\underline{C}^{.99}(\cu)}\leq C\eta r
\qquad\mbox{and}\qquad
|\ahom_r-1|\leq C(\eta r)^2\,.
\end{equation*}
For every square~$V$ and every~$\sigma\in[\nf34,\nf43]$,
\begin{equation*}
\cE(V;\a_r,\sigma)\leq2\,\|\a_r-\sigma\Id\|_{L^\infty(V)}\,.
\end{equation*}
\end{lemma}

\begin{proof}
We do not know in advance that the density is bounded. We therefore solve its equation among the bounded functions, and identify the solution with~$\rho$ by duality. By~\eqref{e.BC.units} the equation is
\begin{equation*}
w=1+\nabla\cdot\bigl(G*(\beta w)\bigr)\,.
\end{equation*}
The operator~$w\mapsto\nabla\cdot(G*(\beta w))$ has norm at most~$\eta r\int|\nabla G|\leq C\eta r$ in~$L^\infty(\R^2)$. If~$c$ is small, the equation therefore has exactly one bounded solution~$w$, and
\begin{equation*}
|w-1|\leq C\eta r\leq\frac14\,.
\end{equation*}
Let~$\varphi$ be smooth with compact support, and let~$u=(1-\Delta+\beta\cdot\nabla)^{-1}\varphi$, which decays exponentially together with its gradient. We apply~$1-\Delta$ to the equation for~$w$ and integrate against~$u$. This gives~$\int w\varphi=\int u$. Since~$\rho$ has the same property for every~$\varphi$, we conclude that~$w=\rho$.

Since~$|\beta\rho|\leq2\eta r$, the first identity in~\eqref{e.BC.units} yields~$|\ee|+|\nabla\ee|\leq C\eta r$ in~$\R^2$. This bounds~$k$, and it bounds the norm of~$\ee$ in~$C^{.99}$ of a unit square, which is the norm of~$r\ee_r$ in the lemma.

For the diffusivity we fix~$x\in\R^2$ and let~$f(y)=\beta(y)\cdot(y-x)$. By It\^o's formula for~$|X_t-x|^2$, and since~$T$ is exponential with mean one and independent of~$X$,
\begin{equation*}
\bfE^x\bigl[|X_T-x|^2\bigr]=4-2\,\bfE^x\biggl[\int_0^Tf(X_t)\,dt\biggr]=4-2\,\bfE^x\bigl[f(X_T)\bigr]\,.
\end{equation*}
We take the expectation with respect to~$\b$, and then the average over the starting points~$x$ in~$r^{-1}[0,1)^2$, which is a period of the law of~$\beta$. By~\eqref{e.running} the left side becomes~$4\ahom_r$. We have to show that the average of~$\E\bigl[\bfE^x[f(X_T)]\bigr]$ is at most~$C(\eta r)^2$ in absolute value. Let~$v=G*f$. Then~$(1-\Delta+\beta\cdot\nabla)v=f+\beta\cdot\nabla v$, and hence
\begin{equation*}
\bfE^x\bigl[f(X_T)\bigr]=v(x)-\bfE^x\bigl[(\beta\cdot\nabla v)(X_T)\bigr]\,,
\qquad
v(x)=\int_{\R^2}G(z)\,\beta(x+z)\cdot z\,dz\,.
\end{equation*}
The first term is linear in the drift. By~(P1) and~(P3) the function~$\E[\beta]$ is periodic and its average over a period is zero. So for each~$z$ the average of~$\E[\beta(x+z)]$ over~$x$ vanishes, and with it that of~$\E[v(x)]$. The second term is of second order for every~$x$ and every realization. Indeed, $|f(z)|\leq\eta r(|z-y|+|y-x|)$, and by~\eqref{e.BC.G}
\begin{equation*}
|\nabla v(y)|\leq\int_{\R^2}|\nabla G(y-z)|\,|f(z)|\,dz\leq C\eta r\bigl(1+|y-x|\bigr)\,.
\end{equation*}
Since~$|X_T-x|\leq\sqrt2\,|W_T|+\eta rT$ has a bounded expectation, the second term is at most~$C(\eta r)^2$.

For the excess we return to the original units. Let~$V'$ be a square contained in~$V$, and let~$|e|=1$. The constant fields~$\sigma^{-\nf12}e$ and~$\pm\sigma^{\nf12}e$ are admissible in~\eqref{e.A}. Since~$e\cdot Je=0$, the number in the parentheses in Definition~\ref{d.excess} is at most
\begin{equation*}
\fint_{V'}\Bigl(\frac{\rho_r}\sigma+\frac\sigma{\rho_r}+\frac{k_r^2}{\rho_r\sigma}\Bigr)-2
=\fint_{V'}\frac{(\rho_r-\sigma)^2+k_r^2}{\rho_r\sigma}
\leq\frac{16}9\,\|\a_r-\sigma\Id\|_{L^\infty(V)}^2\,,
\end{equation*}
because~$\rho_r$ and~$\sigma$ are at least~$\nf34$ and~$|\a_r-\sigma\Id|^2=(\rho_r-\sigma)^2+k_r^2$. We take the square root and then the supremum over~$V'$, with weights which are at most one.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{p.small}]
In units of~$r$ the residual is linear in the drift up to an error of order~$\eta$, and Hoeffding's inequality applies to the linear part. For clause~(R) this is enough, because~$G$ is square integrable. The crux is clause~(E), which concerns the divergence and the curl. Their kernel~$\nabla G$ is not square integrable, and our bound at one point contains the factor~$(1+\log r)^{\nf12}$. The bound for the supremum over the square, with the exceptional probability~$g_r^P$, contains another factor~$(P\log g_r^{-1})^{\nf12}$. Clause~(E) permits both, since~$1+\log r\leq\log g_r^{-1}$.

Let~$\eta$ be small, depending on the law of~$\b$, and let~$1\leq r\leq\eta^{-\nf25}$, so that Lemma~\ref{l.BC.series} applies. We have~$g_0/g_r=1+g_0\log r\leq2$, and therefore~$\eta\leq Cg_r^{\nf12}$. Let~$\cu$ be a square of side~$r$, and let~$\cu_1$ be the corresponding unit square in units of~$r$. The linear part of~$\ee$, centered, is
\begin{equation*}
\ee^{\rm lin}=G*\bigl(\beta-\E[\beta]\bigr)\,,
\qquad\mbox{so that}\qquad
\ee-\ee^{\rm lin}=G*\bigl(\beta(\rho-1)\bigr)+G*\E[\beta]\,.
\end{equation*}
By the lemma and the choice of the lengths, $|\beta(\rho-1)|\leq C(\eta r)^2\leq C\eta^{\nf65}$. The second term is small because~$\E[\b]$ is periodic, with average zero over a period. Let~$\mathbf M$ be the periodic solution of~$\Delta\mathbf M=\E[\b]$ with average zero. Since~$\E[\b]$ is bounded, so are~$\mathbf M$ and its gradient. Since~$G-\Delta G$ is the Dirac mass at the origin,
\begin{equation*}
G*\E[\beta]=\frac\eta r\,G*\Delta\bigl(\mathbf M(r\,\cdot)\bigr)=\frac\eta r\Bigl(G*\mathbf M(r\,\cdot)-\mathbf M(r\,\cdot)\Bigr)\,.
\end{equation*}
Here~$r\geq1$, and the gradient of~$\mathbf M(r\,\cdot)$ is at most~$Cr$. Hence
\begin{equation}
\label{e.BC.remainder}
|\ee-\ee^{\rm lin}|+|\nabla(\ee-\ee^{\rm lin})|\leq C\eta\qquad\mbox{in }\R^2\,.
\end{equation}

\smallskip

\emph{Step 1.} We prove a concentration inequality for linear functionals of the drift. In units of~$r$ the unit squares of the lattice become the squares~$I_z=r^{-1}(z+[0,1)^2)$, $z\in\Z^2$. We claim that, for every~$\mathbf K\in L^1(\R^2;\R^2)$ and~$\lambda\geq0$,
\begin{equation}
\label{e.BC.conc}
\P\biggl[\,\Bigl|\int_{\R^2}\mathbf K\cdot\bigl(\beta-\E[\beta]\bigr)\Bigr|>\lambda\,\eta r\Bigl(\sum_{z\in\Z^2}\Bigl(\int_{I_z}|\mathbf K|\Bigr)^2\Bigr)^{\nf12}\biggr]\leq Ce^{-c\lambda^2}\,.
\end{equation}
By approximation we may assume that~$\mathbf K$ has bounded support. The integral is the sum of its parts over the squares~$I_z$. Each part has mean zero, and its absolute value is at most~$2\eta r\int_{I_z}|\mathbf K|$. If~$z$ runs through a residue class modulo~$2\Z^2$, then the parts are independent by~(P2). We apply Hoeffding's inequality~\cite[Theorem~2]{Hoeffding} in each of the four classes.

Since~$|I_z|=r^{-2}$, the Cauchy--Schwarz inequality shows that the sum in~\eqref{e.BC.conc} is at most~$r^{-2}\|\mathbf K\|_{L^2}^2$. The factor~$r$ disappears, and
\begin{equation}
\label{e.BC.concL2}
\P\biggl[\,\Bigl|\int_{\R^2}\mathbf K\cdot\bigl(\beta-\E[\beta]\bigr)\Bigr|>\lambda\,\eta\,\|\mathbf K\|_{L^2(\R^2)}\biggr]\leq Ce^{-c\lambda^2}\,.
\end{equation}

\smallskip

\emph{Step 2.} We prove clause~(R). The kernel~$G$ belongs to~$H^s(\R^2)$ for every~$s<1$, so that
\begin{equation*}
\|G\|_{L^2(\R^2)}\leq C
\qquad\mbox{and}\qquad
\|G(\cdot+h)-G\|_{L^2(\R^2)}\leq C|h|^{.995}\,.
\end{equation*}
Any exponent between~$.99$ and one would do. By~\eqref{e.BC.concL2}, for all~$x,x'\in\cu_1$ and~$\lambda\geq0$,
\begin{equation*}
\P\bigl[|\ee^{\rm lin}(x)|>\lambda\eta\bigr]+\P\Bigl[|\ee^{\rm lin}(x)-\ee^{\rm lin}(x')|>\lambda\eta\,|x-x'|^{.995}\Bigr]\leq Ce^{-c\lambda^2}\,.
\end{equation*}
We chain along the dyadic points of~$\cu_1$. For~$\lambda\geq1$, the probability that the increment of~$\ee^{\rm lin}$ between some neighboring points at distance~$2^{-j}$, for some~$j\geq0$, exceeds~$\lambda\eta\,2^{-.99j}$ is at most
\begin{equation*}
\sum_{j\geq0}C4^j\exp\bigl(-c\lambda^2\,2^{.01j}\bigr)\leq Ce^{-c\lambda^2}\,.
\end{equation*}
Outside this event, and if also~$|\ee^{\rm lin}|\leq\lambda\eta$ at one fixed point of~$\cu_1$, the norm of~$\ee^{\rm lin}$ in~$C^{.99}(\cu_1)$ is at most~$C\lambda\eta$. We add~\eqref{e.BC.remainder}, take for~$\lambda$ a large multiple of~$q^{\nf12}$, depending on the law of~$\b$, and use~$\eta\leq Cg_r^{\nf12}$. This gives
\begin{equation*}
\P\Bigl[\|r\ee_r\|_{\underline{C}^{.99}(\cu)}>C(qg_r)^{\nf12}\Bigr]\leq e^{-q}\qquad\mbox{for every }q\geq1\,,
\end{equation*}
which is the first part of clause~(R). The second part follows by integration in~$q$.

\smallskip

\emph{Step 3.} We prove clause~(E). By Lemma~\ref{l.BC.series} it suffices to bound~$\a_r-\ahom_r\Id$ in~$L^\infty(\cu)$. We first fix~$x\in\cu_1$. The divergence and the curl of~$\ee^{\rm lin}$ at~$x$ are integrals as in~\eqref{e.BC.conc}, with~$|\mathbf K|=|\nabla G(x-\cdot)|$. The integrals over the squares~$I_z$ cut off the singularity of this function at the distance~$r^{-1}$. By~\eqref{e.BC.G},
\begin{equation*}
\sum_{z\in\Z^2}\Bigl(\int_{I_z}|\nabla G(x-\cdot)|\Bigr)^2
\leq\frac C{r^2}\int_{\R^2}\frac{e^{-\nf{|y|}2}}{(|y|+r^{-1})^2}\,dy
\leq\frac C{r^2}\,(1+\log r)\,.
\end{equation*}
Here~$1+\log r\leq\log g_r^{-1}$, because~$r\leq\eta^{-\nf25}$ and~$g_r\leq g_0\leq C\eta^2$. By~\eqref{e.BC.conc},
\begin{equation*}
\P\Bigl[|\nabla\cdot\ee^{\rm lin}(x)|+|\curl\ee^{\rm lin}(x)|>\lambda\eta\,\bigl(\log g_r^{-1}\bigr)^{\nf12}\Bigr]\leq Ce^{-c\lambda^2}\,.
\end{equation*}

For the supremum we choose at most~$Cr^4$ points in~$\cu_1$ such that every point of~$\cu_1$ has distance at most~$r^{-2}$ to one of them. We take for~$\lambda^2$ a large multiple of~$P\log g_r^{-1}$, depending on the law of~$\b$. Since~$r\leq g_r^{-1}$, the last bound fails at one of the chosen points with probability at most
\begin{equation*}
Cr^4e^{-c\lambda^2}\leq g_r^P\,.
\end{equation*}
From a point of~$\cu_1$ to the nearest chosen one, the divergence and the curl of~$\ee^{\rm lin}$ change by at most
\begin{equation*}
C\eta r\sup_{|h|\leq r^{-2}}\int_{\R^2}\bigl|\nabla G(y+h)-\nabla G(y)\bigr|\,dy\leq C\eta r\cdot r^{-1}=C\eta\,,
\end{equation*}
because the integral is at most~$C|h|^{\nf12}$ for~$|h|\leq1$. By~\eqref{e.BC.units}, \eqref{e.BC.remainder} and~$|\ahom_r-1|\leq C(\eta r)^2\leq C\eta$, we obtain, with probability at least~$1-g_r^P$,
\begin{align*}
\|\a_r-\ahom_r\Id\|_{L^\infty(\cu)}
&\leq\sup_{\cu_1}\bigl(|\nabla\cdot\ee|+|\curl\ee|\bigr)+|\ahom_r-1|\\
&\leq\lambda\eta\,\bigl(\log g_r^{-1}\bigr)^{\nf12}+C\eta
\leq C(Pg_r)^{\nf12}\log g_r^{-1}\,.
\end{align*}
Here it matters that the bound for~$\ahom_r-1$ is quadratic, since~$\eta r$ may be much larger than~$g_r^{\nf12}$. In particular~$\ahom_r\in[\nf34,\nf43]$, and Lemma~\ref{l.BC.series} with~$\sigma=\ahom_r$ gives clause~(E).
\end{proof}

\subsection{The covariance of the residual}
\label{ss.small.covariance}

We return to the original units and to an arbitrary length~$r>0$.

\begin{proof}[Proof of Lemma~\ref{l.covariance}]
In this proof the constants~$C$ and~$c$ may also depend on~$r$ and~$\eta$. Let~$G_r=r^{-2}G(\cdot/r)$ be the kernel of~$(1-r^2\Delta)^{-1}$, and let
\begin{equation*}
\mathbf d(x,y)=\bfE^x\bigl[G_r(y-X_{T_r})\,\b(X_{T_r})\bigr]\,,\qquad x,y\in\R^2\,.
\end{equation*}
This is the drift which a particle started at~$x$ meets at the time~$T_r$, spread over distances of order~$r$ around the place where it is met. We have
\begin{equation}
\label{e.BC.marginals}
\int_{\R^2}\mathbf d(x,y)\,dy=\sfP_r\b(x)
\qquad\mbox{and}\qquad
\eta\int_{\R^2}\mathbf d(x,y)\,dx=\ee_r(y)\,.
\end{equation}
The first identity holds because~$\int G_r=1$. For the second we apply the duality of~$\sfP_r$ and~$\rho_r$, extended by truncation to integrable functions, to~$G_r(y-\cdot)\,\b$, and use the definition of~$\ee_r$. Let
\begin{equation*}
\Phi(x,y)=\int_{\R^2}\int_{\R^2}\cov\bigl[\mathbf d(x,y),\mathbf d(x',y')\bigr]\,dx'\,dy'\,.
\end{equation*}
By~(P1) the law of~$\mathbf d$ is invariant under simultaneous translations of~$x$ and~$y$ by a vector~$z\in\Z^2$. Hence~$\Phi(x,y+z)=\Phi(x-z,y)$. We divide the plane into unit squares and obtain
\begin{equation}
\label{e.BC.exchange}
\int_{[0,1)^2}\int_{\R^2}\Phi(x,y)\,dy\,dx
=\sum_{z\in\Z^2}\int_{[0,1)^2}\int_{[0,1)^2}\Phi(x,y+z)\,dy\,dx
=\int_{[0,1)^2}\int_{\R^2}\Phi(x,y)\,dx\,dy\,.
\end{equation}
This is the identity of the lemma. Indeed, by the first identity in~\eqref{e.BC.marginals} and the definition~\eqref{e.running.Q}, the left side is~$Q_r\,\Id$. By the second, the right side multiplied by~$\eta^2$ is the integral in the lemma.

It remains to show that the integrals converge absolutely and that they may be exchanged with the expectation. For the convergence we need the decay of the covariance. We claim that
\begin{equation}
\label{e.BC.decay}
\int_{\R^2}\int_{\R^2}\bigl|\cov\bigl[\mathbf d(x,y),\mathbf d(x',y')\bigr]\bigr|\,dy\,dy'\leq Ce^{-c|x-x'|}\,.
\end{equation}
Since~$|X_t-x|\leq\sqrt2\,|W_t|+\eta t$, we have, for every~$m\geq0$,
\begin{equation}
\label{e.BC.paths}
\bfP^x\Bigl[\max_{0\leq t\leq T_r}|X_t-x|\geq m\Bigr]\leq Ce^{-cm}\,.
\end{equation}
Let~$|x-x'|\geq1$ and define~$m$ by~$2m=|x-x'|-1$. Let~$\mathbf d_m(x,y)$ be defined like~$\mathbf d(x,y)$, but with the expectation restricted to the event that the particle stays in~$B_m(x)$ up to the time~$T_r$. This field is determined by the restriction of~$\b$ to~$B_m(x)$. The disks~$B_m(x)$ and~$B_m(x')$ have distance at least one, so~$\mathbf d_m(x,y)$ and~$\mathbf d_m(x',y')$ are independent by~(P2). By~\eqref{e.BC.paths} and~$\int G_r=1$,
\begin{equation*}
\int_{\R^2}|\mathbf d(x,y)-\mathbf d_m(x,y)|\,dy\leq Ce^{-cm}
\qquad\mbox{and}\qquad
\int_{\R^2}|\mathbf d(x,y)|\,dy\leq1\,,
\end{equation*}
for every realization, and the same holds at~$x'$. In the covariance we replace first~$\mathbf d(x,y)$ by~$\mathbf d_m(x,y)$ and then~$\mathbf d(x',y')$ by~$\mathbf d_m(x',y')$. Each replacement changes the left side of~\eqref{e.BC.decay} by at most~$Ce^{-cm}$, and after both of them the covariance is zero. This proves~\eqref{e.BC.decay} for~$|x-x'|\geq1$. If~$|x-x'|<1$, then the left side is at most~$2$.

By~\eqref{e.BC.decay}, the integrals in~\eqref{e.BC.exchange} also converge if the covariance in the definition of~$\Phi$ is replaced by its absolute value. This is the absolute convergence in the lemma. By~\eqref{e.BC.paths} and the decay of~$G_r$, the integrals of~$\mathbf d$ may also be exchanged with the expectation, for almost every pair of points.
\end{proof}
\section{Elliptic estimates for the gauged operator}
\label{s.elliptic}

This section contains the deterministic estimates on which the later sections rest. We consider a square in which the excess and the residual are bounded, and in it a solution of an equation for~$\cL$, or the quotient of a solution of an equation for~$\cL^*$ and the density. We prove that this function is regular in a smaller square, with bounds for the supremum and for the norm in~$H^{\nf9{10}}$ (Proposition~\ref{p.TK.interior}). If the excess, the residual and the right side of the equation are small, then the function is close to a solution of an equation with constant coefficients (Proposition~\ref{p.TK.harmonic}). The density may be very large or very small at some points of the square, and no constant depends on its bounds. We use only the definitions, the identities and the inequality~\eqref{e.fluxgradient} of Section~\ref{s.gauge}.

The starting point is~\eqref{e.fluxgradient}. For a solution~$v$ of the homogeneous equation it bounds the average of~$(\a-\sigma)\nabla v$ over a square by the defect of the square and the energy of~$v$. We extend this bound to equations with a right side, and we apply it in all subsquares. The result is an estimate in~$H^{-\nf1{10}}$, which is linear in the excess if the excess is at most one (Proposition~\ref{p.TK.dual}). From then on the density appears only in the energy, and the classical arguments can be carried out in the spaces~$H^{-\nf1{10}}$ and~$H^{\nf9{10}}$: first Caccioppoli's inequality, and then the comparison with constant coefficients. A bound at a point needs one more idea, because a function in~$H^{\nf9{10}}$ can be unbounded. We explain this idea in Subsection~\ref{ss.TK.interior}.

\subsection{The setting}
\label{ss.TK.setting}

In this section the constants~$C$ are universal, unless a dependence is written. We write~$[v]_{H^s(U)}$ for the Gagliardo seminorm.

Let~$U$ be a bounded Lipschitz domain. If~$0<s<\nf12$, then the extension by zero is bounded from~$H^s(U)$ to~$H^s(\R^2)$; see~\cite[Corollary~1.4.4.5]{Grisvard}. The norm of~$v$ in~$H^{\nf{11}{10}}(U)$, which appears in Section~\ref{s.flow}, is the sum of the norms of~$v$ in~$L^2(U)$ and of~$\nabla v$ in~$H^{\nf1{10}}(U)$.

We consider a coefficient field~$\a=\rho\,\Id-kJ$ and a H\"older continuous vector field~$\ee$ in a square. We assume that~$\rho>0$ and that~$\rho$, $\rho^{-1}$ and~$k$ are bounded. These bounds guarantee that the Dirichlet problem for the operator~$-\nabla\cdot(\a\nabla)$ can be solved and that the maximum principle holds, but no constant depends on them. The estimates hold for~$\a$ and for its transpose~$\a^t$, and we denote by~$\mathbf m$ either of these two fields. Both have the symmetric part~$\rho\,\Id$, so that the energy of a function~$v$ is~$\int\rho|\nabla v|^2$ in either case. We also fix~$\sigma\in[\nf12,2]$.

In the applications these fields come from the gauge at a length~$r$, in units of a length~$S>0$. In these units
\begin{equation*}
\rho=\rho_r(S\,\cdot)\,,\qquad
k=k_r(S\,\cdot)\,,\qquad
\ee=S\ee_r(S\,\cdot)
\qquad\mbox{and}\qquad
S^2\cL=-\Delta+S\eta\,\b(S\,\cdot)\cdot\nabla\,.
\end{equation*}
For each realization the assumptions are satisfied. Indeed, the integrals of~$\rho_r$ over the unit disks are bounded from above and from below by duality. By~\eqref{e.gauge.def} and~\eqref{e.divergence}, $\rho_r-1$ is the convolution of~$\eta\rho_r\b$ with a kernel which decays exponentially and belongs to~$L^q(\R^2)$ for~$q<2$. Applying this three times, we find that~$\rho_r$ is bounded. Then~$\rho_r\in H^1_{\mathrm{loc}}(\R^2)$, and the lower bound follows from the weak Harnack inequality~\cite[Theorem~8.18]{GilbargTrudinger}. It follows that~$\ee_r$ and~$k_r$ are bounded and that~$\rho_r$ and~$k_r$ belong to~$W^{1,4}_{\mathrm{loc}}(\R^2)$. The bounds depend only on~$r$ and~$\eta$, and they are uniform in the plane. So all the norms and expectations below are finite.

Let~$\omega=(r/S)^2$. By Lemma~\ref{l.gauge}, which extends to~$u\in H^1_{\mathrm{loc}}$ by approximation, and by duality,
\begin{equation}
\label{e.TK.gauge}
\begin{aligned}
\rho\,S^2\cL f&=-\nabla\cdot(\a\nabla f)+\ee\cdot\nabla f\,,
\\
S^2\cL^*(\rho f)&=-\nabla\cdot\bigl(\a^t\nabla f+f\ee\bigr)
\end{aligned}
\qquad\mbox{and}\qquad
\rho-1=\omega\,\nabla\cdot\ee\,.
\end{equation}
The last identity turns a multiplication by the density into terms which contain only~$\ee$, since for every~$v\in H^1$
\begin{equation}
\label{e.TK.density}
\rho v=v+\omega\bigl(\nabla\cdot(v\ee)-\ee\cdot\nabla v\bigr)\,.
\end{equation}

We shall meet two equations, in squares~$3\cu$ of side~$3S\geq r$, so that~$\omega\leq9$. For the first one let~$0\leq\theta\leq1$, and let~$f,q\in H^1$ satisfy~$(\theta+S^2\cL)f=q$. We multiply the equation by~$\rho$ and apply~\eqref{e.TK.density} to~$f$ and~$q$. This gives
\begin{equation}
\label{e.TK.primal}
-\nabla\cdot(\a\nabla f)=-\theta\omega\nabla\cdot(f\ee)+(\theta\omega-1)\,\ee\cdot\nabla f-\theta f+q+\omega\bigl(\nabla\cdot(q\ee)-\ee\cdot\nabla q\bigr)\,.
\end{equation}
The second one is the equation~$(\theta+S^2\cL^*)(\rho f)=\theta\lambda$ with a constant~$\lambda$. Here we apply~\eqref{e.TK.density} to~$f$ and obtain
\begin{equation}
\label{e.TK.ratio}
-\nabla\cdot(\a^t\nabla f)=(1-\theta\omega)\nabla\cdot(f\ee)+\theta\omega\,\ee\cdot\nabla f-\theta f+\theta\lambda\,.
\end{equation}
Both~\eqref{e.TK.primal} and~\eqref{e.TK.ratio} have the form
\begin{equation}
\label{e.TK.equation}
-\nabla\cdot(\mathbf m\nabla f)=c_1\nabla\cdot(f\ee)+c_2\,\ee\cdot\nabla f+c_3f+\nabla\cdot\mathbf g
\end{equation}
with constants~$c_1,c_2,c_3\in[-10,10]$ and a vector field~$\mathbf g\in H^{\nf1{10}}(\cu)$. The constants lie in this interval, because~$\theta\omega\leq9$, and in both cases~$c_3=-\theta$. The number~$\theta\lambda$ in~\eqref{e.TK.ratio} is the divergence of a linear field. The terms with~$q$ in~\eqref{e.TK.primal} belong to~$H^{-\nf9{10}}(\cu)$, because~$q\in H^1$, and by Lemma~\ref{l.TK.norms} below every element of this space is the divergence of a field in~$H^{\nf1{10}}(\cu)$.

The estimates for solutions of~\eqref{e.TK.equation} hold for all such constants and fields, and they use no relation between~$\rho$, $k$ and~$\ee$. If~$\theta=0$ and~$q=0$, then~$\omega$ does not appear in~\eqref{e.TK.primal} and~\eqref{e.TK.ratio}, and every~$S>0$ is allowed.

\subsection{The excess of a square}
\label{ss.TK.excess}

For the data in Definition~\ref{d.excess}, the minimizers in~\eqref{e.A} can be expressed by two solutions, one for~$\mathbf m^t$ and one for~$\mathbf m$, whose sum has affine boundary values. If~$\a=\sigma\,\Id$, then the first solution is affine and the second one is constant. In general, the energy of the second solution measures the defect. The next lemma constructs this pair. Its two identities compute averages of the flux and the gradient of an arbitrary function~$v$ by testing with the pair.

\begin{lemma}[Pairs of solutions]
\label{l.TK.pairs}
Let~$V$ be a square and~$p\in\R^2$. There are~$u,w\in H^1(V)$ and~$\varphi\in H^1_0(V)$, with gradients which are linear in~$p$, such that
\begin{equation}
\label{e.TK.pair}
\nabla\cdot(\mathbf m^t\nabla u)=0\,,\qquad
\nabla\cdot(\mathbf m\nabla w)=0
\qquad\mbox{and}\qquad
u+w=p\cdot x+\varphi
\end{equation}
and, for every~$v\in H^1(V)$,
\begin{align}
\label{e.TK.pair.flux}
p\cdot\,\fint_V(\mathbf m-\sigma)\nabla v
&=2\,\fint_V\rho\nabla v\cdot\nabla w-\,\fint_V\mathbf m\nabla v\cdot\nabla\varphi\,,
\\
\label{e.TK.pair.gradient}
p\cdot\,\fint_V(\mathbf m^t+\sigma)\nabla v
&=2\,\fint_V\rho\nabla v\cdot\nabla u-\,\fint_V\mathbf m^t\nabla v\cdot\nabla\varphi\,.
\end{align}
The energies of~$u$ and~$w$ satisfy
\begin{equation*}
\fint_V\rho|\nabla u|^2=\sigma|p|^2+\,\fint_V\rho|\nabla w|^2\,.
\end{equation*}
The minimizers in~\eqref{e.A} for the data~$(p,\pm\sigma p)$ are~$\nabla u+\nabla w$ and~$\pm(\mathbf m^t\nabla u-\mathbf m\nabla w)$, with the sign plus if~$\mathbf m=\a^t$ and the sign minus if~$\mathbf m=\a$.
\end{lemma}

\begin{proof}
We obtain~$u$ and~$w$ from the Euler--Lagrange equations of the minimization problem~\eqref{e.A}, and the identities from the products of the minimizers with~$\nabla v$. In the following display the sign is plus if~$\mathbf m=\a^t$ and minus if~$\mathbf m=\a$. With~$\pm G$ in place of~$G$, the two forms of the integrand which precede~\eqref{e.square} give
\begin{equation}
\label{e.TK.minimum}
\binom p{\pm\sigma p}\cdot\bfA(V;\a)\binom p{\pm\sigma p}-2\sigma|p|^2
=\min_{\substack{F\in p+\nabla H^1_0(V)\\ G\in\sigma p+(\nabla H^1(V))^\perp}}\fint_V\frac1\rho\,|G-\mathbf m^tF|^2\,.
\end{equation}
Let~$(F,G)$ be the minimizer on the right side. It is linear in~$p$, and~$F$ and~$\pm G$ are the minimizers in~\eqref{e.A} for the data~$(p,\pm\sigma p)$.

Let~$F=p+\nabla\varphi$ with~$\varphi\in H^1_0(V)$. The variation of~$G$ shows that~$\rho^{-1}(\mathbf m^tF-G)$ is orthogonal to~$(\nabla H^1(V))^\perp$. Hence it is a gradient, which we write as~$2\nabla w$. The variation of~$F$ then gives~$\nabla\cdot(\mathbf m\nabla w)=0$. Let~$u=p\cdot x+\varphi-w$. Since~$\mathbf m+\mathbf m^t=2\rho\,\Id$,
\begin{equation}
\label{e.TK.minimizers}
F=\nabla u+\nabla w
\qquad\mbox{and}\qquad
G=\mathbf m^tF-2\rho\nabla w=\mathbf m^t\nabla u-\mathbf m\nabla w\,.
\end{equation}
As~$\nabla\cdot G=0$, also~$\nabla\cdot(\mathbf m^t\nabla u)=0$, and~\eqref{e.TK.pair} is proved.

From~\eqref{e.TK.minimizers} we compute, for~$v\in H^1(V)$, the pointwise identities
\begin{align*}
F\cdot\mathbf m\nabla v-G\cdot\nabla v&=2\rho\nabla v\cdot\nabla w\,,
\\
F\cdot\mathbf m^t\nabla v+G\cdot\nabla v&=2\rho\nabla v\cdot\nabla u\,,
\\
F\cdot G&=\rho|\nabla u|^2-\rho|\nabla w|^2\,.
\end{align*}
We take averages over~$V$. Since~$G-\sigma p$ is orthogonal to all gradients, the averages of~$G\cdot\nabla v$ and of~$F\cdot G$ are~$\sigma p\cdot\,\fint_V\nabla v$ and~$\sigma|p|^2$. With~$F=p+\nabla\varphi$ we obtain~\eqref{e.TK.pair.flux}, \eqref{e.TK.pair.gradient} and the relation between the energies.
\end{proof}

The next lemma says that~\eqref{e.fluxgradient} is sharp, that the squares of the defects are subadditive, and that a bound for the excess in disjoint squares of the same side passes to every square which they cover. If this square is smaller than they are, then a small power of the ratio of the sides is lost.

\begin{lemma}[Excess of a square]
\label{l.TK.squares}
Let~$V$ be a square with side~$\ell$.
\begin{enumerate}
\item[\textup{(i)}] For both choices of~$\mathbf m$ and every solution~$v\in H^1(V)$ of~$\nabla\cdot(\mathbf m\nabla v)=0$ in~$V$,
\begin{equation*}
\biggl|\fint_V(\mathbf m-\sigma)\nabla v\biggr|\leq\sigma^{\nf12}\,\cE_0(V;\a,\sigma)\,\biggl(\fint_V\rho|\nabla v|^2\biggr)^{\!\nf12}\,,
\end{equation*}
and no smaller constant works for both choices.
\item[\textup{(ii)}] If~$V$ is the union, up to a null set, of countably many disjoint squares~$V_i$, then
\begin{equation*}
\cE_0(V;\a,\sigma)^2\leq\sum_i\frac{|V_i|}{|V|}\,\cE_0(V_i;\a,\sigma)^2\,.
\end{equation*}
\item[\textup{(iii)}] Let~$V$ be contained, up to a null set, in the union of finitely many disjoint squares~$I$ with side~$r$. If~$\cE(I;\a,\sigma)\leq\delta$ for each of them, then
\begin{equation*}
\cE(V;\a,\sigma)\leq C\delta\,\max\Bigl(1,\frac r\ell\Bigr)^{\nf1{96}}\,.
\end{equation*}
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The inequality is~\eqref{e.fluxgradient}. To see that the constant is the least one, we may assume that it is positive. We insert~\eqref{e.TK.minimizers} into~\eqref{e.TK.minimum}. By Definition~\ref{d.excess},
\begin{equation}
\label{e.TK.energy}
4\,\fint_V\rho|\nabla w|^2=\binom p{\pm\sigma p}\cdot\bfA(V;\a)\binom p{\pm\sigma p}-2\sigma|p|^2\leq\sigma\,\cE_0(V;\a,\sigma)^2\,|p|^2\,,
\end{equation}
with equality for one of the fields~$\mathbf m$ and some~$p$ with~$|p|=1$. For this choice we take~$v=w$ in~\eqref{e.TK.pair.flux}. The last integral vanishes, because~$w$ is a solution for~$\mathbf m$, and so no smaller constant is possible:
\begin{equation*}
p\cdot\,\fint_V(\mathbf m-\sigma)\nabla w=2\,\fint_V\rho|\nabla w|^2=\sigma^{\nf12}\,\cE_0(V;\a,\sigma)\biggl(\fint_V\rho|\nabla w|^2\biggr)^{\!\nf12}\,.
\end{equation*}

(ii) Let~$v$ be a solution in~$V$. We apply~(i) in each square~$V_i$ to the restriction of~$v$, multiply by~$|V_i|/|V|$, and use the Cauchy--Schwarz inequality for the sum over~$i$. The result is the inequality in~(i) for~$V$, with a constant whose square is~$\sigma$ times the right side of~(ii). Since~$\sigma^{\nf12}\cE_0(V;\a,\sigma)$ is the least constant, (ii) follows.

(iii) It suffices to prove the bound for the defect~$\cE_0(V;\a,\sigma)$. Indeed, for a square of side~$3^{-i}\ell$ in the~$i$th partition of~$V$ this bound is larger by at most the factor~$3^{\nf i{96}}$, which is removed by the weight in the definition of the excess. We divide~$V$ into countably many triadic subsquares of the squares~$I$ and apply~(ii). A small square is allowed to have a large defect, but the small squares lie near the boundaries of the rectangles~$V\cap I$ and cover little area.

We partition each rectangle~$V\cap I$ into the maximal squares contained in it among all squares of the triadic partitions of~$I$. For those of side~$3^{-i}r$ in one rectangle we show that
\begin{equation*}
\mbox{the total area is at most}\ C\,3^{-i}r\min(\ell,r)
\qquad\mbox{and each defect is at most}\ 3^{\nf i{96}}\delta\,.
\end{equation*}
The bound for the defects is the definition of~$\cE(I;\a,\sigma)$. For the area we note that the sides of the rectangle are at most~$\min(\ell,r)$. If~$i\geq1$, then the triadic square of side~$3^{1-i}r$ which contains a given one is not contained in~$V\cap I$. The given square therefore lies within distance~$C3^{-i}r$ of the boundary of the rectangle, and this gives the bound. If~$i=0$, then~$V\cap I=I$ and~$\min(\ell,r)=r$.

At most~$C(\ell/\min(\ell,r))^2$ of the squares~$I$ meet~$V$, and~$r/\min(\ell,r)=\max(1,r/\ell)$. Squares of side~$3^{-i}r$ occur only if this side is at most~$\min(\ell,r)$, that is, if~$3^i\geq\max(1,r/\ell)$. By~(ii), with the sum over these~$i$,
\begin{equation*}
\cE_0(V;\a,\sigma)^2\leq C\delta^2\sum_i3^{-i}\max\Bigl(1,\frac r\ell\Bigr)3^{\nf{2i}{96}}\leq C\delta^2\max\Bigl(1,\frac r\ell\Bigr)^{\nf2{96}}\,.\qedhere
\end{equation*}
\end{proof}

\subsection{Gradients and fluxes in dual norms}
\label{ss.TK.dual}

We need some facts about fractional norms on a square~$\cu$ of side one. The first is that the multiplication by the residual is a bounded operator. By the definition of the norm,
\begin{equation}
\label{e.TK.product}
\|\ee f\|_{H^s(\cu)}\leq C(s)\,\|\ee\|_{\underline{C}^{\nf18}(\cu)}\,\|f\|_{H^s(\cu)}\,,\qquad0<s<\nf18\,.
\end{equation}
We shall use this for~$s=\nf1{10}$ and for~$s=\nf19$. By duality, the second exponent will allow us to bound~$\ee\cdot\nabla f$ by the norm of~$f$ in~$H^{\nf89}$. This norm is of lower order than that in~$H^{\nf9{10}}$, since by interpolation
\begin{equation}
\label{e.TK.interpolation}
\|f\|_{H^{\nf89}(\cu)}\leq\eps\,\|f\|_{H^{\nf9{10}}(\cu)}+C\eps^{-C}\|f\|_{L^2(\cu)}\,,\qquad0<\eps\leq1\,.
\end{equation}
Any number between~$\nf1{10}$ and~$\nf18$ could take the place of~$\nf19$. The other facts concern gradients, the Laplacian and the divergence.

\begin{lemma}[Fractional norms]
\label{l.TK.norms}
Let~$\cu$ be a square with side one.
\begin{enumerate}
\item[\textup{(i)}] For every~$v\in H^1(\cu)$ and~$s\in\{\nf1{10},\nf19\}$,
\begin{equation}
\label{e.TK.norms.gradient}
\Bigl\|v-\int_\cu v\Bigr\|_{H^{1-s}(\cu)}\leq C\|\nabla v\|_{H^{-s}(\cu)}\leq C\|v\|_{H^{1-s}(\cu)}\,.
\end{equation}
\item[\textup{(ii)}] Let~$\alpha\geq0$. If~$y\in H^1_0(\cu)$ solves~$-\sigma\Delta y+\alpha y=\nabla\cdot\mathbf G+q$ with~$\mathbf G,q\in L^2(\cu)$, then
\begin{equation}
\label{e.TK.norms.dual}
\|y\|_{H^{\nf9{10}}(\cu)}+\|\nabla y\|_{H^{-\nf1{10}}(\cu)}\leq C\bigl(\|\mathbf G\|_{H^{-\nf1{10}}(\cu)}+\|q\|_{H^{-\nf1{10}}(\cu)}\bigr)\,.
\end{equation}
\item[\textup{(iii)}] Every element of~$H^{-\nf9{10}}(\cu)$ is the divergence of a field with a comparable norm in~$H^{\nf1{10}}(\cu)$.
\end{enumerate}
\end{lemma}

\begin{proof}
On a torus these facts follow from Fourier series, and we transfer them to~$\cu$ by reflection. Let~$\mathbb T$ be the torus of side two, which consists of four reflected copies of~$\cu$. We extend a function or field~$\mathbf G$ from~$\cu$ to~$\mathbb T$ by reflections, with a sign for each copy and each component, and denote the extension by~$\tilde{\mathbf G}$. For a smooth~$\Psi$ on~$\mathbb T$ let~$\Psi'$ be the sum of the four reflected restrictions of~$\Psi$, with the same signs. Then, for~$0<s<\nf12$,
\begin{equation*}
\int_{\mathbb T}\tilde{\mathbf G}\cdot\Psi=\int_\cu\mathbf G\cdot\Psi'
\qquad\mbox{and hence}\qquad
\|\tilde{\mathbf G}\|_{H^{-s}(\mathbb T)}\leq C\|\mathbf G\|_{H^{-s}(\cu)}\,.
\end{equation*}

(i) The even extension~$v^+$ of~$v$ has a gradient of this form, and this gives the first inequality. For the second one we test~$\nabla v^+$ with fields in~$C_c^\infty(\cu)$, extended by zero, and use that~$v^+$ is bounded in~$H^{1-s}(\mathbb T)$ by~$C\|v\|_{H^{1-s}(\cu)}$, because the map which folds~$\mathbb T$ onto~$\cu$ does not increase distances.

(ii) The odd extension~$y^-$ of~$y$ solves the equation in~$\mathbb T$ with extensions~$\tilde{\mathbf G}$ and~$\tilde q$ of this form, and it has mean zero. This gives~\eqref{e.TK.norms.dual}.

(iii) An element of~$H^{-\nf9{10}}(\cu)$ belongs to~$H^{-1}(\cu)$, and is therefore equal to~$\Delta y$ for some~$y\in H^1_0(\cu)$. If~$\psi$ is smooth on~$\mathbb T$, then~$\psi'$, with the signs of the odd extension, vanishes on~$\partial\cu$. Hence~$\psi'\in H^{\nf9{10}}_0(\cu)$, and
\begin{equation*}
\int_{\mathbb T}\nabla y^-\cdot\nabla\psi=\int_\cu\nabla y\cdot\nabla\psi'
\leq C\|\Delta y\|_{H^{-\nf9{10}}(\cu)}\|\psi\|_{H^{\nf9{10}}(\mathbb T)}\,.
\end{equation*}
This bounds~$\Delta y^-$ in~$H^{-\nf9{10}}(\mathbb T)$, and by Fourier series~$\nabla y^-$ in~$H^{\nf1{10}}(\mathbb T)$. So~$\nabla y$ is bounded by~$C\|\Delta y\|_{H^{-\nf9{10}}(\cu)}$ in~$H^{\nf1{10}}(\cu)$, and it is the required field. Conversely, the divergence is bounded from~$H^{\nf1{10}}(\cu)$ to~$H^{-\nf9{10}}(\cu)$, by~(i) and duality.
\end{proof}

These facts hold with other constants in every square with side between~$\nf1{10}$ and~$3$. If~$V\subseteq\cu$ are two such squares, then the norm of~$H^{-\nf1{10}}(V)$ is at most~$C$ times that of~$H^{-\nf1{10}}(\cu)$, since test functions can be extended by zero.

In a square~$V$ of side~$\ell\leq1$ we use units of~$\ell$. In an equation~$-\nabla\cdot(\mathbf m\nabla v)=\nabla\cdot\mathbf g$ the field~$\mathbf g$ is then replaced by~$\ell\,\mathbf g$, and we may subtract its average. With the norm on the left in units of~$\ell$ and the seminorm on the right in the original units,
\begin{equation}
\label{e.TK.scaling}
\Bigl\|\ell\,\Bigl(\mathbf g-\,\fint_V\mathbf g\Bigr)\Bigr\|_{H^{\nf1{10}}(V)}\leq C\,\ell^{\nf1{10}}\,[\mathbf g]_{H^{\nf1{10}}(V)}\,.
\end{equation}

We now extend~\eqref{e.weaknorm} to equations with a right side. The excess is not assumed to be small, since we shall use the result in very small squares, where Lemma~\ref{l.TK.squares}~(iii) allows a large excess. For a square~$\cu$ with side one we write~$\cE=\cE(\cu;\a,\sigma)$. For~$v\in H^1(\cu)$ with~$\nabla\cdot(\mathbf m\nabla v)\in H^{-\nf9{10}}(\cu)$ let
\begin{equation*}
Z=\biggl(\int_\cu\rho|\nabla v|^2\biggr)^{\!\nf12}
\qquad\mbox{and}\qquad
Y=\bigl\|\nabla\cdot(\mathbf m\nabla v)\bigr\|_{H^{-\nf9{10}}(\cu)}\,.
\end{equation*}
Thus~$Z^2$ is the energy of~$v$, and~$Y$ measures the right side of its equation. The first estimate of the proposition says that the flux of~$v$ is close to~$\sigma\nabla v$ if the excess is small. The last two bound a function with zero boundary values by the right side of its equation.

\begin{proposition}[Gradients and fluxes]
\label{p.TK.dual}
Let~$\cu$ be a square with side one. For every~$v\in H^1(\cu)$ with~$\nabla\cdot(\mathbf m\nabla v)\in H^{-\nf9{10}}(\cu)$, the numbers~$\cE$, $Z$ and~$Y$ defined above satisfy
\begin{align*}
\|(\mathbf m-\sigma)\nabla v\|_{H^{-\nf1{10}}(\cu)}
&\leq C\cE\bigl(Z+(1+\cE)Y\bigr)\,,
\\
\Bigl\|v-\int_\cu v\Bigr\|_{H^{\nf9{10}}(\cu)}+\|\nabla v\|_{H^{-\nf1{10}}(\cu)}+\|\mathbf m\nabla v\|_{H^{-\nf1{10}}(\cu)}
&\leq C(1+\cE)(Z+\cE Y)\,.
\end{align*}
If~$v\in H^1_0(\cu)$, then
\begin{equation*}
Z\leq C(1+\cE)Y
\qquad\mbox{and}\qquad
\|v\|_{H^{\nf9{10}}(\cu)}\leq C(1+\cE)^2Y\,.
\end{equation*}
\end{proposition}

\begin{proof}
The proof is based on~\eqref{e.TK.pair.flux}, which we use in all squares of the triadic partitions. In its first integral the energy of~$w$ is at most of order~$\cE^2$. The second integral contains only the right side of the equation for~$v$, tested with~$\varphi$. The crux is that~$\varphi$ is small. We obtain this from the homogeneous case, that is, from~\eqref{e.weaknorm}, which we apply to~$u$ and to~$w$.

\smallskip

\emph{Step 1.} We bound a weak norm by averages. We write~$\sum_V$ for the sum over the~$9^i$ squares~$V$ of side~$3^{-i}$ which partition~$\cu$, and we show that every field~$\mathbf G\in L^2(\cu;\R^2)$ satisfies
\begin{equation}
\label{e.TK.averages}
\|\mathbf G\|_{H^{-\nf1{10}}(\cu)}\leq C\sum_{i\geq0}3^{-\nf i{10}}\biggl(\sum_V|V|\,\biggl|\fint_V\mathbf G\biggr|^2\biggr)^{\!\nf12}\,.
\end{equation}
Let~$\Psi\in H^{\nf1{10}}(\cu;\R^2)$, and let~$\mathbf G_i$ and~$\Psi_i$ be the fields which are constant in each square of side~$3^{-i}$ and have the same averages there as~$\mathbf G$ and~$\Psi$. Then~$\|\Psi-\Psi_i\|_{L^2(\cu)}\leq C3^{-\nf i{10}}\|\Psi\|_{H^{\nf1{10}}(\cu)}$, and
\begin{equation*}
\int_\cu\mathbf G\cdot\Psi=\int_\cu\mathbf G_0\cdot\Psi_0+\sum_{i\geq0}\int_\cu\mathbf G_{i+1}\cdot(\Psi_{i+1}-\Psi_i)\,.
\end{equation*}
The Cauchy--Schwarz inequality gives~\eqref{e.TK.averages}.

If~$\nabla\cdot(\mathbf m\nabla v)=0$, then by Lemma~\ref{l.TK.squares}~(i) and the definition of the excess the~$i$th term for~$\mathbf G=(\mathbf m-\sigma)\nabla v$ is at most~$C3^{-\nf i{10}+\nf i{96}}\cE Z$. The sum over~$i$ gives~\eqref{e.weaknorm}, for both choices of~$\mathbf m$.

\smallskip

\emph{Step 2.} We bound the averages over~$\cu$. For every field~$\mathbf g\in H^{\nf1{10}}(\cu;\R^2)$ with~$-\nabla\cdot(\mathbf m\nabla v)=\nabla\cdot\mathbf g$ we show that
\begin{align}
\label{e.TK.one.flux}
\biggl|\int_\cu(\mathbf m-\sigma)\nabla v\biggr|&\leq C\cE Z+C\cE(1+\cE)[\mathbf g]_{H^{\nf1{10}}(\cu)}\,,
\\
\label{e.TK.one.gradient}
\biggl|\int_\cu\nabla v\biggr|&\leq C(1+\cE)Z+C\cE(1+\cE)[\mathbf g]_{H^{\nf1{10}}(\cu)}\,.
\end{align}
Let~$|p|=1$, and let~$u$, $w$ and~$\varphi$ be as in Lemma~\ref{l.TK.pairs} for the square~$\cu$. By~\eqref{e.TK.energy}, the energy of~$w$ is at most~$C\cE^2$, and that of~$u$ is at most~$C(1+\cE)^2$. By~\eqref{e.TK.pair},
\begin{equation*}
-\sigma\Delta\varphi=\nabla\cdot\bigl((\mathbf m^t-\sigma)\nabla u+(\mathbf m-\sigma)\nabla w\bigr)\,.
\end{equation*}
Since~$u$ is a solution for~$\mathbf m^t$ and~$w$ is one for~$\mathbf m$, we can estimate both fields on the right by~\eqref{e.weaknorm}, and~\eqref{e.TK.norms.dual} gives
\begin{equation*}
\|\nabla\varphi\|_{H^{-\nf1{10}}(\cu)}\leq C\cE(1+\cE)\,.
\end{equation*}
As~$\varphi\in H^1_0(\cu)$, we may subtract from~$\mathbf g$ its average, and we obtain
\begin{equation}
\label{e.TK.forcing}
\biggl|\int_\cu\mathbf m\nabla v\cdot\nabla\varphi\biggr|
=\biggl|\int_\cu\Bigl(\mathbf g-\int_\cu\mathbf g\Bigr)\cdot\nabla\varphi\biggr|
\leq C\cE(1+\cE)[\mathbf g]_{H^{\nf1{10}}(\cu)}\,.
\end{equation}
With~\eqref{e.TK.pair.flux} and the bound for the energy of~$w$ this proves~\eqref{e.TK.one.flux}.

For the gradient we also use the lemma with~$\mathbf m^t$ in place of~$\mathbf m$. Let~$\tilde u$ and~$\tilde\varphi$ be the functions which then take the place of~$u$ and~$\varphi$. For these functions the left side of the second identity~\eqref{e.TK.pair.gradient} contains~$\mathbf m+\sigma$. We subtract~\eqref{e.TK.pair.flux} and find
\begin{equation*}
2\sigma p\cdot\int_\cu\nabla v=2\int_\cu\rho\nabla v\cdot(\nabla\tilde u-\nabla w)-\int_\cu\mathbf m\nabla v\cdot(\nabla\tilde\varphi-\nabla\varphi)\,.
\end{equation*}
The energies of~$\tilde u$ and~$w$ are at most~$C(1+\cE)^2$, and~\eqref{e.TK.forcing} holds also for~$\tilde\varphi$. This proves~\eqref{e.TK.one.gradient}.

\smallskip

\emph{Step 3.} We prove the first two estimates of the proposition. By Lemma~\ref{l.TK.norms}~(iii) we can choose~$\mathbf g$ with~$\|\mathbf g\|_{H^{\nf1{10}}(\cu)}\leq CY$. We apply Step~2 in a square~$V$ of side~$\ell=3^{-i}$ in the~$i$th partition of~$\cu$, in units of~$\ell$. The excess of this square is at most~$\ell^{-\nf1{96}}\cE$. In the new units the gradient of~$v$ is multiplied by~$\ell$, and the energy~$\int_V\rho|\nabla v|^2$ does not change. By~\eqref{e.TK.scaling}, the seminorm of~$\mathbf g$ is replaced by~$C\ell^{\nf1{10}}[\mathbf g]_{H^{\nf1{10}}(V)}$. Since~$|V|=\ell^2$, Step~2 gives
\begin{equation*}
|V|\,\biggl|\fint_V(\mathbf m-\sigma)\nabla v\biggr|^2\leq C\ell^{-\nf2{96}}\cE^2\int_V\rho|\nabla v|^2+C\ell^{\nf15-\nf4{96}}\cE^2(1+\cE)^2[\mathbf g]_{H^{\nf1{10}}(V)}^2\,.
\end{equation*}
The sum over~$V$ of~$[\mathbf g]_{H^{\nf1{10}}(V)}^2$ is at most~$[\mathbf g]_{H^{\nf1{10}}(\cu)}^2\leq CY^2$. By~\eqref{e.TK.averages}, the norm of~$(\mathbf m-\sigma)\nabla v$ in~$H^{-\nf1{10}}(\cu)$ is thus at most
\begin{equation*}
C\sum_{\ell=3^{-i}}\ell^{\nf1{10}}\Bigl(\ell^{-\nf1{96}}\cE Z+\ell^{\nf1{10}-\nf2{96}}\cE(1+\cE)Y\Bigr)\leq C\cE\bigl(Z+(1+\cE)Y\bigr)\,.
\end{equation*}
In the same way, \eqref{e.TK.one.gradient} yields~$\|\nabla v\|_{H^{-\nf1{10}}(\cu)}\leq C(1+\cE)(Z+\cE Y)$. The bounds for~$\mathbf m\nabla v$ and for~$v$ follow from the triangle inequality and~\eqref{e.TK.norms.gradient}.

\smallskip

\emph{Step 4.} We prove the two estimates for~$v\in H^1_0(\cu)$. Since~$-\sigma\Delta v=\nabla\cdot((\mathbf m-\sigma)\nabla v+\mathbf g)$, the first estimate of the proposition and~\eqref{e.TK.norms.dual} bound the norm of~$v$ in~$H^{\nf9{10}}(\cu)$ by~$C\cE Z+C(1+\cE)^2Y$. We test the equation with~$v$ itself:
\begin{equation*}
Z^2=\int_\cu\nabla v\cdot\mathbf m\nabla v\leq Y\|v\|_{H^{\nf9{10}}(\cu)}\leq C\cE YZ+C(1+\cE)^2Y^2\,.
\end{equation*}
Hence~$Z\leq C(1+\cE)Y$, and the bound for~$v$ follows.
\end{proof}

\subsection{The interior estimate}
\label{ss.TK.interior}

Proposition~\ref{p.TK.dual} bounds solutions in~$H^{\nf9{10}}$, which is not contained in~$L^\infty$. On an interval, however, functions in~$H^s$ are bounded if~$s>\nf12$. The next lemma says that a function in~$H^{\nf34}$ is bounded on most lines, and hence on the boundary of many squares. We state it for this exponent, which we need in Section~\ref{s.harnack}, and it holds a fortiori for the larger norm of~$H^{\nf9{10}}$.

\begin{lemma}[Restriction to lines]
\label{l.TK.lines}
Let~$V'\subset V$ be concentric squares, and let the side of~$V'$ be smaller than that of~$V$. There is~$C<\infty$, depending on the two sides, such that every continuous function~$f\in H^{\nf34}(V)$ has the following properties.
\begin{enumerate}
\item[\textup{(i)}] The supremum of~$|f|$ over the points of~$V$ on a vertical line is square integrable, with
\begin{equation*}
\int\,\sup_{x_2\,:\,(x_1,x_2)\in V}|f(x_1,x_2)|^2\,dx_1\leq C\,\|f\|_{H^{\nf34}(V)}^2\,,
\end{equation*}
and the same bound holds with the two coordinates exchanged.
\item[\textup{(ii)}] There is a concentric square~$W$ with~$V'\subset W$ and~$\overline W\subset V$ such that
\begin{equation}
\label{e.TK.slice}
\sup_{\partial W}|f|\leq C\,\|f\|_{H^{\nf34}(V)}\,.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
We extend~$f$ to the plane, with a norm which is at most~$C$ times as large. By Plancherel's theorem the integral over~$x_1$ of the squared norm of~$f(x_1,\cdot)$ in~$H^{\nf34}(\R)$ is at most~$\|f\|_{H^{\nf34}(\R^2)}^2$. Since~$\nf34>\nf12$, this norm bounds the supremum. This proves~(i). For~(ii) we integrate over the sides of the concentric squares between~$V'$ and~$V$. By~(i) there is one of them for which the supremum of~$|f|$ on each of its four sides is at most~$C\|f\|_{H^{\nf34}(V)}$.
\end{proof}

The next lemma compares the values of two functions~$f$ and~$h$ at a point~$x$. In every square with center~$x$ we solve the equation of~$f$ with the boundary values of~$h$, and we assume that the solution is close to~$h$ in~$H^{\nf9{10}}$, with a bound which improves by a power of the side. When we pass from one square to a smaller one, the value of the solution at~$x$ changes, by the maximum principle, at most by the supremum of its distance from~$h$ on the boundary of the smaller square. By Lemma~\ref{l.TK.lines} we can choose the smaller square such that this supremum is small. The sum of these changes bounds~$f(x)-h(x)$.

\begin{lemma}[Concentric squares]
\label{l.TK.telescope}
Let~$V_0$ be a square with center~$x$ and side~$\nf16$. Let~$f,h\in H^1(V_0)$, let~$h$ be continuous and let~$\nabla\cdot(\mathbf m\nabla f)\in H^{-\nf9{10}}(V_0)$. For every square~$V\subseteq V_0$ with center~$x$ let~$v_V\in h+H^1_0(V)$ be the solution of
\begin{equation*}
\nabla\cdot(\mathbf m\nabla v_V)=\nabla\cdot(\mathbf m\nabla f)\qquad\mbox{in }V\,.
\end{equation*}
Let~$\nu,\gamma>0$. Suppose that~$\|f-h\|_{H^{\nf9{10}}(V_0)}\leq\nu$ and that, for each of these squares and in units of its side~$\ell$,
\begin{equation}
\label{e.TK.telescope}
\|v_V-h\|_{H^{\nf9{10}}(V)}\leq\nu\,\ell^{\gamma}\,.
\end{equation}
Then~$|f(x)-h(x)|\leq C(\gamma)\,\nu$.
\end{lemma}

\begin{proof}
By Lemma~\ref{l.TK.norms}~(iii), the right side of the equation is the divergence of a field in~$H^{\nf1{10}}(V_0)\subset L^{\nf{20}9}(V_0)$. Since~$\nf{20}9>2$, the functions~$f$ and~$v_V$ are continuous in the interior of their squares by~\cite[Theorem~8.24]{GilbargTrudinger}.

We choose a sequence of squares~$V_0\supset V_1\supset\cdots$ with center~$x$. Let~$v_0=f$, and for~$j\geq1$ let~$v_j$ be the solution~$v_V$ in the square~$V_j$. Given~$V_j$, we apply~\eqref{e.TK.slice} to~$v_j-h$, in units of the side of~$V_j$ and for the squares with sides~$\nf13$ and~$\nf23$. This gives a square~$V_{j+1}$, whose side is at least one third and at most two thirds of that of~$V_j$, such that
\begin{equation*}
\sup_{\partial V_{j+1}}|v_j-h|\leq C\nu\,\bigl(\nf23\bigr)^{\gamma j}\,.
\end{equation*}

In~$V_{j+1}$ the function~$v_j-v_{j+1}$ solves the homogeneous equation, and it has the boundary values~$v_j-h$. By the maximum principle~$|v_j(x)-v_{j+1}(x)|\leq C\nu(\nf23)^{\gamma j}$, and the sum over~$j$ is at most~$C(\gamma)\,\nu$.

It remains to show that~$v_j(x)\to h(x)$. The function~$f-v_j$ solves the homogeneous equation in~$V_j$ with the boundary values~$f-h$. So its value at~$x$ lies between the minimum and the maximum of~$f-h$ on~$\partial V_j$. Both converge to~$f(x)-h(x)$, since~$f$ and~$h$ are continuous at~$x$.
\end{proof}

We can now bound a solution of~\eqref{e.TK.equation} and its gradient in a smaller square by its norm in~$L^2$ and the field~$\mathbf g$. The constant depends on a bound for the excess and the residual, and not on the bounds for the density.

\begin{proposition}[Interior estimate]
\label{p.TK.interior}
Let~$\cu$ be a square with side one, let~$K<\infty$ and suppose that
\begin{equation*}
\cE(3\cu;\a,\sigma)+\|\ee\|_{\underline{C}^{\nf18}(3\cu)}\leq K\,.
\end{equation*}
There is~$C(K)<\infty$ such that every solution~$f\in H^1(3\cu)$ of~\eqref{e.TK.equation} in~$3\cu$ with~$\mathbf g\in H^{\nf1{10}}(3\cu)$ satisfies
\begin{multline*}
\sup_{2\cu}|f|+\|f\|_{H^{\nf9{10}}(2\cu)}+\|\nabla f\|_{H^{-\nf1{10}}(2\cu)}+\biggl(\int_{2\cu}\rho|\nabla f|^2\biggr)^{\!\nf12}
\\
\leq C(K)\bigl(\|f\|_{L^2(3\cu)}+\|\mathbf g\|_{H^{\nf1{10}}(3\cu)}\bigr)
\end{multline*}
and
\begin{equation*}
\|(\mathbf m-\sigma)\nabla f\|_{H^{-\nf1{10}}(2\cu)}
\leq C(K)\,\cE(3\cu;\a,\sigma)\bigl(\|f\|_{L^2(3\cu)}+\|\mathbf g\|_{H^{\nf1{10}}(3\cu)}\bigr)\,.
\end{equation*}
\end{proposition}

\begin{proof}
First we show that the right side of the equation is of lower order. Then we prove Caccioppoli's inequality, where the product of~$f$ and the flux~$\mathbf m\nabla f$ is estimated by the duality of~$H^{\nf1{10}}$ and~$H^{-\nf1{10}}$. Finally, Lemma~\ref{l.TK.telescope} gives the supremum. Let~$M=\|f\|_{L^2(3\cu)}+\|\mathbf g\|_{H^{\nf1{10}}(3\cu)}$.

\smallskip

\emph{Step 1.} We bound~$f$, its flux and the right side of its equation by the energy. Let~$W$ be a square with the center of~$\cu$ and side in~$[2,3]$, and let~$Z_W^2=\int_W\rho|\nabla f|^2$. We show that, for~$0<\eps\leq1$,
\begin{align}
\label{e.TK.absorbed}
\|f\|_{H^{\nf9{10}}(W)}+\|\nabla f\|_{H^{-\nf1{10}}(W)}+\|\mathbf m\nabla f\|_{H^{-\nf1{10}}(W)}&\leq C(K)(Z_W+M)\,,
\\
\label{e.TK.lower}
\|\nabla\cdot(\mathbf m\nabla f)\|_{H^{-\nf9{10}}(W)}+\|f\|_{H^{\nf1{10}}(W)}&\leq\eps Z_W+C(K)\eps^{-C}M\,.
\end{align}
We estimate the terms with~$\ee$ in~\eqref{e.TK.equation} by duality. Let~$\psi\in C_c^\infty(W)$ have norm one in~$H^{\nf9{10}}(W)$. By~\eqref{e.TK.product} and~\eqref{e.TK.norms.gradient},
\begin{align*}
\biggl|\int_Wf\ee\cdot\nabla\psi\biggr|&\leq\|f\ee\|_{H^{\nf1{10}}(W)}\|\nabla\psi\|_{H^{-\nf1{10}}(W)}\leq C(K)\|f\|_{H^{\nf1{10}}(W)}\,,
\\
\biggl|\int_W\psi\ee\cdot\nabla f\biggr|&\leq\|\psi\ee\|_{H^{\nf19}(W)}\|\nabla f\|_{H^{-\nf19}(W)}\leq C(K)\|f\|_{H^{\nf89}(W)}\,.
\end{align*}
The terms~$c_3f$ and~$\nabla\cdot\mathbf g$ are at most~$CM$ in~$H^{-\nf9{10}}(W)$, and so
\begin{equation*}
\|\nabla\cdot(\mathbf m\nabla f)\|_{H^{-\nf9{10}}(W)}\leq C(K)\bigl(\|f\|_{H^{\nf89}(W)}+M\bigr)\,.
\end{equation*}
By Lemma~\ref{l.TK.squares}~(iii), $\cE(W;\a,\sigma)\leq C\cE(3\cu;\a,\sigma)$. Hence Proposition~\ref{p.TK.dual} bounds the left side of~\eqref{e.TK.absorbed} by~$C(K)(Z_W+\|f\|_{H^{\nf89}(W)}+M)$. By~\eqref{e.TK.interpolation}, the norm of~$f$ in~$H^{\nf89}(W)$ is at most a small multiple of its norm in~$H^{\nf9{10}}(W)$, which the left side absorbs, plus~$C(K)M$. This proves~\eqref{e.TK.absorbed}. Then~\eqref{e.TK.lower} follows from the bound for~$\nabla\cdot(\mathbf m\nabla f)$ and~\eqref{e.TK.interpolation}, now with an arbitrary~$\eps$.

\smallskip

\emph{Step 2.} We bound the energy. Let~$W\subset W'$ be two squares as in Step~1 whose sides differ by~$\tau$, and let~$\zeta\in C_c^\infty(W')$ be a cutoff function with~$\zeta=1$ in~$W$ and~$|\nabla^j\zeta|\leq C\tau^{-j}$ for~$j\leq2$. We test the equation with~$\zeta^2f$. By the product rule and duality,
\begin{align*}
\int\zeta^2\rho|\nabla f|^2
&=\int\mathbf m\nabla f\cdot\nabla(\zeta^2f)-\int f\,\nabla(\zeta^2)\cdot\mathbf m\nabla f
\\
&\leq C\tau^{-2}\,\|\nabla\cdot(\mathbf m\nabla f)\|_{H^{-\nf9{10}}(W')}\|f\|_{H^{\nf9{10}}(W')}
\\
&\qquad+C\tau^{-2}\,\|f\|_{H^{\nf1{10}}(W')}\|\mathbf m\nabla f\|_{H^{-\nf1{10}}(W')}\,.
\end{align*}
In each of the two products one factor is bounded by~\eqref{e.TK.absorbed} and the other by~\eqref{e.TK.lower}. We choose~$\eps$ as a small multiple of~$\tau^2$, depending on~$K$, and obtain
\begin{equation*}
Z_W^2\leq\nf12\,Z_{W'}^2+C(K)\tau^{-C}M^2\,.
\end{equation*}
Since the energies are bounded by~$\int_{3\cu}\rho|\nabla f|^2<\infty$, the usual iteration over squares whose sides increase from~$\nf73$ to~$3$ gives~$Z_W\leq C(K)M$ for~$W=\nf73\,\cu$. By~\eqref{e.TK.absorbed}, \eqref{e.TK.lower} and the first estimate of Proposition~\ref{p.TK.dual}, this square~$W$ then satisfies
\begin{equation}
\label{e.TK.larger}
\begin{aligned}
\|f\|_{H^{\nf9{10}}(W)}+\|\nabla f\|_{H^{-\nf1{10}}(W)}+\|\nabla\cdot(\mathbf m\nabla f)\|_{H^{-\nf9{10}}(W)}&\leq C(K)\,M\,,
\\
\|(\mathbf m-\sigma)\nabla f\|_{H^{-\nf1{10}}(W)}&\leq C(K)\,\cE(3\cu;\a,\sigma)\,M\,.
\end{aligned}
\end{equation}
Since~$2\cu\subset W$, only the bound for the supremum is missing.

\smallskip

\emph{Step 3.} We bound~$f(x)$ for~$x\in2\cu$. Let~$V_0\subset W$ be the square with center~$x$ and side~$\nf16$. We apply Lemma~\ref{l.TK.telescope} with~$h=0$ and with~$C(K)M$ in place of~$\nu$. The assumption on~$f-h$ is contained in~\eqref{e.TK.larger}.

To verify~\eqref{e.TK.telescope}, we use Lemma~\ref{l.TK.norms}~(iii) and write~$-\nabla\cdot(\mathbf m\nabla f)=\nabla\cdot\mathbf G$ in~$W$, with a field~$\mathbf G$ which is bounded by~$C(K)M$ in~$H^{\nf1{10}}(W)$. Let~$V\subseteq V_0$ be a square with center~$x$ and side~$\ell$. By Lemma~\ref{l.TK.squares}~(iii), $\cE(V;\a,\sigma)\leq C(K)\ell^{-\nf1{96}}$. Since~$v_V\in H^1_0(V)$, the last estimate of Proposition~\ref{p.TK.dual} and~\eqref{e.TK.scaling} give, with the norm of~$v_V$ in units of~$\ell$ and the seminorm of~$\mathbf G$ in the original units,
\begin{equation*}
\|v_V\|_{H^{\nf9{10}}(V)}\leq C\bigl(1+\cE(V;\a,\sigma)\bigr)^2\,\ell^{\nf1{10}}\,[\mathbf G]_{H^{\nf1{10}}(V)}\leq C(K)\,\ell^{\nf1{10}-\nf2{96}}M\,.
\end{equation*}
Here we need that~$\nf1{96}<\nf1{20}$, so that the exponent is positive. The lemma gives~$|f(x)|\leq C(K)M$.
\end{proof}

The first application concerns the drift~$\eta\b$ itself, which varies at the scale one. We multiply it by a solution~$u$ of the adjoint equation which is comparable to the density. By~\eqref{e.current}, the product is~$u/\rho_r$ times a sum of the residual and of derivatives of the gauge. We move these derivatives to the other factors and find that the averages at the scale~$r$ are of size~$r^{-1}$.

\begin{corollary}[Averages of the weighted drift]
\label{c.TK.drift}
Let~$\cu$ be a square with side~$r>0$, let~$\ahom_r\in[\nf12,2]$ and suppose that~$\cE(3\cu;\a_r,\ahom_r)\leq1$ and~$r\|\ee_r\|_{\underline{C}^{\nf18}(3\cu)}\leq1$. Let~$0\leq\theta\leq1$ and~$\lambda\in\R$, and let~$u\in H^1(3\cu)$ be a solution of~$(\theta r^{-2}+\cL^*)u=\theta\lambda r^{-2}$ in~$3\cu$. For every~$\psi\in C_c^2(2\cu;\R^2)$ with~$|\nabla^j\psi|\leq r^{-j}$ for~$j\in\{0,1,2\}$,
\begin{equation*}
\frac1r\,\biggl|\int\psi\cdot\eta\b\,u\biggr|\leq C\Bigl(\Bigl\|\frac u{\rho_r}\Bigr\|_{\L^2(3\cu)}+|\lambda|\Bigr)\,.
\end{equation*}
\end{corollary}

\begin{proof}
We use units of~$r$, omit the index~$r$ of the gauge, and write~$\beta=r\eta\,\b(r\,\cdot)$. The left side is then~$|\int\psi\cdot\beta u|$. Since~$\beta$ is bounded, $\rho$ is a positive function in~$W^{1,4}_{\mathrm{loc}}(\R^2)$, and~$u\in L^4(3\cu)$. So~$f=u/\rho$ belongs to~$H^1(3\cu)$. It solves~\eqref{e.TK.ratio} with~$\omega=1$, and by Proposition~\ref{p.TK.interior}
\begin{equation*}
\|f\|_{L^2(2\cu)}+\|\nabla f\|_{H^{-\nf1{10}}(2\cu)}+\|\a^t\nabla f\|_{H^{-\nf1{10}}(2\cu)}\leq C\bigl(\|f\|_{L^2(3\cu)}+|\lambda|\bigr)\,.
\end{equation*}
We test~\eqref{e.current}, which is~$\rho\beta=\ee-\nabla\rho-J\nabla k$, with the field~$f\psi$ and integrate by parts. Since~$\a^t=\rho\,\Id+kJ$, this gives
\begin{equation*}
\int\psi\cdot\beta u=\int\psi\cdot(f\ee+\a^t\nabla f)+\int f\bigl(\rho\,\nabla\cdot\psi+k\curl\psi\bigr)\,.
\end{equation*}
The first integral is bounded as claimed. In the second one we insert~$\rho=1+\nabla\cdot\ee$, which is the last identity in~\eqref{e.TK.gauge}, and~$k=\curl\ee$. We integrate by parts once more, and find that it is equal to
\begin{equation*}
\int f\,\nabla\cdot\psi-\int\ee\cdot\nabla(f\,\nabla\cdot\psi)-\int J^t\ee\cdot\nabla(f\curl\psi)\,.
\end{equation*}
The derivatives of~$\psi$ up to order two are bounded, and~$\ee$ is bounded in~$C^{\nf18}$. So these integrals are at most~$C\|f\|_{L^2(2\cu)}+C\|\nabla f\|_{H^{-\nf1{10}}(2\cu)}$.
\end{proof}

\subsection{Harmonic approximation}
\label{ss.TK.harmonic}

If the excess, the residual and~$\mathbf g$ are small, then a solution of~\eqref{e.TK.equation} is close to a solution of an equation with constant coefficients, and the error is linear in these quantities. We assume that~$c_3\leq0$, as in~\eqref{e.TK.primal} and~\eqref{e.TK.ratio}, so that the Dirichlet problem for the operator~$-\sigma\Delta-c_3$ can be solved.

\begin{proposition}[Harmonic approximation]
\label{p.TK.harmonic}
Let~$\cu$ be a square with side one, let~$0<\delta\leq1$ and suppose that
\begin{equation*}
\cE(3\cu;\a,\sigma)+\|\ee\|_{\underline{C}^{\nf18}(3\cu)}\leq\delta\,.
\end{equation*}
For every solution~$f\in H^1(3\cu)$ of~\eqref{e.TK.equation} in~$3\cu$ with~$c_3\leq0$ and~$\mathbf g\in H^{\nf1{10}}(3\cu)$ there is a solution~$\bar f$ of~$-\sigma\Delta\bar f=c_3\bar f$ in~$2\cu$ such that
\begin{multline*}
\sup_{2\cu}|f-\bar f|+\|f-\bar f\|_{H^{\nf9{10}}(2\cu)}+\|\nabla f-\nabla\bar f\|_{H^{-\nf1{10}}(2\cu)}+\|\mathbf m\nabla f-\sigma\nabla\bar f\|_{H^{-\nf1{10}}(2\cu)}
\\
\leq C\bigl(\delta\,\|f\|_{L^2(3\cu)}+\|\mathbf g\|_{H^{\nf1{10}}(3\cu)}\bigr)\,.
\end{multline*}
\end{proposition}

\begin{proof}
The estimates in~$H^{\nf9{10}}$ and in the dual norms follow by duality from the bound for~$(\mathbf m-\sigma)\nabla f$. The supremum requires more care. The equation for~$f-\bar f$ with the field~$\mathbf m$ contains the divergence of~$(\mathbf m-\sigma)\nabla\bar f$. This field is in general not small in a dual norm, since the averages of~$\rho$ can differ from~$\sigma$. We therefore use Lemma~\ref{l.TK.telescope}, which compares~$f$ with solutions for~$\mathbf m$ which are equal to~$\bar f$ on the boundary.

Let~$M=\|f\|_{L^2(3\cu)}+\|\mathbf g\|_{H^{\nf1{10}}(3\cu)}$, as in the proof of Proposition~\ref{p.TK.interior}, and let~$\nu=\delta\|f\|_{L^2(3\cu)}+\|\mathbf g\|_{H^{\nf1{10}}(3\cu)}$, so that~$\delta M\leq\nu\leq M$. We work in the square~$W=\nf73\,\cu$, where~$f$ satisfies~\eqref{e.TK.larger} with~$K=1$.

\smallskip

\emph{Step 1.} We prove the estimates in~$H^{\nf9{10}}$ and in the dual norms. Let~$\bar f\in f+H^1_0(W)$ be the solution of~$-\sigma\Delta\bar f=c_3\bar f$ in~$W$. We show that
\begin{equation}
\label{e.TK.harmonic.weak}
\|f-\bar f\|_{H^{\nf9{10}}(W)}+\|\nabla f-\nabla\bar f\|_{H^{-\nf1{10}}(W)}+\|\mathbf m\nabla f-\sigma\nabla\bar f\|_{H^{-\nf1{10}}(W)}\leq C\nu\,.
\end{equation}
By~\eqref{e.TK.equation}, the difference~$f-\bar f\in H^1_0(W)$ solves
\begin{equation*}
-\sigma\Delta(f-\bar f)-c_3(f-\bar f)=\nabla\cdot\bigl((\mathbf m-\sigma)\nabla f+c_1f\ee+\mathbf g\bigr)+c_2\,\ee\cdot\nabla f\,.
\end{equation*}
By~\eqref{e.TK.product}, the multiplication by~$\ee$ is bounded by~$C\delta$ on~$H^{\nf1{10}}(W)$, and by duality on~$H^{-\nf1{10}}(W)$. With~\eqref{e.TK.larger} we find that the field in the parentheses and the function~$\ee\cdot\nabla f$ are at most~$C\delta M+C\|\mathbf g\|_{L^2(W)}\leq C\nu$ in~$H^{-\nf1{10}}(W)$. Since~$-c_3\geq0$, \eqref{e.TK.norms.dual} bounds~$f-\bar f$ and its gradient. The bound for the fluxes follows, because~$\mathbf m\nabla f-\sigma\nabla\bar f=(\mathbf m-\sigma)\nabla f+\sigma\nabla(f-\bar f)$.

\smallskip

\emph{Step 2.} We bound~$|f(x)-\bar f(x)|$ for~$x\in2\cu$. Let~$V_0\subset W$ be the square with center~$x$ and side~$\nf16$. We apply Lemma~\ref{l.TK.telescope} with~$h=\bar f$ and with~$C\nu$ in place of~$\nu$. The assumption on~$f-h$ is contained in~\eqref{e.TK.harmonic.weak}, and it remains to verify~\eqref{e.TK.telescope}.

We first write the equation of~$f$ as a perturbation of that of~$\bar f$. By~\eqref{e.TK.larger} and~\eqref{e.TK.harmonic.weak}, the distribution
\begin{equation*}
-\nabla\cdot(\mathbf m\nabla f)-c_3\bar f=\nabla\cdot(c_1f\ee+\mathbf g)+c_2\,\ee\cdot\nabla f+c_3(f-\bar f)
\end{equation*}
is at most~$C\nu$ in~$H^{-\nf9{10}}(W)$. By Lemma~\ref{l.TK.norms}~(iii) it is the divergence of a field~$\mathbf G$ which is bounded by~$C\nu$ in~$H^{\nf1{10}}(W)$. The function~$\bar f$ is bounded by~$CM$ in~$L^2(W)$, and by interior regularity its derivatives up to order two are bounded by~$CM$ in~$V_0$.

Let~$V\subseteq V_0$ be a square with center~$x$ and side~$\ell$. In the rest of the proof we use units of~$\ell$ in~$V$. Let~$\mathbf G_\ell$ be the field~$\ell\,(\mathbf G-\,\fint_V\mathbf G)$ in these units. The function~$v_V$ is equal to~$\bar f$ on~$\partial V$ and solves
\begin{equation*}
-\nabla\cdot(\mathbf m\nabla v_V)=\ell^2c_3\bar f+\nabla\cdot\mathbf G_\ell\,.
\end{equation*}
The bounds for~$\bar f$ and~\eqref{e.TK.scaling} give
\begin{equation*}
\|\nabla\bar f\|_{H^{\nf1{10}}(V)}\leq C\ell M
\qquad\mbox{and}\qquad
\|\mathbf G_\ell\|_{H^{\nf1{10}}(V)}\leq C\ell^{\nf1{10}}\nu\,.
\end{equation*}
Since~$\nu\leq M$, the right side of the equation is at most~$C\ell^{\nf1{10}}M$ in~$H^{-\nf9{10}}(V)$. By Lemma~\ref{l.TK.squares}~(iii), the excess of~$V$ is at most~$C\delta\ell^{-\nf1{96}}$.

The function~$z=v_V-\bar f\in H^1_0(V)$ solves~$-\sigma\Delta z=\nabla\cdot((\mathbf m-\sigma)\nabla v_V+\mathbf G_\ell)$. By~\eqref{e.TK.norms.dual}, its norm in~$H^{\nf9{10}}(V)$ is at most~$C$ times the norm of the field in the parentheses in~$H^{-\nf1{10}}(V)$. Let~$Z^2=\int_V\rho|\nabla v_V|^2$. The first estimate of Proposition~\ref{p.TK.dual} gives
\begin{equation}
\label{e.TK.z}
\|z\|_{H^{\nf9{10}}(V)}
\leq C\delta\ell^{-\nf1{96}}\bigl(Z+\ell^{\nf1{10}-\nf1{96}}M\bigr)+C\ell^{\nf1{10}}\nu\,.
\end{equation}
To bound~$Z$ we test the equation for~$v_V$ with~$z$, and use~\eqref{e.TK.z} and the second estimate of Proposition~\ref{p.TK.dual}:
\begin{align*}
Z^2
&=\int_V\nabla\bar f\cdot\mathbf m\nabla v_V+\int_V\bigl(\ell^2c_3\bar fz-\mathbf G_\ell\cdot\nabla z\bigr)
\\
&\leq C\ell^{\nf1{10}}M\Bigl(\|\mathbf m\nabla v_V\|_{H^{-\nf1{10}}(V)}+\|z\|_{H^{\nf9{10}}(V)}\Bigr)
\leq C\ell^{\nf1{10}-\nf1{96}}M\bigl(Z+\ell^{\nf1{10}-\nf1{96}}M\bigr)\,.
\end{align*}
Hence~$Z\leq C\ell^{\nf1{10}-\nf1{96}}M$. We insert this into~\eqref{e.TK.z}. Since~$\delta M\leq\nu$,
\begin{equation*}
\|v_V-\bar f\|_{H^{\nf9{10}}(V)}\leq C\ell^{\nf1{10}-\nf2{96}}\,\delta M+C\ell^{\nf1{10}}\nu\leq C\ell^{\nf1{10}-\nf2{96}}\nu\,.
\end{equation*}
This is~\eqref{e.TK.telescope}, and the lemma gives~$|f(x)-\bar f(x)|\leq C\nu$.
\end{proof}
\section{The flow}
\label{s.flow}

This section proves Proposition~\ref{p.flow} on the flow, Proposition~\ref{p.displacement} on the displacement of the particle, and Proposition~\ref{p.limit} on the limit of the diffusivity. The later sections use only the first two. The last subsection computes the variance of the displacement in a given drift. We take from Section~\ref{s.elliptic} the estimates in squares where the excess and the residual are small, and we use Lemma~\ref{l.BC.series} at the length one.

For the flow we carry out the expansion of Subsection~\ref{ss.outline.flow}, with one shorter length~$s$. A comparison of resolvents in squares with a side of order~$s\log g_r^{-1}$ gives the local operators~$\mathsf D_z$ in~\eqref{e.rows}. We expand around an operator which contains their mean. It is not the resolvent of a Laplacian, but it commutes with the translations in~$\Z^2$, and Fourier variables show the same decay.

\subsection{The resolvent in a square}
\label{ss.FL.square}

In a square which consists of good squares of side~$s$, and is not too large, the resolvent of~$s^2\cL$ is close to that of~$-s^2\ahom_s\Delta$. The solutions of~$(1+s^2\cL)w=0$ decay exponentially away from the boundary.

Let~$s\geq1$ be a length with~$\sigma=\ahom_s\in[\nf12,2]$. In units of~$s$ we write~$\cL=-\Delta+s\eta\,\b(s\,\cdot)\cdot\nabla$ and
\begin{equation*}
\rho=\rho_s(s\,\cdot)\,,\qquad \ee=s\ee_s(s\,\cdot)\,,\qquad \a=\a_s(s\,\cdot)\,.
\end{equation*}
The drift in~$\cL$ is bounded, but by a large number. No constant below depends on this number, because we use the drift only through the gauge. By Lemma~\ref{l.gauge},
\begin{equation}
\label{e.FL.gauge}
\rho\,\cL u=-\nabla\cdot(\a\nabla u)+\ee\cdot\nabla u
\qquad\mbox{and}\qquad
\nabla\cdot\ee=\rho-1\,.
\end{equation}

We call a unit square~$\cu$ \emph{$\delta$-good} if, in the original units, it is~$\delta$-good at the length~$s$ in the sense of Definition~\ref{d.good}. This means that the norm of~$\ee$ in~$C^{\nf18}(\cu)$ and the excess~$\cE(\cu;\a,\sigma)$ are at most~$\delta$.

A square~$U$ whose side~$\ell$ is an odd integer is partitioned into unit squares, the \emph{cells} of~$U$. If all of them are~$\delta$-good, we call~$U$ a \emph{square of~$\delta$-good cells}. By Lemma~\ref{l.TK.squares}~(iii), the excess of every square~$V\subseteq U$ with side at least one is then at most~$C\delta$.

Let~$\sfP^U$ and~$\mathsf H^U$ be the operators~$(1+\cL)^{-1}$ and~$(1-\sigma\Delta)^{-1}$ in~$U$ with zero boundary values. The next lemma compares them. We shall use it for sides~$\ell$ of order~$\log g_r^{-1}$.

\begin{lemma}[The resolvent in a square]
\label{l.FL.patch}
There is~$C<\infty$ such that, for every square~$U$ of~$\delta$-good cells with side~$\ell\geq3$ and~$\ell^C\delta\leq1$,
\begin{equation*}
\bigl\|\bigl(\sfP^U-\mathsf H^U\bigr)f\bigr\|_{H^{\nf9{10}}(U)}\leq\ell^C\delta\,\|f\|_{H^{\nf9{10}}(U)}
\qquad\mbox{for all}\ f\in H^{\nf9{10}}(U)\,.
\end{equation*}
\end{lemma}

\begin{proof}
The flux~$\a\nabla u$ of the solution~$u=\sfP^Uf$ is close to~$\sigma\nabla u$ in a weak norm. We test the equation for~$u-\mathsf H^Uf$ with a smooth function, and then this norm suffices.

In this proof~$\|\cdot\|$ is the norm of~$H^{\nf9{10}}(U)$, and~$C(\ell)$ stands for constants which are bounded by a power of~$\ell$. The excess of~$U$ is at most~$C\delta$, and by a dilation Proposition~\ref{p.TK.dual} holds in~$U$ with constants~$C(\ell)$. Since~$\nf18>\nf1{10}$, multiplication by~$\ee$ is bounded by~$C(\ell)\delta$ on~$H^{\nf1{10}}(U)$. Hence
\begin{equation}
\label{e.FL.products}
\biggl|\int_U\ee\cdot\nabla(v\varphi)\biggr|
+\biggl|\int_U\varphi\,\ee\cdot\nabla v\biggr|
\leq C(\ell)\delta\,\|v\|\,\|\varphi\|\,.
\end{equation}

By density we may assume that~$f\in H^1(U)$. By~\eqref{e.FL.gauge}, $u\in H^1_0(U)$ solves
\begin{equation}
\label{e.FL.patch.equation}
-\nabla\cdot(\a\nabla u)=f-u+h\,,\qquad
h=(\nabla\cdot\ee)(f-u)-\ee\cdot\nabla u\,,
\end{equation}
and~$\|h\|_{H^{-\nf9{10}}(U)}\leq C(\ell)\delta(\|f\|+\|u\|)$ by~\eqref{e.FL.products}. We test the equation with~$u$. Since~$J$ is skew-symmetric and~$2\int u\,\ee\cdot\nabla u=-\int(\rho-1)u^2$, we obtain
\begin{equation*}
\frac12\int_Uu^2
\leq\int_U\rho fu
\leq\|f\|_{L^2(U)}\|u\|_{L^2(U)}+C(\ell)\delta\,\|f\|\,\|u\|\,.
\end{equation*}
This bounds~$\|u\|_{L^2(U)}$ by~$C\|f\|+(C(\ell)\delta\|f\|\|u\|)^{\nf12}$, and therefore Proposition~\ref{p.TK.dual} gives
\begin{equation*}
\|u\|\leq C(\ell)\bigl(\|f\|+\delta\|u\|\bigr)
\qquad\mbox{and}\qquad
\bigl\|(\a-\sigma)\nabla u\bigr\|_{H^{-\nf1{10}}(U)}\leq C(\ell)\delta\bigl(\|f\|+\|u\|\bigr)\,.
\end{equation*}
If the exponent~$C$ in the lemma is large, then~$\|u\|\leq C(\ell)\|f\|$, and the second bound is~$C(\ell)\delta\|f\|$.

The difference~$v=u-\mathsf H^Uf$ belongs to~$H^1_0(U)$ and solves~$(1-\sigma\Delta)v=h+\nabla\cdot((\a-\sigma)\nabla u)$ by~\eqref{e.FL.patch.equation}. Let~$\psi\in C_c^\infty(U)$ and~$\varphi=\mathsf H^U\psi$. Then
\begin{equation*}
\int_Uv\psi=\langle h,\varphi\rangle-\bigl\langle(\a-\sigma)\nabla u,\nabla\varphi\bigr\rangle
\leq C(\ell)\delta\,\|f\|\,\|\varphi\|_{H^{\nf{11}{10}}(U)}
\leq C(\ell)\delta\,\|f\|\,\|\psi\|_{H^{-\nf9{10}}(U)}\,.
\end{equation*}
The last step is the regularity of~$\mathsf H^U$, which is read off from the Fourier series of the odd reflections of~$\psi$ and~$\varphi$. The supremum over~$\psi$ is the norm of~$v$ in~$H^{\nf9{10}}_0(U)$.
\end{proof}

We turn to the decay of solutions away from the boundary.

\begin{lemma}[Decay]
\label{l.FL.decay}
There is~$\delta_0>0$ with the following property. Let~$U$ be a square of~$\delta_0$-good cells with side~$\ell\geq3$, and let~$\cu$ be the cell at its center. If~$w\in H^1(U)$ solves~$(1+\cL)w=0$, then
\begin{equation*}
\sup_{2\cu}|w|+\|w\|_{H^{\nf9{10}}(2\cu)}\leq Ce^{-c\ell}\,\|w\|_{L^2(U)}\,.
\end{equation*}
The same holds with~$1-\sigma\Delta$ in place of~$1+\cL$.
\end{lemma}

\begin{proof}
We bound the integral of~$w^2$ over a square~$t\cu$ by its integral over a frame around this square. The integral over~$t\cu$ therefore decreases geometrically as~$t$ decreases from~$\ell$ to three.

Let~$t$ be an odd integer with~$5\leq t\leq\ell-2$, and let~$\varphi$ be a smooth function supported in~$t\cu$, with~$\varphi=1$ on~$(t-2)\cu$ and derivatives bounded by~$C$. By~\eqref{e.FL.gauge} we have~$\rho w-\nabla\cdot(\a\nabla w)+\ee\cdot\nabla w=0$. We test with~$\varphi^2w$ and integrate the last term by parts, using~$\nabla\cdot\ee=\rho-1$. The result is
\begin{equation*}
\int\varphi^2\rho|\nabla w|^2+\frac12\int\varphi^2(1+\rho)w^2
=-2\int\varphi w\,\nabla\varphi\cdot\a\nabla w+\int\varphi w^2\,\ee\cdot\nabla\varphi\,.
\end{equation*}
The right side is an integral over the cells~$V$ in~$t\cu\setminus(t-2)\cu$. For each of them~$3V\subseteq(t+2)\cu\setminus(t-4)\cu$.

Since~$\rho w=w+\nabla\cdot(w\ee)-\ee\cdot\nabla w$, the equation has the form~\eqref{e.TK.equation} with~$\mathbf g=0$, and we may apply Proposition~\ref{p.TK.interior} in~$3V$. It bounds the norms of~$w$ in~$H^{\nf1{10}}(V)$ and of~$\a\nabla w$ in~$H^{-\nf1{10}}(V)$ by~$C\|w\|_{L^2(3V)}$. A cell therefore contributes at most~$C\|w\|^2_{L^2(3V)}$ to the right side. Since every point lies in at most nine of the larger squares, we obtain
\begin{equation*}
\int_{(t-4)\cu}w^2\leq\int_{(t-2)\cu}w^2\leq C\int_{(t+2)\cu\setminus(t-4)\cu}w^2\,.
\end{equation*}
So the integral over~$(t-4)\cu$ is at most a fixed fraction, less than one, of the integral over~$(t+2)\cu$. We iterate as long as~$t-4\geq3$, and then apply Proposition~\ref{p.TK.interior} in~$3\cu$. For~$1-\sigma\Delta$ we take~$\a=\sigma\Id$ and~$\ee=0$.
\end{proof}

The decay also bounds the displacement of the particle. The next lemma contains Proposition~\ref{p.displacement}, and it needs only that unit squares are likely to be good.

\begin{lemma}[Displacement]
\label{l.FL.displacement}
There is~$\delta_0>0$ such that the following holds if every unit square is~$\delta_0$-good with probability at least~$1-\delta_0$. Let~$0<\theta\leq1$ and let~$T$ be an exponential random variable with mean~$\theta^{-1}$, independent of~$X$ and~$\b$. In units of~$s$, for every unit square~$\cu$ and~$d\geq1$,
\begin{equation*}
\E\Bigl[\,\sup_{x\in\cu}\bfP^x\Bigl[\max_{0\leq t\leq T}|X_t-x|\geq d\Bigr]\Bigr]\leq Ce^{-c\theta d}\,.
\end{equation*}
\end{lemma}

\begin{proof}
A path which travels the distance~$d$ crosses of order~$d$ squares of a fixed side. By the strong Markov property the probabilities of leaving these squares before~$T$ multiply along the worst sequence. Those of distant squares are independent, while being good depends on the whole drift.

For an odd integer~$\ell$ and~$j\in\Z^2$ let~$V_j=\ell j+\ell[-\nf12,\nf12)^2$ and~$O_j=\ell j+\ell(-\nf32,\nf32)^2$. We write~$\tau(V)$ for the time at which the process leaves an open set~$V$. Let~$\lambda_j$ be the supremum of~$\bfE^y[e^{-\tau(O_j)}]$ over~$y\in V_j$. We first choose~$\ell$ and~$\delta_0$ such that
\begin{equation}
\label{e.FL.percolation}
\E[\lambda_j]\leq(24e)^{-16}
\qquad\mbox{for every }j\in\Z^2\,.
\end{equation}
If~$U$ is a square of~$\delta_0$-good cells with side~$\ell$, then~$w(y)=\bfE^y[e^{-\tau(U)}]$ solves~$(1+\cL)w=0$ in~$U$, and~$0\leq w\leq1$. By Lemma~\ref{l.FL.decay}, $w$ is at most~$C\ell e^{-c\ell}$ in the closed cell at the center of~$U$.

We fix~$\ell$ so large that this is less than half of the bound in~\eqref{e.FL.percolation}. Since~$O_j$ contains the square of side~$\ell$ around each cell of~$V_j$, the same bound holds for~$\lambda_j$ if all cells in~$O_j$ are~$\delta_0$-good. This fails with probability at most~$9\ell^2\delta_0$, and~\eqref{e.FL.percolation} follows if~$\delta_0$ is small.

It suffices to consider the maximum norm~$|\cdot|_\infty$ and~$d\geq10\ell$, and we may assume that~$\cu$ has the center~$0$. Let~$O=(-d+\nf12,d-\nf12)^2$. If the process starts at~$x\in\cu$ and~$|X_t-x|_\infty\geq d$, then it has left~$O$ before the time~$t$. Since~$T$ is exponential, $\bfP^x[\tau(O)\leq T]=\bfE^x[e^{-\theta\tau(O)}]$.

Let~$m_j$ be the supremum of this function of~$x$ over~$V_j$ if~$O_j\subset O$, and let~$m_j=1$ for all other indices. We have to estimate~$m_0$. The process leaves~$O_j$ at a point of some~$V_{j'}$ with~$0<|j'-j|_\infty\leq2$. If~$O_j\subset O$, then the strong Markov property and Jensen's inequality give
\begin{equation}
\label{e.FL.markov}
m_j\leq\sup_{y\in V_j}\bfE^y\bigl[e^{-\theta\tau(O_j)}\bigr]\max_{0<|j'-j|_\infty\leq2}m_{j'}
\leq\lambda_j^\theta\max_{0<|j'-j|_\infty\leq2}m_{j'}\,.
\end{equation}

We start from~$j_0=0$ and choose for~$j_{i+1}$ an index which attains the maximum in~\eqref{e.FL.markov} for~$j=j_i$, as long as~$O_{j_i}\subset O$. For each realization~$\lambda_j<1$ and~$m_j>0$, so the numbers~$m_{j_i}$ increase and no index occurs twice. The sequence therefore ends, at an index with~$|j|_\infty\geq4d/(5\ell)$, and it has at least~$n=\lceil2d/(5\ell)\rceil$ steps. Hence~$m_0$ is at most the maximum of~$\prod_{i<n}\lambda_{j_i}^\theta$ over the self-avoiding paths of~$n$ indices which start from~$0$ and have steps as in~\eqref{e.FL.markov}.

There are at most~$24^n$ such paths, and each contains at least~$\nf n{16}$ indices which are congruent modulo~$4\Z^2$. Their squares~$O_j$ have distances at least~$\ell$, and~$\lambda_j$ is determined by the drift in~$O_j$. So these factors are independent by~\textup{(P2)}. We bound the others by one, and use Jensen's inequality:
\begin{equation*}
\E[m_0]\leq\biggl(\sum_{(j_i)}\E\Bigl[\prod_{i<n}\lambda_{j_i}\Bigr]\biggr)^{\!\theta}
\leq\bigl(24^n(24e)^{-n}\bigr)^\theta=e^{-\theta n}\,.
\qedhere
\end{equation*}
\end{proof}

\subsection{The local corrections}
\label{ss.FL.expansion}

In the rest of the section we assume~$\cS(R)$. We fix a length~$r_0\in[1,g_R^{-\nf14}R]$ and let~$g=g_{r_0}$. The shorter length~$s$, and the lengths~$r$ at which we compute, are
\begin{equation*}
s=\max\bigl(1,\lfloor g^{\nf13}r_0\rfloor\bigr)
\qquad\mbox{and}\qquad
r=Ks\quad\mbox{with}\ 1\leq K\leq3g^{-\nf13}\,.
\end{equation*}
The numbers~$r_0$, $g$ and~$s$ are fixed, while~$K$ and~$r$ vary. Since~$r_0\leq2g^{-\nf13}s$, the ratio~$r_0/s$ is one of the values of~$K$. We have~$s\leq r_0$, and if~$r_0>R$, then~$g\leq g_R$ and~$g^{\nf13}r_0\leq g_R^{\nf13-\nf14}R$. Hence~$s\leq R$.

We write~$\Lambda$ for a quantity which is at most~$C(\log g^{-1})^C$, with constants that may depend on the orders of derivatives and moments.

Let~$\eps=g^{\nf{49}{100}}$, which will bound the residual and the excess at the length~$s$. We assume that~$g$ is small, so that for instance~$\Lambda\eps K\leq g^{\nf18}$, and until the end of Subsection~\ref{ss.FL.comparison} that~$\sigma=\ahom_s\in[\nf12,2]$.

We use the induction statement at the length~$s$. Since~$\log(r_0/s)\leq\log g^{-1}$, the numbers~$g_s^P$ and~$g^P$ differ at most by a factor two if~$\eta$ is small, depending on~$P$. We take~$q=P\log g_s^{-1}$ in clause~(R). The bounds in clauses~(R) and~(E) are then smaller than~$c\,\eps$, since~$\nf{49}{100}<\nf12$, and the norm of~$C^{\nf18}$ is at most~$C$ times that of~$C^{.99}$. For every unit square~$\cu$ in units of~$s$ they give
\begin{equation}
\label{e.FL.anchor}
\P\bigl[\cu\ \mbox{is not}\ \eps\mbox{-good}\bigr]\leq g^{P-1}\,.
\end{equation}

We now construct the operators~$\mathsf D_z$ in~\eqref{e.rows}. Let~$\sfP=(1+\cL)^{-1}$ and~$\mathsf H=(1-\sigma\Delta)^{-1}$ be the two resolvents in the plane. Near a point~$z\in\Z^2$ we compare them through the resolvents in the square~$U_z=z+\ell(-\nf12,\nf12)^2$. Here~$\ell$ is the smallest odd integer with~$e^{-c\ell}\leq g^{30}$, where~$c$ is the constant in Lemma~\ref{l.FL.decay}. Thus~$\ell\leq C\log g^{-1}$.

For~$h\in H^{\nf9{10}}(U_z)$ let~$|h|_z$ be the distance of~$h$ from the constant functions, in the norm of~$H^{\nf9{10}}(U_z)$. Let~$\omega_z=\omega(\cdot-z)$, where~$\omega$ is a smooth function supported in~$(-1,1)^2$ and invariant under the symmetries of the square, such that~$\sum_z\omega_z=1$. Since~$g$ is small, $\ell$ satisfies the hypotheses of Lemma~\ref{l.FL.patch} with~$\delta=\eps$. We fix a universal constant~$C$, larger than the exponent in this lemma, such that for every square~$U_z$ of~$\eps$-good cells
\begin{equation}
\label{e.FL.local}
\Bigl\|\omega_z\bigl(\sfP^{U_z}-\mathsf H^{U_z}\bigr)\Bigl(h-\fint_{U_z}h\Bigr)\Bigr\|_{H^{\nf9{10}}(\R^2)}\leq\ell^C\eps\,|h|_z
\qquad\mbox{for all}\ h\in H^{\nf9{10}}(U_z)\,.
\end{equation}
The following definition uses this inequality, because it depends only on the drift in~$U_z$.

\begin{definition}[Local corrections]
\label{d.FL.corrections}
Let~$z\in\Z^2$. If~\eqref{e.FL.local} holds, then the \emph{correction}~$\mathsf D_z$ is the operator~$h\mapsto\omega_z(\sfP^{U_z}-\mathsf H^{U_z})(h-\fint_{U_z}h)$ on~$H^{\nf9{10}}(U_z)$. Otherwise~$\mathsf D_z=0$. Let
\begin{equation*}
\mathsf D=\sum_z\mathsf D_z\,,\qquad
\overline{\mathsf D}=\E[\mathsf D]\qquad\mbox{and}\qquad
\mathsf D_z'=\mathsf D_z-\E[\mathsf D_z]\,.
\end{equation*}
\end{definition}

A function in~$H^{\nf9{10}}(\R^2)$ which is supported in~$z+[-1,1]^2$ is called a \emph{source at}~$z$. The first of the following properties holds for every realization, the others concern the law.
\begin{itemize}
\item $\mathsf D_z$ is determined by the drift in~$U_z$, $\mathsf D_z1=0$, and~$\mathsf D_zh$ is a source at~$z$ with norm at most~$\Lambda\eps|h|_z$. The same bound holds for~$\mathsf D_z'$ and~$\E[\mathsf D_z]$.

\item If two sets of points have distance larger than~$\ell$ in the maximum norm, then the squares~$U_z$ around them have distance at least one, and by~\textup{(P2)} the corrections are independent.

\item Since~$s$ is an integer, the law of the corrections is stationary under~$\Z^2$ by~\textup{(P1)}. By~\textup{(P3)} it is invariant under the symmetries of the square, which act on the points~$z$ and on the functions~$h$.
\end{itemize}

\subsection{The mean resolvent}
\label{ss.FL.mean}

Where all cells are good, the operator~$\widetilde{\sfP}=\mathsf H+\mathsf D$ agrees with~$\sfP$ up to a small error. We write~$\theta=K^{-2}$ and~$\gamma=1-\theta$. In units of~$s$, the resolvent at the length~$r$ is
\begin{equation*}
\sfP_\theta=\theta\,(\theta+\cL)^{-1}=\theta\,\sfP\,(1-\gamma\sfP)^{-1}\,,
\end{equation*}
and we shall therefore need the inverse of
\begin{equation*}
1-\gamma\widetilde{\sfP}=\overline{\mathsf R}^{\,-1}-\gamma\sum_{z\in\Z^2}\mathsf D_z'\,,
\qquad\mbox{where}\qquad
\overline{\mathsf R}=\bigl(1-\gamma\mathsf H-\gamma\overline{\mathsf D}\bigr)^{-1}\,.
\end{equation*}
A dot denotes the derivative~$K\partial_K$, so that~$\dot\gamma=2K^{-2}$. The operators~$\mathsf H$ and~$\mathsf D$ do not depend on~$K$.

The operator~$\overline{\mathsf R}$ is not random, and an expansion around it contains only centered corrections. Since it commutes with the translations in~$\Z^2$, we construct it by the Floquet--Bloch decomposition, on the functions~$e^{ip\cdot x}f$ with periodic~$f$.

Let~$\mathfrak h=H^{\nf9{10}}(\R^2/\Z^2)$, and let~$\langle f\rangle$ be the mean of~$f\in\mathfrak h$ over a period. Functionals on~$\mathfrak h$ are linear and bounded, the value of~$\Psi$ at~$f$ is~$\langle\Psi,f\rangle$, and~$1$ is the functional~$f\mapsto\langle f\rangle$. An operator~$\mathsf A$ which commutes with these translations acts on~$\mathfrak h$ through its \emph{fibers}~$\mathsf A_p=e^{-ip\cdot x}\mathsf A\,e^{ip\cdot x}$, $p\in\R^2$.

In the operators~$e^{-ip\cdot x}\,\E[\mathsf D_z]\,e^{ip\cdot x}$, whose sum over~$z$ is~$\overline{\mathsf D}_p$, we may replace~$x$ by~$x-z$ in both exponents. So a derivative in~$p$ gives a factor of order~$\ell$. Since at most four of the operators are different from zero at a given point, the norms of~$\overline{\mathsf D}_p$ and its derivatives are at most~$\Lambda\eps$. Moreover~$\overline{\mathsf D}_01=0$.

The operator~$\mathsf H_p$ multiplies~$e^{2\pi in\cdot x}$ by~$(1+\sigma|2\pi n+p|^2)^{-1}$. For~$p\in[-\pi,\pi]^2$ this number is at most~$1-c$ if~$n\neq0$ or~$|p|\geq\nf12$. Hence, if~$|p|\geq\nf12$, all derivatives in~$p$ of~$\overline{\mathsf R}_p$ and~$K^2\dot{\overline{\mathsf R}}_p$ are at most~$\Lambda$.

For small~$p$ and~$\theta$ the operator~$1-\gamma\mathsf H_p$ is small on the constants, of size~$\theta+\sigma|p|^2$, and invertible on the functions of mean zero. The next lemma says that~$\overline{\mathsf R}_p$ is accordingly a bounded operator plus an operator of rank one with a small denominator~$\Theta(p)$.

\begin{lemma}[Fibers of the mean resolvent]
\label{l.FL.fibers}
For~$|p|\leq1$ there are~$\vartheta(p)\in\R$, $\Phi_p\in\mathfrak h$, a functional~$\Psi_p$ and an operator~$\mathsf G_p$ on~$\mathfrak h$, all smooth in~$p$, such that, for~$f\in\mathfrak h$,
\begin{equation}
\label{e.FL.fiber}
\overline{\mathsf R}_pf=\mathsf G_pf+\frac{\langle\Psi_p,f\rangle}{\Theta(p)}\,\Phi_p
\qquad\mbox{with}\qquad
\Theta(p)=1-\gamma\Bigl(\frac1{1+\sigma|p|^2}-\vartheta(p)\Bigr)\,.
\end{equation}
\begin{enumerate}
\item[\textup{(i)}] $\vartheta$ is even, $\vartheta(0)=0$ and~$\Theta(p)\geq c(\theta+|p|^2)$. All derivatives in~$p$ of~$\vartheta$ and~$\dot\vartheta$ are at most~$\Lambda\eps$ and~$\Lambda\eps^2K^{-2}$.

\item[\textup{(ii)}] $\mathsf G_p1=0$, $\langle\mathsf G_pf\rangle=0$, $\langle\Phi_p\rangle=\langle\Psi_p,1\rangle=1$ and~$\Phi_0=1$. The inversion~$x\mapsto-x$ replaces~$p$ by~$-p$ in~$\Phi_p$, $\Psi_p$ and~$\mathsf G_p$.

\item[\textup{(iii)}] All derivatives in~$p$ of~$\mathsf G_p$ are at most~$\Lambda$, those of~$\Phi_p-1$ and~$\Psi_p-1$ at most~$\Lambda\eps$. The derivatives~$K\partial_K$ satisfy the same bounds with an additional factor~$K^{-2}$.
\end{enumerate}
\end{lemma}

\begin{proof}
We invert~$1-\gamma\mathsf H_p-\gamma\overline{\mathsf D}_p$ first on the functions of mean zero, and then solve for the mean. The restriction of this operator to the functions of mean zero, followed by the projection~$f\mapsto f-\langle f\rangle$, has an inverse, since~$1-\gamma\mathsf H_p\geq c$ there and~$\overline{\mathsf D}_p$ is small. Let~$\mathsf G_pf$ be this inverse, applied to~$f-\langle f\rangle$. The bounds for~$\mathsf G_p$ follow, and those for~$\dot{\mathsf G}_p$ contain the factor~$\dot\gamma=2K^{-2}$.

Let~$v$ be the solution of~$(1-\gamma\mathsf H_p-\gamma\overline{\mathsf D}_p)v=f$. The part of mean zero of this equation gives~$v-\langle v\rangle=\mathsf G_pf+\gamma\langle v\rangle\mathsf G_p\overline{\mathsf D}_p1$. We insert this into the mean of the equation and solve for~$\langle v\rangle$. If~$\Theta(p)\neq0$, the result is~\eqref{e.FL.fiber} with
\begin{align*}
\Phi_p&=1+\gamma\,\mathsf G_p\overline{\mathsf D}_p1\,,
\qquad
\langle\Psi_p,f\rangle=\langle f\rangle+\gamma\bigl\langle\overline{\mathsf D}_p\mathsf G_pf\bigr\rangle\,,
\\
\vartheta(p)&=-\bigl\langle\overline{\mathsf D}_p1\bigr\rangle-\gamma\bigl\langle\overline{\mathsf D}_p\mathsf G_p\overline{\mathsf D}_p1\bigr\rangle\,.
\end{align*}
The bounds for these three objects follow, since~$\overline{\mathsf D}$ does not depend on~$K$. The identities in~(ii) are contained in these formulas. The inversion maps~$\overline{\mathsf D}_p$ to~$\overline{\mathsf D}_{-p}$ by the symmetry of the law. This gives the rest of~(ii) and shows that~$\vartheta$ is even. Since~$\overline{\mathsf D}$ is a real operator, $\vartheta(p)$ is the complex conjugate of~$\vartheta(-p)$, hence real. Finally~$\vartheta(0)=0$ since~$\overline{\mathsf D}_01=0$, so that~$|\vartheta(p)|\leq\Lambda\eps|p|^2$. This gives the lower bound for~$\Theta$, which in particular does not vanish.
\end{proof}

The next lemma gives the decay of~$\overline{\mathsf R}$ in space. We apply functionals on~$\mathfrak h$ to a rapidly decaying function~$f$ through the periodic function~$\sum_nf(\cdot+n)$. The exponent~$50$ could be any number above~$42$.

\begin{lemma}[The mean resolvent]
\label{l.FL.mean}
For~$x,z\in\Z^2$ let~$u$ be a source at~$z-x$ with norm at most one.
\begin{enumerate}
\item[\textup{(i)}] We have
\begin{align*}
\bigl\|\overline{\mathsf R}u\bigr\|_{H^{\nf9{10}}(U_z)}
&\leq\Lambda\Bigl(1+\frac{|x|}K\Bigr)^{-50}\,,
\\
\bigl|\overline{\mathsf R}u\bigr|_z
&\leq\frac\Lambda{1+|x|}\,\Bigl(1+\frac{|x|}K\Bigr)^{-50}\,,
\\
\bigl|\dot{\overline{\mathsf R}}u\bigr|_z
&\leq\frac{\Lambda(1+|x|)}{K^2}\,\Bigl(1+\frac{|x|}K\Bigr)^{-50}\,.
\end{align*}

\item[\textup{(ii)}] For~$\overline{\mathsf R}-(1-\gamma\mathsf H)^{-1}$ the last two bounds hold with an additional factor~$\eps$.

\item[\textup{(iii)}] Let~$f\in\mathfrak h$ be odd and let the functional~$\nu$ on~$\mathfrak h$ vanish on constants, both with norm at most one. Then
\begin{equation*}
\bigl|\langle\nu,\overline{\mathsf R}u\rangle\bigr|+\bigl\|\overline{\mathsf R}f\bigr\|_{\mathfrak h}\leq\Lambda
\qquad\mbox{and}\qquad
\bigl|\langle\nu,\dot{\overline{\mathsf R}}u\rangle\bigr|+\bigl\|\dot{\overline{\mathsf R}}f\bigr\|_{\mathfrak h}\leq\Lambda K^{-2}\,.
\end{equation*}

\item[\textup{(iv)}] $\theta\int_{\R^2}\overline{\mathsf R}u=\langle\Psi_0,u\rangle$, with~$\Psi_0$ from Lemma~\textup{\ref{l.FL.fibers}}.
\end{enumerate}
\end{lemma}

In~(iii) all translates of a source contribute. By summing~(i) we would lose at least a factor~$K$.

\begin{proof}
We write~$\overline{\mathsf R}u$ as an integral over~$p$. The integrand varies most rapidly for~$|p|$ of order~$K^{-1}$, so that each integration by parts gains a factor~$K/|x|$. The crux is the third bound in~(i) for~$|x|\leq K$, where absolute values lose a factor~$K$. Since the law is invariant under~$x\mapsto-x$, the function~$\Theta$ is even. The contributions of~$p$ and~$-p$ therefore cancel at first order, and only a logarithm remains.

\smallskip

\emph{Step 1.} We isolate the singular part. We may assume that~$x=z$, so that~$u$ is a source at~$0$. The functions~$\hat u_p=\sum_ne^{-ip\cdot(\cdot+n)}u(\cdot+n)$ belong to~$\mathfrak h$ and depend smoothly on~$p$, and
\begin{equation*}
\overline{\mathsf R}u(y)=\int_{[-\pi,\pi]^2}e^{ip\cdot y}\bigl(\overline{\mathsf R}_p\hat u_p\bigr)(y)\,\frac{dp}{(2\pi)^2}\,.
\end{equation*}
Let~$\varphi$ be a smooth radial function with~$\varphi(p)=1$ for~$|p|\leq\nf12$ and~$\varphi(p)=0$ for~$|p|\geq1$. By~\eqref{e.FL.fiber} we have~$\overline{\mathsf R}_p\hat u_p=F_p+\alpha(p)\Phi_p$ with
\begin{equation*}
\alpha(p)=\frac{\varphi(p)}{\Theta(p)}\,\langle\Psi_p,\hat u_p\rangle
\qquad\mbox{and}\qquad
F_p=\varphi(p)\,\mathsf G_p\hat u_p+(1-\varphi(p))\,\overline{\mathsf R}_p\hat u_p\,.
\end{equation*}

By Lemma~\ref{l.FL.fibers}, and by the bounds for~$|p|\geq\nf12$ which precede it, $F_p$ and its derivatives in~$p$ are at most~$\Lambda$, and those of~$\dot F_p$ are at most~$\Lambda K^{-2}$. The function~$p\mapsto e^{ip\cdot y}F_p(y)$ extends smoothly with the periods~$2\pi\Z^2$, and we integrate by parts~$51$ times. On~$U_z$ the contribution of~$F_p$ is therefore at most~$\Lambda(1+|x|)^{-51}$, and its derivative~$K\partial_K$ at most~$\Lambda K^{-2}(1+|x|)^{-51}$. This is better than~(i).

It remains to consider~$\alpha(p)\Phi_p$. With~$\Gamma_p(y)=e^{ip\cdot(y-x)}\Phi_p(y)-1$ its contribution on~$U_z$ is
\begin{equation}
\label{e.FL.singular}
\int e^{ip\cdot x}\,\alpha(p)\,\frac{dp}{(2\pi)^2}+\int e^{ip\cdot x}\,\alpha(p)\,\Gamma_p\,\frac{dp}{(2\pi)^2}\,.
\end{equation}
The first integral is constant in~$U_z$ and does not contribute to~$|\cdot|_z$. Since~$\Phi_0=1$, both~$\Gamma_p$ and~$\dot\Gamma_p$ vanish at~$p=0$. Their derivatives in~$p$ are at most~$\Lambda$ and~$\Lambda K^{-2}$ in~$H^{\nf9{10}}(U_z)$.

Let~$\mu=K^{-1}+|p|$. By Lemma~\ref{l.FL.fibers}~(i) we have~$\Theta\geq c\mu^2$ and~$|\nabla\Theta|\leq\Lambda\mu$, since~$\Theta$ is even. The other derivatives of~$\Theta$ are at most~$\Lambda$, and those of~$\dot\Theta$ at most~$\Lambda K^{-2}$. Hence, for every~$j\geq0$,
\begin{equation}
\label{e.FL.amplitude}
|\nabla^j\alpha|\leq\Lambda\mu^{-2-j}
\qquad\mbox{and}\qquad
|\nabla^j\dot\alpha|\leq\Lambda K^{-2}\mu^{-4-j}\,.
\end{equation}

\smallskip

\emph{Step 2.} We prove the first two bounds in~(i). We integrate by parts~$n$ times in the direction of the larger component of~$x$. Since~$|\Gamma_p|\leq\Lambda|p|$, the two integrals in~\eqref{e.FL.singular} are at most
\begin{equation*}
\frac\Lambda{|x|^n}\int_{|p|\leq1}\mu^{-2-n}\,dp
\qquad\mbox{and}\qquad
\frac\Lambda{|x|^n}\int_{|p|\leq1}\mu^{-1-n}\,dp\,.
\end{equation*}
Since~$\log(2K)\leq\Lambda$, the first is at most~$\Lambda(K/|x|)^n$. The second is at most~$\Lambda$ if~$n=0$, and at most~$\Lambda|x|^{-1}(K/|x|)^{n-1}$ if~$n\geq1$. If~$|x|>K$, we take~$n=50$ in the first integral and~$n=51$ in the second. If~$|x|\leq K$, we take~$n=0$ in the first and~$n=1$ in the second, and~$n=0$ in both if~$x=0$.

\smallskip

\emph{Step 3.} We prove the third bound in~(i). Up to functions which are constant in~$U_z$, the derivative~$K\partial_K$ of~\eqref{e.FL.singular} is the integral of~$e^{ip\cdot x}(\dot\alpha\Gamma_p+\alpha\dot\Gamma_p)/(2\pi)^2$. The second term is~$K^{-2}$ times a term as in Step~2. If~$|x|\geq K$, then by~\eqref{e.FL.amplitude} the first term contributes at most
\begin{equation*}
\frac{\Lambda K^{-2}}{|x|^{50}}\int_{|p|\leq1}\mu^{-53}\,dp
\leq\Lambda K^{-2}\,K\Bigl(\frac K{|x|}\Bigr)^{50}
\leq\Lambda K^{-2}|x|\Bigl(1+\frac{|x|}K\Bigr)^{-50}\,.
\end{equation*}

Let~$|x|\leq K$. By Taylor's formula, $\Gamma_p$ is the sum of a linear function of~$p$ and a remainder, which are at most~$\Lambda|p|$ and~$\Lambda|p|^2$ in~$H^{\nf9{10}}(U_z)$. By~\eqref{e.FL.amplitude} the remainder contributes at most~$\Lambda K^{-2}$, since
\begin{equation}
\label{e.FL.log}
\int_{|p|\leq1}|p|^2\mu^{-4}\,dp\leq\Lambda\,.
\end{equation}
In the linear part we add the contributions of~$p$ and~$-p$, and we have to estimate the odd part of~$e^{ip\cdot x}\dot\alpha(p)$. The functions~$\varphi$ and~$\Theta$ are even. If~$p$ is replaced by~$-p$, then the smooth function~$\langle\Psi_p,\hat u_p\rangle$ changes by at most~$\Lambda|p|$, and its derivative~$K\partial_K$ by at most~$\Lambda K^{-2}|p|$. Hence
\begin{equation*}
\bigl|e^{ip\cdot x}\dot\alpha(p)-e^{-ip\cdot x}\dot\alpha(-p)\bigr|
\leq2|p||x|\,|\dot\alpha(p)|+\bigl|\dot\alpha(p)-\dot\alpha(-p)\bigr|
\leq\Lambda K^{-2}(1+|x|)\,|p|\,\mu^{-4}\,.
\end{equation*}
By~\eqref{e.FL.log} the linear part contributes at most~$\Lambda K^{-2}(1+|x|)$. This proves~(i).

\smallskip

\emph{Step 4.} We prove~(ii). Let~$\Theta^\circ$, $\alpha^\circ$, $\Gamma^\circ_p$ and~$F^\circ_p$ be the quantities of Step~1 for the operator~$(1-\gamma\mathsf H)^{-1}$, that is, for~$\overline{\mathsf D}=0$. Then
\begin{equation*}
\frac1\Theta-\frac1{\Theta^\circ}=-\frac{\gamma\vartheta}{\Theta\,\Theta^\circ}
\qquad\mbox{and}\qquad
\alpha\Gamma_p-\alpha^\circ\Gamma^\circ_p=(\alpha-\alpha^\circ)\,\Gamma_p+\alpha^\circ\bigl(\Gamma_p-\Gamma^\circ_p\bigr)\,.
\end{equation*}
Since~$\vartheta$ is even and~$|\vartheta|\leq\Lambda\eps|p|^2$, the differences~$\alpha-\alpha^\circ$, $\Gamma_p-\Gamma^\circ_p$ and~$F_p-F^\circ_p$ have the properties used above with an additional factor~$\eps$. We apply Steps~2 and~3 to both terms of the last sum.

\smallskip

\emph{Step 5.} We prove~(iii) and~(iv), for which only~$p=0$ matters. The periodic function~$\sum_n(\overline{\mathsf R}u)(\cdot+n)$ is~$\overline{\mathsf R}_0\hat u_0$. In~\eqref{e.FL.fiber} we have~$\Phi_0=1$ and~$\Theta(0)=1-\gamma=\theta$, and therefore
\begin{equation*}
\overline{\mathsf R}_0\hat u_0=\mathsf G_0\hat u_0+\theta^{-1}\langle\Psi_0,\hat u_0\rangle\,.
\end{equation*}
The mean of the left side is~$\int\overline{\mathsf R}u$, and~$\mathsf G_0\hat u_0$ has mean zero. This proves~(iv). Since~$\nu$ vanishes on constants, $\langle\nu,\overline{\mathsf R}u\rangle=\langle\nu,\mathsf G_0\hat u_0\rangle$. Finally~$\overline{\mathsf R}f=\mathsf G_0f$, because~$\Psi_0$ is invariant under the inversion and vanishes on the odd function~$f$. The bounds in~(iii) now follow from Lemma~\ref{l.FL.fibers}~(iii).
\end{proof}

\subsection{The series}
\label{ss.FL.series}

We invert~$1-\gamma\widetilde{\sfP}$ in spaces of functions which may grow. For~$0\leq n\leq40$ let~$\mathcal Y_n$ be the space of functions with a finite norm
\begin{equation*}
\|f\|_{\mathcal Y_n}=\sup_{z\in\Z^2}\Bigl(1+\frac{|z|}K\Bigr)^{-n}\|\omega_zf\|_{H^{\nf9{10}}(\R^2)}\,.
\end{equation*}
The value~$n=2$ is for quadratic polynomials, and~$n=40$ gives little weight to distant places. The centered corrections enter through their sum~$\mathsf D'=\sum_z\mathsf D'_z=\mathsf D-\overline{\mathsf D}$.

\begin{lemma}[The series]
\label{l.FL.series}
For~$0\leq n\leq40$ and every realization, $1-\gamma\widetilde{\sfP}$ has an inverse~$\widetilde{\mathsf R}$ on~$\mathcal Y_n$, and
\begin{equation}
\label{e.FL.series}
\widetilde{\mathsf R}=\sum_{m\geq0}\overline{\mathsf R}\,\bigl(\gamma\,\mathsf D'\,\overline{\mathsf R}\bigr)^m
\qquad\mbox{with}\qquad
\bigl\|\widetilde{\mathsf R}\bigr\|_{\mathcal Y_n\to\mathcal Y_n}\leq\Lambda K^2\,.
\end{equation}
\end{lemma}

\begin{proof}
By the first bound in Lemma~\ref{l.FL.mean}~(i), $\overline{\mathsf R}$ extends to an operator on~$\mathcal Y_n$ with norm at most~$\Lambda K^2$, which is the inverse of~$1-\gamma\mathsf H-\gamma\overline{\mathsf D}$ there. By the second one,
\begin{equation*}
\bigl\|\mathsf D'\,\overline{\mathsf R}\bigr\|_{\mathcal Y_n\to\mathcal Y_n}
\leq\Lambda\eps\sum_{x\in\Z^2}\frac1{1+|x|}\Bigl(1+\frac{|x|}K\Bigr)^{n-50}
\leq\Lambda\eps K\leq g^{\nf18}\,.
\end{equation*}
So the series converges, and since~$1-\gamma\widetilde{\sfP}=1-\gamma\mathsf H-\gamma\overline{\mathsf D}-\gamma\mathsf D'$, its sum is the inverse.
\end{proof}

We now express the strength and the diffusivity at the length~$r$ by~$\sfP_\theta$. Let~$W_i=\theta(x_i-\sfP_\theta x_i)$ for~$i\in\{1,2\}$. Since~$\cL x_i$ is the~$i$th component of the drift, $W_i$ is its image under~$\sfP_\theta$. By~\eqref{e.running}, \eqref{e.running.Q} and scaling,
\begin{equation}
\label{e.FL.observables}
\begin{aligned}
\int_{\R^2}\int_{[0,1)^2}\cov\bigl[W_i(y),W_j(y+z)\bigr]\,dy\,dz&=\eta^2Q_r\,\delta_{ij}\,,
\\
\frac\theta4\,\E\biggl[\int_{[0,1)^2}\bigl(\sfP_\theta|\cdot-x|^2\bigr)(x)\,dx\biggr]&=\ahom_r\,.
\end{aligned}
\end{equation}

The operator~$\widetilde{\sfP}_\theta=\theta\,\widetilde{\sfP}\,\widetilde{\mathsf R}$ takes the place of~$\sfP_\theta$, and the function~$\widetilde W_i=\theta(x_i-\widetilde{\sfP}_\theta x_i)$ takes the place of~$W_i$. Since~$\mathsf Hx_i=x_i$ and~$\theta+\gamma=1$,
\begin{equation}
\label{e.FL.W}
\widetilde W_i=\theta\,\widetilde{\mathsf R}\,(1-\widetilde{\sfP})\,x_i=-\theta\,\widetilde{\mathsf R}\,\mathsf D\,x_i\,.
\end{equation}
We insert these in~\eqref{e.FL.observables} and define the \emph{modified strength}~$\widetilde Z$ and the \emph{modified diffusivity}~$\widetilde{\a}$ by
\begin{equation}
\label{e.FL.modified}
\begin{aligned}
\widetilde Z&=\int_{\R^2}\int_{[0,1)^2}\cov\bigl[\widetilde W_1(y),\widetilde W_1(y+z)\bigr]\,dy\,dz\,,
\\
\widetilde{\a}&=\frac\theta4\,\E\biggl[\int_{[0,1)^2}\bigl(\widetilde{\sfP}_\theta|\cdot-x|^2\bigr)(x)\,dx\biggr]\,.
\end{aligned}
\end{equation}

\subsection{Clusters}
\label{ss.FL.clusters}

For~$\mathbf z=(z_1,\ldots,z_m)\in(\Z^2)^m$ and a function~$h$ we consider the \emph{chain}
\begin{equation*}
\mathcal C_{\mathbf z}[h]=\mathsf D'_{z_1}\overline{\mathsf R}\,\mathsf D'_{z_2}\overline{\mathsf R}\cdots\overline{\mathsf R}\,\mathsf D'_{z_m}h\,,
\end{equation*}
which is a source at~$z_1$. Its factors~$\overline{\mathsf R}$ are called \emph{bonds}, and the length of a bond is the distance between the two points which it joins. A bond \emph{carries a dot} if~$\overline{\mathsf R}$ is replaced by~$\dot{\overline{\mathsf R}}$.

Since~$K^{-1}(1+|x|)\leq1+|x|/K$, Lemma~\ref{l.FL.mean}~(i) gives
\begin{equation*}
\bigl|\overline{\mathsf R}u\bigr|_z+\bigl|\dot{\overline{\mathsf R}}u\bigr|_z\leq\Lambda\varpi(z-z')
\qquad\mbox{with}\qquad
\varpi(x)=\frac1{1+|x|}\Bigl(1+\frac{|x|}K\Bigr)^{-48}\,,
\end{equation*}
for every source~$u$ at~$z'$ with norm at most one. Let~$\nu$ be a functional on~$\mathfrak h$ with norm at most one, and let~$|h|_{z_m}\leq1$. Both may depend on~$\mathbf z$. For~$Y=\langle\nu,\mathcal C_{\mathbf z}[h]\rangle$ we have
\begin{equation}
\label{e.FL.kappa}
|Y|\leq(\Lambda\eps)^m\prod_{i<m}\varpi(z_i-z_{i+1})
\end{equation}
for every realization, also if some bonds carry a dot. A second chain~$\mathbf z'$, with~$\nu'$ and~$h'$, gives~$Y'$.

In expectations we gain from independence. We join two points of~$\Z^2$ if their distance in the maximum norm is at most~$\ell$, and call the connected components of the points of one or two chains, counted with multiplicity, \emph{clusters}. The corrections in different clusters are independent, and an expectation is linear in each centered correction. Hence the expectation of a chain vanishes if one of its clusters has a single element. The covariance of two chains vanishes for the same reason if a cluster has a single element, and also if no cluster contains elements of both chains.

The next lemma sums the expectations and the covariances over the positions.

\begin{lemma}[Clusters]
\label{l.FL.clusters}
Let~$m\geq2$ and~$n\geq1$.
\begin{enumerate}
\item[\textup{(i)}] The sum of~$|\cov[Y,Y']|$ over all pairs~$(\mathbf z,\mathbf z')$ with~$m$ points in total, $n$ clusters and~$z_1=0$ is at most~$\Lambda\eps^mK^{n-1}$.

\item[\textup{(ii)}] The sum of~$(1+|z_m|)\,|\E[Y]|$ over all~$\mathbf z\in(\Z^2)^m$ with~$n$ clusters and~$z_1=0$ is at most~$\Lambda\eps^m$ if~$n=1$, and at most~$\Lambda\eps^mK^n$ if~$n\geq2$.

\item[\textup{(iii)}] If the number of clusters is not restricted, then both sums are at most~$(\Lambda\eps K)^m$.
\end{enumerate}
Here~$\Lambda$ depends on~$m$ in~\textup{(i)} and~\textup{(ii)}, but not in~\textup{(iii)}. The same bounds hold if some of the bonds carry a dot, and for~$n=1$ they then hold with an additional factor~$K^{-2}$.
\end{lemma}

\begin{proof}
If one point of a cluster is given, there are at most~$\Lambda$ positions for the others. The clusters are joined by bonds, and by~\eqref{e.FL.kappa} each cluster after the first contributes a factor~$\sum_x\varpi(x)\leq CK$. So the number of clusters determines the power of~$K$.

For fixed~$m$ there are at most~$C(m)$ ways to divide the points into~$n$ clusters. We contract every cluster to a point. The bonds form a connected graph, for two chains because of the cluster which contains elements of both. We keep the~$n-1$ bonds of a spanning tree, bound the others by one, and sum over the positions of the clusters. This gives the factor~$K^{n-1}$. The factor~$1+|z_m|$ is at most~$\Lambda$ plus the sum of the lengths of the bonds in the tree. If~$n\geq2$, one of these bonds contributes~$\sum_x(1+|x|)\varpi(x)\leq CK^2$ in place of~$CK$. If~$n=1$, all bonds have length at most~$\Lambda$, and Lemma~\ref{l.FL.mean}~(i) gives the factor~$K^{-2}$ for a dot.

For~(iii) we use only that for two chains a point of~$\mathbf z$ and a point of~$\mathbf z'$ have distance at most~$\ell$. There are at most~$m^2$ choices of these points and~$C\ell^2$ values of their difference. Together with this link the~$m-2$ bonds connect all points, and so the sum of~\eqref{e.FL.kappa} is at most~$Cm^2\ell^2(\Lambda\eps)^m(CK)^{m-2}$. For one chain with the weight it is at most~$m(\Lambda\eps)^m(CK)^m$. We absorb~$m^2\ell^2$ in~$\Lambda^m$.
\end{proof}

For four corrections in two clusters these bounds do not suffice, and we have to compute the expectations. We divide the corrections into two pairs~$A$ and~$B$. Let~$\E'$ be the expectation for which the two pairs are independent of each other, while the joint law of the two corrections in each pair is unchanged. We write the letters as in Figure~\ref{f.pairings}, with a bar between two chains. For~$m\geq2$ let~$\mathsf M^{(m)}=\E[\mathsf D'(\overline{\mathsf R}\,\mathsf D')^{m-1}]$ be the mean of the sum of all chains with~$m$ corrections. The operator~$\mathsf M^{(2)}$ describes a pair of neighbors in a chain.

\begin{lemma}[Four corrections]
\label{l.FL.pairings}
\leavevmode
\begin{enumerate}
\item[\textup{(i)}] Let~$m=4$. If we sum over all positions with~$z_1=0$, then
\begin{equation*}
\sum_{\mathbf z}(1+|z_4|)\,\Bigl|\E[Y]-\sum\E'[Y]\Bigr|\leq\Lambda\eps^4
\quad\mbox{and}\quad
\sum_{(\mathbf z,\mathbf z')}\Bigl|\cov[Y,Y']-\sum\E'[YY']\Bigr|\leq\Lambda\eps^4\,.
\end{equation*}
The first inner sum is over the pairings~$ABAB$, $ABBA$ and~$AABB$, and the second over all pairings except~$AA|BB$. If a bond carries a dot, there is an additional factor~$K^{-2}$.

\item[\textup{(ii)}] The operator~$\mathsf M^{(2)}$ vanishes on constants and commutes with the translations in~$\Z^2$ and the inversion. The derivatives in~$p$ of~$\mathsf M^{(2)}_p$ and~$\dot{\mathsf M}^{(2)}_p$ are at most~$\Lambda\eps^2$ and~$\Lambda\eps^2K^{-2}$.
\end{enumerate}
\end{lemma}

\begin{proof}
If there are two clusters of two elements, then~$\E=\E'$ for the partition into clusters, and~$\E'=0$ for the two others, because there the elements of a pair are independent and centered. For~$AA|BB$ we have~$\E'[YY']=\E[Y]\E[Y']$, which is subtracted in the covariance. If a cluster has one element, all these expectations vanish. If there is only one cluster, we estimate each expectation as in Lemma~\ref{l.FL.clusters}, where only absolute values were used. This proves~(i). In~$\mathsf M^{(2)}$ only the chains with~$|z_1-z_2|_\infty\leq\ell$ remain, and~(ii) follows from Lemma~\ref{l.FL.mean}~(i) and the symmetry of the law.
\end{proof}

\subsection{The coupling and the diffusivity}
\label{ss.FL.coupling}

We begin with the modified strength. Let
\begin{equation*}
Z_0=\sum_{z\in\Z^2}\E\biggl[\int_{\R^2}\mathsf D_0'x_1\int_{\R^2}\mathsf D_z'x_1\biggr]
\end{equation*}
be the sum of the covariances of the integrals of the corrections, which does not depend on~$K$. The next proposition is the computation of Subsection~\ref{ss.pairings} for the modified operators. To leading order~$\widetilde Z$ is equal to~$Z_0$, and for large~$K$ its derivative in~$\log K$ is~$-Z_0^2/(4\pi\sigma^2)$.

\begin{proposition}[Coupling]
\label{p.FL.coupling}
We have~$|Z_0|\leq\Lambda\eps^2$,
\begin{equation*}
\bigl|\widetilde Z-Z_0\bigr|\leq\Lambda\bigl(\eps^3+\eps^4K\bigr)+g^3
\qquad\mbox{and}\qquad
\Bigl|\dot{\widetilde Z}+\frac{Z_0^2}{4\pi\sigma^2}\Bigr|\leq\Lambda\bigl(\eps^3K^{-2}+\eps^4K^{-1}+\eps^5K\bigr)+g^3\,.
\end{equation*}
\end{proposition}

\begin{proof}
The covariance is a sum over pairs of chains with~$m$ corrections in total. The main part~$Z_0$ comes from~$m=2$. For~$m=4$ the four pairings with two long bonds have the weights~$2$, $-1$, $-1$ and~$-1$, whose sum gives the coefficient of the flow. All other terms are errors.

\smallskip

\emph{Step 1.} We write~$\widetilde Z$ as a sum over chains. The function~$\overline{\mathsf D}x_1$ is periodic, because~$\overline{\mathsf D}$ vanishes on constants. It is odd and at most~$\Lambda\eps$. Let~$\hat x_1=x_1+\gamma\,\overline{\mathsf R}\,\overline{\mathsf D}x_1$. By Lemma~\ref{l.FL.mean}~(iii) the function~$\hat x_1-x_1$ is also odd, periodic and at most~$\Lambda\eps$, and its derivative~$K\partial_K$ is at most~$\Lambda\eps K^{-2}$. We insert~\eqref{e.FL.series} and~$\mathsf D=\overline{\mathsf D}+\mathsf D'$ in~\eqref{e.FL.W}, and collect the terms with the same number of corrections:
\begin{equation*}
\widetilde W_1=-\theta\,\overline{\mathsf R}\,\overline{\mathsf D}x_1-\theta\,\overline{\mathsf R}\sum_{z\in\Z^2}f_z\,,
\qquad
f_z=\sum_{m\geq1}\gamma^{m-1}\sum_{\mathbf z\in(\Z^2)^m,\,z_1=z}\mathcal C_{\mathbf z}[\hat x_1]\,.
\end{equation*}
The first term is not random, and~$f_z$ is a source at~$z$. Since the family of the fields~$\theta\,\overline{\mathsf R}f_z$ is stationary, the sum over the translates unfolds the integral over~$[0,1)^2$ in~\eqref{e.FL.modified}, and by Lemma~\ref{l.FL.mean}~(iv)
\begin{equation*}
\widetilde Z=\sum_{z\in\Z^2}\cov\bigl[\langle\Psi_0,f_0\rangle,\langle\Psi_0,f_z\rangle\bigr]=\sum_{m\geq2}Z^{(m)}\,.
\end{equation*}
Here~$Z^{(m)}$ is the part with~$m$ corrections in total. The bound~\eqref{e.FL.kappa} also holds for the norm of the source~$\mathcal C_{\mathbf z}[h]$, and the proof of Lemma~\ref{l.FL.clusters}~(iii) shows that all sums and integrals converge absolutely.

\smallskip

\emph{Step 2.} We bound the terms with~$m\neq4$. The derivative~$K\partial_K$ falls on a power of~$\gamma$, on~$\Psi_0$, on~$\hat x_1$ or on a bond. The number of clusters is at most~$\nf m2$, so that by Lemma~\ref{l.FL.clusters}~(i) and since~$\eps K\leq1$,
\begin{equation*}
\bigl|Z^{(m)}\bigr|+\bigl|\dot Z^{(m)}\bigr|\leq\Lambda\eps^mK^{\lfloor\nf m2\rfloor-1}\leq\Lambda\eps^5K
\qquad\mbox{for}\ 5\leq m<40\,.
\end{equation*}
There are at most~$m$ ways to distribute~$m$ corrections over two chains, and the derivative of a term is a sum of at most~$2m$ terms. By Lemma~\ref{l.FL.clusters}~(iii) the terms with~$m\geq40$ contribute at most
\begin{equation}
\label{e.FL.tail}
\sum_{m\geq40}2m^2\,(\Lambda\eps K)^m\leq\sum_{m\geq40}2m^2g^{\nf m8}\leq Cg^5\leq g^4\,.
\end{equation}

If~$m\leq3$, there is only one cluster, so that~$|Z^{(3)}|\leq\Lambda\eps^3$ and~$|\dot Z^{(3)}|\leq\Lambda\eps^3K^{-2}$. If we replace~$\Psi_0$ by~$1$ and~$\hat x_1$ by~$x_1$ in~$Z^{(2)}$, we obtain~$Z_0$. By Step~1 and Lemma~\ref{l.FL.fibers}~(iii) the errors in~$Z^{(2)}$ and~$\dot Z^{(2)}$ satisfy the same bounds. Lemma~\ref{l.FL.clusters}~(i) also gives~$|Z_0|\leq\Lambda\eps^2$ and~$|Z^{(4)}|\leq\Lambda\eps^4K$. This proves the first two estimates. It remains to compute~$\dot Z^{(4)}$.

\smallskip

\emph{Step 3.} We show that, up to an error of at most~$\Lambda\eps^4K^{-1}$, only the four pairings in Figure~\ref{f.pairings} contribute to~$\dot Z^{(4)}$, and only through the derivatives of their bonds. The derivatives of~$\gamma$, $\Psi_0$ and~$\hat x_1$ contribute at most~$\Lambda\eps^4K\cdot K^{-2}$. By Lemma~\ref{l.FL.pairings}~(i) it remains to consider~$A|ABB$ and~$A|BBA$ and their mirror images, in which the pair~$B$ enters through the operator~$\mathsf M^{(2)}$.

In~$A|ABB$ the bond between the pairs acts on~$\mathsf M^{(2)}\hat x_1$, which is odd and periodic. In~$A|BBA$ this bond acts on a source, and the result is paired with the functional~$\langle\Psi_0,\mathsf M^{(2)}\,\cdot\,\rangle$, which vanishes on constants. In both cases Lemma~\ref{l.FL.mean}~(iii) bounds the bond, summed over the positions of~$B$, by~$\Lambda$ and its derivative by~$\Lambda K^{-2}$. The derivative of~$\mathsf M^{(2)}$ has the same additional factor. The two corrections~$A$ have distance at most~$\ell$. So these pairings contribute at most~$\Lambda\eps^4K^{-2}$ to~$\dot Z^{(4)}$.

\smallskip

\emph{Step 4.} We show that a long bond is a derivative of~$G=(\theta-\sigma\Delta)^{-1}$, up to a small error. We use the same letter for the kernel of~$G$, and note that~$(1-\gamma\mathsf H)^{-1}=1+\gamma G$. The kernel of~$\dot G=2\theta G^2$ satisfies
\begin{equation}
\label{e.FL.Gdot}
\nabla\dot G(x)=-\frac\theta\sigma\,x\,G(x)\,,
\end{equation}
because both sides decay and~$\theta-\sigma\Delta$ maps them to the same function~$2\theta\nabla G$. Together with the bounds for the kernel~$G$ this gives, for~$|x|\geq1$ and~$1\leq j\leq3$,
\begin{equation}
\label{e.FL.green}
|\nabla^jG(x)|\leq C|x|^{-j}e^{-c|x|/K}
\qquad\mbox{and}\qquad
|\nabla^j\dot G(x)|\leq\Lambda K^{-2}|x|^{2-j}e^{-c|x|/K}\,.
\end{equation}

Every bond in the four pairings joins a correction~$A$ and a correction~$B$. Let~$x$ be the position of the~$A$ relative to the~$B$ at the ends of the first bond. By Lemma~\ref{l.FL.mean}~(i) the configurations with~$|x|\leq10\ell$ contribute at most~$\Lambda\eps^4K^{-2}$ to~$\dot Z^{(4)}$.

Let~$|x|>10\ell$. We consider a bond which leads from a correction~$A$ at the point~$z$ to a correction~$B$ at the point~$z'$, and a source~$u$ at~$z'$ with norm at most one. Then, for~$y\in U_z$,
\begin{equation}
\label{e.FL.bond}
\overline{\mathsf R}u(y)=\mbox{constant}+\gamma\,\partial_jG(x)\,(y-z)_j\int u+v(y)\,,
\end{equation}
with summation over~$j$, and with an error~$v$ which satisfies
\begin{equation*}
|v|_z\leq\Lambda\,\frac{\eps|x|+1}{|x|^2}\Bigl(1+\frac{|x|}K\Bigr)^{-50}
\qquad\mbox{and}\qquad
|\dot v|_z\leq\Lambda\,\frac{\eps|x|+1}{K^2}\Bigl(1+\frac{|x|}K\Bigr)^{-50}\,.
\end{equation*}
Indeed, by Lemma~\ref{l.FL.mean}~(ii) we may replace~$\overline{\mathsf R}$ by~$1+\gamma G$. Since~$u=0$ on~$U_z$ and~$|z-z'-x|\leq4\ell$, \eqref{e.FL.bond} follows from~\eqref{e.FL.green} by Taylor's formula. For a bond from~$B$ to~$A$ the same holds with~$-x$.

We insert~\eqref{e.FL.bond} for both bonds, and replace~$\Psi_0$ by~$1$ and~$\hat x_1$ by~$x_1$. The bonds and their derivatives are of order~$|x|^{-1}$ and~$K^{-2}|x|$, up to logarithms. So the error in~$\dot Z^{(4)}$ is at most
\begin{equation*}
\Lambda\eps^4\sum_{x\in\Z^2}K^{-2}\Bigl(\eps+\frac1{1+|x|}\Bigr)\Bigl(1+\frac{|x|}K\Bigr)^{-50}
\leq\Lambda\bigl(\eps^5+\eps^4K^{-1}\bigr)\,.
\end{equation*}

\smallskip

\emph{Step 5.} We show that~$\dot Z^{(4)}=-Z_0^2/(4\pi\sigma^2)$, up to an error of at most~$\Lambda(\eps^4K^{-1}+\eps^5)$, which proves the last estimate. By stationarity and the symmetries of the square, the sum over~$z'$ of~$\E[\int\mathsf D_z'x_i\int\mathsf D_{z'}'x_j]$ is~$Z_0\,\delta_{ij}$. By~\eqref{e.FL.bond}, a correction at~$z$ followed by a bond gives~$\gamma\,\partial_jG\int\mathsf D_z'x_j$, and the last one of a chain gives~$\int\mathsf D_z'x_1$. The powers of~$\gamma$, from the bonds and from Step~1, give~$\gamma^4$.

In~$AB|AB$ both bonds lead from~$A$ to~$B$, and the sum over the pairs gives~$|\nabla G(x)|^2$. In the three others, a correction followed by a bond is paired with the last one of a chain. So both derivatives are in the direction~$1$, while the bonds lead in opposite directions. The sum is
\begin{equation*}
\gamma^4Z_0^2\Bigl(|\nabla G(x)|^2+3\,\partial_1G(x)\,\partial_1G(-x)\Bigr)
=\gamma^4Z_0^2\Bigl(\bigl(\partial_2G(x)\bigr)^2-2\bigl(\partial_1G(x)\bigr)^2\Bigr)\,.
\end{equation*}
The sums over~$x$ of~$(\partial_1G)^2$ and~$(\partial_2G)^2$ are equal. We may replace~$\gamma$ by one, since~$1-\gamma^4$ and its derivative are at most~$CK^{-2}$.

It remains to compare the sum of~$2\,\partial_1G\,\partial_1\dot G$ over~$|x|>10\ell$ with~$1/(4\pi\sigma^2)$. By~\eqref{e.FL.green}, for~$|x|\geq1$ the gradient of this function is at most~$\Lambda K^{-2}|x|^{-1}e^{-c|x|/K}$, and by~\eqref{e.FL.Gdot} its integral over~$|x|\leq10\ell$ is at most~$\Lambda K^{-2}$. So the sum differs by at most~$\Lambda K^{-1}$ from the integral over~$\R^2$, which we compute as in~\eqref{e.integral}. Since~$G$ is a function of~$|x|/K$, the derivative~$K\partial_K$ of~$|\nabla G|^2$ is~$-\nabla\cdot(x|\nabla G|^2)$ for~$x\neq0$. Moreover~$x\cdot\nabla G\to-(2\pi\sigma)^{-1}$ as~$x\to0$. By symmetry and the divergence theorem outside a small disk,
\begin{equation*}
\int_{\R^2}2\,\partial_1G\,\partial_1\dot G
=\frac12\,\lim_{a\to0}\,a\int_{\partial B_a}|\nabla G|^2
=\lim_{|x|\to0}\pi\,\bigl(x\cdot\nabla G(x)\bigr)^2
=\frac1{4\pi\sigma^2}\,.
\qedhere
\end{equation*}
\end{proof}

The modified diffusivity is close to~$\sigma$, and by the cancellation described in Subsection~\ref{ss.structure} its derivative has no term of order~$\eps^2$ without a factor~$K^{-2}$. For Proposition~\ref{p.limit} we also need the terms of order~$\eps^4$. If~$K$ is close to~$g^{-\nf13}$, they are smaller than the contribution of two neighboring corrections, which is of order~$\eps^2K^{-2}$. But up to a smaller error this contribution is a combination of~$K^{-2}$ and~$K^{-2}\log K$, with coefficients which do not depend on~$K$. We remove it by a combination of three lengths, which we shall use for functions of~$K$ and of~$r$. For a function~$f$ on an interval of positive numbers let
\begin{equation}
\label{e.FL.three}
\mathcal Df(t)=f(t)-\frac12\,f\Bigl(\frac t2\Bigr)+\frac1{16}\,f\Bigl(\frac t4\Bigr)\,.
\end{equation}
The functions~$t^{-2}$ and~$t^{-2}\log t$ satisfy~$\mathcal Df=0$, and for constants~$\mathcal Df=\nf9{16}\,f$.

\begin{proposition}[Diffusivity]
\label{p.FL.diffusivity}
We have
\begin{equation}
\label{e.FL.diffusivity}
|\widetilde{\a}-\sigma|\leq\Lambda\eps
\qquad\mbox{and}\qquad
\bigl|\dot{\widetilde{\a}}\bigr|\leq\Lambda\bigl(\eps^2K^{-2}+\eps^4\bigr)\,.
\end{equation}
If~$K\geq4$, then
\begin{equation}
\label{e.FL.diffusivity.three}
\Bigl|\mathcal D\dot{\widetilde{\a}}(K)+\frac9{16}\,\frac{Z_0^2}{8\pi^2\sigma^3}\Bigr|
\leq\Lambda\bigl(\eps^2K^{-4}+\eps^3K^{-2}+\eps^4K^{-1}+\eps^5K\bigr)\,.
\end{equation}
\end{proposition}

The next lemma concerns the bond between two neighboring corrections, without the operator~$\overline{\mathsf D}$ and with a factor~$\gamma$.

\begin{lemma}[Short bonds]
\label{l.FL.short}
Let~$\mathsf B$ be the derivative~$K\partial_K$ of~$\gamma\,(1-\gamma\mathsf H)^{-1}$, let~$K\geq4$, and let~$u$ be a source at~$z'$ with norm at most one. If~$|z-z'|_\infty\leq\ell$, then~$|\mathcal D\mathsf Bu|_z\leq\Lambda K^{-4}$.
\end{lemma}

\begin{proof}
If~$K\leq20\ell$, then~$K^{-4}\geq\Lambda^{-1}$, and the claim follows from the bounds of Lemma~\ref{l.FL.mean}~(i), which hold also without~$\overline{\mathsf D}$. So let~$K>20\ell$.

As in the proof of Proposition~\ref{p.FL.coupling} let~$G=(\theta-\sigma\Delta)^{-1}$, so that~$\gamma\,(1-\gamma\mathsf H)^{-1}=\gamma+\gamma^2G$. The derivative of~$\gamma$ is~$2K^{-2}$, and~$\mathcal D$ removes it. The kernel of~$G$ is~$(2\pi\sigma)^{-1}\mathrm K_0(|x|/(\sqrt\sigma K))$ with the modified Bessel function~$\mathrm K_0$, and there are entire functions~$a_0$ and~$a_1$ with~$a_1(0)=-1$ and~$\mathrm K_0(\tau)=a_0(\tau^2)+a_1(\tau^2)\log\tau$.

We expand~$a_0$ and~$a_1$ to first order, and insert~$\gamma^2=1-2K^{-2}+K^{-4}$. For~$0<|x|\leq5\ell$, also with~$\nf K2$ or~$\nf K4$ in place of~$K$, this gives
\begin{equation*}
\gamma^2G(x)=\alpha(K)-\frac1{2\pi\sigma}\log|x|+K^{-2}\bigl(h_0(x)+h_1(x)\log K\bigr)+q_K(x)\,,
\end{equation*}
where~$h_0$ and~$h_1$ do not depend on~$K$, and~$|\nabla\dot q_K(x)|\leq\Lambda K^{-4}|x|^{-1}$. We take the derivative~$K\partial_K$ and apply~$\mathcal D$. Then the second and the third term vanish. The first one gives a kernel which is constant in~$x$, and hence a constant function. Since the points of~$U_z$ have distance at most~$5\ell$ from the support of~$u$, the last term gives a function whose gradient is at most~$\Lambda K^{-4}$ in~$L^2(U_z)$. This proves the lemma.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{p.FL.diffusivity}]
We express~$\widetilde{\a}$ by the second derivative at~$p=0$ of a function whose expansion consists of single chains. Two corrections are neighbors, and we use Lemma~\ref{l.FL.short}. With four corrections, $ABAB$ gives the main term. In~$ABBA$ the main term vanishes by symmetry, and the singular part of~$AABB$ contains the square of a function which vanishes to second order at~$p=0$. With five and six corrections the second reason, or a cycle of bonds, gives a factor~$K^{-1}$ which Lemma~\ref{l.FL.clusters} does not contain.

\smallskip

\emph{Step 1.} We write~$\widetilde{\a}$ as a sum over chains. If an operator~$\mathsf A$ commutes with the translations in~$\Z^2$, then the integral of~$(\mathsf A|\cdot-x|^2)(x)$ over~$[0,1)^2$ is~$-\Delta_p\langle\mathsf A_p1\rangle$ at~$p=0$. We apply this to~$\E[\widetilde{\sfP}_\theta]$. We have~$\gamma\widetilde{\sfP}_\theta=\theta(\widetilde{\mathsf R}-1)$, and by~\eqref{e.FL.series} and~$\E[\mathsf D']=0$,
\begin{equation*}
\E\bigl[\widetilde{\mathsf R}\bigr]=\overline{\mathsf R}+\sum_{m\geq2}\gamma^m\,\overline{\mathsf R}\,\mathsf M^{(m)}\,\overline{\mathsf R}\,.
\end{equation*}
By Lemma~\ref{l.FL.fibers} we have~$\overline{\mathsf R}_p1=\Theta(p)^{-1}\Phi_p$ and~$\langle\overline{\mathsf R}_pf\rangle=\Theta(p)^{-1}\langle\Psi_p,f\rangle$. Let~$M^{(m)}(p)=\langle\Psi_p,\mathsf M^{(m)}_p\Phi_p\rangle$, and let~$M$ be the sum of~$\gamma^{m-1}M^{(m)}$ over~$m\geq2$. Then
\begin{equation}
\label{e.FL.chainsum}
\begin{aligned}
\widetilde{\a}&=-\frac{\theta^2}{4\gamma}\,\Delta\Bigl(\frac1\Theta+\frac{\gamma M}{\Theta^2}\Bigr)(0)
\\
&=\sigma+\frac14\,\Delta\vartheta(0)+\sum_{m\geq2}\widetilde{\a}^{(m)}\,,
\qquad
\widetilde{\a}^{(m)}=-\frac{\gamma^{m-1}}4\,\Delta M^{(m)}(0)\,.
\end{aligned}
\end{equation}
This holds for~$K>1$, and by continuity the second line is equal to~$\widetilde{\a}$ also for~$K=1$. For the second equality we used that~$\Theta$ and~$M$ are even, that~$\Theta(0)=\theta$ and~$\Delta\Theta(0)=\gamma(4\sigma+\Delta\vartheta(0))$ by~\eqref{e.FL.fiber}, and that~$M(0)=0$, since~$\Phi_0=1$ and the operators~$\mathsf M^{(m)}$ vanish on constants.

By stationarity, and since~$\mathsf D'_{z_m}$ is linear,
\begin{equation}
\label{e.FL.phases}
M^{(m)}(p)=\sum_{\mathbf z\in(\Z^2)^m,\,z_1=0}e^{ip\cdot z_m}\,\E\Bigl[\Bigl\langle\Psi_p,e^{-ip\cdot x}\,\mathcal C_{\mathbf z}\bigl[e^{ip\cdot(x-z_m)}\Phi_p\bigr]\Bigr\rangle\Bigr]\,.
\end{equation}
At~$p=0$ the function in the inner brackets is~$1$, and the last correction vanishes on it. So in~$\Delta M^{(m)}(0)$ one derivative falls on this function, and the other gives at most a factor~$\Lambda(1+|z_m|)$. Thus~$\widetilde{\a}^{(m)}$ and~$\dot{\widetilde{\a}}{}^{(m)}$ are bounded by the sum in Lemma~\ref{l.FL.clusters}~(ii). As in~\eqref{e.FL.tail}, the terms with~$m\geq40$ are at most~$g^4$. If~$7\leq m<40$, there are at most~$\nf m2$ clusters, and since~$\eps K\leq1$ the bound is~$\Lambda\eps^5K$.

\smallskip

\emph{Step 2.} We treat~$\vartheta$ and the chains with~$m\leq3$. By Lemma~\ref{l.FL.fibers}~(i), $\vartheta$ contributes at most~$\Lambda\eps$ to~$\widetilde{\a}-\sigma$ and~$\Lambda\eps^2K^{-2}$ to~$\dot{\widetilde{\a}}$.

The function~$\vartheta$ depends on~$K$ only through~$\gamma\langle\overline{\mathsf D}_p\mathsf G_p\overline{\mathsf D}_p1\rangle$. Here~$\mathsf G_p$ is the inverse, on functions of mean zero, of an operator which is affine in~$\theta$, and it is bounded uniformly up to~$\theta=0$. By Taylor's formula in~$\theta=K^{-2}$, $\Delta\dot\vartheta(0)$ is a multiple of~$K^{-2}$ up to an error of at most~$\Lambda\eps^2K^{-4}$. Therefore~$|\mathcal D\,\Delta\dot\vartheta(0)|\leq\Lambda\eps^2K^{-4}$.

If~$m\leq3$, there is one cluster, so that~$|\widetilde{\a}^{(m)}|\leq\Lambda\eps^m$ and~$|\dot{\widetilde{\a}}{}^{(m)}|\leq\Lambda\eps^mK^{-2}$. For~$m=2$ we replace~$\Phi_p$ and~$\Psi_p$ by~$1$ and~$\overline{\mathsf R}$ by~$(1-\gamma\mathsf H)^{-1}$. By Lemma~\ref{l.FL.fibers}~(iii) and Lemma~\ref{l.FL.mean}~(ii) this changes the derivative by at most~$\Lambda\eps^3K^{-2}$. Then~$K$ enters only through the operator~$\gamma\,(1-\gamma\mathsf H)^{-1}$ in a short bond, and by Lemma~\ref{l.FL.short}
\begin{equation*}
\bigl|\mathcal D\dot{\widetilde{\a}}{}^{(2)}\bigr|\leq\Lambda\bigl(\eps^2K^{-4}+\eps^3K^{-2}\bigr)\,.
\end{equation*}

\smallskip

\emph{Step 3.} We show that~$|\widetilde{\a}^{(m)}|+|\dot{\widetilde{\a}}{}^{(m)}|\leq\Lambda\eps^5K$ for~$m\in\{5,6\}$, and that for~$m=4$ only~$ABAB$ and~$ABBA$ contribute, up to an error of at most~$\Lambda\eps^4$ in~$\widetilde{\a}^{(4)}$ and~$\Lambda\eps^4K^{-2}$ in its derivative.

Let~$m\in\{4,5,6\}$ and let~$n$ be the integer part of~$\nf m2$. We divide the corrections of a chain into~$n$ blocks with at least two elements, that is, into pairs and at most one triple. As before, let~$\E'$ be the expectation for which the blocks are independent, while the joint law in each block is unchanged. As in the proof of Lemma~\ref{l.FL.pairings}~(i), $\E[Y]$ is equal to the sum of~$\E'[Y]$ over all divisions unless there are at most~$n-1$ clusters. By the proof of Lemma~\ref{l.FL.clusters}~(ii) the difference contributes at most~$\Lambda\eps^m$ if~$n=2$, with a factor~$K^{-2}$ in the derivative, and at most~$\Lambda\eps^6K^2\leq\Lambda\eps^5K$ if~$n=3$.

First let every block consist of consecutive corrections, as in~$AABB$. The sum over the positions then gives products like~$\langle\Psi_p,\mathsf M^{(2)}_p\overline{\mathsf R}_p\mathsf M^{(3)}_p\Phi_p\rangle$. For the same reasons as~$\mathsf M^{(2)}$, the operator~$\mathsf M^{(3)}$ satisfies Lemma~\ref{l.FL.pairings}~(ii), with~$\eps^3$ in place of~$\eps^2$. We insert~\eqref{e.FL.fiber} for each~$\overline{\mathsf R}_p$. The term which contains only the operators~$\mathsf G_p$ contributes at most~$\Lambda\eps^m$, with a factor~$K^{-2}$ in the derivative. The other terms are products of at least two factors like
\begin{equation*}
\bigl\langle\Psi_p,\mathsf M^{(2)}_p\Phi_p\bigr\rangle
\qquad\mbox{or}\qquad
\bigl\langle\Psi_p,\mathsf M^{(2)}_p\mathsf G_p\mathsf M^{(3)}_p\Phi_p\bigr\rangle\,,
\end{equation*}
divided by a power of~$\Theta(p)$. Each factor is smooth and even, and it vanishes at~$p=0$, since~$\Phi_0=1$ and the operators~$\mathsf M^{(j)}$ vanish on constants. So the product vanishes to the fourth order there, for every~$K$. Since~$\Theta(0)=\theta>0$, the second derivatives at~$p=0$ of these terms and of their derivatives~$K\partial_K$ are zero.

Now let~$m\in\{5,6\}$, and suppose that the corrections of some block are not consecutive. We contract every block to a point. Then at least~$n$ bonds join the~$n$ points, so that they contain a cycle. In Lemma~\ref{l.FL.clusters} we have bounded all bonds outside a spanning tree by one. If we keep one more bond of the cycle, then by the Cauchy--Schwarz inequality one of the sums over the positions is at most~$\sum_x\varpi(x)^2\leq\Lambda$ in place of~$\sum_x\varpi(x)\leq CK$. The factor~$1+|z_m|$ is at most~$\Lambda K$, if we lower the exponent~$48$ in~$\varpi$ by one. So the contribution is at most~$\Lambda\eps^mK^{n-1}\leq\Lambda\eps^5K$, also if a bond carries a dot.

\smallskip

\emph{Step 4.} We bound~$ABAB$ and~$ABBA$, and prove~\eqref{e.FL.diffusivity}. Let~$x$ be the position of the~$A$ relative to the~$B$ at the ends of the first bond. In~$ABAB$ three bonds join~$A$ and~$B$, and in~$ABBA$ two, with~$|z_4-z_1|_\infty\leq\ell$. By~\eqref{e.FL.kappa}, whether or not a bond carries a dot, they contribute at most
\begin{equation*}
\Lambda\eps^4\sum_{x\in\Z^2}(1+|x|)\,\varpi(x)^3\leq\Lambda\eps^4
\qquad\mbox{and}\qquad
\Lambda\eps^4\sum_{x\in\Z^2}\varpi(x)^2\leq\Lambda\eps^4\,.
\end{equation*}
Since~$\eps^5K\leq\eps^4$, this and the previous steps give~\eqref{e.FL.diffusivity}.

\smallskip

\emph{Step 5.} We compute~$\dot{\widetilde{\a}}{}^{(4)}$ up to an error of at most~$\Lambda(\eps^4K^{-1}+\eps^5)$. The derivatives of~$\gamma$, $\Phi_p$, $\Psi_p$ and of the short bond in~$ABBA$ contribute at most~$\Lambda\eps^4K^{-2}$, and by Lemma~\ref{l.FL.mean}~(i) so do the configurations with~$|x|\leq10\ell$.

If~$|x|>10\ell$, we insert~\eqref{e.FL.bond} for each bond between~$A$ and~$B$, and replace~$\Phi_p$ and~$\Psi_p$ by~$1$. The bonds and their derivatives are of order~$|x|^{-1}$ and~$K^{-2}|x|$, up to logarithms, and the errors are smaller by a factor~$\eps+|x|^{-1}$. In~$ABAB$ there are three such bonds and a factor of order~$|x|$ from~$z_4$, and in~$ABBA$ there are two such bonds. In both cases the error in the derivative is at most
\begin{equation*}
\Lambda\eps^4\sum_{x\in\Z^2}K^{-2}\Bigl(\eps+\frac1{1+|x|}\Bigr)\Bigl(1+\frac{|x|}K\Bigr)^{-48}
\leq\Lambda\bigl(\eps^5+\eps^4K^{-1}\bigr)\,.
\end{equation*}
After these replacements the pair~$B$ enters~$ABBA$ only through the numbers~$\langle\mathsf M^{(2)}x_j\rangle$. They are zero, since~$\mathsf M^{(2)}x_j$ is periodic and odd.

In~$ABAB$ one derivative in~\eqref{e.FL.phases} falls on the inner brackets and gives~$ix_j$, up to a constant. The other one falls on~$e^{ip\cdot z_4}$ and gives~$i(z_4)_j$, where we may replace~$z_4$ by~$-x$. Otherwise a factor~$|x|$ is lost, and the contribution is part of the error above.

By~\eqref{e.FL.bond} a correction at~$z$ followed by a bond gives~$\gamma\,\partial_kG\int\mathsf D_z'x_k$, and the last one gives~$\int\mathsf D_z'x_j$. As in Step~5 of the proof of Proposition~\ref{p.FL.coupling}, the sum over the positions in a pair gives~$Z_0$ and makes the indices of its two factors equal. The first and the third bond lead from~$A$ to~$B$ and the second from~$B$ to~$A$. So the main part of~$\widetilde{\a}^{(4)}$ is
\begin{equation*}
\frac{\gamma^6Z_0^2}2\sum_{|x|>10\ell}\sum_{j,k}(-x_j)\,\partial_kG(x)\,\partial_jG(-x)\,\partial_kG(x)
=\gamma^6Z_0^2\sum_{|x|>10\ell}V(x)
\end{equation*}
with~$V(x)=\nf12\,|\nabla G(x)|^2\,x\cdot\nabla G(x)$. We may replace~$\gamma$ by one, since~$1-\gamma^6$ and its derivative are at most~$CK^{-2}$.

It remains to compute the sum of~$\dot V$. By~\eqref{e.FL.green}, for~$|x|\geq1$ the gradient of~$\dot V$ is at most~$\Lambda K^{-2}|x|^{-1}e^{-c|x|/K}$, and by~\eqref{e.FL.Gdot} the integral of~$|\dot V|$ over~$|x|\leq10\ell$ is at most~$\Lambda K^{-2}$. So the sum differs by at most~$\Lambda K^{-1}$ from the integral over~$\R^2$.

As in Step~5 of the proof of Proposition~\ref{p.FL.coupling}, $\dot V=-\nabla\cdot(xV)$ for~$x\neq0$, and by the divergence theorem
\begin{equation*}
\int_{\R^2}\dot V=\lim_{a\to0}\,a\int_{\partial B_a}V
=\lim_{|x|\to0}\pi\,\bigl(x\cdot\nabla G(x)\bigr)^3
=-\frac1{8\pi^2\sigma^3}\,.
\end{equation*}
Hence~$\dot{\widetilde{\a}}{}^{(4)}=-Z_0^2/(8\pi^2\sigma^3)+O(\Lambda(\eps^4K^{-1}+\eps^5))$. We apply~$\mathcal D$ to the derivative of~\eqref{e.FL.chainsum}, and use Steps~1 to~3 for the other terms. This proves~\eqref{e.FL.diffusivity.three}.
\end{proof}

\subsection{Comparison with the diffusion}
\label{ss.FL.comparison}

It remains to show that the replacement of~$\sfP$ by~$\widetilde{\sfP}$ changes the strength, the diffusivity and their derivatives by at most~$g^3$.

\begin{proposition}[Comparison]
\label{p.FL.comparison}
For~$1\leq K\leq3g^{-\nf13}$ and~$r=Ks$,
\begin{equation*}
\bigl|\eta^2Q_r-\widetilde Z\bigr|+\bigl|\ahom_r-\widetilde{\a}\bigr|
+\Bigl|r\frac{d}{dr}\bigl(\eta^2Q_r\bigr)-\dot{\widetilde Z}\Bigr|+\Bigl|r\frac{d\ahom_r}{dr}-\dot{\widetilde{\a}}\Bigr|\leq g^3\,.
\end{equation*}
\end{proposition}

\begin{proof}
We apply~$\sfP_\theta$ and~$\widetilde{\sfP}_\theta$ to the same polynomial. Where all cells are good, both results satisfy the same equation up to an error of order~$e^{-c\ell}$, and we invert this equation by Lemma~\ref{l.FL.series}. For the derivatives we interpolate with a rough bound for the second derivatives.

For~$N\in\{x_1,x_2,|x|^2\}$ let~$u=\sfP_\theta N$ and~$\tilde u=\widetilde{\sfP}_\theta N$. Let~$\cu_z$ be the cell with center~$z\in\Z^2$. The main step is the following estimate:
\begin{equation}
\label{e.FL.close}
\E\bigl[\|u-\tilde u\|_{L^2(\cu_0)}^2\bigr]^{\nf12}\leq g^{20}\,.
\end{equation}
Any exponent above~$14$ would suffice, since Step~5 loses a factor~$g^{-4}$ twice and takes a square root.

\smallskip

\emph{Step 1.} We bound~$u$ and~$\tilde u$. By~\eqref{e.FL.anchor}, Lemma~\ref{l.FL.displacement} applies. Integration over the distance gives, for every unit square~$\cu$, $n\geq1$ and an exponential time~$T$ with mean~$K^2$ or, for Step~4, $2K^2$,
\begin{equation}
\label{e.FL.moments}
\E\Bigl[\,\sup_{x\in\cu}\bfE^x\Bigl[\max_{0\leq t\leq T}|X_t-x|^n\Bigr]\Bigr]\leq C(n)\,K^{2n}\,.
\end{equation}
On the other hand, $\|N\|_{\mathcal Y_2}\leq CK^2$ and~$\|\widetilde{\sfP}_\theta\|_{\mathcal Y_2\to\mathcal Y_2}\leq\Lambda$ by~\eqref{e.FL.series}. Thus, for every~$z\in\Z^2$,
\begin{equation}
\label{e.FL.apriori}
\E\Bigl[\|u\|_{L^2(\cu_z)}^4+\|\tilde u\|_{L^2(\cu_z)}^4\Bigr]^{\nf14}\leq\Lambda\bigl(K^4+|z|^2\bigr)\,.
\end{equation}

Let~$\mathcal G$ be the event that all cells~$\cu_z$ in~$(-4g^{-1},4g^{-1})^2$ are~$\eps$-good. Its complement has probability at most~$g^{P-4}$ by~\eqref{e.FL.anchor}. We write~$\|\cdot\|_{\mathcal G}$ for the norm of~$L^2(\P;H^{\nf9{10}}(\R^2))$ after multiplication by~$\indc_{\mathcal G}$.

On~$\mathcal G$ we apply Proposition~\ref{p.TK.interior} to the equation~$(\theta+\cL)u=\theta N$ in the squares~$3\cu_z$. We multiply it by~$\rho$ and rewrite~$\rho u$ and~$\rho N$ as in the proof of Lemma~\ref{l.FL.decay}. It then has the form~\eqref{e.TK.equation} with a field~$\mathbf g$ whose norm is at most~$C\theta(1+|z|^2)$, and therefore
\begin{equation}
\label{e.FL.regular}
\|\omega_zu\|_{\mathcal G}\leq\Lambda\bigl(K^4+|z|^2\bigr)
\qquad\mbox{if}\ |z|_\infty\leq4g^{-1}-2\,.
\end{equation}

\smallskip

\emph{Step 2.} We show that on~$\mathcal G$ there are sources~$f_z$ at~$z$ such that in~$(-3g^{-1}+2,3g^{-1}-2)^2$
\begin{equation}
\label{e.FL.difference}
(1-\gamma\widetilde{\sfP})u=\theta\widetilde{\sfP}N+\sum_zf_z
\qquad\mbox{and}\qquad
\|f_z\|_{\mathcal G}\leq\Lambda e^{-c\ell}\bigl(K^4+|z|^2\bigr)\,.
\end{equation}
The function~$h=\theta N+\gamma u$ satisfies~$(1+\cL)u=h$, and we compare~$u$ with~$\widetilde{\sfP}h$. Let~$|z|_\infty\leq3g^{-1}$ and~$U=U_z$. We subtract the same constant from~$u$ and~$h$, so that~$\fint_Uh=0$. On~$\mathcal G$ the inequality~\eqref{e.FL.local} holds, and by the definition of~$\mathsf D_z$
\begin{equation*}
\omega_zu=\omega_z\,\mathsf Hh+\mathsf D_zh+\omega_z(w-\bar w)
\qquad\mbox{with}\qquad
w=u-\sfP^Uh
\quad\mbox{and}\quad
\bar w=\mathsf Hh-\mathsf H^Uh\,.
\end{equation*}
In~$U$ we have~$(1+\cL)w=0$ and~$(1-\sigma\Delta)\bar w=0$. We bound~$w$ and~$\bar w$ in~$L^2(U)$ by~\eqref{e.FL.apriori}, \eqref{e.FL.regular}, Lemma~\ref{l.FL.patch} and the exponential decay of the kernel of~$\mathsf H$. Lemma~\ref{l.FL.decay} then gives the estimate for~$f_z=\omega_z(w-\bar w)$. The sum over~$z$ is the equation~$u=\widetilde{\sfP}h+\sum_zf_z$.

\smallskip

\emph{Step 3.} We prove~\eqref{e.FL.close}. Let~$\varphi$ be a smooth function with~$\varphi=1$ in~$(-g^{-1},g^{-1})^2$ and support in~$(-2g^{-1},2g^{-1})^2$. Then~$\varphi u-\tilde u=\widetilde{\mathsf R}f$ with~$f=(1-\gamma\widetilde{\sfP})(\varphi u)-\theta\widetilde{\sfP}N$, since~$\tilde u=\theta\,\widetilde{\mathsf R}\,\widetilde{\sfP}N$. We show
\begin{equation*}
\|\omega_zf\|_{\mathcal G}\leq
\begin{cases}
\Lambda e^{-c\ell}\bigl(K^4+|z|^2\bigr)\,, & |z|_\infty\leq\nf12\,g^{-1}\,,\\
\Lambda|z|^2\,, & |z|_\infty>\nf12\,g^{-1}\,.
\end{cases}
\end{equation*}
If~$|z|_\infty\leq\nf12\,g^{-1}$, then~$\varphi=1$ on the squares of all corrections which contribute to~$f$ on the support of~$\omega_z$. There, by~\eqref{e.FL.difference}, $f-\sum_yf_y=\gamma\mathsf H((1-\varphi)u)$, which is exponentially small in~$g^{-1}$.

Let~$|z|_\infty>\nf12\,g^{-1}$. By~\eqref{e.FL.regular} and since~$K^4\leq Cg^{-2}$, we have~$\|\omega_y\varphi u\|_{\mathcal G}\leq\Lambda g^{-2}$, and~$\omega_y\varphi u=0$ if~$|y|_\infty\geq2g^{-1}+1$. The operator~$\mathsf H$ is bounded in this norm and its kernel decays exponentially, while~$\mathsf D_y$ is bounded and involves only the values in~$U_y$. So the same bound holds for~$\omega_z\mathsf H(\varphi u)$ and~$\omega_z\mathsf D(\varphi u)$. Finally~$\theta\widetilde{\sfP}N$ is at most~$\Lambda$ in~$\mathcal Y_2$, which gives~$\Lambda|z|^2$.

The bound for~$\widetilde{\mathsf R}$ in~$\mathcal Y_{40}$ now shows that the contribution of~$\mathcal G$ to the left side of~\eqref{e.FL.close} is at most
\begin{equation*}
\Lambda K^2\sum_{z\in\Z^2}\Bigl(1+\frac{|z|}K\Bigr)^{-40}\|\omega_zf\|_{\mathcal G}
\leq\Lambda K^2\Bigl(K^6e^{-c\ell}+g^{-4}(2gK)^{40}\Bigr)\,.
\end{equation*}
Since~$K\leq3g^{-\nf13}$ and~$e^{-c\ell}\leq g^{30}$, both terms are at most~$\Lambda g^{22}$. For large~$P$ the complement of~$\mathcal G$ contributes at most~$\Lambda K^4g^{\nf{(P-4)}4}\leq g^{21}$, by~\eqref{e.FL.apriori} and H\"older's inequality.

\smallskip

\emph{Step 4.} We show that the fields~$W_i$ and~$\widetilde W_i$ and their derivatives~$K\partial_K$ are bounded and local. Let~$\|\cdot\|$ be the norm of~$L^2(\P;L^2(\cu_0))$, and let~$d\geq\nf18\,g^{-2}$. We construct fields~$W_i^{(d)}$ and~$\widetilde W_i^{(d)}$ on~$\cu_0$, which are determined by the drift in~$(-2d,2d)^2$, such that
\begin{equation}
\label{e.FL.far}
\|W_i\|+\|\widetilde W_i\|\leq\Lambda
\qquad\mbox{and}\qquad
\bigl\|W_i-W_i^{(d)}\bigr\|+\bigl\|\widetilde W_i-\widetilde W_i^{(d)}\bigr\|\leq\Lambda K^2\Bigl(\frac Kd\Bigr)^{40}\,,
\end{equation}
also for their first two derivatives~$K\partial_K$. In the other cells the fields are defined by translation.

We have~$W_i(y)=-\theta\bfE^y[(X_T-y)_i]$, where~$T$ has mean~$K^2$. Let~$W_i^{(d)}(y)$ be the same expectation, on the event that~$X$ does not leave~$y+(-d,d)^2$ before~$T$. The density~$\theta e^{-\theta t}$ of~$T$ and its first two derivatives~$K\partial_K$ are at most~$C\theta e^{-\nf{\theta t}2}$. So the bounds for~$W_i$ and its derivatives follow from~\eqref{e.FL.moments}, and those for the difference from Lemma~\ref{l.FL.displacement} and the Cauchy--Schwarz inequality, since~$\theta d\geq g^{-1}$.

Since~$\dot{\widetilde{\mathsf R}}=2\theta\,\widetilde{\mathsf R}\,\widetilde{\sfP}\,\widetilde{\mathsf R}$, by~\eqref{e.FL.series} the operator~$\theta\widetilde{\mathsf R}$ and its first two derivatives are at most~$\Lambda$ on~$\mathcal Y_n$. With~\eqref{e.FL.W} this bounds~$\widetilde W_i$ and its derivatives.

We now set~$\mathsf D_z=0$ for~$|z|>d$, without a change of the mean~$\overline{\mathsf D}$, and denote by~$\mathsf D^{(d)}$, $\widetilde{\mathsf R}^{(d)}$ and~$\widetilde W_i^{(d)}$ the resulting operators and fields. In~\eqref{e.FL.series} this replaces~$\mathsf D_z'$ by~$-\E[\mathsf D_z]$ for~$|z|>d$. Since~$\E[\mathsf D_z]$ satisfies the same bounds as~$\mathsf D_z'$, those for~$\theta\widetilde{\mathsf R}^{(d)}$ are the same as for~$\theta\widetilde{\mathsf R}$. By~\eqref{e.FL.W},
\begin{equation*}
\widetilde W_i-\widetilde W_i^{(d)}
=-\theta\,\widetilde{\mathsf R}^{(d)}\bigl(\mathsf D-\mathsf D^{(d)}\bigr)\bigl(x_i+\gamma\widetilde{\mathsf R}\,\mathsf Dx_i\bigr)\,.
\end{equation*}
Here~$\widetilde{\mathsf R}\,\mathsf Dx_i$ and its first two derivatives~$K\partial_K$ are at most~$\Lambda K^2$ in~$\mathcal Y_0$. So~$\theta\widetilde{\mathsf R}^{(d)}$ acts on a sum of sources at points~$|z|>d$. The norm of this sum in~$\mathcal Y_{40}$ is at most~$\Lambda K^2(1+d/K)^{-40}$, and the same bound holds for its first two derivatives. This proves~\eqref{e.FL.far}.

\smallskip

\emph{Step 5.} We compare the values and the derivatives. By stationarity we may integrate over~$\cu_0$ in place of~$[0,1)^2$. We expand~$|y-x|^2$ in powers of~$x\in\cu_0$. Since~$\sfP_\theta1=\widetilde{\sfP}_\theta1=1$, \eqref{e.FL.close} gives
\begin{equation*}
|\ahom_r-\widetilde{\a}|\leq g^{19}
\qquad\mbox{and}\qquad
\bigl\|W_i-\widetilde W_i\bigr\|\leq g^{20}\,.
\end{equation*}
By stationarity the second bound holds in every cell. So the parts~$|z|\leq g^{-2}$ of the integrals of the two covariances differ by at most~$\Lambda g^{-4}g^{20}$. If~$|z|=8d\geq g^{-2}$, then the fields~$W_i^{(d)}$ and~$\widetilde W_i^{(d)}$ in~$\cu_0$ are independent of those in the cells which meet~${\cu_0+z}$. By~\eqref{e.FL.far} the parts~$|z|\geq g^{-2}$ are therefore at most the integral of~$\Lambda K^2(8K/|z|)^{40}$ over this set, which is smaller than~$g^{20}$. Hence~$|\eta^2Q_r-\widetilde Z|$ and~$|\ahom_r-\widetilde{\a}|$ are at most~$g^{15}$.

We claim that the second derivatives~$(K\partial_K)^2$ of these four numbers are at most~$\Lambda g^{-4}$. For~$\eta^2Q_r$ and~$\widetilde Z$ we split the integral of the covariance at~$|z|=g^{-2}$ as before, and use the bounds of Step~4 for the derivatives of the fields.

For~$\ahom_r$ the two derivatives fall on the factor~$\nf\theta4$ in~\eqref{e.FL.observables} and on the density of~$T$, and the result is at most~$C\theta K^4$ by~\eqref{e.FL.moments}. The operator~$\theta\widetilde{\sfP}_\theta$ and its first two derivatives~$K\partial_K$ are at most~$\Lambda$ on~$\mathcal Y_2$, so that the second derivative of~$\widetilde{\a}$ is at most~$\Lambda K^2$.

By~\eqref{e.FL.observables} the derivative of~$\eta^2Q_r$ and~$\ahom_r$ with respect to~$\log r$ is the derivative~$K\partial_K$ at fixed~$s$. Let~$F$ be~$\eta^2Q_r-\widetilde Z$ or~$\ahom_r-\widetilde{\a}$. Since the interval for~$\log K$ has length at least one,
\begin{equation*}
\sup|\dot F|\leq C\sup|F|+C\bigl(\sup|F|\,\sup|\ddot F|\bigr)^{\nf12}\leq Cg^5\,.
\qedhere
\end{equation*}
\end{proof}

\subsection{Proofs of Propositions~\ref{p.flow} and~\ref{p.displacement}}
\label{ss.FL.proofs}

\begin{proof}[Proof of Proposition~\ref{p.flow}]
We compute the derivatives at~$r$ from the corrections at~$s$, if~$s\geq2$, and integrate them. For smaller~$r$ we compare the values at~$r$ and at the length one. The hypothesis~$\ahom_s\in[\nf12,2]$ is obtained by continuity.

Since~$r\partial_r\sfP_r=2(\sfP_r^2-\sfP_r)$, and the covariances of~$\sfP_r\b$ and~$\sfP_r^2\b$ decay exponentially as in~\eqref{e.BC.decay}, $\ahom_r$ and~$Q_r$ are continuously differentiable in~$r$.

Let~$r_*$ be the largest length in~$[1,g_R^{-\nf14}R]$ with~$|\ahom_r-1|\leq\nf14$ for~$1\leq r\leq r_*$, which exists by Step~1. Since~$s\leq r_0$, the previous subsections apply for~$r_0\leq r_*$, and we prove the proposition there. The second bound in~\eqref{e.flow.diffusivity} then gives~$|\ahom_r-1|\leq\nf18$ for small~$\eta$, and by continuity~$r_*=g_R^{-\nf14}R$.

\smallskip

\emph{Step 1.} At the length one we show that
\begin{equation*}
|\ahom_1-1|\leq C\eta^2
\qquad\mbox{and}\qquad
\bigl|\eta^2Q_1-4\pi g_0\bigr|\leq C\eta^3\,.
\end{equation*}
The first is part of Lemma~\ref{l.BC.series}. For the second let~$W=(1+\cL)^{-1}(\eta\b)$ in the original units. Then
\begin{equation*}
W=(1-\Delta)^{-1}\bigl(\eta\b-\eta\b\cdot\nabla W\bigr)
\qquad\mbox{and}\qquad
|\nabla W|\leq C\eta\,.
\end{equation*}
The kernel of~$(1-\Delta)^{-1}$ has integral one and does not change the integral of a covariance. So~$\eta^2Q_1\,\Id$ is the integral of the covariance of~$\eta\b-\eta\b\cdot\nabla W$, to which the first term alone contributes~$\eta^2Q\,\Id=4\pi g_0\,\Id$. If the drift is changed outside~$x+(-d,d)^2$, then~$\nabla W(x)$ changes by at most~$C\eta e^{-cd}$, because the equation for~$\nabla W$ is a contraction also in the supremum norm with the weight~$e^{-c|\cdot-x|}$. By~\textup{(P2)} the covariances which contain the second term therefore decay exponentially, and they have the factor~$\eta^3$ or~$\eta^4$.

\smallskip

\emph{Step 2.} Let~$r<2g_r^{-\nf13}$ and~$g=g_r$. We show that
\begin{equation}
\label{e.FL.short}
\bigl|\eta^2Q_r-\eta^2Q_1\bigr|\leq g^{\nf75}
\qquad\mbox{and}\qquad
|\ahom_r-\ahom_1|\leq g^{\nf9{10}}\,.
\end{equation}
In Subsection~\ref{ss.FL.expansion} we take~$r_0=r$. Then~$s=1$, and we let~$K$ vary from~$1$ to~$r$. By Propositions~\ref{p.FL.comparison} and~\ref{p.FL.coupling}, at both ends with the same number~$Z_0$, the first difference is at most~$\Lambda(\eps^3+\eps^4K)+4g^3$, and~$\eps^3=g^{\nf{147}{100}}$. We integrate the bound for~$\dot{\widetilde{\a}}$ in~\eqref{e.FL.diffusivity} over~$\log K$, and find that the second difference is at most~$\Lambda\eps^2+2g^3$, and~$\eps^2=g^{\nf{49}{50}}$.

Since~$g_0^{-1}=g^{-1}-\log r$ and~$\log r\leq\log(2g^{-\nf13})$, we have~$g_0\leq2g$. With Step~1 we obtain
\begin{equation}
\label{e.FL.start}
\hat g_r=g_0\bigl(1+O(g^{\nf25})\bigr)
\qquad\mbox{and}\qquad
\Bigl|\frac1{\hat g_r}-\frac1{g_r}\Bigr|\leq Cg_r^{-\nf35}+\log r\leq Cg_r^{-\nf35}\,.
\end{equation}

\smallskip

\emph{Step 3.} We prove~\eqref{e.flow.derivatives}. Let~$r\geq2g_r^{-\nf13}$ and~$g=g_r$, and let~$r_0=r$. Now~$s\geq2$, and at~$r=Ks$ we have~$g^{-\nf13}\leq K\leq\nf32\,g^{-\nf13}$. Propositions~\ref{p.FL.comparison}, \ref{p.FL.coupling} and~\ref{p.FL.diffusivity} give, with~$\eps=g^{\nf{49}{100}}$,
\begin{align*}
\Bigl|r\frac{d}{dr}\bigl(\eta^2Q_r\bigr)+\frac{Z_0^2}{4\pi\sigma^2}\Bigr|
&\leq\Lambda\bigl(\eps^3g^{\nf23}+\eps^4g^{\nf13}+\eps^5g^{-\nf13}\bigr)+2g^3
\leq\Lambda g^{\nf{127}{60}}\,,
\\
\Bigl|r\frac{d\ahom_r}{dr}\Bigr|
&\leq\Lambda\bigl(\eps^2g^{\nf23}+\eps^4\bigr)+g^3
\leq\Lambda g^{\nf{247}{150}}\,.
\end{align*}
The second line proves the bound for~$\ahom_r$, since~$\nf{247}{150}>\nf85$. Moreover
\begin{equation*}
|Z_0|\leq\Lambda g^{\nf{98}{100}}\,,\qquad
\bigl|\eta^2Q_r-Z_0\bigr|\leq\Lambda g^{\nf{147}{100}}
\qquad\mbox{and}\qquad
|\ahom_r-\sigma|\leq\Lambda g^{\nf{49}{100}}\,.
\end{equation*}
In the first line we may therefore replace~$Z_0$ by~$\eta^2Q_r$ and~$\sigma$ by~$\ahom_r$, with an error of at most~$\Lambda g^{\nf{245}{100}}$. Since~$\hat g_r=\eta^2Q_r/(4\pi\ahom_r^2)$ and~$\nf{127}{60}>\nf{21}{10}$, we obtain the bound for~$\hat g_r$:
\begin{equation*}
r\frac{d\hat g_r}{dr}
=\frac1{4\pi\ahom_r^2}\,r\frac{d}{dr}\bigl(\eta^2Q_r\bigr)-\frac{2\hat g_r}{\ahom_r}\,r\frac{d\ahom_r}{dr}
=-\hat g_r^2+O\bigl(\Lambda g^{\nf{127}{60}}\bigr)\,.
\end{equation*}

\smallskip

\emph{Step 4.} We prove~\eqref{e.flow.values} and~\eqref{e.flow.diffusivity}. The function~$g_r^{\nf13}r$ is increasing. Let~$r_1$ be the length at which it is equal to~$2$. Step~2 applies for~$r<r_1$, and by continuity its estimates hold also at~$r_1$. Step~3 applies for~$r\geq r_1$.

As long as~$\nf12\,g_r\leq\hat g_r\leq2g_r$, by Step~3 the derivative of~$1/\hat g_r$ with respect to~$\log r$ differs from one by at most~$4g_r^{\nf1{10}}$. The derivative of~$1/g_r$ is equal to one. For~$r\leq r_1$ the estimate~\eqref{e.flow.values} is contained in~\eqref{e.FL.start}. For~$r>r_1$ we integrate from~$r_1$ to~$r$ and use~\eqref{e.FL.start} at~$r_1$:
\begin{equation*}
\Bigl|\frac1{\hat g_r}-\frac1{g_r}\Bigr|
\leq Cg_{r_1}^{-\nf35}+4\int_{r_1}^rg_t^{\nf1{10}}\,\frac{dt}t
\leq Cg_r^{-\nf9{10}}\,.
\end{equation*}
For small~$\eta$ the right side is at most~$\nf14\,g_r^{-1}$, and by continuity the condition on~$\hat g_r$ holds for all~$r$. This proves~\eqref{e.flow.values}. For the first bound in~\eqref{e.flow.diffusivity} let~$1\leq t\leq r$. If~$t\geq r_1$, then
\begin{equation*}
|\ahom_r-\ahom_t|\leq\int_t^rg_{t'}^{\nf85}\,\frac{dt'}{t'}\leq\frac53\,g_t^{\nf35}\,.
\end{equation*}
If~$r\leq r_1$, we use~\eqref{e.FL.short} for both lengths, and in the remaining case we add the two bounds at~$r_1$. The second bound in~\eqref{e.flow.diffusivity} is the first one with~$t=1$, together with~$|\ahom_1-1|\leq C\eta^2$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{p.displacement}]
Let first~$r\leq R$. By Proposition~\ref{p.flow} we have~$\ahom_r\in[\nf12,2]$. By~$\cS(R)$ at the length~$r$, every square of side~$r$ is~$\delta_0$-good at the length~$r$ with probability at least~$1-2g_r^P\geq1-\delta_0$, if~$\eta$ is small, depending on~$P$ and~$C_*$. We apply Lemma~\ref{l.FL.displacement} with~$s=r$, $\theta=1$ and~$d=n$.

If~$R<r\leq2R$, we apply it with~$s=R$, $\theta=(R/r)^2\geq\nf14$ and~$d=n$. In units of~$R$ the time~$T_r$ has mean~$\theta^{-1}$ and the distance~$nr$ is at least~$n$. Nine unit squares cover a square of side~$r$.
\end{proof}

\subsection{Proof of Proposition~\ref{p.limit}}
\label{ss.FL.limit}

\begin{proof}
Now~$\cS(R)$ holds for every~$R$, so that Proposition~\ref{p.flow} and the previous subsections apply at every length. Since~$\ahom_r$ hardly changes between~$\nf r4$ and~$r$, it suffices to integrate~\eqref{e.FL.diffusivity.three}. This gives~\eqref{e.limit} for~$r\geq4r_1$, where~$r_1=2g_{r_1}^{-\nf13}$ as in the proof of Proposition~\ref{p.flow}. For smaller~$r$ we use the expansion with~$s=1$, and for the smallest a perturbation of the Laplacian.

\smallskip

\emph{Step 1.} We show that for~$r\geq r_1$
\begin{equation}
\label{e.FL.limit.three}
\Bigl|\mathcal D\Bigl(r\frac{d\ahom_r}{dr}\Bigr)+\frac98\,\ahom\,g_r^2\Bigr|\leq Cg_r^{\nf{21}{10}}\,.
\end{equation}
Let~$g=g_r$ and~$r_0=r$. As in Step~3 of the proof of Proposition~\ref{p.flow}, $s\geq2$ and~$r=Ks$ with~$g^{-\nf13}\leq K\leq\nf32\,g^{-\nf13}$. The lengths~$\nf r2$ and~$\nf r4$ belong to the same~$s$ and to the ratios~$\nf K2$ and~$\nf K4$, which are at least one. By Proposition~\ref{p.FL.comparison} and~\eqref{e.FL.diffusivity.three}, with~$\mathcal D$ from~\eqref{e.FL.three},
\begin{equation*}
\Bigl|\mathcal D\Bigl(r\frac{d\ahom_r}{dr}\Bigr)+\frac9{16}\,\frac{Z_0^2}{8\pi^2\sigma^3}\Bigr|
\leq\Lambda\bigl(\eps^2g^{\nf43}+\eps^3g^{\nf23}+\eps^4g^{\nf13}+\eps^5g^{-\nf13}\bigr)+2g^3
\leq\Lambda g^{\nf{127}{60}}\,.
\end{equation*}
As in the same step we may replace~$Z_0$ by~$\eta^2Q_r$ and~$\sigma$ by~$\ahom_r$. This replaces~$Z_0^2/(8\pi^2\sigma^3)$ by~$2\ahom_r\hat g_r^2$, which by~\eqref{e.flow.values} and~\eqref{e.flow.diffusivity} is equal to~$2\ahom g_r^2$ up to an error of at most~$Cg_r^{\nf{21}{10}}$.

\smallskip

\emph{Step 2.} We prove~\eqref{e.limit} for~$r\geq4r_1$. As~$r\to\infty$, the function~$\mathcal D\ahom_r$ converges to~$\nf9{16}\,\ahom$. We divide~\eqref{e.FL.limit.three} by~$r$ and integrate from~$r$ to infinity. By~\eqref{e.ahom.formal},
\begin{equation*}
\Bigl|\frac9{16}\,\ahom-\mathcal D\ahom_r+\frac98\,\ahom\,g_r\Bigr|\leq C\int_r^\infty g_t^{\nf{21}{10}}\,\frac{dt}t\leq Cg_r^{\nf{11}{10}}\,.
\end{equation*}
By~\eqref{e.flow.derivatives} the numbers~$\ahom_{r/2}$ and~$\ahom_{r/4}$ differ from~$\ahom_r$ by at most~$Cg_r^{\nf85}$. So we may replace~$\mathcal D\ahom_r$ by~$\nf9{16}\,\ahom_r$. This proves~\eqref{e.limit}.

\smallskip

\emph{Step 3.} We prove~\eqref{e.limit} for~$L\leq r\leq4r_1$, where~$L=g_0^{-\nf1{16}}$. This includes every~$r\geq g_r^{-\nf1{16}}$ below~$4r_1$, since~$g_r\leq g_0$. If~$\eta$ is small, then~$r_1\leq3g_0^{-\nf13}$ and~$g_0\leq2g_r$.

By~\eqref{e.flow.derivatives} the diffusivity changes by at most~$Cg_0^{\nf85}$ between~$r_1$ and~$4r_1$. Between~$L$ and~$r_1$ we use the expansion with~$r_0=1$, for which~$s=1$, $g=g_0$ and~$K=r$. By Proposition~\ref{p.FL.comparison} and~\eqref{e.FL.diffusivity} the diffusivity changes there by at most
\begin{equation*}
\int_L^{r_1}\Bigl(\Lambda\bigl(g_0^{\nf{49}{50}}t^{-2}+g_0^{\nf{49}{25}}\bigr)+g_0^3\Bigr)\,\frac{dt}t
\leq\Lambda\bigl(g_0^{\nf{49}{50}}L^{-2}+g_0^{\nf{49}{25}}\bigr)\leq g_0^{\nf{11}{10}}\,,
\end{equation*}
because~$\nf{49}{50}+\nf18>\nf{11}{10}$. Moreover~$g_r$ and~$g_{4r_1}$ differ by at most~$g_0^2\log(4r_1)\leq g_0^{\nf32}$. So~\eqref{e.limit} at~$4r_1$ implies~\eqref{e.limit} for these~$r$.

\smallskip

\emph{Step 4.} For~$1\leq r\leq L$ we show that
\begin{equation*}
|\ahom_r-1|\leq C\bigl(\eta^2+(\eta r)^3\bigr)\leq Cg_0\,.
\end{equation*}
With~\eqref{e.limit} at~$L$ this gives~$|\ahom_r-\ahom|\leq Cg_0\leq Cg_r$, and the proposition is proved.

We use the notation of the proof of Lemma~\ref{l.BC.series}. There we have seen that~$\ahom_r-1$ is~$\nf12$ times the average over~$x$ of~$\E[\bfE^x[h(X_T)]]$, where~$h=\beta\cdot\nabla(G*f)$ and~$|h(y)|\leq C(\eta r)^2(1+|y-x|)$. The same argument, with~$h$ in place of~$f$, gives
\begin{equation*}
\bigl|\bfE^x[h(X_T)]-(G*h)(x)\bigr|\leq C(\eta r)^3\,.
\end{equation*}
Let~$S(z)$ be the average over~$y$ of the matrix~$\E[\b(y)\otimes\b(y+z)]$. In~$(G*h)(x)$ let~$x+w$ be the point at which~$h$ is evaluated, and~$x+w+z$ the point at which~$f$ is evaluated, so that~$f$ contains the factor~$w+z$. Since~$G$ is even, the contribution of~$w$ vanishes, and since its integral is one, the average over~$x$ of~$\E[(G*h)(x)]$ is
\begin{equation*}
(\eta r)^2\sum_{i,j}\int_{\R^2}\partial_iG(-z)\,z_j\,S_{ij}(rz)\,dz\,.
\end{equation*}
It suffices to show that the integral is at most~$Cr^{-2}$ in absolute value.

We write~$S$ as the sum of the averaged covariance and the average of~$\E[\b(y)]\otimes\E[\b(y+z)]$. By~\textup{(P2)} the first vanishes if~$r|z|\geq1$, and~$|z||\nabla G(z)|\leq C$ by~\eqref{e.BC.G}. The second is a Fourier series with the frequencies~$k\in2\pi\Z^2\setminus\{0\}$, because the mean of~$\E[\b]$ is zero, and its coefficients are absolutely summable. The Fourier transform of~$z_j\,\partial_iG(-z)$ is at most~$C(1+|\xi|^2)^{-1}$, and here~$|\xi|=r|k|\geq r$.
\end{proof}

\subsection{The variance of the displacement}
\label{ss.FL.variance}

The running diffusivity is defined by the annealed second moment of the displacement. It contains the square of the mean displacement in a given drift, which we now compute. The result is not used elsewhere.

\begin{proposition}[Mean displacement and variance]
\label{p.variance}
Assume that~$\cS(R)$ holds for every~$R\geq1$. If~$r\geq g_r^{-\nf1{16}}$, then
\begin{equation}
\label{e.mean.square}
\biggl|\E\biggl[\int_{[0,1)^2}\bigl|\bfE^x[X_{T_r}]-x\bigr|^2\,dx\biggr]-2\ahom\,g_r\,r^2\biggr|\leq Cg_r^{\nf{11}{10}}r^2
\end{equation}
and
\begin{equation}
\label{e.variance}
\biggl|\E\biggl[\int_{[0,1)^2}\bfE^x\Bigl[\bigl|X_{T_r}-\bfE^x[X_{T_r}]\bigr|^2\Bigr]\,dx\biggr]-4r^2\,\ahom\Bigl(1+\frac32\,g_r\Bigr)\biggr|\leq Cg_r^{\nf{11}{10}}r^2\,.
\end{equation}
\end{proposition}

\begin{proof}
The second estimate follows from the first one, from~\eqref{e.running} and from~\eqref{e.limit}, since
\begin{equation*}
4r^2\bigl(\ahom+2\ahom\,g_r\bigr)-2\ahom\,g_r\,r^2=4r^2\,\ahom\Bigl(1+\frac32\,g_r\Bigr)\,.
\end{equation*}
For the first one we use the notation of Subsections~\ref{ss.FL.expansion} to~\ref{ss.FL.comparison}. In units of~$s$ the mean displacement has the components~$\sfP_\theta x_i-x_i=-K^2W_i$. Let~$\|\cdot\|$ be the norm of~$L^2(\P;L^2(\cu_0))$. Since~$s$ is an integer, by stationarity and isotropy the expectation in~\eqref{e.mean.square} is equal to~$2r^2K^2\|W_1\|^2$. We show that
\begin{equation}
\label{e.FL.meansquare}
\bigl|K^2\|W_1\|^2-\ahom_r\,\hat g_r\bigr|\leq\Lambda\bigl(\eps^2K^{-2}+\eps^3+\eps^4K\bigr)+g^2\,.
\end{equation}
The covariance is a sum over pairs of chains, as in the proof of Proposition~\ref{p.FL.coupling}. There only the integrals of the fields entered. Here we need the integral of the product of two fields~$\overline{\mathsf R}u$, and the crux is that it is close to a multiple of the product of the integrals of the sources.

By~\eqref{e.FL.far} and Step~5 of the proof of Proposition~\ref{p.FL.comparison}, $\|\widetilde W_1\|\leq\Lambda$ and~$\|W_1-\widetilde W_1\|\leq g^{20}$. We may therefore replace~$W_1$ by~$\widetilde W_1$. By Step~1 of the proof of Proposition~\ref{p.FL.coupling},
\begin{equation*}
\widetilde W_1=-\theta\,\overline{\mathsf R}\,\overline{\mathsf D}x_1-\theta\,\overline{\mathsf R}\sum_{z\in\Z^2}f_z\,.
\end{equation*}

\smallskip

\emph{Step 1.} The expectation of~$\widetilde W_1$ contributes at most~$\Lambda\eps^2K^{-2}$. Indeed, $\overline{\mathsf D}x_1$ and~$\E[\sum_zf_z]=\sum_{m\geq2}\gamma^{m-1}\mathsf M^{(m)}\hat x_1$ are periodic and odd. The first is at most~$\Lambda\eps$ in~$\mathfrak h$, and so is the second, by the proof of Lemma~\ref{l.FL.clusters}~(ii) and~(iii), since a chain with~$m$ corrections has at most~$\nf m2$ clusters and~$\eps K\leq1$. By Lemma~\ref{l.FL.mean}~(iii) the norm of~$\E[\widetilde W_1]$ is at most~$\Lambda\theta\eps$, and~$K^2\theta^2=K^{-2}$.

\smallskip

\emph{Step 2.} For two sources~$u$ and~$u'$ let
\begin{equation*}
\mathsf B(u,u')=\int_{\R^2}\overline{\mathsf R}u\,\overline{\mathsf R}u'\,.
\end{equation*}
We show that~$|\mathsf B(u,u')|\leq\Lambda K^2$ if the norms of~$u$ and~$u'$ are at most one, and that
\begin{equation}
\label{e.FL.product}
\biggl|\mathsf B(u,u')-\frac{K^2}{4\pi\sigma}\int_{\R^2}u\int_{\R^2}u'\biggr|\leq\Lambda\bigl(\eps K^2+1\bigr)
\end{equation}
if moreover the distance of their points is at most~$\ell$. By the Cauchy--Schwarz inequality the first bound follows from the second one with~$u=u'$.

We may assume that~$u$ is a source at~$0$. Let~$\hat u_p$ and~$\hat u_p'$ be the periodic functions in Step~1 of the proof of Lemma~\ref{l.FL.mean}. They and their derivatives in~$p$ are at most~$\Lambda$. By Plancherel's identity, $\mathsf B(u,u')$ is the integral over~$[-\pi,\pi]^2$ of~$\langle\overline{\mathsf R}_p\hat u_p\,\overline{\overline{\mathsf R}_p\hat u'_p}\rangle$ with respect to~$dp/(2\pi)^2$. For~$|p|\geq\nf12$ the integrand is at most~$\Lambda$. For~$|p|\leq\nf12$ we insert~\eqref{e.FL.fiber}. Since~$\langle\mathsf G_pf\rangle=0$ and~$|\Phi_p-1|\leq\Lambda|p|$, the integrand is
\begin{equation*}
\frac{N(p)}{\Theta(p)^2}+O\Bigl(\Lambda+\frac{\Lambda|p|}{\Theta(p)}\Bigr)
\qquad\mbox{with}\qquad
N(p)=\langle\Psi_p,\hat u_p\rangle\,\overline{\langle\Psi_p,\hat u'_p\rangle}\,\bigl\langle|\Phi_p|^2\bigr\rangle\,.
\end{equation*}
By Lemma~\ref{l.FL.fibers} the function~$N$ is smooth with derivatives at most~$\Lambda$, and~$N(0)$ differs from~$\int u\int u'$ by at most~$\Lambda\eps$. The linear part of~$N$ does not contribute to the integral, because~$\Theta$ is even. Since~$\Theta\geq c(\theta+|p|^2)$ and
\begin{equation*}
\int_{|p|\leq\nf12}\frac{dp}{(\theta+|p|^2)^2}\leq CK^2\,,\qquad
\int_{|p|\leq\nf12}\frac{|p|^2\,dp}{(\theta+|p|^2)^2}\leq\Lambda\,,
\end{equation*}
we may replace~$N(p)$ by~$\int u\int u'$, up to an error of at most~$\Lambda(\eps K^2+1)$. By~\eqref{e.FL.fiber} and~$|\vartheta(p)|\leq\Lambda\eps|p|^2$,
\begin{equation*}
\bigl|\Theta(p)-\theta-\sigma|p|^2\bigr|\leq\Lambda\,|p|^2\bigl(\eps+\theta+|p|^2\bigr)\,.
\end{equation*}
So we may also replace~$\Theta(p)$ by~$\theta+\sigma|p|^2$, with an error of the same size, and then integrate over~$\R^2$. This proves~\eqref{e.FL.product}, because
\begin{equation*}
\int_{\R^2}\frac1{(\theta+\sigma|p|^2)^2}\,\frac{dp}{(2\pi)^2}=\frac1{4\pi\sigma\theta}=\frac{K^2}{4\pi\sigma}\,.
\end{equation*}

\smallskip

\emph{Step 3.} We sum over the chains. The sum over the translates unfolds the integral over~$\cu_0$, so that
\begin{equation*}
K^2\,\bigl\|\widetilde W_1-\E[\widetilde W_1]\bigr\|^2=K^{-2}\sum_{z\in\Z^2}\Bigl(\E\bigl[\mathsf B(f_0,f_z)\bigr]-\mathsf B\bigl(\E[f_0],\E[f_z]\bigr)\Bigr)\,.
\end{equation*}
We insert the chains. In the proof of Lemma~\ref{l.FL.clusters} we have used only that the product~$YY'$ is linear in each correction and at most the product of the bounds~\eqref{e.FL.kappa}. By Step~2 the numbers~$\mathsf B(\mathcal C_{\mathbf z}[\hat x_1],\mathcal C_{\mathbf z'}[\hat x_1])$ have the same properties, with an additional factor~$\Lambda K^2$ in the bound. Since~$\mathsf B$ is bilinear, the difference above also vanishes if no cluster contains elements of both chains. So parts~(i) and~(iii) of the lemma hold for them with this factor. As in Step~2 of the proof of Proposition~\ref{p.FL.coupling}, the terms with three or more corrections contribute at most~$\Lambda(\eps^3+\eps^4K)+g^3$ to the right side.

There remain two corrections, at points with distance at most~$\ell$. If we replace~$\hat x_1$ by~$x_1$, the error is at most~$\Lambda\eps^3$. By~\eqref{e.FL.product} the sum is then
\begin{equation*}
K^{-2}\sum_{z\in\Z^2}\E\bigl[\mathsf B(\mathsf D_0'x_1,\mathsf D_z'x_1)\bigr]
=\frac{Z_0}{4\pi\sigma}+O\bigl(\Lambda\eps^2(\eps+K^{-2})\bigr)\,.
\end{equation*}
By Propositions~\ref{p.FL.coupling} and~\ref{p.FL.comparison} we may replace~$Z_0$ by~$\eta^2Q_r$, with an error of at most~$\Lambda(\eps^3+\eps^4K)+2g^3$. By Proposition~\ref{p.FL.diffusivity} and since~$\eta^2Q_r\leq\Lambda\eps^2$, we may replace~$\sigma$ by~$\ahom_r$, with an error of at most~$\Lambda\eps^3$. This proves~\eqref{e.FL.meansquare}, because~$\eta^2Q_r=4\pi\ahom_r^2\,\hat g_r$.

\smallskip

\emph{Step 4.} We choose the lengths. Let~$r_1$ be as in the proof of Proposition~\ref{p.flow}. If~$r\geq r_1$, we take~$r_0=r$. Then~$g=g_r$ and~$g^{-\nf13}\leq K\leq\nf32\,g^{-\nf13}$, and the right side of~\eqref{e.FL.meansquare} is at most
\begin{equation*}
\Lambda\bigl(g^{\nf{49}{50}+\nf23}+g^{\nf{147}{100}}+g^{\nf{49}{25}-\nf13}\bigr)+g^2\leq g_r^{\nf{11}{10}}\,.
\end{equation*}
If~$g_r^{-\nf1{16}}\leq r<r_1$, we take~$r_0=1$. Then~$s=1$, $g=g_0\leq2g_r$ and~$K=r\leq3g_0^{-\nf13}$, as in Step~3 of the proof of Proposition~\ref{p.limit}. Since~$K^{-2}\leq g_r^{\nf18}$ and~$\nf{49}{50}+\nf18>\nf{11}{10}$, the right side is at most~$Cg_r^{\nf{11}{10}}$ in this case too. Finally, $\hat g_r$ differs from~$g_r$ by at most~$Cg_r^{\nf{11}{10}}$ by~\eqref{e.flow.values}, and~$\ahom_r$ from~$\ahom$ by at most~$Cg_r$ by Proposition~\ref{p.limit}.
\end{proof}
\section{Solutions in good squares}
\label{s.harnack}

We prove Propositions~\ref{p.dirichlet} and~\ref{p.harnack}, and estimates for the exit from a disk. From Harnack's inequality we deduce three properties of positive solutions of~$\cL^*w=0$. In a much smaller square~$w$ is almost a multiple of the density. If the flux through circles vanishes, then the averages of~$w$ over annuli change little from one scale to the next, and the ratio of two such solutions is almost constant far from the boundary. Section~\ref{s.density} rests on these properties, and Section~\ref{s.moments} uses the exit from a disk.

\subsection{Good squares}
\label{ss.EX.good}

In this section the constants~$c$, $C$ and~$\delta_0$ are positive and universal, unless a dependence is written. We call a square~$\delta$-good, without naming a length, if it is~$\delta$-good at some length.

Let~$\cu$ be a square with center~$0$ and side~$S$ which is~$\delta$-good at the length~$r$. We take~$S$ as the unit of length and use the notation of Section~\ref{s.elliptic}, with~$\sigma=\ahom_r$. Thus~$\cu$ is the unit square, $\rho=\rho_r(S\,\cdot)$, $\a=\a_r(S\,\cdot)$ and~$\ee=S\ee_r(S\,\cdot)$, and the identities~\eqref{e.TK.gauge} hold with~$\omega=(r/S)^2\leq1$.

Besides these identities we use two bounds. The squares~$\cu'$ in Definition~\ref{d.good} are disjoint and cover~$\cu$. Since~$r\leq S$, Lemma~\ref{l.TK.squares} gives
\begin{equation}
\label{e.EX.subsquares}
\cE(V;\a_r,\ahom_r)\leq C\delta\,\Bigl(\frac S\ell\Bigr)^{\nf1{96}}
\qquad\mbox{for every square}\ V\subseteq\cu\ \mbox{with side}\ \ell\,.
\end{equation}
The bound for the residual in the same definition gives, since~$\omega\leq1$,
\begin{equation}
\label{e.EX.small}
(1+\omega)\,\|\ee\|_{\underline C^{\nf18}(\cu)}\leq2\delta\,.
\end{equation}

We shall cover general domains with small squares, and we need the same properties there.

\begin{lemma}[Smaller squares]
\label{l.EX.smaller}
Let~$\cu$ be~$\delta$-good at the length~$r$, and let~$V\subseteq\cu$ be a square whose side is~$t$ times that of~$\cu$. In units of the side of~$V$, the identities~\eqref{e.TK.gauge} and the bounds~\eqref{e.EX.subsquares} and~\eqref{e.EX.small} hold in~$V$ with~$C(t)\delta$ in place of~$\delta$ and~$t^{-2}\omega$ in place of~$\omega$.
\end{lemma}

\begin{proof}
The identities~\eqref{e.TK.gauge} hold in every unit of length. In~\eqref{e.EX.subsquares} the constant grows by the factor~$t^{-\nf1{96}}$. Up to a translation the new residual is~$t\ee(t\,\cdot)$. Since~$t\leq1$, we have~$(1+t^{-2}\omega)\,t\leq t^{-1}(1+\omega)$, and this gives~\eqref{e.EX.small}.
\end{proof}

The estimates for solutions below use only~\eqref{e.TK.gauge}, \eqref{e.EX.subsquares}, \eqref{e.EX.small} and~$\sigma\in[\nf12,2]$. Hence they hold in~$V$ as well, if~$\delta$ is small depending on~$t$, even if the side of~$V$ is shorter than~$r$.

The terms which contain the residual are small in dual norms. To see this, let~$U$ be a Lipschitz domain in the unit square. Since~$\nf18>\nf1{10}$, the multiplication by~$\ee$ is bounded on~$H^{\nf1{10}}(U)$, with a norm at most~$C\|\ee\|_{\underline C^{\nf18}(\cu)}$. The gradient is bounded from~$H^{\nf9{10}}(U)$ to~$H^{-\nf1{10}}(U)$, because functions in~$H^{\nf9{10}}(U)$ can be extended to the plane, and functions in~$H^{\nf1{10}}(U)$ can be extended by zero. By duality and~\eqref{e.EX.small}, every function~$f$ and every vector field~$\mathbf f$ satisfy
\begin{equation}
\label{e.EX.residual}
\|\nabla\cdot(f\ee)\|_{H^{-\nf9{10}}(U)}\leq\frac{C\delta}{1+\omega}\,\|f\|_{H^{\nf1{10}}(U)}
\qand
\|\ee\cdot\mathbf f\|_{H^{-\nf9{10}}(U)}\leq\frac{C\delta}{1+\omega}\,\|\mathbf f\|_{H^{-\nf1{10}}(U)}\,,
\end{equation}
where~$C$ depends on~$U$. The denominator compensates the factor~$\omega$ in the last identity in~\eqref{e.TK.gauge}, which is not bounded in the smaller squares of Lemma~\ref{l.EX.smaller}. The next lemma says that the density is close to one in a dual norm, however large or small its values are.

\begin{lemma}[The density in a good square]
\label{l.EX.good}
Let~$U$ be a Lipschitz domain in the unit square with center~$0$. In every~$\delta$-good square with center~$0$, in units of its side,
\begin{equation*}
\|(\rho-1)f\|_{H^{-\nf9{10}}(U)}\leq C(U)\,\delta\,\|f\|_{H^{\nf9{10}}(U)}
\qquad\mbox{for all}\ f\in H^{\nf9{10}}(U)\,.
\end{equation*}
\end{lemma}

\begin{proof}
By the last identity in~\eqref{e.TK.gauge}, $(\rho-1)f=\omega\bigl(\nabla\cdot(f\ee)-\ee\cdot\nabla f\bigr)$, and~\eqref{e.EX.residual} bounds both terms.
\end{proof}

The next lemma is the only one in this section which uses the induction statement. It proves the bounds for the probability of good squares which were stated after Definition~\ref{d.good}.

\begin{lemma}[Probability of good squares]
\label{l.EX.probability}
There is a universal constant~$C<\infty$ with the following property. Assume~$\cS(R)$, and let~$1\leq r\leq R$ and~$S\geq r$ be such that
\begin{equation*}
\delta=C\,C_*\Bigl(\frac Sr\Bigr)^{\!\nf98}(Pg_r)^{\nf12}\log g_r^{-1}\leq1\,.
\end{equation*}
Then every square with side~$S$ is~$\delta$-good at the length~$r$ with probability at least~$1-C(S/r)^2g_r^P$.
\end{lemma}

\begin{proof}
By Proposition~\ref{p.flow}, $\ahom_r\in[\nf12,2]$. By clause~(R) of Definition~\ref{d.induction} with~$q=P\log g_r^{-1}$ and by clause~(E), a given square~$\cu'$ with side~$r$ satisfies, with probability at least~$1-2g_r^P$,
\begin{equation*}
\|r\ee_r\|_{\underline C^{.99}(\cu')}+\cE_r(\cu')\leq2C_*(Pg_r)^{\nf12}\log g_r^{-1}\,.
\end{equation*}
Let~$\cu$ be a square with center~$x$ and side~$S$, and consider the squares~$\cu'$ with side~$r$ and center in~$x+(r/2)\Z^2$ which intersect~$\cu$. There are at most~$C(S/r)^2$ of them, and they include those in Definition~\ref{d.good}. With the probability in the lemma, the bound therefore holds for all of them.

To bound the residual in~$\cu$, let~$Y$ be the largest norm of~$r\ee_r$ in~$\underline C^{\nf18}(\cu')$ for these squares. For all~$y\neq y'$ in~$\cu$ we have
\begin{equation*}
S\,|\ee_r(y)|\leq\frac SrY
\qqand
S^{\nf98}\,\frac{|\ee_r(y)-\ee_r(y')|}{|y-y'|^{\nf18}}\leq C\Bigl(\frac Sr\Bigr)^{\!\nf98}Y\,.
\end{equation*}
The first bound holds because the squares~$\cu'$ cover~$\cu$. If~$|y-y'|<r/2$, then~$y$ and~$y'$ lie in a common square~$\cu'$, and the second bound follows from the definition of the norm. For points at a larger distance it follows from the first one. Since the norm in~$\underline C^{\nf18}(\cu')$ is at most twice the norm in~$\underline C^{.99}(\cu')$, this proves the lemma.
\end{proof}

\subsection{The Dirichlet problem}
\label{ss.EX.dirichlet}

A solution in a good square is close in~$H^{\nf34}$ to a solution with constant coefficients, whatever the bounds of the coefficient field are. The difference solves an equation for the Laplacian, whose right side is bounded only in a norm which is weaker than that of~$H^{-1}$, so that the energy estimate does not apply. The first lemma provides the missing tenth of a derivative. Any exponent between~$\nf12$ and~$\nf89$ could take the place of~$\nf34$.

\begin{lemma}[The Laplacian with a weak right side]
\label{l.EX.laplace}
Let~$U$ be a bounded Lipschitz domain. There is~$C<\infty$, depending on~$U$, such that, if~$v\in H^1_0(U)$ solves~$-\Delta v=\nabla\cdot\mathbf f+G$ in~$U$ with~$\mathbf f\in L^2(U)$ and~$G\in H^{-\nf9{10}}(U)$, then
\begin{equation*}
\|v\|_{H^{\nf34}(U)}\leq C\bigl(\|\mathbf f\|_{H^{-\nf1{10}}(U)}+\|G\|_{H^{-\nf9{10}}(U)}\bigr)\,.
\end{equation*}
\end{lemma}

\begin{proof}
We argue by duality. The crux is a bound in~$H^{\nf1{10}}(U)$ for the gradient of the solution of the dual problem. As in Savar\'e~\cite{Savare}, we compare the energy of this solution with that of its translates.

Let~$\phi\in L^2(U)$ have norm at most one in~$H^{-\nf34}(U)$, and let~$\psi\in H^1_0(U)$ solve~$-\Delta\psi=\phi$. Then
\begin{equation*}
\int_Uv\phi=\int_U\nabla v\cdot\nabla\psi=-\int_U\mathbf f\cdot\nabla\psi+\langle G,\psi\rangle\,.
\end{equation*}
These functions~$\phi$ are dense in the unit ball of~$H^{-\nf34}(U)$, so that the supremum of the left side is the norm of~$v$. Hence it suffices to bound~$\psi$ in~$H^{\nf9{10}}(U)$ and~$\nabla\psi$ in~$H^{\nf1{10}}(U)$.

We test the equation with~$\psi$ and obtain~$\|\nabla\psi\|_{L^2(U)}^2\leq\|\psi\|_{H^{\nf34}(U)}\leq C\|\nabla\psi\|_{L^2(U)}$. Hence~$\psi$ is bounded in~$H^1(U)$.

We extend~$\psi$ by zero to the plane. Since~$U$ is a Lipschitz domain, every point of~$\overline U$ is the center of a disk~$B$ with the following property. There is an open cone of directions such that, for every unit vector~$e$ in it and every small~$h>0$, the translation by~$-he$ maps~$2B\setminus U$ into the complement of~$U$. Hence~$\psi_h=\psi(\cdot-he)$ vanishes in~$2B\setminus U$.

Let~$\chi\in C_c^\infty(2B)$ satisfy~$0\leq\chi\leq1$ and~$\chi=1$ in~$B$. The function~$\varphi=\chi(\psi_h-\psi)$ belongs to~$H^1_0(U)$, and the equation for~$\psi$ gives
\begin{equation*}
\frac12\int_U|\nabla\varphi|^2=\frac12\int_U|\nabla(\psi+\varphi)|^2-\frac12\int_U|\nabla\psi|^2-\int_U\phi\,\varphi\,.
\end{equation*}

The Dirichlet integral of~$\psi+\varphi$ exceeds that of~$\psi$ at most by~$Ch$. Indeed,
\begin{equation*}
\nabla(\psi+\varphi)=(1-\chi)\nabla\psi+\chi\nabla\psi_h+(\psi_h-\psi)\nabla\chi\,.
\end{equation*}
The square of the first two terms is at most~$(1-\chi)|\nabla\psi|^2+\chi|\nabla\psi_h|^2$ by convexity, and the integral of~$\chi|\nabla\psi_h|^2$ changes at most by~$Ch$ when we translate it back. The last term is at most~$Ch$ in~$L^2$. By interpolation and Poincar\'e's inequality,
\begin{equation*}
\Bigl|\int_U\phi\,\varphi\Bigr|\leq\|\varphi\|_{H^{\nf34}(U)}\leq C\|\varphi\|_{L^2(U)}^{\nf14}\|\nabla\varphi\|_{L^2(U)}^{\nf34}\leq Ch^{\nf14}\|\nabla\varphi\|_{L^2(U)}^{\nf34}\,.
\end{equation*}
We insert these bounds into the identity and find~$\|\nabla\varphi\|_{L^2(U)}\leq Ch^{\nf15}$.

Since~$\chi=1$ in~$B$, this is a bound for the difference of~$\nabla\psi$ and its translate by~$he$ in~$L^2(B)$. Every vector is the difference of two vectors in the cone, whose lengths are comparable to its own. The bound therefore holds in~$L^2(\nf12B)$ for the translates by all vectors of length~$h$, if~$h$ is small. Finitely many of the disks~$\nf12B$ cover~$\overline U$. The square of the seminorm of~$\nabla\psi$ in~$H^{\nf1{10}}(U)$ is thus at most
\begin{equation*}
C\|\nabla\psi\|_{L^2(U)}^2+C\int_0^1h^{-2-\nf15}\,h^{\nf25}\,h\,dh\leq C\,.\qedhere
\end{equation*}
\end{proof}

The next lemma contains the main part of the proof of Proposition~\ref{p.dirichlet}. For Harnack's inequality we need it also for the equation of the quotients~$w/\rho_r$, and with measures as right sides.

\begin{lemma}[Solutions with a forcing term]
\label{l.EX.dirichlet}
Let~$U$ be a Lipschitz domain in the unit square with center~$0$, and let~$\cu$ be a square with center~$0$ which is~$\delta$-good at the length~$r$, with~$\delta\leq\delta_0(U)$. Let~$G\in H^{-\nf9{10}}(U)$ and~$h\in H^2(U)$. In units of the side of~$\cu$, let~$z\in h+H^1_0(U)$ satisfy either
\begin{equation*}
-\nabla\cdot(\a\nabla z)+\ee\cdot\nabla z=G
\qquad\mbox{or}\qquad
-\nabla\cdot(\a^t\nabla z+z\ee)=G
\qquad\mbox{in}\ U\,,
\end{equation*}
and let~$\bar z\in h+H^1_0(U)$ satisfy~$-\ahom_r\Delta\bar z=G$ in~$U$. Then
\begin{equation*}
\|z-\bar z\|_{H^{\nf34}(U)}\leq C(U)\,\delta\bigl(\|G\|_{H^{-\nf9{10}}(U)}+\|h\|_{H^2(U)}\bigr)\,.
\end{equation*}
\end{lemma}

\begin{proof}
We write the equation as~$-\nabla\cdot(\mathbf m\nabla z)+G'=G$. In the first case~$\mathbf m=\a$ and~$G'=\ee\cdot\nabla z$, and in the second case~$\mathbf m=\a^t$ and~$G'=-\nabla\cdot(z\ee)$. The crux is that~$(\mathbf m-\sigma)\nabla z$ is of order~$\delta$ in~$H^{-\nf1{10}}(U)$. In a square this is Proposition~\ref{p.TK.dual}, and we apply it in the squares of a Whitney decomposition of~$U$. In a square of side~$\ell$ near~$\partial U$ the excess can be as large as~$C\delta\ell^{-\nf1{96}}$. This is compensated by a factor~$\ell^{\nf1{10}}$, which comes from the scaling of the dual norm. All norms are over~$U$ unless another domain is written.

\smallskip

\emph{Step 1.} We bound the gradient and the flux of a function~$v\in H^1(U)$ by the two numbers
\begin{equation*}
Z=\biggl(\int_U\rho|\nabla v|^2\biggr)^{\!\nf12}
\qqand
Y=\bigl\|\nabla\cdot(\mathbf m\nabla v)\bigr\|_{H^{-\nf9{10}}}\,,
\end{equation*}
as in Proposition~\ref{p.TK.dual}. We show that
\begin{equation}
\label{e.EX.whitney}
\begin{aligned}
\|(\mathbf m-\sigma)\nabla v\|_{H^{-\nf1{10}}}&\leq C\delta(Z+Y)\,,
\\
\|\nabla v\|_{H^{-\nf1{10}}}+\|\mathbf m\nabla v\|_{H^{-\nf1{10}}}&\leq C(Z+Y)\,.
\end{aligned}
\end{equation}

We decompose~$U$ into Whitney squares~$W$. The side~$\ell=\ell(W)$ of such a square is comparable to its distance from~$\partial U$. Let~$\Psi$ be a vector field with norm at most one in~$H^{\nf1{10}}(U)$, and let
\begin{equation*}
\gamma_W^2=\int_W\!\int_W\frac{|\Psi(x)-\Psi(y)|^2}{|x-y|^{2+\nf15}}\,dx\,dy+\ell^{-\nf15}\int_W|\Psi|^2\,.
\end{equation*}
The sum of the double integrals over all~$W$ is at most one. For the other terms we extend~$\Psi$ by zero~\cite[Corollary~1.4.4.5]{Grisvard}. The norm of the extension in~$H^{\nf1{10}}(\R^2)$ is bounded, and the pairs of a point in~$U$ and a point outside contribute at least~$c\int_U|\Psi|^2\dist(\cdot,\partial U)^{-\nf15}$ to its square. Hence~$\sum_W\gamma_W^2\leq C$.

Let~$Z_W$ and~$Y_W$ be the numbers~$Z$ and~$Y$ for the square~$W$ in place of~$U$. Then~$\sum_WZ_W^2=Z^2$. To show that~$\sum_WY_W^2\leq CY^2$ we choose~$\phi_W\in C_c^\infty(W)$ such that
\begin{equation*}
\|\phi_W\|_{H^{\nf9{10}}(W)}\leq Y_W
\qqand
\bigl\langle\nabla\cdot(\mathbf m\nabla v),\phi_W\bigr\rangle\geq\frac12\,Y_W^2\,.
\end{equation*}
Since~$\phi_W$ has compact support, by the same corollary and by scaling its extension by zero has a norm of at most~$CY_W$ in~$H^{\nf9{10}}(\R^2)$. The supports are disjoint. For every finite family of squares~$W$, the squared norm of the sum of these functions is therefore at most~$C\sum_WY_W^2$, with the sum over this family. Hence the pairing of~$\nabla\cdot(\mathbf m\nabla v)$ with the sum of the functions is at most~$CY(\sum_WY_W^2)^{\nf12}$. By the choice of~$\phi_W$ it is at least~$\nf12\sum_WY_W^2$, and the claim follows for every finite family, with the same constant.

It remains to estimate the integral of~$(\mathbf m-\sigma)\nabla v\cdot\Psi$ over one square~$W$. We take~$\ell$ as the unit of length. By scaling, the norm of~$\Psi$ in~$H^{\nf1{10}}$ of the unit square is at most~$C\ell^{-\nf9{10}}\gamma_W$, the energy~$Z_W^2$ of~$v$ does not change, and the norm of~$\nabla\cdot(\mathbf m\nabla v)$ is at most~$C\ell^{\nf1{10}}Y_W$.

By~\eqref{e.EX.subsquares} the excess~$\cE_W$ of~$W$ is at most~$C\delta\ell^{-\nf1{96}}$. In Proposition~\ref{p.TK.dual} the factors~$1+\cE_W$ and~$\cE_W$ in front of~$Y$ are therefore compensated by~$\ell^{\nf1{10}}$, and it gives
\begin{align*}
\Bigl|\int_W(\mathbf m-\sigma)\nabla v\cdot\Psi\Bigr|
&\leq C\ell\cdot\ell^{-\nf9{10}}\gamma_W\cdot\delta\ell^{-\nf1{96}}\,(Z_W+Y_W)
\\
&=C\delta\,\ell^{\nf1{10}-\nf1{96}}\,\gamma_W\,(Z_W+Y_W)\,.
\end{align*}
The first factor~$\ell$ comes from the area and the gradient, and the last power of~$\ell$ is at most one. We sum over~$W$ with the Cauchy--Schwarz inequality and obtain the first bound in~\eqref{e.EX.whitney}. The second one follows in the same way from the second estimate of Proposition~\ref{p.TK.dual}, with~$1+\cE_W$ in the place of the first factor~$\cE_W$.

\smallskip

\emph{Step 2.} By linearity we may assume that~$\|G\|_{H^{-\nf9{10}}}+\|h\|_{H^2}\leq1$. Let~$Z$ and~$Y$ be the numbers of Step~1 for~$v=z$. We show that both are bounded. We extend~$z-h\in H^1_0(U)$ by zero to the square~$V$ with center~$0$ and side two. A test field on~$V$ can be restricted to~$U$. Hence the norm of~$\nabla(z-h)$ in~$H^{-\nf1{10}}(V)$ is at most that in~$H^{-\nf1{10}}(U)$. The extension vanishes in~$V$ outside the unit square, so that~\eqref{e.TK.norms.gradient} bounds its mean as well, and
\begin{equation*}
\|z-h\|_{H^{\nf9{10}}}\leq C\|\nabla(z-h)\|_{H^{-\nf1{10}}}\,.
\end{equation*}
With~\eqref{e.EX.whitney} we obtain
\begin{equation*}
\|z\|_{H^{\nf9{10}}}+\|\nabla z\|_{H^{-\nf1{10}}}+\|\mathbf m\nabla z\|_{H^{-\nf1{10}}}\leq C(Z+Y+1)\,.
\end{equation*}
By~\eqref{e.EX.residual} the norm of~$G'$ in~$H^{-\nf9{10}}$ is at most~$C\delta$ times the left side. Since~$Y$ is the norm of~$G-G'$, this gives~$Y\leq1+C\delta(Z+Y+1)$, and hence~$Y\leq2+C\delta Z$ if~$\delta_0$ is small. We now test the equation with~$z-h$. Since~$J$ is skew-symmetric, these bounds give
\begin{align*}
Z^2=\int_U\mathbf m\nabla z\cdot\nabla z
&=\int_U\mathbf m\nabla z\cdot\nabla h+\bigl\langle G-G',z-h\bigr\rangle
\\
&\leq C(1+Y)(Z+Y+1)
\leq C(1+\delta Z)(1+Z)\,.
\end{align*}
For small~$\delta_0$ this implies~$Z\leq C$, and hence~$Y\leq C$.

\smallskip

\emph{Step 3.} The function~$z-\bar z$ belongs to~$H^1_0(U)$ and satisfies
\begin{equation*}
-\sigma\Delta(z-\bar z)=\nabla\cdot\bigl((\mathbf m-\sigma)\nabla z\bigr)-G'\,.
\end{equation*}
By Steps~1 and~2, the norms of~$(\mathbf m-\sigma)\nabla z$ in~$H^{-\nf1{10}}$ and of~$G'$ in~$H^{-\nf9{10}}$ are at most~$C\delta$. The lemma follows from Lemma~\ref{l.EX.laplace}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{p.dirichlet}]
In units of~$S$, the first equation in the proposition is~$S^2\cL u=f$. We multiply it by~$\rho$. By~\eqref{e.TK.gauge}, $u$ solves the first equation of Lemma~\ref{l.EX.dirichlet} with~$G=\rho f$, whose norm is at most~$C\|f\|_{H^1(U)}$ by Lemma~\ref{l.EX.good}. So the claimed bound holds for~$u-\bar z$, where~$\bar z\in h+H^1_0(U)$ solves~$-\ahom_r\Delta\bar z=\rho f$.

It remains to compare~$\bar z$ and~$\bar u$. Their difference vanishes on~$\partial U$ and satisfies~$-\ahom_r\Delta(\bar z-\bar u)=(\rho-1)f$. By Lemmas~\ref{l.EX.laplace} and~\ref{l.EX.good}, its norm in~$H^{\nf34}(U)$ is at most~$C\delta\|f\|_{H^1(U)}$.
\end{proof}

\subsection{Zero boundary values and exit from a disk}
\label{ss.EX.exit}

A function which is small in~$H^{\nf34}$ can be large at a given point. By Lemma~\ref{l.TK.lines}, however, a continuous function of this kind is small on the boundary of some square around the point, and the maximum principle carries the bound inside. Constants do not in general solve~$\cL^*w=0$, and for this equation the maximum principle has the following form. It holds for every bounded drift, and hence in every unit of length.

\begin{lemma}[Comparison]
\label{l.EX.comparison}
Let~$\Omega$ be a bounded open set, let~$\theta\geq0$, and let~$w\in H^1(\Omega)$ satisfy~$(\theta+\cL^*)w\geq0$ in~$\Omega$. If the negative part~$w_-$ belongs to~$H^1_0(\Omega)$, then~$w\geq0$ in~$\Omega$.
\end{lemma}

\begin{proof}
We show that~$w_-$ is a subsolution, and pair it with a nonnegative solution of the dual problem. Let~$\beta$ be the drift in the units in use, so that~$\cL=-\Delta+\beta\cdot\nabla$. Let~$\phi\in C_c^\infty(\Omega)$ be nonnegative and let~$\eps>0$. We test the inequality for~$w$ with the function~$\phi\min(1,w_-/\eps)$, which vanishes where~$w\geq0$. This gives
\begin{align*}
\int_\Omega\min\Bigl(1,\frac{w_-}\eps\Bigr)\bigl((\nabla w_-+w_-\beta)\cdot\nabla\phi+\theta w_-\phi\bigr)
&\leq-\frac1\eps\int_{\{0<w_-<\eps\}}\phi\bigl(|\nabla w_-|^2+w_-\,\beta\cdot\nabla w_-\bigr)
\\
&\leq\|\beta\|_{L^\infty(\Omega)}\int_{\{0<w_-<\eps\}}\phi\,|\nabla w_-|\,.
\end{align*}
The right side tends to zero as~$\eps\to0$, and in the limit we find~$(\theta+\cL^*)w_-\leq0$. For a bounded function~$f\geq0$ the equation~$(\theta+\cL)v=f$ has a solution~$v\geq0$ in~$H^1_0(\Omega)$~\cite[Theorems~8.1 and~8.3]{GilbargTrudinger}. Therefore
\begin{equation*}
\int_\Omega w_-f=\bigl\langle(\theta+\cL^*)w_-,v\bigr\rangle\leq0\,,
\end{equation*}
and hence~$w_-=0$.
\end{proof}

By the second identity in~\eqref{e.TK.gauge}, the equation~$S^2\cL^*w=G$ becomes~$-\nabla\cdot(\a^t\nabla\zeta+\zeta\ee)=G$ for the quotient~$\zeta=w/\rho$. We call the solution of the latter with zero boundary values the \emph{potential} of~$G$. The next lemma bounds the potentials and compares those in two domains.

\begin{lemma}[Potentials]
\label{l.EX.potentials}
Let~$\cu$ be a~$\delta_0$-good square with center~$0$. In units of its side, let~$G\in H^{-\nf9{10}}(\cu)$ and let~$z\in H^1_0(\cu)$ be the solution of~$-\nabla\cdot(\a^t\nabla z+z\ee)=G$ in~$\cu$. Then
\begin{equation*}
\sup_{\nf12\,\cu}|z|\leq C\|G\|_{H^{-\nf9{10}}(\cu)}\,.
\end{equation*}
If~$G\geq0$, then the solution~$z_U\in H^1_0(U)$ of the same equation in a Lipschitz domain~$U\subseteq\nf12\,\cu$ satisfies~$0\leq z_U\leq z$.
\end{lemma}

\begin{proof}
By Lemmas~\ref{l.EX.laplace} and~\ref{l.EX.dirichlet} for~$U=\cu$, the norm of~$z$ in~$L^2(\cu)$ is at most~$C\|G\|_{H^{-\nf9{10}}(\cu)}$. By Lemma~\ref{l.TK.norms} we can write~$G=\nabla\cdot\mathbf g$ with the corresponding bound for~$\mathbf g$ in~$H^{\nf1{10}}(\cu)$. We apply Proposition~\ref{p.TK.interior} in squares of a fixed side with centers in~$\nf12\,\cu$ and obtain the first bound.

Let~$G\geq0$. By~\eqref{e.TK.gauge} the functions~$\rho z$ and~$\rho z_U$ solve~$S^2\cL^*w=G$, and they are nonnegative by Lemma~\ref{l.EX.comparison}. Therefore~$\rho(z-z_U)$ solves~$\cL^*w=0$ in~$U$, and its negative part is at most~$\rho z_U$, so it belongs to~$H^1_0(U)$. The same lemma gives~$z_U\leq z$.
\end{proof}

We now bound three quantities of the diffusion. In~(i), $S^2\rho_rv$ is the density of the time which the particle spends in~$U$ before the exit, integrated over the starting points in~$U$ against~$dx$ or~$\rho_r\,dx$. In~(ii), $\tau$ is the mean exit time from a disk, and in~(iii), $u$ is the probability to hit a small disk before leaving a larger one.

\begin{proposition}[Zero boundary values]
\label{p.EX.exit}
There are universal constants~$\delta_0,c>0$ and~$C<\infty$ with the following property. Let~$\cu$ be a square with center~$x$ and side~$S$ which is~$\delta_0$-good at the length~$r$, and let~$S/64\leq s\leq S/16$.
\begin{enumerate}
\item[\textup{(i)}] Let~$U\subseteq\nf12\,\cu$ be a Lipschitz domain and let~$v\in H^1_0(U)$ satisfy either~$S^2\cL^*(\rho_rv)=1$ or~$S^2\cL^*(\rho_rv)=\rho_r$ in~$U$. Then~$0\leq v\leq C$.

\item[\textup{(ii)}] The solution~$\tau$ of~$\cL\tau=1$ in~$B_{4s}(x)$ with~$\tau=0$ on the boundary satisfies~$\tau\geq cs^2$ in~$B_s(x)$.

\item[\textup{(iii)}] The solution~$u$ of~$\cL u=0$ in~$B_{2s}(x)\setminus\overline B_{s/2}(x)$ with the boundary values~$1$ on~$\partial B_{s/2}(x)$ and~$0$ on~$\partial B_{2s}(x)$ satisfies~$u\geq\nf14$ on~$\partial B_s(x)$.
\end{enumerate}
\end{proposition}

\begin{proof}
We may assume that~$x=0$, and we use units of~$S$. By Lemma~\ref{l.EX.good} with~$f=1$ the functions~$1$ and~$\rho$ have bounded norms in~$H^{-\nf9{10}}(\cu)$. Hence~(i) is a case of Lemma~\ref{l.EX.potentials}.

For~(ii) and~(iii) we compare with constant coefficients. By Lemma~\ref{l.EX.smaller} we may apply the estimates in the concentric square of side~$16s$. So let~$S=16s$ and~$t=s/S=\nf1{16}$, and the domains are fixed. With~$-\sigma\Delta$ in place of~$S^2\cL$, the solutions~$S^{-2}\tau$ and~$u$ become
\begin{equation*}
\bar\tau(y)=\frac{16t^2-|y|^2}{4\sigma}
\qqand
\bar u(y)=\frac{\log(2t/|y|)}{\log4}\,.
\end{equation*}
For~$S^{-2}\tau$ we argue as in the proof of Proposition~\ref{p.dirichlet}, in units of~$S$, with the right side~$1$ and zero boundary values. For~$u$ we apply Lemma~\ref{l.EX.dirichlet} with~$G=0$ and a smooth function~$h$ with the boundary values of~$u$. So the differences~$S^{-2}\tau-\bar\tau$ and~$u-\bar u$ are at most~$C\delta_0$ in~$H^{\nf34}$.

Let~$y\in B_t$. In the square with center~$y$ and side~$ct$ we have~$\bar\tau\geq\nf32\,t^2$. By Lemma~\ref{l.TK.lines} this square contains a smaller one with the same center, on whose boundary~$S^{-2}\tau\geq t^2$ if~$\delta_0$ is small. By the maximum principle for~$\cL$ the same bound holds at~$y$. This proves~(ii).

If~$|y|=t$, then~$\bar u(y)=\nf12$, and hence~$\bar u\geq\nf38$ in the square with center~$y$ and side~$ct$. The same argument gives~$u(y)\geq\nf14$, which is~(iii).
\end{proof}

\subsection{The Harnack inequality}
\label{ss.EX.harnack}

A positive solution of~$\cL^*w=0$ is in general as irregular as the density, but in a good square the quotient of the two is not.

\begin{theorem}[Harnack inequality]
\label{t.EX.harnack}
Let~$D$ be a domain in the unit square with center~$0$ and let~$K\subseteq D$ be compact. There are~$\delta_0>0$ and~$C<\infty$, depending on~$K$ and~$D$, with the following property. Let~$\cu$ be a square with center~$0$ which is~$\delta_0$-good at the length~$r$. In units of its side, every positive solution~$w$ of~$\cL^*w=0$ in~$D$ satisfies
\begin{equation*}
\sup_K\frac w{\rho_r}\leq C\inf_K\frac w{\rho_r}\,.
\end{equation*}
\end{theorem}

If~$D$ is the unit square, $K$ is the closure of~$\nf14\,D$ and the side of~$\cu$ is~$r$, this is Proposition~\ref{p.harnack}. The density~$\rho_{S'}$ at a larger length satisfies the same bound, although~$\cL^*\rho_{S'}=(S')^{-2}(1-\rho_{S'})$ is in general not zero.

\begin{corollary}[Densities at larger lengths]
\label{c.EX.densities}
There are universal constants~$\delta_0,c>0$ and~$C<\infty$ with the following property. Let~$\cu$ be a square of side~$S$ which is~$\delta_0$-good at the length~$r$, and let~$S'\geq S$. Then
\begin{equation*}
\sup_{\nf14\,\cu}\frac{\rho_{S'}}{\rho_r}\leq C\inf_{\nf14\,\cu}\frac{\rho_{S'}}{\rho_r}
\qqand
\inf_{\nf14\,\cu}\frac{\rho_{S'}}{\rho_r}\geq c\Bigl(\frac S{S'}\Bigr)^2\,.
\end{equation*}
\end{corollary}

\begin{proof}[Proof of Theorem~\ref{t.EX.harnack} and Corollary~\ref{c.EX.densities}]
We first prove the inequality in~$\nf14\,\cu$, for an equation with an additional term~$\theta\rho\zeta$, which the corollary needs. The small number~$\theta\geq0$ is called the \emph{mass}.

Suppose that~$\zeta=w/\rho_r$ is of order~$M$ at a point of~$\nf14\,\cu$. By the maximum principle, a connected set on which~$\zeta\geq cM$ joins this point to the boundary of~$\nf38\,\cu$. The crux is that this set, however irregular it is, carries a probability measure~$\nu$ with a bounded norm in~$H^{-\nf9{10}}$, because we can choose~$\nu$ with a uniform projection to one of the axes. By comparison, $\zeta$ is at least~$cM$ times the potential of~$\nu$, which is bounded from below in~$\nf14\,\cu$.

\smallskip

\emph{Step 1.} We bound potentials from above and from below. Let~$A\geq1$, and let~$f$ be a nonnegative measure with~$\|f\|_{H^{-\nf9{10}}(\cu)}\leq A$ and~$f(\nf38\,\cu)\geq A^{-1}$. For~$0\leq\theta\leq1$, the potential of~$f$ with the mass~$\theta$ is the solution~$z\in H^1_0(\nf12\,\cu)$ of
\begin{equation*}
-\nabla\cdot(\a^t\nabla z+z\ee)+\theta\rho z=f\qquad\mbox{in}\ \nf12\,\cu\,.
\end{equation*}
In this step~$C$ and~$c$ may depend on~$A$. We show that, if~$\theta$ and~$\delta_0$ are small depending on~$A$,
\begin{equation}
\label{e.EX.potentials}
0\leq z\leq C\quad\mbox{in}\ \nf12\,\cu
\qqand
z\geq c\quad\mbox{in}\ \nf14\,\cu\,.
\end{equation}

For a fixed realization the coefficients are bounded and elliptic, and~$f=\nabla\cdot\mathbf g$ with a field~$\mathbf g$ in~$H^{\nf1{10}}(\cu)\subset L^{\nf{20}9}(\cu)$. Since~$\nf{20}9>2$, the function~$z$ is continuous up to the boundary of~$\nf12\,\cu$, where it vanishes~\cite[Theorem~8.29]{GilbargTrudinger}.

First let~$\theta=0$. The upper bound is contained in Lemma~\ref{l.EX.potentials}. For the lower bound let~$\bar z\in H^1_0(\nf12\,\cu)$ be the solution of~$-\sigma\Delta\bar z=f$. The Green function of~$\nf12\,\cu$ is bounded from below on~$\nf38\,\cu\times\nf38\,\cu$, and hence~$\bar z\geq c$ in~$\nf38\,\cu$. By Lemma~\ref{l.EX.dirichlet} the difference~$z-\bar z$ is at most~$C\delta_0$ in~$H^{\nf34}(\nf12\,\cu)$. By Lemma~\ref{l.TK.lines} there is therefore a concentric square~$V$ between~$\nf14\,\cu$ and~$\nf38\,\cu$ on whose boundary~$z\geq c-C\delta_0$.

To carry this bound into~$V$ we compare~$z$ with a solution of the homogeneous equation which is close to one. Let~$\zeta_0\in1+H^1_0(\cu)$ solve~$\nabla\cdot(\a^t\nabla\zeta_0+\zeta_0\ee)=0$ in~$\cu$. Then~$\zeta_0-1$ is the potential of~$\nabla\cdot\ee$, and by Lemma~\ref{l.EX.potentials} and~\eqref{e.EX.residual},
\begin{equation}
\label{e.EX.zeta}
\sup_{\nf12\,\cu}|\zeta_0-1|\leq C\delta_0\leq\frac12\,.
\end{equation}
On~$\partial V$ we thus have~$z\geq c\,\zeta_0$ with a smaller constant~$c$. Since~$S^2\cL^*(\rho z)=f\geq0=S^2\cL^*(\rho\zeta_0)$, Lemma~\ref{l.EX.comparison} gives the same bound in~$V$, and in particular in~$\nf14\,\cu$.

Now let~$\theta>0$, and let~$z^0$ be the potential of~$f$ with the mass zero, which satisfies~\eqref{e.EX.potentials}. Lemma~\ref{l.EX.comparison} gives~$0\leq z\leq z^0$. The difference~$z^0-z$ is the potential with the mass zero of~$\theta\rho z$, which is at most~$C\theta\rho$. By Lemma~\ref{l.EX.good} with~$f=1$ the norm of~$\rho$ in~$H^{-\nf9{10}}(\cu)$ is bounded. Hence~$z^0-z\leq C\theta$ by comparison and Lemma~\ref{l.EX.potentials}, and the lower bound for~$z$ follows if~$\theta$ is small.

\smallskip

\emph{Step 2.} We prove Harnack's inequality with a mass. Let~$\zeta\geq0$ be a continuous solution of
\begin{equation}
\label{e.EX.mass}
-\nabla\cdot(\a^t\nabla\zeta+\zeta\ee)+\theta\rho\zeta=0\qquad\mbox{in}\ \nf12\,\cu
\end{equation}
which is positive on the boundary of~$\nf12\,\cu$. We show that, if~$\theta$ and~$\delta_0$ are small,
\begin{equation*}
\sup_{\nf14\,\cu}\zeta\leq C\inf_{\nf14\,\cu}\zeta\,.
\end{equation*}

With~$\zeta_0$ as in~\eqref{e.EX.zeta}, let~$M$ be the maximum of~$\zeta/\zeta_0$ over~$\nf14\,\overline\cu$, attained at~$y$. We may assume that~$M>0$. Let~$\Omega$ be the connected component which contains~$y$ of the open set~$\{\zeta>\nf12\,M\zeta_0\}\cap\nf38\,\cu$, as in Figure~\ref{f.EX.level}.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1.1]
\draw(-2,-2)rectangle(2,2);\draw[dashed](-1.5,-1.5)rectangle(1.5,1.5);\draw(-1,-1)rectangle(1,1);
\fill[gray!30]plot[smooth cycle,tension=.7]coordinates{(-.5,.3)(-.25,.78)(.2,.45)(.4,-.05)(.6,.1)(.85,.75)(1.2,.95)(1.47,.8)(1.47,.5)(1.15,.4)(.9,-.3)(.4,-.65)(-.15,-.3)};
\draw[very thick](.3,-.35)--(.72,-.35)(.72,.12)--(1,.12)(1,.65)--(1.4,.65);
\fill(-.28,.4)circle(.03)node[above]{$y$};\draw[dotted](.3,-.35)--(.3,-2.3)(1.4,.65)--(1.4,-2.3);
\draw[very thick](.3,-2.3)--node[below]{$I$}(1.4,-2.3);
\node at(-.58,-.76){$\nf14\,\cu$};\node at(-.58,-1.25){$\nf38\,\cu$};\node at(-.58,-1.75){$\nf12\,\cu$};\node at(.08,.05){$\Omega$};\node at(1.75,.65){$\Sigma$};
\end{tikzpicture}
\caption{The set~$\Omega$ in the proof of Theorem~\ref{t.EX.harnack}, in gray, and the three segments which form~$\Sigma$.}
\label{f.EX.level}
\end{figure}

The closure of~$\Omega$ meets the boundary of~$\nf38\,\cu$. Otherwise~$\zeta=\nf12\,M\zeta_0$ on~$\partial\Omega$. Since~$S^2\cL^*(\rho\zeta)=-\theta\rho\zeta\leq0$, Lemma~\ref{l.EX.comparison} would give~$\zeta\leq\nf12\,M\zeta_0$ in~$\Omega$, which is false at~$y$.

Hence the projection of~$\Omega$ to one of the axes, say the first, is an interval of length at least~$\nf1{16}$. Let~$I$ be a compact subinterval of length~$\nf1{20}$. Over each point of~$I$ there is a point of~$\Omega$, and a short horizontal segment through it is contained in the open set~$\Omega$. By compactness, the projections of finitely many of these segments cover~$I$. We shorten the segments so that the projections still cover~$I$, but meet only at end points. The union~$\Sigma$ of the closed segments obtained in this way is a compact subset of~$\Omega$.

Let~$\nu$ be the probability measure on~$\Sigma$ whose projection to the first axis is uniform on~$I$. By Lemma~\ref{l.TK.lines} every~$\phi\in C_c^\infty(\cu)$ satisfies
\begin{equation*}
\Bigl|\int\phi\,d\nu\Bigr|\leq\fint_I\sup_{x_2}|\phi(x_1,x_2)|\,dx_1\leq C\|\phi\|_{H^{\nf9{10}}(\cu)}\,.
\end{equation*}
So the norm of~$\nu$ in~$H^{-\nf9{10}}(\cu)$ is bounded. The dimension is used here and in Lemma~\ref{l.TK.lines}: in the plane four lines bound a rectangle, and a connected set meets all vertical lines over an interval.

Let~$z$ be the potential of~$\nu$ with the mass~$\theta$. By Step~1 it satisfies~\eqref{e.EX.potentials} with universal constants. On~$\Sigma$ we have~$\zeta\geq\nf12\,M\zeta_0\geq\nf14\,M$ and~$z\leq C$. For a small constant~$c$ the function~$\zeta-cMz$ is therefore positive on~$\Sigma$. It is also positive near the boundary of~$\nf12\,\cu$, where~$z$ vanishes. In~$\nf12\,\cu\setminus\Sigma$ it solves~\eqref{e.EX.mass}, and by Lemma~\ref{l.EX.comparison} it is nonnegative there. With the lower bound for~$z$ we obtain, for a smaller constant~$c$,
\begin{equation*}
cM\leq\zeta\leq M\zeta_0\leq2M\qquad\mbox{in}\ \nf14\,\cu\,.
\end{equation*}

\smallskip

\emph{Step 3.} We prove the theorem. We enlarge~$K$ to a connected compact subset of~$D$ and cover it by finitely many squares~$\nf14\,V$, where the squares~$V\subset D$ have the same side~$t$, depending on~$K$ and~$D$. By Lemma~\ref{l.EX.smaller}, Step~2 with~$\theta=0$ applies in each~$V$ to~$\zeta=w/\rho_r$, if~$\delta_0$ is small depending on~$t$. A chain of these squares connects any two points of~$K$, and the theorem follows.

\smallskip

\emph{Step 4.} We prove the corollary. We cover~$\nf14\,\overline\cu$ as in Step~3 by squares~$\nf14\,V$, where the side~$t$ of~$V\subset\cu$ is now a small universal number. By its definition, the density~$w=\rho_{S'}$ solves~$(1+(S')^2\cL^*)w=1$. We multiply this equation by~$\theta=(tS/S')^2\leq t^2$. In units of the side~$tS$ of~$V$, the quotient~$\zeta=w/\rho_r$ therefore satisfies
\begin{equation*}
-\nabla\cdot(\a^t\nabla\zeta+\zeta\ee)+\theta\rho\zeta=\theta\qquad\mbox{in}\ V\,.
\end{equation*}
Let~$z\in H^1_0(\nf12\,V)$ be the potential of the Lebesgue measure with the mass~$\theta$. We choose~$t$ and then~$\delta_0$ so small that Steps~1 and~2 apply in~$V$. The function~$\zeta-\theta z$ solves~\eqref{e.EX.mass}. It is positive on the boundary of~$\nf12\,V$, and hence nonnegative in~$\nf12\,V$ by Lemma~\ref{l.EX.comparison}. By Step~1, $\zeta\geq\theta z\geq c\,\theta$ in~$\nf14\,V$, and since~$t$ is universal, this is the second estimate of the corollary. We apply Step~2 to~$\zeta-\theta z$ and use that~$z\leq C$. This gives
\begin{equation*}
\sup_{\nf14\,V}\zeta\leq C\inf_{\nf14\,V}(\zeta-\theta z)+C\theta\leq C\inf_{\nf14\,V}\zeta\,,
\end{equation*}
and the first estimate follows by a chain of squares.
\end{proof}

In a much smaller concentric square the quotient~$w/\rho_r$ is almost constant. If it is normalized, its gradient is small in the dual norm. The second estimate in the next proposition is a product of two small factors. With this estimate the error for one octave in Lemma~\ref{l.SC.log.octave} is smaller than~$g_\ell^{\nf12}$.

\begin{proposition}[Flatness]
\label{p.EX.flatness}
Let~$0<\lambda\leq\nf1{64}$, let~$\cu$ be~$\delta$-good and~$4\lambda\cu$ be~$\delta'$-good at the same length~$r$, with~$\delta,\delta'\leq\delta_0$. For every positive solution~$w$ of~$\cL^*w=0$ in~$\cu$ there is a constant~$c_w>0$ such that, in units of the side of~$\lambda\cu$, the quotient~$\zeta=w/(c_w\rho_r)$ satisfies
\begin{align*}
\sup_{\lambda\cu}|\zeta-1|+\|\nabla\zeta\|_{H^{-\nf1{10}}(\lambda\cu)}
&\leq C(\lambda+\delta+\delta')\,,
\\
\bigl\|(\a_r^t-\ahom_r)\nabla\zeta\bigr\|_{H^{-\nf1{10}}(\lambda\cu)}
&\leq C\delta'(\lambda+\delta+\delta')\,.
\end{align*}
\end{proposition}

\begin{proof}
By harmonic approximation in~$\cu$, the function~$\zeta-1$ is of order~$\lambda+\delta$ in~$4\lambda\cu$. The interior estimate in this smaller square bounds the gradient, and its excess gives the second small factor~$\delta'$.

Let~$0$ be the center of~$\cu$. We take~$c_w=w(0)/\rho_r(0)$, so that~$\zeta(0)=1$. By Theorem~\ref{t.EX.harnack} we have~$\zeta\leq C$ in~$\nf14\,\cu$. By Proposition~\ref{p.TK.harmonic} in~$\nf14\,\cu$ there is a harmonic function~$\bar\zeta$ with~$|\zeta-\bar\zeta|\leq C\delta$ in~$\nf16\,\cu$. It is bounded there, so its gradient is bounded in~$\nf1{16}\,\cu$, in units of the side of~$\cu$. Since~$4\lambda\leq\nf1{16}$,
\begin{equation*}
\sup_{4\lambda\cu}|\zeta-1|\leq2\sup_{4\lambda\cu}|\zeta-\bar\zeta|+\sup_{4\lambda\cu}|\bar\zeta-\bar\zeta(0)|\leq C(\delta+\lambda)\,.
\end{equation*}

We now take the side of~$\lambda\cu$ as the unit of length, also in the definition of~$\ee$. By~\eqref{e.TK.gauge},
\begin{equation*}
-\nabla\cdot\bigl(\a_r^t\nabla(\zeta-1)\bigr)=\nabla\cdot\bigl((\zeta-1)\ee\bigr)+\nabla\cdot\ee\qquad\mbox{in}\ 4\lambda\cu\,.
\end{equation*}
Since~$4\lambda\cu$ is~$\delta'$-good, the excess of~$3\lambda\cu$ and the norm of~$\ee$ are at most~$C\delta'$. Proposition~\ref{p.TK.interior} with~$\mathbf g=\ee$ bounds~$\nabla\zeta$ by
\begin{equation*}
C\bigl(\|\zeta-1\|_{L^2(3\lambda\cu)}+\|\ee\|_{H^{\nf1{10}}(3\lambda\cu)}\bigr)\leq C(\lambda+\delta+\delta')\,,
\end{equation*}
and its second estimate gives the bound for the flux, with the additional factor~$C\delta'$.
\end{proof}

\subsection{Averages and ratios of positive solutions}
\label{ss.EX.ratios}

As in Subsection~\ref{ss.density.picture}, let~$\psi$ be a smooth radial probability density on~$\R^2$ with support in~$\{\nf12<|y|<1\}$, and let~$\psi_s=s^{-2}\psi(\cdot/s)$. In an annulus there are positive solutions, like~$1+c\log|y|$ without a drift, whose averages against~$\psi_s$ change from scale to scale. We exclude them by a condition on the flux. A solution~$w$ of~$\cL^*w=0$ in an annulus~$\{d_-<|y|<d_+\}$ has \emph{zero flux} if
\begin{equation}
\label{e.EX.flux}
\int(\nabla w+\eta w\b)\cdot\nabla\varphi=0
\end{equation}
for every smooth function~$\varphi$ with compact support in~$B_{d_+}$ which is constant in a neighborhood of~$\overline B_{d_-}$. This means that the flux of~$\nabla w+\eta w\b$ through the circles in the annulus vanishes, as it does if~$w$ is a solution in the disk~$B_{d_+}$. By approximation, \eqref{e.EX.flux} holds for all such~$\varphi\in H^1(\R^2)$.

To obtain a condition for the quotient~$\zeta=w/\rho_r$, we multiply~\eqref{e.current} by~$\zeta$ and find
\begin{equation*}
\nabla w+\eta w\b=\a_r^t\nabla\zeta+\zeta\ee_r-J\nabla(k_r\zeta)\,.
\end{equation*}
The last term does not contribute to~\eqref{e.EX.flux}, since~$\nabla\varphi$ has compact support in the annulus and~$\nabla\cdot(J\nabla\varphi)=0$. For a solution with zero flux and the same functions~$\varphi$ we therefore have
\begin{equation}
\label{e.EX.quotientflux}
\int\bigl(\a_r^t\nabla\zeta+\zeta\ee_r\bigr)\cdot\nabla\varphi=0\,.
\end{equation}

The next proposition says that in a good square the averages of such a solution over two consecutive annuli differ only by a factor~$1+O(\delta)$.

\begin{proposition}[Averages of positive solutions]
\label{p.EX.averages}
For every~$N\geq8$ there are~$\delta_0>0$ and~$C<\infty$, depending on~$N$, such that the following holds. Let~$s>0$ and let a square with center~$0$ and side between~$2Ns$ and~$4Ns$ be~$\delta$-good at the length~$r$, with~$\delta\leq\delta_0$. For every positive solution~$w$ of~$\cL^*w=0$ in~$\{s/N<|y|<Ns\}$ with zero flux,
\begin{equation*}
\Bigl|\log\frac{\int w\,\psi_{2s}}{\int w\,\psi_s}\Bigr|\leq C\delta\,.
\end{equation*}
The same estimate holds with~$w/\rho_r$ in place of~$w$.
\end{proposition}

\begin{proof}
By Lemma~\ref{l.EX.smaller} we may apply the estimates in the concentric square of side~$S=2Ns$. We use units of~$S$, and let~$t=s/S=(2N)^{-1}$. All constants depend on~$N$. Let~$\zeta=w/\rho$, and multiply~$w$ by a constant such that~$\int\zeta\psi_t=1$. Since~$N\geq8$, the set~$\{t/4\leq|y|\leq4t\}$ is a compact subset of the annulus~$\{t/N<|y|<Nt\}$. By Theorem~\ref{t.EX.harnack} we have~$\zeta\leq C$ in this set.

Let~$\varphi$ be the radial solution of~$-\Delta\varphi=\psi_t-\psi_{2t}$ which vanishes for~$|y|\geq2t$. Since~$\psi_t$ and~$\psi_{2t}$ have the same integral, $\varphi$ is smooth, and it is constant for~$|y|\leq t/2$. We insert it into~\eqref{e.EX.quotientflux}, and integrate by parts in the term with constant coefficients. This gives
\begin{equation*}
\sigma\int\zeta\,(\psi_t-\psi_{2t})=-\int(\a^t-\sigma)\nabla\zeta\cdot\nabla\varphi-\int\zeta\,\ee\cdot\nabla\varphi\,.
\end{equation*}
The second term on the right is at most~$C\delta$. For the first one we cover the support of~$\nabla\varphi$ by at most~$C$ squares~$V$ with side~$ct$, for which~$3V\subset\{t/4\leq|y|\leq4t\}$. By Proposition~\ref{p.TK.interior} in~$3V$ and~\eqref{e.EX.subsquares},
\begin{equation*}
\|(\a^t-\sigma)\nabla\zeta\|_{H^{-\nf1{10}}(V)}\leq C\delta
\qqand
\|\zeta\|_{H^{\nf9{10}}(V)}\leq C\,.
\end{equation*}
With a partition of unity, the first of these estimates bounds the first term by~$C\delta$. This proves the estimate for~$\zeta$, if~$\delta_0$ is small.

To pass to~$w=\rho\zeta$ we use the second estimate and Lemma~\ref{l.EX.good}. They show that the integrals of~$(\rho-1)\zeta\psi_t$ and~$(\rho-1)\zeta\psi_{2t}$ are at most~$C\delta$. So~$\int w\psi_t$ and~$\int w\psi_{2t}$ differ from one by at most~$C\delta$, and the estimate for~$w$ follows.
\end{proof}

Far from the two boundary circles of an annulus, the ratio of two positive solutions with zero flux is almost constant. In the next proposition~$F$ measures the distance to these circles. Good squares are needed only at about~$\log F$ scales near each of them, and not at the scales in between.

\begin{proposition}[Ratios of positive solutions]
\label{p.EX.ratios}
There are an integer~$N\geq8$, $\delta_0>0$ and~$C<\infty$ with the following property. Let~$F\geq N$, and let~$n$ be the integer with~$N^n\leq F<N^{n+1}$.
\begin{enumerate}
\item[\textup{(i)}] Let~$0<d_-<F^{-2}d_+$, and suppose that the squares with center~$0$ and sides
\begin{equation*}
4N^{1+j}d_-\qqand4N^{1-j}d_+\,,\qquad1\leq j\leq n\,,
\end{equation*}
are~$\delta_0$-good. Positive solutions~$w_1,w_2$ of~$\cL^*w=0$ in~$\{d_-<|y|<d_+\}$ with zero flux satisfy
\begin{equation*}
\osc_{\{Fd_-\leq|y|\leq d_+/F\}}\,\log\frac{w_1}{w_2}\leq CF^{-\nf34}\,.
\end{equation*}
\item[\textup{(ii)}] Suppose only that the squares with center~$0$ and sides~$4N^{1-j}d_+$, $1\leq j\leq n$, are~$\delta_0$-good. Positive solutions of~$\cL^*w=0$ in the disk~$B_{d_+}$ satisfy the same estimate, with the oscillation over~$B_{d_+/F}$.
\end{enumerate}
\end{proposition}

\begin{proof}
In a good square, a positive solution with zero flux is a multiple of~$\rho_r$ on a circle far from the boundary, up to a factor~$1+O(1/N)$. The crux is to relate the multiples near~$d_-$ and near~$d_+$, since no square in between is assumed to be good. But the ratio of two solutions takes a common value on any two circles, because otherwise a truncation of it would contradict the zero flux. So the oscillation of the ratio decreases by the factor~$C/N$ when both circles move inward by a factor~$N$.

\smallskip

\emph{Step 1.} We show that for every~$N\geq8$ there is~$\delta_0>0$ such that the following holds if the square with center~$0$ and side~$4Ns$ is~$\delta_0$-good at a length~$r$. For every positive solution~$w$ of~$\cL^*w=0$ in~$\{s/N<|y|<Ns\}$ with zero flux there is a constant~$c_w>0$ with
\begin{equation}
\label{e.EX.ring}
\Bigl|\frac w{c_w\rho_r}-1\Bigr|\leq\frac5N\qquad\mbox{on}\ \{|y|=s\}\,.
\end{equation}
If~$w$ is a solution in~$B_{Ns}$, then this holds in~$\overline B_s$.

If this is false for some~$N$, then there are~$\delta_i\to0$, squares which are~$\delta_i$-good, and solutions~$w_i$ for which~\eqref{e.EX.ring} fails for every constant~$c_w$. We use units of~$s$, and let~$\zeta_i$ be the quotient of~$w_i$ and the density, normalized by~$\int\zeta_i\psi=1$. By Theorem~\ref{t.EX.harnack} these functions are bounded, uniformly for large~$i$, on every compact subset of the annulus~$\{1/N<|y|<N\}$. By Proposition~\ref{p.TK.harmonic} in small squares, they are there within~$C\delta_i$ of harmonic functions, where~$C$ depends on the subset. A subsequence therefore converges locally uniformly to a harmonic function~$\bar\zeta\geq0$.

By Proposition~\ref{p.EX.averages}, $\int\bar\zeta\psi_2=\int\bar\zeta\psi=1$. The average of~$\bar\zeta$ over the circle~$\{|y|=e^x\}$ is an affine function of~$x$, and the two integrals show that it is constant and equal to one.

For~$j\neq0$ let~$\bar\zeta_j(x)$ be the~$j$th Fourier coefficient of~$\bar\zeta$ on this circle. Since~$\bar\zeta\geq0$, it is bounded by the average, which is one. It solves~$\bar\zeta_j''=j^2\bar\zeta_j$ for~$|x|<\log N$. By the maximum principle,
\begin{equation*}
|\bar\zeta_j(x)|\leq\frac{\cosh(jx)}{\cosh(j\log N)}\,.
\end{equation*}
For~$x=0$ the right side is at most~$2N^{-|j|}$, and the sum over~$j\neq0$ is at most~$4/(N-1)<5/N$. So~\eqref{e.EX.ring} holds for~$w_i$ with~$c_w=1$ if~$i$ is large, a contradiction.

If the functions~$w_i$ are solutions in the disk, then~$\bar\zeta$ is harmonic in~$B_N$, and~$\bar\zeta_j$ is a multiple of~$e^{|j|x}$. So~$|\bar\zeta_j(x)|\leq N^{-|j|}$ for~$x\leq0$, and we obtain a contradiction in the same way.

\smallskip

\emph{Step 2.} Let~$v$ and~$w$ be positive solutions with zero flux in~$\{d_-<|y|<d_+\}$, let~$f=v/w$, and let~$d_-<s<s'<d_+$. We show that the ranges of~$f$ on~$\{|y|=s\}$ and~$\{|y|=s'\}$ intersect. If they do not, then, possibly after exchanging~$v$ and~$w$, there are numbers~$\alpha>\alpha'>0$ such that~$f>\alpha$ on the first circle and~$f<\alpha'$ on the second. Let
\begin{equation*}
\varphi=
\begin{cases}
1&\mbox{in}\ B_s\,,\\
\min\bigl(1,(\alpha-\alpha')^{-1}(f-\alpha')_+\bigr)&\mbox{for}\ s\leq|y|\leq s'\,,\\
0&\mbox{outside}\ B_{s'}\,.
\end{cases}
\end{equation*}
Then~$\varphi$ is admissible in~\eqref{e.EX.flux}. The field~$f\nabla\varphi$ is the gradient of a function of~$f$. This function is constant near each of the two circles. Extended by these constants to~$B_s$ and to the complement of~$B_{s'}$, it is also admissible, if the constant outside is zero. Since~$v=fw$, the zero flux of~$v$ and of~$w$ gives
\begin{equation*}
0=\int(\nabla v+\eta v\b)\cdot\nabla\varphi-\int(\nabla w+\eta w\b)\cdot f\nabla\varphi
=\int w\nabla f\cdot\nabla\varphi=(\alpha-\alpha')\int w\,|\nabla\varphi|^2\,.
\end{equation*}
So~$\nabla\varphi=0$. But~$\varphi$ is continuous and takes the values zero and one, a contradiction.

\smallskip

\emph{Step 3.} We iterate. Let~$f=w_1/w_2$. For~(i) let~$A_0=\{d_-<|y|<d_+\}$, and for~$1\leq j\leq n$ let
\begin{equation*}
A_j=\bigl\{N^jd_-\leq|y|\leq N^{-j}d_+\bigr\}\,.
\end{equation*}
They are not empty, since~$N^{2n}\leq F^2<d_+/d_-$. For~$m=0$ and for~$0<m<\inf_{A_{j-1}}f$ we claim
\begin{equation}
\label{e.EX.contraction}
\osc_{A_j}f\leq\frac CN\inf_{A_j}(f-m)\,,
\end{equation}
with~$C$ independent of~$N$. The function~$v=w_1-mw_2$ is a positive solution with zero flux in the interior of~$A_{j-1}$. Let~$s$ be the radius of a boundary circle of~$A_j$. Then~$A_{j-1}$ contains the annulus~$\{s/N<|y|<Ns\}$, and the square with side~$4Ns$ is one of those in the statement.

We apply Step~1 to~$v$ and to~$w_2$. Since~$\rho_r$ is the same for both, $f-m=v/w_2$ is constant on each of the two circles up to a factor~$1+O(1/N)$. By Step~2 the two constants agree up to such a factor. By Lemma~\ref{l.EX.comparison} for~$v-\lambda w_2$ and~$\lambda w_2-v$ with constants~$\lambda$, the ratio~$v/w_2$ lies between its extrema on the two circles. This proves~\eqref{e.EX.contraction}.

For~(ii) we let~$A_0=B_{d_+}$ and~$A_j=\overline B_{N^{-j}d_+}$. Here the last assertion of Step~1, applied to~$v=w_1-mw_2$ and to~$w_2$, gives~\eqref{e.EX.contraction} directly, without Step~2. Let~$C$ be the larger of the constants in the two cases.

We use~\eqref{e.EX.contraction} for~$j=1$ with~$m=0$, and for~$j\geq2$ with~$m$ tending to the infimum of~$f$ over~$A_{j-1}$. In the second case the right side is at most~$C/N$ times the oscillation of~$f$ over~$A_{j-1}$. Therefore
\begin{equation*}
\osc_{A_n}\log f\leq\frac{\osc_{A_n}f}{\inf_{A_n}f}\leq\Bigl(\frac CN\Bigr)^{n}\,\frac{\inf_{A_1}f}{\inf_{A_n}f}\leq\Bigl(\frac CN\Bigr)^{n}\,.
\end{equation*}
We now fix~$N$ so large that~$C\leq N^{\nf14}$, and then~$\delta_0$ as in Step~1. The right side is at most~$N^{-\nf{3n}4}\leq N^{\nf34}F^{-\nf34}$. Since~$N^n\leq F$, the sets in~(i) and in~(ii) are contained in~$A_n$, and this proves both estimates.
\end{proof}

\begin{remark}[Events which depend on the drift in a domain]
\label{r.EX.locality}
The event that a square is good depends on~$\b$ in the whole plane, through~$\rho_r$. The estimates in Proposition~\ref{p.EX.exit}~(ii) and~(iii), the first one in Proposition~\ref{p.EX.averages} and those in Proposition~\ref{p.EX.ratios} do not contain~$\rho_r$. Hence the event that one of them holds for all solutions in the given domain, with a given number on the right side, depends only on~$\b$ in this domain. We apply~\textup{(P2)} to quantities which are determined by the drift in sets at distance at least one. Good squares enter only through bounds of probabilities.
\end{remark}
\section{The logarithm of the density}
\label{s.density}

This section proves Proposition~\ref{p.density}: in a disk of radius~$r$, the ratios of the values of a positive solution of~$\cL^*w=0$ have moments which are at most powers of~$g_r^{-1}$. Later sections use only this proposition. We use the bounds for the flow and for the displacement, and the estimates of Section~\ref{s.harnack} for positive solutions in good squares.

From one dyadic scale to the next, the logarithm of the average of~$w$ changes by a term which is linear in the residual, up to an error slightly smaller than~$g_s^{\nf12}$ at the scale~$s$. Subsection~\ref{ss.octave} proves this and bounds the variance of the linear term by~$Cg_s$. The sum of these bounds over the scales is at most of order~$\log g_r^{-1}$, and this is the origin of the powers of~$g_r^{-1}$. The errors are too large to be summed, and Subsection~\ref{ss.shell} finds the mean of the increment in another way. If a square is bad, we use a weaker bound, which Subsection~\ref{ss.neighbors} proves by induction on the scale.

\subsection{One octave}
\label{ss.octave}

Two facts are used throughout. First, let~$1\leq s\leq r$, with~$\nf rs$ at most a fixed power of~$g_r^{-1}$. Then~$g_s^{-1}=g_r^{-1}-\log(\nf rs)$, and the logarithm is at most a multiple of~$\log g_r^{-1}$. Hence, if~$\eta_0$ is small depending on this power and on~$P$,
\begin{equation*}
g_r\leq g_s\leq2g_r
\qqand
g_s^P\leq2g_r^P\,.
\end{equation*}
Second, assume~$\cS(R)$, let~$1\leq r\leq R$ and~$r\leq S\leq g_r^{-\nf25}r$, and let
\begin{equation}
\label{e.SC.good}
\delta=C(P,C_*)\Bigl(\frac Sr\Bigr)^{\!\nf98}g_r^{\nf12}\log g_r^{-1}\,.
\end{equation}
By Lemma~\ref{l.EX.probability}, a square of side~$S$ is~$\delta$-good at the length~$r$ with probability at least~$1-Cg_r^{P-\nf45}$. Since~$\nf98\cdot\nf25<\nf12$, the number~$\delta$ is small if~$\eta_0$ is small. We call a square \emph{good} at a length if it is~$\delta_0$-good there, where~$\delta_0>0$ is universal and small enough for the results of Section~\ref{s.harnack} used here.

If a square~$\cu$ of side~$S$ is~$\delta$-good at the length~$r$, then~$|\ee_r|\leq\nf\delta S$ in~$\cu$. Since~$\rho_r-1=r^2\,\nabla\cdot\ee_r$, for every smooth~$f$ with compact support in~$\cu$,
\begin{equation}
\label{e.SC.average}
\Bigl|\int(\rho_r-1)f\Bigr|\leq\delta\,\frac{r^2}S\int|\nabla f|\,.
\end{equation}
Let~$\psi_s=s^{-2}\psi(\cdot/s)$ be the radial probability densities introduced before~\eqref{e.EX.flux}, which are supported in~$\{\nf s2<|y|<s\}$. If~$\cu$ is good at the length~$r$ and contains~$B_s(a)$, with~$s\geq\nf r8$, then~\eqref{e.SC.average} shows that~$\int\rho_r\,\psi_s(\cdot-a)$ lies in~$[\nf12,2]$.

\smallskip

We turn to the rigorous form of~\eqref{e.octave}. The increment from the length~$s$ to the length~$2s$ is computed with the gauge at a shorter length~$\ell$. We assume that
\begin{equation}
\label{e.SC.scales}
g_\ell^{-1}\leq\ell\leq R\,,
\qquad
\frac12g_\ell^{-\nf1{20}}\leq K\leq2g_\ell^{-\nf1{20}}
\qqand
s=K\ell\,.
\end{equation}
Since~$K$ is large, a test function which varies at the scale~$s$ is smooth at the scale~$\ell$ of the gauge. Since~$K$ is only a small power of~$g_\ell^{-1}$, squares of side~$s$ can be good at the length~$\ell$.

Let~$\varphi_s$ be the solution of~$-\ahom_\ell\Delta\varphi_s=\psi_s-\psi_{2s}$ in~$\R^2$ which vanishes outside~$B_{2s}$. It is constant in~$B_{\nf s2}$, and its derivatives of order~$i$ are at most~$C(i)s^{-i}$, since~$\ahom_\ell\geq\nf12$. The linear term of the octave around a point~$a\in\R^2$ is
\begin{equation}
\label{e.SC.Z}
Z_s(a)=-\int\ee_\ell\cdot\nabla\varphi_s(\cdot-a)\,.
\end{equation}

The next lemma says that this is the increment of every positive solution, up to an error which is smaller than~$g_\ell^{\nf12}$. Any exponent slightly larger than~$\nf12$ would do in place of~$\nf{13}{25}$. The errors of~$C\log g_\ell^{-1}$ octaves then add up to less than~$g_\ell^{\nf12}$.

\begin{lemma}[One octave]
\label{l.SC.log.octave}
Assume~$\cS(R)$, and let~$\ell$, $K$ and~$s$ be as in~\eqref{e.SC.scales}. Let~$a_0\in\R^2$ and~$d=64\,g_\ell^{-\nf16}s$. With probability at least~$1-g_\ell^{P-1}$, for all~$w\in\cP(B_d(a_0))$ and~$|a-a_0|\leq s$,
\begin{equation*}
\biggl|\log\frac{\int w\,\psi_s(\cdot-a)}{\int w\,\psi_{2s}(\cdot-a)}-Z_s(a)\biggr|\leq g_\ell^{\nf{13}{25}}
\qquad\mbox{and}\qquad
|Z_s(a)|\leq g_\ell^{\nf25}\,.
\end{equation*}
\end{lemma}

\begin{proof}
The quotient of~$w$ and~$\rho_\ell$ is almost constant in a square whose side is of order~$s$. We test its equation with~$\varphi_s$, and find~$Z_s(a)$ and two terms which are products of two small factors.

Let~$g=g_\ell$ and~$\delta=g^{\nf{11}{25}}$. We use the squares~$\cu_{64s}(a_0)$ and~$\cu_d(a_0)$, whose sides are at most~$Cg^{-\nf1{20}}\ell$ and~$Cg^{-\nf16-\nf1{20}}\ell$. Outside an event of probability at most~$g^{P-1}$, which we exclude from now on, the first is~$\delta$-good and the second~$g^{\nf14}$-good at the length~$\ell$, by~\eqref{e.SC.good} and since
\begin{equation*}
\frac98\cdot\frac1{20}<\frac12-\frac{11}{25}
\qqand
\frac98\Bigl(\frac16+\frac1{20}\Bigr)<\frac14\,.
\end{equation*}

We apply Proposition~\ref{p.EX.flatness} in~$\cu_d(a_0)$, which is contained in~$B_d(a_0)$, with~$4\lambda=g^{\nf16}$. The two smaller squares in its statement are then~$\cu_{64s}(a_0)$ and~$\cu_{16s}(a_0)$. We divide~$w$ by the constant~$c_w$ of the proposition, which does not change the ratio in the lemma. With norms in~$\cu_{16s}(a_0)$ and in units of~$s$, the quotient~$\zeta=w/\rho_\ell$ then satisfies
\begin{equation}
\label{e.SC.flat}
\sup|\zeta-1|+\|\nabla\zeta\|_{H^{-\nf1{10}}}\leq Cg^{\nf16}
\qqand
\bigl\|(\a_\ell^t-\ahom_\ell)\nabla\zeta\bigr\|_{H^{-\nf1{10}}}\leq C\delta g^{\nf16}\,.
\end{equation}

Let~$|a-a_0|\leq s$. We take~$s$ as the unit of length and~$a$ as the origin, and write~$\varphi$ and~$\ee$ for~$\varphi_s$ and~$s\ee_\ell$ in these units. The test functions below are supported in~$B_2$, which lies in the square in~\eqref{e.SC.flat}. There~$\ee$ is at most~$C\delta$, together with its Hölder seminorm of exponent~$\nf18$. We test~\eqref{e.adjoint.quotient}, at the length~$\ell$, with~$\varphi$. Since~$-\ahom_\ell\Delta\varphi=\psi_1-\psi_2$,
\begin{equation*}
\int\zeta\,(\psi_1-\psi_2)
=\ahom_\ell\int\nabla\zeta\cdot\nabla\varphi
=-\int\ee\cdot\nabla\varphi-\int(\zeta-1)\,\ee\cdot\nabla\varphi-\int(\a_\ell^t-\ahom_\ell)\nabla\zeta\cdot\nabla\varphi\,.
\end{equation*}
The first term on the right is~$Z_s(a)$, and by~\eqref{e.SC.flat} the two others are at most~$C\delta g^{\nf16}$.

It remains to pass from~$\zeta$ to~$w=\rho_\ell\,\zeta$. In the present units~$\rho_\ell-1=K^{-2}\,\nabla\cdot\ee$. Hence, for~$f\in\{\psi_1,\psi_2\}$,
\begin{equation*}
\int(\rho_\ell-1)\,\zeta f=-\frac1{K^2}\int\bigl(\zeta\,\ee\cdot\nabla f+f\,\ee\cdot\nabla\zeta\bigr)=O(K^{-2}\delta)\,,
\end{equation*}
by~\eqref{e.SC.flat} and since~$f\ee$ is at most~$C\delta$ in~$H^{\nf1{10}}$. With~$K^{-2}\leq4g^{\nf1{10}}$ and~$|Z_s(a)|\leq C\delta$ we find
\begin{equation*}
\frac{\int w\,(\psi_1-\psi_2)}{\int w\,\psi_2}
=\frac{Z_s(a)+O(\delta g^{\nf1{10}})}{1+O(g^{\nf1{10}})}
=Z_s(a)+O\bigl(g^{\nf{27}{50}}\bigr)\,.
\end{equation*}
The left side is the ratio in the lemma minus one, and the logarithm of the ratio differs from it by~$O(\delta^2)$. The first estimate follows, since~$\nf{27}{50}>\nf{13}{25}$, and the second from~$|Z_s(a)|\leq C\delta$, since~$\nf{11}{25}>\nf25$.
\end{proof}

The variance of the linear term is at most of the order of the coupling. Up to a very small error, the linear term depends only on the drift in an annulus around~$a$.

\begin{lemma}[The linear part]
\label{l.SC.octave}
Assume~$\cS(R)$, and let~$\ell$, $K$ and~$s$ be as in~\eqref{e.SC.scales}. For every~$a\in\R^2$ there is a random variable~$Z_s'(a)$, which depends only on~$\b$ in~$\{\nf s4<|x-a|<3s\}$, such that
\begin{equation*}
\var\bigl[Z_s(a)\bigr]\leq Cg_\ell
\qqand
\E\bigl[|Z_s(a)-Z_s'(a)|^2\bigr]\leq g_\ell^6\,.
\end{equation*}
\end{lemma}

\begin{proof}
By~\eqref{e.SC.Z} the variable~$Z_s(a)$ is the integral of~$\nabla\cdot\ee_\ell$ against~$\varphi_s(\cdot-a)$. We first average the variance over~$a$. Since the test function varies at a scale much larger than~$\ell$, this average is determined to leading order by the second moments of the covariance of the divergence, and these follow from Lemma~\ref{l.covariance}. To bound the error we need a rate of decay of the covariance, which the lemma does not give for~$\ee_\ell$. For local averages of the divergence there is such a rate, because they are expectations over paths. By~\eqref{e.divergence} and duality, for smooth functions~$f$ with compact support,
\begin{equation}
\label{e.SC.duality}
\int(\nabla\cdot\ee_\ell)\,f=\frac1{\ell^2}\int(\sfP_\ell f-f)\,,
\end{equation}
and~$\sfP_\ell f(x)=\bfE^x[f(X_{T_\ell})]$ involves the particle only up to the time~$T_\ell$.

Let~$g=g_\ell$, and let~$\|\cdot\|$ be the norm in~$L^2(\P)$. For~$n\geq1$ let
\begin{equation*}
f^{(n)}(x)=\bfE^x\Bigl[\bigl(f(X_{T_\ell})-f(x)\bigr)\,\indc_{\{\max_{t\leq T_\ell}|X_t-x|<n\ell\}}\Bigr]\,.
\end{equation*}
This number depends only on~$\b$ in~$B_{n\ell}(x)$. The function~$f$ is constant in the disk around~$x$ whose radius is the distance of~$x$ from the support of~$\nabla f$. Therefore only the paths which leave both disks contribute to the difference of~$\sfP_\ell f(x)-f(x)$ and~$f^{(n)}(x)$. If~$|f|\leq1$, then by~\eqref{e.SC.duality}, Proposition~\ref{p.displacement} and Minkowski's inequality
\begin{equation}
\label{e.SC.kill}
\Bigl\|\int(\nabla\cdot\ee_\ell)\,f-\frac1{\ell^2}\int f^{(n)}\Bigr\|\leq\frac C{\ell^2}\int\exp\Bigl(-c\max\Bigl(n,\frac{\dist(x,\supp\nabla f)}\ell\Bigr)\Bigr)\,dx\,.
\end{equation}

\smallskip

\emph{Step 1.} We construct the localized variable. Let~$f=\varphi_s(\cdot-a)$, let~$n$ be a large multiple of~$\log g^{-1}$, and let~$Z_s'(a)=\ell^{-2}\int f^{(n)}$. The integrand vanishes at the points whose distance from the support of~$\nabla f$ is larger than~$n\ell$, and this support is contained in~$\{\nf s2\leq|x-a|\leq2s\}$. Since~$n$ is much smaller than~$K$, we have~$2n\ell<\nf s4$, and the integral depends only on~$\b$ in the annulus of the lemma. By~\eqref{e.SC.kill} the norm of~$Z_s(a)-Z_s'(a)$ is at most~$CK^2e^{-cn}\leq g^3$.

\smallskip

\emph{Step 2.} We compute the moments of the covariance of the divergence. Since clause~(R) bounds~$\ee_\ell$ and not its divergence, we first average over distances of order~$\ell$. Let
\begin{equation*}
\Upsilon=\psi_\ell*(\nabla\cdot\ee_\ell)
\qqand
\gamma(z)=\int_{[0,1)^2}\cov\bigl[\Upsilon(y),\Upsilon(y+z)\bigr]\,dy\,.
\end{equation*}
We show that
\begin{equation}
\label{e.SC.spectrum}
\int\gamma=0\,,\qquad
\int z_iz_j\,\gamma(z)\,dz=-2\eta^2Q_\ell\,\delta_{ij}
\qqand
\int|z|^4\,|\gamma(z)|\,dz\leq C\,C_*\,g\,(\log g^{-1})^6\,\ell^2\,.
\end{equation}

We begin with the last bound. By clause~(R) we have~$\|\Upsilon(y)\|^2\leq CC_*g\,\ell^{-4}$, and~$|\gamma|$ has the same bound. This suffices for~$|z|\leq C\ell\log g^{-1}$.

For larger~$|z|$ we localize~$\Upsilon$. We apply~\eqref{e.SC.kill} to a multiple of~$f=\psi_\ell(y-\cdot)$, which is at most~$C\ell^{-2}$, with~$n=\nf{|z|}{(8\ell)}$. The random variable~$\Upsilon_n(y)=\ell^{-2}\int f^{(n)}$ then satisfies
\begin{equation*}
\|\Upsilon(y)-\Upsilon_n(y)\|\leq C\ell^{-2}e^{-cn}\,,
\end{equation*}
and it depends only on~$\b$ in~$B_{(2n+1)\ell}(y)$. The disks for~$y$ and~$y+z$ have distance at least one. Therefore~$\Upsilon_n(y)$ and~$\Upsilon_n(y+z)$ are independent, and~$|\gamma(z)|\leq C\ell^{-4}e^{-c|z|/\ell}$.

For the first two identities let~$\Gamma_{ij}(z)$ be the integral over~$y\in[0,1)^2$ of the covariance of the~$i$th component of~$\psi_\ell*\ee_\ell$ at~$y$ and the~$j$th component at~$y+z$. Since the covariance is~$\Z^2$-periodic in~$y$, we have~$\gamma=-\sum_{i,j}\partial_i\partial_j\Gamma_{ij}$. The convolution with~$\psi_\ell$ does not change the integral of a covariance, so that~$\int\Gamma_{ij}=\eta^2Q_\ell\,\delta_{ij}$ by Lemma~\ref{l.covariance}. We integrate by parts twice, with a cutoff function whose contribution vanishes in the limit because~$\Gamma$ is integrable, and obtain the two identities.

\smallskip

\emph{Step 3.} We bound the variance. Let~$\Phi(z)=\int\varphi_s(x)\,\varphi_s(x+z)\,dx$. This function is even, and by Taylor's formula
\begin{equation*}
\Bigl|\Phi(z)-\int\varphi_s^2+\frac12\int(z\cdot\nabla\varphi_s)^2\Bigr|\leq|z|^4\int|D^2\varphi_s|^2\,.
\end{equation*}
Since the law of~$\Upsilon$ is invariant under~$\Z^2$, we first average over~$a$ in a unit cell. By~\eqref{e.SC.spectrum},
\begin{align*}
\int_{[0,1)^2}\var\Bigl[\int\Upsilon\,\varphi_s(\cdot-a)\Bigr]\,da
&=\int\gamma(z)\,\Phi(z)\,dz
\\
&\leq\eta^2Q_\ell\int|\nabla\varphi_s|^2+C\,C_*\,g\,(\log g^{-1})^6\,\ell^2\int|D^2\varphi_s|^2
\leq Cg\,.
\end{align*}
In the last step we used that~$\eta^2Q_\ell=4\pi\ahom_\ell^2\,\hat g_\ell\leq Cg$ by Proposition~\ref{p.flow}, that the last integral is at most~$Cs^{-2}$, and that~$(\ell/s)^2=K^{-2}\leq4g^{\nf1{10}}$.

It remains to remove the two averages. Since~$\psi$ is radial, the average over distances of order~$\ell$ replaces~$\nabla\varphi_s$ in~\eqref{e.SC.Z} by~$\nabla(\psi_\ell*\varphi_s)$, which changes it by at most~$C\ell^2s^{-3}$. A translation by a vector in the unit cell changes~$\nabla\varphi_s$ by at most~$Cs^{-2}$. By clause~(R) both change~$Z_s(a)$ by at most~$C(C_*g)^{\nf12}(K^{-1}+\ell^{-1})\leq g^{\nf12}$ in norm, and so the bound holds for every~$a$.
\end{proof}

\subsection{Neighboring squares}
\label{ss.neighbors}

If one of its squares is bad, Lemma~\ref{l.SC.log.octave} gives no information. In this subsection we bound the exponential moments of the difference of the averages of~$\log w$ over two neighboring squares, at all lengths up to~$R$ and without an exceptional event. At lengths of order~$\eta^{-1}$ the bound follows from the classical Harnack inequality. In units of such a length the drift is bounded, and by~\cite[Theorem~8.20]{GilbargTrudinger} in a chain of small disks, for every~$A\geq1$,
\begin{equation}
\label{e.SC.small}
\sup_{B_r(y)}w\leq C(A)\inf_{B_r(y)}w
\qquad\mbox{if }0<r\leq A\eta^{-1}\mbox{ and }w\in\cP(B_{2r}(y))\,.
\end{equation}

We compare the averages of~$\log w$ over the squares~$\cu_r(y)$ and~$\cu_r(y+rv)$, which are neighbors if~$v\in\R^2$ satisfies~$|v|_\infty\leq1$ in the maximum norm. Let
\begin{equation*}
M_r(y;w)=\fint_{\cu_r(y)}\log w
\qqand
D_r(y,v)=\sup_{w\in\cP(B_{5r}(y))}\bigl|M_r(y;w)-M_r(y+rv;w)\bigr|\,.
\end{equation*}
The supremum depends only on~$\b$ in~$B_{5r}(y)$. Its exponential moments are bounded uniformly in~$r$.

\begin{proposition}[Neighboring squares]
\label{p.SC.squares}
Assume~$\cS(R)$. There is~$C_0<\infty$, depending only on the law of~$\b$, such that the following holds for every~$\alpha\geq1$, if~$\eta_0$ is small depending on~$\alpha$. For~$0<r\leq R$ and~$y,v\in\R^2$ with~$|v|_\infty\leq1$,
\begin{equation}
\label{e.SC.squares}
\E\bigl[\exp\bigl(\alpha D_r(y,v)\bigr)\bigr]\leq e^{C_0\alpha}\,.
\end{equation}
\end{proposition}

The proof is by induction on~$r$, and the next two lemmas prepare it. In them~\eqref{e.SC.squares} is a hypothesis, for one number~$\alpha$ and up to a given length, and the constants may depend on~$C_0$. The first lemma compares averages over two annuli. For~$s\geq1$ and~$y\in\R^2$ let
\begin{equation*}
\overline M_s(y;w)=\int\psi_s(x-y)\,M_{\nf s{16}}(x;w)\,dx\,.
\end{equation*}
This is an average of~$\log w$ over an annulus around~$y$ with radii of order~$s$. We write~$\overline M_s(w)$ if~$y=0$.

\begin{lemma}[Two annuli]
\label{l.SC.radial}
Let~$y\in\R^2$, let~$s\geq1$, let~$m\geq0$ be an integer and let~$t=2^ms$. Suppose that~\eqref{e.SC.squares} holds with some~$\alpha\geq1$ for~$0<r\leq t$, and let~$1\leq\beta\leq c\alpha$.
\begin{enumerate}
\item[\textup{(i)}] Let~$V=\{\nf s6<|x-y|<\nf{5t}4\}$. Then
\begin{equation*}
\E\Bigl[\exp\Bigl(\beta\sup_{w\in\cP(V)}\bigl|\overline M_s(y;w)-\overline M_t(y;w)\bigr|\Bigr)\Bigr]\leq e^{C\beta m}\,.
\end{equation*}

\item[\textup{(ii)}] Let~$s\leq2$ and~$d\geq\max(5,\nf{5t}4)$. Then
\begin{equation*}
\E\Bigl[\exp\Bigl(\beta\sup_{w\in\cP(B_d(y))}\bigl|\log w(y)-\overline M_t(y;w)\bigr|\Bigr)\Bigr]\leq e^{C\beta(m+1)}\,.
\end{equation*}
\end{enumerate}
\end{lemma}

\begin{proof}
The increments over the octaves are bounded by random variables which depend on~$\b$ in different annuli. We take~$y$ as the origin of the coordinates. This is possible because the hypothesis holds for all centers. For~$0\leq i<m$ let~$t_i=2^is$. Then
\begin{equation*}
\overline M_{t_i}(w)-\overline M_{2t_i}(w)=\int\psi(x)\,\bigl(M_{\nf{t_i}{16}}(t_ix;w)-M_{\nf{t_i}8}(2t_ix;w)\bigr)\,dx\,.
\end{equation*}
The square with center~$2t_ix$ and side~$\nf{t_i}8$ consists of four squares of side~$\nf{t_i}{16}$. The segments from~$t_ix$ to their centers are divided into boundedly many displacements which are admissible in the definition of~$D_{\nf{t_i}{16}}$. The disks of radius~$\nf{5t_i}{16}$ around the points of these segments lie in the annulus~$\{\nf{t_i}6<|x|<\nf{5t_i}2\}$, which is a subset of~$V$. Therefore the absolute value of the left side is, for all~$w\in\cP(V)$, at most a random variable~$\overline D_i$ which depends only on~$\b$ in this annulus, and which is an average of sums of boundedly many variables~$D_{\nf{t_i}{16}}$.

The annuli for~$t_i$ and~$t_{i+5}$ have distance at least one, so that~$\overline D_i,\overline D_{i+5},\overline D_{i+10},\ldots$ are independent. We use Hölder's inequality for the five classes of indices, and then Jensen's and Hölder's inequalities:
\begin{equation*}
\E\Bigl[\exp\Bigl(\beta\sum_{i<m}\overline D_i\Bigr)\Bigr]\leq\prod_{i<m}\E\bigl[\exp(5\beta\overline D_i)\bigr]^{\nf15}\leq e^{C\beta m}
\qquad\mbox{if }C\beta\leq\alpha\,.
\end{equation*}
This proves~(i). If~$s\leq2$, then~$|\log w(0)-\overline M_s(w)|\leq C$ for~$w\in\cP(B_5)$, by~\eqref{e.SC.small}. Since~$V\subseteq B_d$, the second assertion follows from the first.
\end{proof}

The second lemma is needed because Lemma~\ref{l.SC.log.octave} concerns the logarithm of an average, and~\eqref{e.SC.squares} the average of the logarithm. We fix a length~$h\geq1$. For~$a\in\R^2$ and a positive function~$w$ let
\begin{equation}
\label{e.SC.gap}
\Gamma_a(w)=\log\int w\,\psi_h(\cdot-a)-M_h(a;w)\,.
\end{equation}
If~$w$ is replaced by~$w'$, then each of the two terms changes by a number between the infimum and the supremum of~$\log(w'/w)$ in~$B_h(a)$. Hence
\begin{equation}
\label{e.SC.osc}
|\Gamma_a(w)-\Gamma_a(w')|\leq\osc_{B_h(a)}\,\log\frac w{w'}\,.
\end{equation}

The number~$\Gamma_a(w)$ is not small. But in good squares, by this estimate and Harnack's inequality, it depends only weakly on~$w$. We compute it for one solution which is determined by the drift near~$a$. For~$F\geq8$ let~$w_a$ be the solution of~$\cL^*w_a=0$ in~$B_{Fh}(a)$ with~$w_a=1$ on the boundary. The \emph{local term}~$\Gamma_a^F=\Gamma_a(w_a)$ depends only on~$\b$ in~$B_{Fh}(a)$, and its law is~$\Z^2$-periodic in~$a$. Hence its mean almost cancels in a difference of two averages over~$a$, and its fluctuations average out.

\begin{lemma}[Local terms]
\label{l.SC.tiles}
Suppose that~\eqref{e.SC.squares} holds for~$0<r\leq h$ with some~$\alpha\geq C$. Then~$\E[|\Gamma_a^F|^{2p}]\leq C(p)(1+\log h)^{2p}$ for every~$a\in\R^2$ and~$p\in\N$. Let~$\nu$ be a probability measure on~$\R^2$ with bounded support, and let~$U$ range over the squares of side~$2Fh+1$. For every~$p\in\N$,
\begin{equation*}
\E\biggl[\Bigl|\int\bigl(\Gamma_a^F-\E[\Gamma_a^F]\bigr)\,\nu(da)\Bigr|^{2p}\biggr]\leq C(p)\,\Bigl((1+\log h)^2\,\sup_U\nu(U)\Bigr)^{\!p}\,.
\end{equation*}
\end{lemma}

\begin{proof}
For the first estimate we compare~$\log w$ at a point with its average over a square, through~$C(1+\log h)$ octaves. For~$|x-a|\leq h$ let~$\Sigma(x)$ be the supremum of~$|\log w(x)-M_h(a;w)|$ over~$w\in\cP(B_{5h}(x))$. We write
\begin{equation*}
\log w(x)-M_h(a;w)=\bigl(\log w(x)-\overline M_h(x;w)\bigr)+\int\psi_h(y-x)\,\bigl(M_{\nf h{16}}(y;w)-M_h(a;w)\bigr)\,dy\,.
\end{equation*}
The first term is bounded by Lemma~\ref{l.SC.radial}~(ii). The second is an average of sums of boundedly many differences which are bounded by variables~$D_{\nf h{16}}$. By Hölder's and Jensen's inequalities and~\eqref{e.SC.squares}, the exponential moment of~$\Sigma(x)$ is at most~$e^{C(1+\log h)}$. Since~$B_{5h}(x)\subseteq B_{Fh}(a)$, the logarithm of~$w_a(x)e^{-M_h(a;w_a)}$ is at most~$\Sigma(x)$ in absolute value. By Jensen's inequality
\begin{equation*}
\exp\bigl(|\Gamma_a^F|\bigr)\leq\int\psi_h(x-a)\,e^{\Sigma(x)}\,dx\,,
\end{equation*}
and hence the moment of order~$2p$ of~$\Gamma_a^F$ is at most~$C(p)(1+\log h)^{2p}$ for every~$p\in\N$.

For the second estimate we use that~$\Gamma_a^F$ depends only on~$\b$ in~$B_{Fh}(a)$. We divide the plane into squares~$U$ of side~$2Fh+1$, and these into four classes, with distances at least~$2Fh+1$ in each class. In one class, the contributions of the squares~$U$ to the integral are centered and independent, and their moments of order~$2p$ are at most~$C(p)((1+\log h)\,\nu(U))^{2p}$. By the inequalities of Marcinkiewicz--Zygmund and Minkowski, the moment of order~$2p$ of their sum is at most
\begin{equation*}
C(p)\Bigl((1+\log h)^2\sum_U\nu(U)^2\Bigr)^{\!p}\leq C(p)\Bigl((1+\log h)^2\,\sup_U\nu(U)\Bigr)^{\!p}\,.
\qedhere
\end{equation*}
\end{proof}

\begin{proof}[Proof of Proposition~\ref{p.SC.squares}]
The proof is by induction on~$r$. Outside a rare event, $D_r(y,v)$ is at most a constant which does not depend on~$C_0$, and this constant determines~$C_0$. On the rare event, on which a square is bad or a certain average is large, we use the bound at the length~$\nf r{300}$. Since distant parts of a square are independent, it gives a bound for the exponential moment of order~$2\alpha$. This bound is much worse than~\eqref{e.SC.squares}, but by the Cauchy--Schwarz inequality the small probability of the event compensates for it.

\smallskip

\emph{Step 1.} We describe the induction. By Jensen's inequality we may assume that~$\alpha$ is large. If~$r\leq300\,\eta^{-1}$, then~$D_r(y,v)\leq C$ by~\eqref{e.SC.small}. Let~$n=300$ and~$300\,\eta^{-1}<r\leq R$, and suppose that~\eqref{e.SC.squares} holds up to the length~$\nf rn$. We show in Step~2 that
\begin{equation}
\label{e.SC.recursion}
\E\bigl[\exp\bigl(2\alpha D_r(y,v)\bigr)\bigr]\leq e^{2nC_0\alpha}\,,
\end{equation}
and in Steps~3 to~5 that there is an event~$\mathcal G$ with
\begin{equation}
\label{e.SC.typical}
D_r(y,v)\leq C\quad\mbox{on the event }\mathcal G
\qqand
\P[\mathcal G^c]\leq g_r\,,
\end{equation}
where~$C$ does not depend on~$C_0$. By the Cauchy--Schwarz inequality, these two bounds imply
\begin{equation*}
\E\bigl[\exp\bigl(\alpha D_r(y,v)\bigr)\bigr]\leq e^{C\alpha}+g_r^{\nf12}e^{nC_0\alpha}\leq e^{C_0\alpha}\,,
\end{equation*}
if~$C_0=C+1$ and~$\eta_0$ is small depending on~$\alpha$.

\smallskip

\emph{Step 2.} We prove~\eqref{e.SC.recursion}. Let~$z$ range over the centers of the~$n^2$ squares of side~$\nf rn$ which form~$\cu_r(y)$. We divide the displacement~$rv$ into~$n$ equal parts and find
\begin{equation*}
D_r(y,v)\leq\frac1{n^2}\sum_z\sum_{0\leq i<n}D_{z,i}\,,
\qquad
D_{z,i}=D_{\nf rn}\Bigl(z+\frac inrv,v\Bigr)\,.
\end{equation*}
We divide the centers into~$144$ classes, so that the coordinates of two centers in one class differ by multiples of~$12\,\nf rn$. For a fixed~$i$, the disks of radius~$5\,\nf rn$ around the points~$z+\nf in\,rv$ of one class have distance at least~$\nf rn\geq1$, and the variables~$D_{z,i}$ of this class are independent.

By convexity, the left side of~\eqref{e.SC.recursion} is at most the largest of the following expectations, where~$i$ is fixed and~$z$ ranges over one class. Each class has~$\nf{n^2}{144}$ elements, because~$n=300$ is a multiple of~$12$. Since~$288\leq n$, Jensen's inequality gives
\begin{equation*}
\E\Bigl[\exp\Bigl(\frac{288\,\alpha}n\sum_zD_{z,i}\Bigr)\Bigr]
\leq\prod_z\E\bigl[e^{\alpha D_{z,i}}\bigr]^{\nf{288}n}
\leq e^{2nC_0\alpha}\,.
\end{equation*}

\smallskip

\emph{Step 3.} We define the event~$\mathcal G$. Let~$g=g_r$. We divide each of the two squares into~$N^2$ tiles of side~$h=\nf rN$ and compare the tiles in pairs, where~$N$ is the least integer which is at least~$\min(\eta r,g^{-2})$. Then~$1\leq h\leq\nf r{300}$ and~$N\leq2g^{-2}$. If~$\eta r\leq g^{-2}$, then~$h\leq\eta^{-1}$, and~\eqref{e.SC.small} applies in each tile. Otherwise there are at least~$g^{-4}$ pairs, and we average over them.

The drift should have the same law near both tiles of a pair. We therefore replace~$rv$ by a displacement~$u\in\Z^2$ with~$|u-rv|_\infty\leq\nf12$. By~\eqref{e.SC.small}, this changes~$M_r(y+rv;w)$ by at most~$C$. Let~$\mathcal A$ be the set of the centers of the tiles in~$\cu_r(y)$. By~\eqref{e.SC.gap}, for~$w\in\cP(B_{5r}(y))$,
\begin{equation}
\label{e.SC.pairs}
M_r(y;w)-M_r(y+u;w)
=\frac1{N^2}\sum_{a\in\mathcal A}\log\frac{\int w\,\psi_h(\cdot-a)}{\int w\,\psi_h(\cdot-a-u)}
-\frac1{N^2}\sum_{a\in\mathcal A}\bigl(\Gamma_a(w)-\Gamma_{a+u}(w)\bigr)\,.
\end{equation}

In the first sum we pass from the length~$h$ to a length of order~$r$ through the octaves~$s_i=2^ih$, with~$0\leq i\leq m$ and~$\nf r8<s_m\leq\nf r4$. The terms of the second sum are bounded if~$h\leq\eta^{-1}$, and otherwise we replace~$\Gamma_a(w)$ by the local term~$\Gamma_a^8$.

Let~$\mathcal G$ be the event that the following assertions hold.
\begin{enumerate}
\item[(i)] For every~$a\in\mathcal A\cup(\mathcal A+u)$ and~$0\leq i<m$, the square~$\cu_{16s_i}(a)$ is~$\delta_i$-good at the length~$s_i$, where~$\delta_i$ is the number~\eqref{e.SC.good} for this square.

\item[(ii)] The square~$\cu_{7r}(y)$ is good at the length~$r$.

\item[(iii)] If~$h>\eta^{-1}$, then for every~$a\in\mathcal A\cup(\mathcal A+u)$ the square~$\cu_{8h}(a)$ is good at the length~$h$.

\item[(iv)] If~$h>\eta^{-1}$, then the averages of~$\Gamma_a^8-\E[\Gamma_a^8]$ over~$a\in\mathcal A$ and over~$a\in\mathcal A+u$ are at most one in absolute value.
\end{enumerate}

\smallskip

\emph{Step 4.} We show that the two sums in~\eqref{e.SC.pairs} are bounded on the event~$\mathcal G$. This gives the first part of~\eqref{e.SC.typical}. Let~$w\in\cP(B_{5r}(y))$ and~$a\in\mathcal A\cup(\mathcal A+u)$. For~$i<m$ we have~$B_{8s_i}(a)\subseteq B_{5r}(y)$. By~(i) we can apply Proposition~\ref{p.EX.averages}, with its parameter equal to~$8$, in each of the at most~$C\log g^{-1}$ octaves. This gives
\begin{equation*}
\Bigl|\log\frac{\int w\,\psi_h(\cdot-a)}{\int w\,\psi_{s_m}(\cdot-a)}\Bigr|\leq C\sum_{i<m}\delta_i\leq1\,.
\end{equation*}
It remains to compare the integrals at the length~$s_m$ for different~$a$. The disks~$B_{s_m}(a)$ lie in~$\cu_{5r}(y)$, and~$\cu_{7r}(y)$ is a subset of~$B_{5r}(y)$. By~(ii) and Theorem~\ref{t.EX.harnack}, the quotient~$w/\rho_r$ varies in~$\cu_{5r}(y)$ at most by the factor~$C$. Since the integrals of~$\rho_r\,\psi_{s_m}(\cdot-a)$ lie in~$[\nf12,2]$, the numbers~$\int w\,\psi_{s_m}(\cdot-a)$ are comparable for all~$a$. Hence the first sum is bounded.

We turn to the second sum. If~$h\leq\eta^{-1}$, then~$|\Gamma_a(w)|\leq C$ by~\eqref{e.SC.small}. If~$h>\eta^{-1}$, we apply Theorem~\ref{t.EX.harnack} in the square of~(iii) to~$w$ and to the solution~$w_a$ in the definition of~$\Gamma_a^8$. With~\eqref{e.SC.osc} we obtain~$|\Gamma_a(w)-\Gamma_a^8|\leq C$. Since~$u\in\Z^2$, the expectations of~$\Gamma_a^8$ and~$\Gamma_{a+u}^8$ are equal, and by~(iv) the second sum is bounded.

\smallskip

\emph{Step 5.} We bound the probability of~$\mathcal G^c$. Since~$N\leq2g^{-2}$, assertions~(i)--(iii) concern at most~$Cg^{-4}\log g^{-1}$ squares. For each of them the assertion fails with probability at most~$Cg^{P-\nf45}$.

For~(iv) let~$h>\eta^{-1}$, so that~$N\geq g^{-2}$. By the induction hypothesis we may apply Lemma~\ref{l.SC.tiles}, with~$p=1$ and with the uniform probability measures on~$\mathcal A$ and on~$\mathcal A+u$. These measures give at most the mass~$CN^{-2}\leq Cg^4$ to a square of side~$16h+1$. Since~$\log h\leq\log r\leq g^{-1}$, the two averages in~(iv) have second moments at most~$Cg^2$, and~(iv) fails with probability at most~$Cg^2$. Since~$P$ is large, this proves the second part of~\eqref{e.SC.typical}.
\end{proof}

\subsection{One shell}
\label{ss.shell}

We want to compare all positive solutions with the density~$\rho_S$. It is not a solution itself, since~$\cL^*\rho_S=S^{-2}(1-\rho_S)$. But in a disk whose radius is shorter than~$S$ by a power of~$g_S$, it is close to the solution which has the same values on the boundary.

\begin{lemma}[A solution close to the density]
\label{l.SC.lengths}
Assume~$\cS(R)$. Let~$y\in\R^2$, $s\geq1$ and~$S=g_s^{-\nf12}s$, with~$S\leq R$, and let~$\hat w$ be the solution of~$\cL^*\hat w=0$ in~$B_s(y)$ with~$\hat w=\rho_S$ on the boundary. With probability at least~$1-g_s^{P-1}$,
\begin{equation*}
\Bigl|\log\frac{\rho_S}{\hat w}\Bigr|\leq Cg_s\qquad\mbox{in }B_s(y)\,.
\end{equation*}
\end{lemma}

\begin{proof}
The difference~$\rho_S-\hat w$ is the potential of~$S^{-2}(1-\rho_S)$. We show that it is at most~$C(\nf sS)^2(\rho_s+\rho_S)$, and that~$\rho_S\geq c\rho_s$.

Let~$s'=g_s^{-\nf14}s$, so that~$S=g_s^{-\nf14}s'$. By~\eqref{e.SC.good}, with the probability in the lemma, $\cu_{8s}(y)$ and~$\cu_{s'}(y)$ are good at the length~$s$, and~$\cu_S(y)$ is good at the length~$s'$. In~$\cu_S(y)$ and~$\cu_{s'}(y)$ we apply the second estimate in Corollary~\ref{c.EX.densities} to the density whose length is the side of the square:
\begin{equation*}
\rho_S\geq c\,\rho_{s'}\geq c\,\rho_s\qquad\mbox{in }B_s(y)\,.
\end{equation*}
Let~$\chi=\rho_S/\rho_s$. In~$B_s(y)$ we have~$\chi\geq c$, and by the first estimate of the same corollary in~$\cu_{8s}(y)$ also~$\sup\chi\leq C\inf\chi$.

The function~$v=(\rho_S-\hat w)/\rho_s$ vanishes on~$\partial B_s(y)$ and solves
\begin{equation*}
\cL^*(\rho_sv)=S^{-2}(1-\rho_S)=S^{-2}-S^{-2}\rho_s\,\chi\qquad\mbox{in }B_s(y)\,.
\end{equation*}
The right side lies between~$-S^{-2}\rho_s\sup\chi$ and~$S^{-2}$. By Lemma~\ref{l.EX.comparison} and Proposition~\ref{p.EX.exit}~(i) in~$\cu_{8s}(y)$,
\begin{equation*}
-C\Bigl(\frac sS\Bigr)^{\!2}\sup_{B_s(y)}\chi\leq v\leq C\Bigl(\frac sS\Bigr)^{\!2}\,.
\end{equation*}
Since~$1\leq C\chi$ and~$\sup\chi\leq C\chi$, we find~$|v|\leq C(\nf sS)^2\chi=Cg_s\chi$. Finally~$\hat w/\rho_S=1-v/\chi$.
\end{proof}

We group the dyadic scales into shells. Let~$r_0$ be the least power of two with~$r_0\geq g_0^{-10}$ and, for~$j\geq0$, let~$r_{j+1}$ be the least power of two with~$r_{j+1}\geq g_{r_j}^{-10}r_j$. The exponent~$10$ could be larger. The ratio of two solutions is almost constant only far from the boundary. We therefore widen each shell by the factor~$g_{r_j}^{-2}$ on both sides. Let~$V_j$ be the wider shell. For each of the two signs, let~$\Xi_j^\pm$ be the supremum of the increment over all~$w\in\cP(V_j)$ which have zero flux in the sense of~\eqref{e.EX.flux}:
\begin{equation*}
V_j=\bigl\{g_{r_j}^2r_j<|x|<g_{r_j}^{-2}r_{j+1}\bigr\}
\qqand
\Xi_j^{\pm}=\sup_w\,\pm\bigl(\overline M_{r_j}(w)-\overline M_{r_{j+1}}(w)\bigr)\,.
\end{equation*}

By Remark~\ref{r.EX.locality}, the random variables~$\Xi_j^\pm$ depend only on~$\b$ in~$V_j$. The annuli~$V_j$ and~$V_{j'}$ have distance at least one if~$j'\geq j+2$, because the inner radius of~$V_{j'}$ is at least~$g_{r_j}^{-7}r_{j+1}$. Hence the variables~$\Xi_j^\pm$ with even~$j$ are independent, and so are those with odd~$j$.

There are at most~$C\log g_{r_j}^{-1}$ octaves in a shell. The next proposition bounds the exponential moments of~$\Xi_j^\pm$ like those of a centered Gaussian variable with the variance~$Cg_{r_j}$ per octave.

\begin{proposition}[One shell]
\label{p.SC.shell}
Assume~$\cS(R)$, let~$\beta_0<\infty$ and let~$P$ be large enough, depending on~$\beta_0$. If~$g_{r_j}^{-5}r_{j+1}\leq R$, then for~$1\leq\beta\leq\beta_0$
\begin{equation*}
\E\bigl[\exp\bigl(\beta\,\Xi_j^{\pm}\bigr)\bigr]\leq\exp\bigl(C\beta^2g_{r_j}\log g_{r_j}^{-1}\bigr)\,.
\end{equation*}
\end{proposition}

\begin{proof}
The crux is the mean of the increment. Lemma~\ref{l.SC.log.octave} gives it only up to an error of order~$g_{r_j}^{\nf12}$, much larger than the bound we claim. We use instead that all positive solutions with zero flux have almost the same increment, so that we may compute it for the density~$\rho_S$, with~$S$ much larger than~$r_{j+1}$. For~$\rho_S$ it is a difference of two averages of~$\log\rho_S$. Up to small errors and a truncation, its mean almost vanishes, because the law of~$\rho_S$ is invariant under~$\Z^2$. Lemmas~\ref{l.SC.log.octave} and~\ref{l.SC.octave} are needed for the second moment, and to show that the increment is small outside a rare event.

We write~$g=g_{r_j}$, $r=r_j$ and~$r'=r_{j+1}$. Let~$h$ be the largest of the lengths~$2^{-i}r$ which is at most~$g^4r$. This is the length in the definition of the local terms. Let
\begin{equation*}
d=g^{-2}r'
\qqand
S=g_d^{-\nf12}d\,,
\end{equation*}
so that~$d$ is the outer radius of~$V_j$. Since~$tg_t^{10}$ increases with~$t$, we have~$r\geq\nf12\,g^{-10}$. All lengths in this proof lie between~$g^5r\geq\nf12\,g^{-5}$ and~$g^{-5}r'\leq R$, and their couplings lie between~$\nf g2$ and~$2g$.

\smallskip

\emph{Step 1.} We define a random variable~$Y$ with an almost vanishing mean, to which we shall compare the increments of all solutions. The squares of sides~$\nf r{16}$ and~$\nf{r'}{16}$ in the definition of~$\overline M_r$ and~$\overline M_{r'}$ consist of squares of side~$h$. Hence there are probability densities~$\nu_r$ and~$\nu_{r'}$ such that, with~$\nu=\nu_r-\nu_{r'}$,
\begin{equation*}
\overline M_r(w)-\overline M_{r'}(w)=\int\nu(a)\,M_h(a;w)\,da\,.
\end{equation*}
For~$t\in\{r,r'\}$, the density~$\nu_t$ is supported in~$\{\nf{9t}{20}<|a|<\nf{21t}{20}\}$, and it satisfies~$\nu_t\leq Ct^{-2}$ and~$|\nabla\nu_t|\leq Ct^{-3}$. The integral of a bounded~$\Z^2$-periodic function~$\phi$ against~$\nu_t$ therefore differs from the mean of~$\phi$ by at most~$Ct^{-1}\sup|\phi|$, and so
\begin{equation}
\label{e.SC.periodic}
\Bigl|\int\nu\,\phi\Bigr|\leq Cr^{-1}\sup|\phi|\,.
\end{equation}

By~\eqref{e.SC.gap}, $M_h(a;\rho_S)$ is the difference of~$f(a)=\log\int\rho_S\,\psi_h(\cdot-a)$ and~$\Gamma_a(\rho_S)$. We replace the second term by the local term~$\Gamma_a^F$ with~$F=g^{-2}$. We also replace~$f$ by its truncation~$\tilde f$ at~$\pm g^{-1}$, because no bound for the moments of~$\rho_S$ is available here. Let
\begin{equation*}
Y=\int\nu(a)\,\bigl(\tilde f(a)-\Gamma_a^F\bigr)\,da\,.
\end{equation*}
The laws of~$\rho_S$ and of the drift are invariant under~$\Z^2$, so the expectation of~$\tilde f(a)-\Gamma_a^F$ is periodic in~$a$. By Proposition~\ref{p.SC.squares} we may apply Lemma~\ref{l.SC.tiles}. Since~$1+\log h\leq Cg^{-1}$, it gives with~\eqref{e.SC.periodic}
\begin{equation}
\label{e.SC.mean}
\bigl|\E[Y]\bigr|\leq Cg^{-1}r^{-1}\leq Cg^8
\qqand
\E\bigl[Y^2\bigr]\leq Cg^{-2}\,.
\end{equation}

\smallskip

\emph{Step 2.} We define an event~$\mathcal G$ on which~$Y$ can be computed, and estimate the probability of its complement. Let~$\hat w$ be the solution of~$\cL^*\hat w=0$ in~$B_d$ with~$\hat w=\rho_S$ on the boundary.

We shall compute its averages with the octaves~$s_i=2^ih$, up to a length slightly larger than~$r'$. Let~$m$ be such that~$g^{-1}r'\leq s_m<2g^{-1}r'$. Thus~$m\leq C\log g^{-1}$. For~$i<m$ the lengths~$s=s_i$ and~$\ell=\ell_i=g_h^{\nf1{20}}s_i$ satisfy~\eqref{e.SC.scales}, since~$\ell_i\geq g^{-5}$. Figure~\ref{f.shell} shows the lengths.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.15cm,y=.5cm,font=\small]
\draw (.4,0)--(7.17,0); \draw[->] (7.33,0)--(12.8,0);
\draw (7.1,-.2)--(7.24,.2); \draw (7.26,-.2)--(7.4,.2);
\foreach \x/\t in {1/$h$,3/$Fh$,5/$r$,9.5/$r'$,10.5/$s_m$,11.5/$d$,12/$S$} {\draw (\x,.12)--(\x,-.12); \node[below,text height=1.7ex,text depth=.5ex] at (\x,-.12) {\t};}
\draw[|-|,thick] (1,.8)--(3,.8); \node[above] at (2,.8) {local terms};
\draw[|-|,thick] (5,.8)--(9.5,.8); \node[above] at (7.25,.8) {the increment~$\overline M_r-\overline M_{r'}$};
\draw[|-|,thick] (3,2.3)--(11.5,2.3); \node[above] at (7.25,2.3) {the annulus~$V_j$};
\draw[|-|,thick] (1,3.8)--(10.5,3.8); \node[above] at (5.75,3.8) {octaves around a point~$a$};
\foreach \i in {1,...,37} \draw (1+.25*\i,3.68)--(1+.25*\i,3.92);
\end{tikzpicture}
\caption{The lengths in the proof of Proposition~\ref{p.SC.shell}, on a logarithmic axis which is shortened between~$r$ and~$r'$. The drawing shows the powers of~$g$ and not the constant factors. For instance, the inner radius~$g^2r$ of~$V_j$ is at most twice~$Fh$, and it is drawn at~$Fh$.}
\label{f.shell}
\end{figure}

Let~$\mathcal N$ be a set of at most~$Cg^{-28}$ points of~$B_{2r'}$ such that every point of this disk has distance at most~$h$ from~$\mathcal N$. Let~$\mathcal G$ be the event that the following assertions hold.
\begin{enumerate}
\item[(i)] $\osc\log(w_1/w_2)\leq Cg$ in~$\{\nf{2r}5\leq|x|\leq\nf{11r'}{10}\}$ for all~$w_1,w_2\in\cP(V_j)$ with zero flux.

\item[(ii)] $\osc\log(w_1/w_2)\leq Cg$ in~$B_{2h}(a_0)$ for all~$w_1,w_2\in\cP(B_{Fh/2}(a_0))$ and~$a_0\in\mathcal N$.

\item[(iii)] $|\log(\rho_S/\hat w)|\leq Cg$ in~$B_d$, and~$|f(a)|\leq C\log g^{-1}$ for~$|a|\leq\nf{11r'}{10}$.

\item[(iv)] The estimates of Lemma~\ref{l.SC.log.octave} hold for~$s=s_i$, $\ell=\ell_i$, $0\leq i<m$ and~$a_0\in\mathcal N$, and~$\cu_{16s_m}(0)$ is good at the length~$s_m$.

\item[(v)] The integral of~$\nu(a)\,\Gamma_a^F$ over~$a$ is at most~$g^{\nf12}$ in absolute value.
\end{enumerate}
We claim that for every~$n<\infty$, if~$P$ is large depending on~$n$,
\begin{equation}
\label{e.SC.badevent}
\P[\mathcal G^c]\leq g^n\,.
\end{equation}

Assertions~(i) and~(ii) hold, with errors at most~$Cg^{\nf32}$, on the event that the squares in Proposition~\ref{p.EX.ratios} are good at the length of their side. For~(i) we apply the proposition in~$V_j$, with~$d_-=g^2r$, $d_+=d$ and~$\nf{2F}5$ in place of~$F$. The sides of the squares are between~$g^2r$ and~$4d$.

For~(ii) we apply the proposition in the disk~$B_{Fh/2}(a_0)$, with~$\nf F4$ in place of~$F$. Only the outer squares are needed there, and their sides are between~$h$ and~$2Fh$. There are at most~$C\log g^{-1}$ squares in~(i), and in~(ii) for each~$a_0$.

The first part of~(iii) is Lemma~\ref{l.SC.lengths} at the length~$d$. The second part holds on the event that~$\cu_S(0)$ is good at the length~$S$ and that~$\cu_{16h}(a_0)$ is good at the length~$h$ for every~$a_0\in\mathcal N$. Indeed, the integral of~$\rho_S$ over~$B_{2r'}$ is then at most~$2S^2$, by~\eqref{e.density.average}, and~$\rho_S\geq c(\nf hS)^2\rho_h$ in~$B_{2h}(a_0)$, by Corollary~\ref{c.EX.densities}. Hence, for~$|a|\leq\nf{11r'}{10}$,
\begin{equation*}
c\Bigl(\frac hS\Bigr)^{\!2}\leq\int\rho_S\,\psi_h(\cdot-a)\leq C\Bigl(\frac Sh\Bigr)^{\!2}\,,
\end{equation*}
and~$\nf Sh$ is at most a power of~$g^{-1}$. Altogether, (i)--(iv) consist of at most~$Cg^{-28}\log g^{-1}$ conditions, each of which fails with probability at most~$Cg^{P-1}$.

For~(v) we use that a square of side~$2Fh+1$ has mass at most~$C(Fh/r)^2\leq Cg^4$ under~$\nu_r$ and~$\nu_{r'}$. By Lemma~\ref{l.SC.tiles} the centered integral has a moment of order~$2p$ which is at most~$C(p)g^{2p}$, for every~$p\in\N$. By~\eqref{e.SC.periodic} the mean of the integral is at most~$g$. Hence~(v) fails with probability at most~$C(p)g^p$, and this proves~\eqref{e.SC.badevent}.

\smallskip

\emph{Step 3.} We show that on the event~$\mathcal G$
\begin{equation}
\label{e.SC.agree}
\Xi_j^\pm\leq\pm Y+Cg\,.
\end{equation}
Let~$w\in\cP(V_j)$ have zero flux. The restriction of~$\hat w$ to~$V_j$ is also a positive solution with zero flux. By~(i) and~(iii), the increments of~$w$, $\hat w$ and~$\rho_S$ differ by at most~$Cg$. By~(iii) the truncation of~$f$ has no effect, so that~$\tilde f=f$ on the support of~$\nu$.

It remains to compare~$\Gamma_a(\rho_S)$ and~$\Gamma_a^F$ for~$|a|\leq\nf{11r'}{10}$. Let~$a_0\in\mathcal N$ with~$|a-a_0|\leq h$. Both~$\hat w$ and~$w_a$ are positive solutions in~$B_{Fh/2}(a_0)$. By~\eqref{e.SC.osc}, with~(iii) for the pair~$\rho_S,\hat w$ and with~(ii) for the pair~$\hat w,w_a$, the difference is at most~$Cg$.

\smallskip

\emph{Step 4.} We compare~$Y$ with~$\overline Z=\int\nu(a)\sum_{i<m}Z_{s_i}(a)\,da$ and show that
\begin{align}
\label{e.SC.second}
\E\bigl[\overline Z^2\bigr]&\leq Cg\log g^{-1}\qquad\mbox{and}
\\
\label{e.SC.octaves}
Y&=\overline Z+O(g^{\nf12})\qquad\mbox{on the event }\mathcal G\,.
\end{align}

The expectations of~$Z_{s_i}(a)$ are~$\Z^2$-periodic in~$a$, and by clause~(R) they are at most one in absolute value. By~\eqref{e.SC.periodic} we have~$|\E[\overline Z]|\leq Cmr^{-1}\leq g$. For the variance we use Lemma~\ref{l.SC.octave}. We may replace~$Z_{s_i}(a)$ by~$Z_{s_i}'(a)$ with an error at most~$Cg^3$ in~$L^2(\P)$, and for fixed~$a$ the variables~$Z'_{s_i}(a)$ and~$Z'_{s_{i'}}(a)$ are independent if~$|i-i'|\geq4$. By Minkowski's inequality,
\begin{equation*}
\var\bigl[\overline Z\bigr]\leq4\,\sup_a\,\var\Bigl[\sum_{i<m}Z_{s_i}(a)\Bigr]\leq C\sup_a\sum_{i<m}\var\bigl[Z_{s_i}(a)\bigr]+Cg\leq Cg\log g^{-1}\,.
\end{equation*}

For~\eqref{e.SC.octaves} let~$f_i(a)=\log\int\hat w\,\psi_{s_i}(\cdot-a)$ for~$0\leq i\leq m$. By~(iii) and~(v), $Y$ differs from the integral of~$\nu f_0$ by at most~$Cg^{\nf12}$. We write~$f_0$ as the sum of~$f_m$ and of the differences~$f_i-f_{i+1}$ for~$i<m$. The disks in Lemma~\ref{l.SC.log.octave} have radii at most~$Cg^{-\nf76}r'$, and they lie in~$B_d$. By~(iv) the sum of the differences is therefore~$\sum_{i<m}Z_{s_i}(a)$, up to an error at most~$Cmg^{\nf{13}{25}}\leq g^{\nf12}$.

The function~$f_m$ is almost constant. By~(iv) and Theorem~\ref{t.EX.harnack} the quotient~$\hat w/\rho_{s_m}$ varies in~$B_{2s_m}$ at most by the factor~$C$, and the averages of~$\rho_{s_m}$ over disks of radius~$s_m$ are bounded by~\eqref{e.SC.average}. Therefore~$|\nabla f_m|\leq Cs_m^{-1}\leq\nf{Cg}{r'}$ in~$B_{2r'}$, and~$\int\nu f_m=O(g)$ because~$\nu$ has integral zero.

\smallskip

\emph{Step 5.} We bound the exponential moment on~$\mathcal G$ and on its complement. By~(iv) and~\eqref{e.SC.octaves}, $|Y|\leq Cmg^{\nf25}+Cg^{\nf12}$ on the event~$\mathcal G$, so that~$\beta|Y|\leq1$. Since~$e^t\leq1+t+t^2$ for~$t\leq1$, \eqref{e.SC.agree} gives
\begin{equation*}
\E\bigl[\indc_{\mathcal G}e^{\beta\Xi_j^\pm}\bigr]\leq e^{C\beta g}\Bigl(1+\beta\bigl|\E[\indc_{\mathcal G}Y]\bigr|+\beta^2\E\bigl[\indc_{\mathcal G}Y^2\bigr]\Bigr)\,.
\end{equation*}
The errors in~\eqref{e.SC.octaves} enter only the second moment. By~\eqref{e.SC.mean}, \eqref{e.SC.second} and~\eqref{e.SC.octaves},
\begin{equation*}
\bigl|\E[\indc_{\mathcal G}Y]\bigr|\leq Cg^8+Cg^{-1}\,\P[\mathcal G^c]^{\nf12}
\qqand
\E\bigl[\indc_{\mathcal G}Y^2\bigr]\leq2\E\bigl[\overline Z^2\bigr]+Cg\leq Cg\log g^{-1}\,.
\end{equation*}

On the complement we use the bound of Subsection~\ref{ss.neighbors}. There are at most~$C\log g^{-1}$ octaves between~$r$ and~$r'$. By Lemma~\ref{l.SC.radial}~(i) and~\eqref{e.SC.squares} for~$\alpha=C\beta_0$,
\begin{equation*}
\E\bigl[\indc_{\mathcal G^c}e^{\beta\Xi_j^\pm}\bigr]\leq\P[\mathcal G^c]^{\nf12}\,\E\bigl[e^{2\beta\Xi_j^\pm}\bigr]^{\nf12}\leq\P[\mathcal G^c]^{\nf12}g^{-C\beta_0}\,.
\end{equation*}
The last constant depends neither on~$\beta_0$ nor on~$P$. We choose~$n$ in~\eqref{e.SC.badevent} depending on~$\beta_0$, and then~$P$, such that this is at most~$g$ and~$|\E[\indc_{\mathcal G}Y]|\leq Cg$. The two contributions then add up to the bound in the proposition.
\end{proof}

\subsection{The sum over the shells}

We compare a solution with its averages at the scale~$r$, through the shells in between.

\begin{proof}[Proof of Proposition~\ref{p.density}]
If~$r\leq\eta^{-1}$, then~$H_r(x,y)\leq C$ by~\eqref{e.SC.small}, and~$C^p\leq g_r^{-p}$. Let~$\eta^{-1}<r\leq g_R^5R$. Let~$x',y'\in\Z^2$ be the lattice points closest to~$x$ and~$y$, and let~$s$ be the power of two with~$\nf r4<s\leq\nf r2$. For~$w\in\cP(B_{3r}(x))$, \eqref{e.SC.small} gives
\begin{equation*}
\Bigl|\log\frac{w(x)}{w(y)}\Bigr|\leq C+\sum_{z\in\{x',y'\}}\bigl|\log w(z)-\overline M_s(z;w)\bigr|+\bigl|\overline M_s(x';w)-\overline M_s(y';w)\bigr|\,.
\end{equation*}
The last term is at most an average of sums of boundedly many variables~$D_{\nf s{16}}$. By Proposition~\ref{p.SC.squares} with~$\alpha=Cp_0$, its supremum over~$w$ has an exponential moment of order~$3p$ which is at most~$e^{Cp}$. The disks~$B_r(x')$ and~$B_r(y')$ are contained in~$B_{3r}(x)$. By Hölder's inequality and stationarity it therefore suffices to show, for both signs and~$1\leq p\leq3p_0$, that
\begin{equation}
\label{e.SC.center}
\E\Bigl[\exp\Bigl(p\sup_{w\in\cP(B_r)}\pm\bigl(\log w(0)-\overline M_s(w)\bigr)\Bigr)\Bigr]\leq g_r^{-Cp^2}\,.
\end{equation}

Let~$n$ be the least~$j\geq0$ with~$g_{r_j}^{-2}r_{j+1}>r$. For~$j<n$ we have~$V_j\subseteq B_r$ and~$g_{r_j}^{-5}r_{j+1}\leq g_r^{-3}r\leq g_R^2R\leq R$, so that Proposition~\ref{p.SC.shell} applies.

If~$n=0$, then~$r\leq g_0^{-C}$, and Lemma~\ref{l.SC.radial}~(ii) between the lengths~$1$ and~$s$ bounds the left side of~\eqref{e.SC.center} by~$\exp(Cp(1+\log r))\leq g_r^{-Cp}$. Let~$n\geq1$. Then~$r_n\leq s$ and, by the choice of~$n$, $r_n\geq cg_r^{12}r$. We write
\begin{equation*}
\log w(0)-\overline M_s(w)=\bigl(\log w(0)-\overline M_{r_0}(w)\bigr)+\sum_{j<n}\bigl(\overline M_{r_j}(w)-\overline M_{r_{j+1}}(w)\bigr)+\bigl(\overline M_{r_n}(w)-\overline M_s(w)\bigr)\,.
\end{equation*}
We apply Hölder's inequality with four factors, for the first term, the last term, the shells with even~$j$ and those with odd~$j$. By Lemma~\ref{l.SC.radial} the first two factors are at most~$g_r^{-Cp}$, the first as in the case~$n=0$, and the second since there are at most~$C\log g_r^{-1}$ octaves between~$r_n$ and~$s$. The restriction of~$w$ to~$V_j$ is a positive solution with zero flux, and the shells of one parity are independent. By Proposition~\ref{p.SC.shell} with~$\beta=4p\leq\beta_0=12p_0$, the left side of~\eqref{e.SC.center} is thus at most
\begin{equation*}
g_r^{-Cp}\prod_{j<n}\E\bigl[\exp(4p\,\Xi_j^\pm)\bigr]^{\nf14}\leq g_r^{-Cp}\exp\Bigl(Cp^2\sum_{j<n}g_{r_j}\log g_{r_j}^{-1}\Bigr)\,.
\end{equation*}

The last sum is the one in~\eqref{e.loglog}, taken over the shells instead of the octaves, and it is the reason why the moments are powers of~$g_r^{-1}$. By the definition of~$r_{j+1}$ we have~$10\log g_{r_j}^{-1}\leq\log(r_{j+1}/r_j)$, and~$g_{r_j}\leq2g_t$ for~$r_j\leq t\leq r_{j+1}$. Hence~\eqref{e.SC.center} follows from
\begin{equation*}
\sum_{j<n}g_{r_j}\log g_{r_j}^{-1}\leq\frac15\int_{r_0}^{r_n}g_t\,\frac{dt}t=\frac15\log\frac{g_{r_0}}{g_{r_n}}\leq\log g_r^{-1}\,.
\qedhere
\end{equation*}
\end{proof}
\section{Moments of the density and of the gauge}
\label{s.moments}

This section proves Proposition~\ref{p.moments}. We use the bounds for the displacement and for the ratios of positive solutions, Propositions~\ref{p.displacement} and~\ref{p.density}, and in good squares Proposition~\ref{p.EX.exit} and Corollary~\ref{c.TK.drift}. Sections~\ref{s.residual} and~\ref{s.excess} need bounds which hold in every square, good or not. The latter uses them also in the form of Corollary~\ref{c.DM.squares}, for all subsquares of a square at once.

The moments of the density rest on two estimates in a disk. The first bounds the inverse of~$\cL$ in the disk, with a constant which depends on the drift only through the oscillation of positive solutions. The second bounds the density at the center from below, if the drift lets the particle reach the neighborhood of the center from a distance comparable with the radius. The drift may prevent this at one distance, or the oscillation may be large there, but it is unlikely that this happens at many distances.

The fields~$k_r$ and~$r\ee_r$ are sums, over the dyadic scales, of averages of~$\eta\rho_r\b$. If we use only that~$\b$ is bounded, then the bound for such an average grows linearly with the scale. Lemma~\ref{l.DM.averages} replaces the growing factor by a power of~$g_r^{-1}$, and the moments of the density do the rest.

\subsection{Positive solutions in a disk}
\label{ss.DM.disk}

In this section the constants~$c$, $C$ and~$B$ may also depend on the order~$p$ of a moment, but not on~$P$. Since~$g_r\leq g_0$ is small, a constant factor in front of~$g_r^{-B}$ can be removed by a larger~$B$.

Proposition~\ref{p.density} bounds the moments of the Harnack ratio~$H_d(x,y)$ of~\eqref{e.Harnack.ratio} for two given points, and not those of its supremum over~$y$. We therefore use an average. For~$d>0$ let
\begin{equation*}
\Theta_d(x)=\bigl\|H_d(x,\cdot)\bigr\|_{\L^4(B_d(x))}\,.
\end{equation*}
The set~$\cP(B_{3d}(x))$ is not empty, since it contains the solution with boundary values one in a larger disk. Hence~$H_d\geq1$ and~$\Theta_d(x)\geq1$. By the definition of~$H_d$, each element~$w$ of~$\cP(B_{3d}(x))$ satisfies
\begin{equation}
\label{e.DM.Theta}
\Bigl\|\frac{w}{w(x)}\Bigr\|_{\L^4(B_d(x))}\leq\Theta_d(x)
\qquad\mbox{and}\qquad
\Bigl\|\frac{w(x)}{w}\Bigr\|_{\L^4(B_d(x))}\leq\Theta_d(x)\,,
\end{equation}
and therefore, by Jensen's inequality,
\begin{equation}
\label{e.DM.mean}
\Theta_d(x)^{-1}\;\fint_{B_d(x)}w\leq w(x)\leq\Theta_d(x)\;\fint_{B_d(x)}w\,.
\end{equation}
If~$\cS(R)$ holds, $p\geq4$ and~$P$ is large enough, depending on~$p$, then by Jensen's inequality and Proposition~\ref{p.density}
\begin{equation}
\label{e.DM.Theta.moments}
\E\bigl[\Theta_d(x)^p\bigr]\leq\sup_{|y-x|\leq d}\E\bigl[H_d(x,y)^p\bigr]\leq g_d^{-B}
\qquad\mbox{for}\ 0<d\leq\max\bigl(\eta^{-1},g_R^5R\bigr)\,.
\end{equation}
If~$\eta d\leq1$, then the drift is bounded by one in units of~$d$. In this case~$\Theta_d(x)\leq C$ for every realization of~$\b$, by the classical Harnack inequality~\cite[Theorem~8.20]{GilbargTrudinger}.

If~$d$ is much larger than~$\eta^{-1}$, then the constants in the classical estimates for the inverse of~$\cL$ in a disk are too large, because they depend on~$\eta d$. The next lemma bounds the inverse in terms of~$\Theta_d(x)$ only.

\begin{lemma}[Maximum bound]
\label{l.DM.moser}
Let~$x\in\R^2$ and~$d>0$, let~$\mathsf G$ be the inverse of~$\cL$ in~$B_d(x)$ with zero boundary values, and let~$\mathsf G^*$ be its adjoint. Then
\begin{equation*}
\sup_{B_d(x)}\mathsf G1\leq Cd^2\,\Theta_d(x)^2\,.
\end{equation*}
For every~$f\geq0$ and every~$w\in\cP(B_{3d}(x))$ with~$w(x)=1$,
\begin{equation*}
\sup_{B_d(x)}\frac{\mathsf G^*f}w\leq Cd^2\,\Theta_d(x)\,\|f\|_{\L^4(B_d(x))}\,.
\end{equation*}
\end{lemma}

\begin{proof}
Let~$w$ be as in the second bound. We multiply the equation for~$\mathsf G1$ by~$w$, and in the equation for~$\mathsf G^*f$ we take~$w^{-1}\mathsf G^*f$ as the unknown. Both equations then have the leading coefficient~$w$ and a divergence-free drift, which does not contribute to the energy. The norm of~$w^{-1}$ in~$L^4$ gives a Sobolev inequality with the weight~$w$, and the maximum is then bounded by truncation.

We use units of~$d$ with~$x=0$, so that the disk is~$B_1$ and~$\eta$ is replaced by~$\eta d$. The field~$\mathbf F=\nabla w+\eta w\b$ is divergence free, because~$\cL^*w=0$. The function~$v=w^{-1}\mathsf G^*f$ vanishes on~$\partial B_1$ and satisfies
\begin{equation*}
-\nabla\cdot(w\nabla v)-\mathbf F\cdot\nabla v=f
\qquad\mbox{in}\ B_1\,.
\end{equation*}
The function~$v=\mathsf G1$ satisfies the same equation with~$+\mathbf F$ in place of~$-\mathbf F$ and with~$w$ in place of~$f$. We show that, for both signs of the drift and every~$f\geq0$, a solution~$v$ which vanishes on~$\partial B_1$ satisfies
\begin{equation}
\label{e.DM.truncation}
\sup_{B_1}v\leq C\,\|w^{-1}\|_{L^4(B_1)}\,\|f\|_{L^4(B_1)}\,.
\end{equation}
This implies the lemma, because by~\eqref{e.DM.Theta} the norms of~$w$ and~$w^{-1}$ in~$L^4(B_1)$ are at most~$C\Theta_d(x)$.

Let~$t\geq0$ and~$A_t=\{v>t\}$. For each realization~$v$ is bounded, and~$w$ is continuous and positive in~$\overline B_1$. We test the equation for~$v$ with~$(v-t)_+$. The drift contributes half the integral of~$\pm\mathbf F\cdot\nabla(v-t)_+^2$, which vanishes, because~$\mathbf F$ is divergence free. By H\"older's inequality,
\begin{equation*}
\int_{B_1}w\,|\nabla(v-t)_+|^2=\int_{B_1}f\,(v-t)_+\leq\|f\|_{L^4(B_1)}\,|A_t|^{\nf58}\,\|(v-t)_+\|_{L^8(B_1)}\,.
\end{equation*}
The energy on the left bounds the last norm. Indeed, by the embedding of~$W^{1,\nf85}_0(B_1)$ into~$L^8(B_1)$ and H\"older's inequality,
\begin{equation*}
\|(v-t)_+\|_{L^8(B_1)}^2\leq C\,\|\nabla(v-t)_+\|_{L^{\nf85}(B_1)}^2\leq C\,\|w^{-1}\|_{L^4(B_1)}\int_{B_1}w\,|\nabla(v-t)_+|^2\,.
\end{equation*}
Let~$M$ be the product of the two norms in~\eqref{e.DM.truncation}. We combine the last two displays. If the norm of~$(v-t)_+$ is not zero, we divide by it, and in both cases
\begin{equation*}
\|(v-t)_+\|_{L^8(B_1)}\leq CM\,|A_t|^{\nf58}\,.
\end{equation*}

We turn this bound into a differential inequality for the function~$\Psi(t)=\int_{B_1}(v-t)_+$. By H\"older's inequality,
\begin{equation*}
\Psi(t)\leq|A_t|^{\nf78}\,\|(v-t)_+\|_{L^8(B_1)}\leq CM\,|A_t|^{\nf32}\,.
\end{equation*}
In particular~$\Psi(0)\leq CM$. For almost every~$t$ the derivative of~$\Psi$ is~$-|A_t|$. If moreover~$\Psi(t)>0$, then
\begin{equation*}
\Psi'(t)\leq-c\Bigl(\frac{\Psi(t)}M\Bigr)^{\!\nf23}\,,
\qquad\mbox{and hence}\qquad
\frac{d}{dt}\,\Psi(t)^{\nf13}\leq-c\,M^{-\nf23}\,.
\end{equation*}
Since~$\Psi(0)^{\nf13}\leq CM^{\nf13}$, it follows that~$\Psi(t)=0$ for some~$t\leq CM$. Then~$v\leq t$ in~$B_1$, and this proves~\eqref{e.DM.truncation}.
\end{proof}

The ratio~$\Theta_d(x)$ does not bound the density from below, because it says nothing about the mass which the drift transports to~$x$. We describe this transport by an event. The particle starts in a disk~$K'$ at a distance of order~$d$ from~$x$, and it has to reach a disk~$K$ close to~$x$ without leaving a rectangle~$U$ which contains both disks. Let~$e_1$ be the first unit vector and let
\begin{equation*}
U=x+\bigl(\tfrac14d,6d\bigr)\times(-d,d)\,,
\qquad
K=B_{\nf d4}\bigl(x+\tfrac34d\,e_1\bigr)
\qand
K'=B_{\nf d{16}}\bigl(x+4d\,e_1\bigr)\,,
\end{equation*}
as in Figure~\ref{f.DM.tube}.

Let~$v$ be the solution of~$d^2\cL v=\indc_K$ in~$U$ with~$v=0$ on~$\partial U$. Then~$d^2v(y)$ is the mean time which a particle started at~$y$ spends in~$K$ before it leaves~$U$. For~$\gamma>0$ let~$\mathcal W_d(x)$ be the event that~$v\geq\gamma$ on~$K'$. It depends only on the drift in~$U$.

The next lemma says that on this event the density at~$x$ is bounded from below, unless the oscillation of positive solutions is large in comparison with~$r/d$. It also says that the event is certain at small distances and very likely up to the distance~$R$.

\begin{lemma}[Lower bound at a point]
\label{l.DM.lower}
There are~$\gamma>0$ and~$c\in(0,1)$, depending only on the law of~$\b$, such that the following holds for all~$x\in\R^2$ and~$d>0$.
\begin{enumerate}
\item[\textup{(i)}] Let~$r>0$, and let~$\Theta$ be the larger of~$\Theta_d(x)$ and~$\Theta_{8d}(x)$. If~$\mathcal W_d(x)$ holds and~$\Theta^4\leq c(r/d)^2$, then
\begin{equation*}
\rho_r(x)\geq c\,\Bigl(\frac dr\Bigr)^2\,\Theta^{-1}\,.
\end{equation*}
\item[\textup{(ii)}] If~$\eta d\leq c$, then~$\mathcal W_d(x)$ holds for every realization of~$\b$. If~$\cS(R)$ holds and~$1\leq d\leq R$, then~$\P[\mathcal W_d(x)]\geq1-Cg_d^P$.
\end{enumerate}
\end{lemma}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.6cm,y=1.6cm]
\draw[dashed] (0,0) circle (1);
\draw (.25,-1) rectangle (6,1);
\draw (.0078,-.0312) rectangle (.1875,.0312);
\fill (0,0) circle (.6pt);
\node[left] at (0,0) {$x$};
\node at (-.42,.42) {$B_d(x)$};
\foreach \i in {0,...,52} \draw[gray!65] (.75+.0625*\i,0) circle (.0625);
\draw[thick] (.75,0) circle (.25);
\draw[thick] (4,0) circle (.0625);
\node at (.5,.42) {$K$};
\node at (4,.27) {$K'$};
\node at (5.7,.75) {$U$};
\end{tikzpicture}
\caption{The rectangle~$U$, the disks~$K$ and~$K'$, and every second disk of the chain in the proof of Lemma~\ref{l.DM.lower}. The small rectangle is~$U$ for~$d/32$, the next distance in the proof of Lemma~\ref{l.DM.density}.}
\label{f.DM.tube}
\end{figure}

\begin{proof}
On the event~$\mathcal W_d(x)$, a particle which starts in~$K'$ spends on average at least the time~$\gamma d^2$ in~$K$. By duality, the paths which start in~$K'$ have an occupation density whose mass in~$B_d(x)$ is bounded from below, and~$\Theta_d(x)$ compares its average over this disk with its value at~$x$. The time~$T_r$ is finite, and therefore the comparison of this occupation density with~$\rho_r$ contains a correction. The condition on~$\Theta$ ensures that the correction is at most half of the main term. The number~$\gamma$ is fixed in the proof of~(ii), which does not use~(i), and~$c$ is chosen after it.

\smallskip

(i) Let~$\Omega=B_{8d}(x)$, which contains~$U$. Let~$\mathsf G$ be the inverse of~$\cL$ in~$\Omega$ with zero boundary values, and let~$f=\mathsf G^*\indc_{K'}$. The function~$f-r^{-2}\mathsf G^*f$ vanishes on~$\partial\Omega$ and satisfies
\begin{equation*}
(r^{-2}+\cL^*)\bigl(f-r^{-2}\,\mathsf G^*f\bigr)=\indc_{K'}-r^{-4}\,\mathsf G^*f\leq1=(r^{-2}+\cL^*)(r^2\rho_r)
\qquad\mbox{in}\ \Omega\,.
\end{equation*}
Since~$\rho_r$ is positive on~$\partial\Omega$, Lemma~\ref{l.EX.comparison} gives~$r^2\rho_r\geq f-r^{-2}\mathsf G^*f$ in~$\Omega$, and in particular
\begin{equation}
\label{e.DM.compare}
r^2\rho_r(x)\geq f(x)-r^{-2}\,\mathsf G^*f(x)\,.
\end{equation}

We bound~$f(x)$ from below. The disk~$K'$ does not meet~$B_{3d}(x)$, and~$f$ is positive by the weak Harnack inequality~\cite[Theorem~8.18]{GilbargTrudinger}, so that~$f\in\cP(B_{3d}(x))$. By~\eqref{e.DM.mean} and duality, and since~$K\subset B_d(x)$,
\begin{equation*}
f(x)\geq\Theta^{-1}\;\fint_{B_d(x)}f\geq\frac1{\pi\Theta d^2}\int_Kf=\frac1{\pi\Theta d^2}\int_{K'}\mathsf G\indc_K\,.
\end{equation*}
By the maximum principle in~$U$ we have~$\mathsf G\indc_K\geq d^2v$ there. If~$\mathcal W_d(x)$ holds, then~$v\geq\gamma$ on~$K'$, a disk of area~$\pi d^2/256$. Hence
\begin{equation}
\label{e.DM.occupation}
f(x)\geq\frac{\gamma d^2}{256\,\Theta}\,.
\end{equation}

For the last term in~\eqref{e.DM.compare} we use Lemma~\ref{l.DM.moser} twice, in the disk~$\Omega$. Let~$w\in\cP(B_{24d}(x))$ with~$w(x)=1$. The lemma for~$\mathsf G^*\indc_{K'}$ gives~$f\leq Cd^2\Theta w$ in~$\Omega$. We then apply it to~$\mathsf G^*f$ and obtain
\begin{equation*}
\mathsf G^*f(x)\leq Cd^2\Theta\,\|f\|_{\L^4(\Omega)}\leq Cd^4\Theta^2\,\|w\|_{\L^4(\Omega)}\leq Cd^4\Theta^3\,,
\end{equation*}
where the last inequality is~\eqref{e.DM.Theta}. By~\eqref{e.DM.occupation} the right side is at most~$Cd^2\Theta^4f(x)$, with a constant~$C$ which depends on~$\gamma$.

It remains to choose~$c$. If~$\Theta^4\leq c(r/d)^2$ and~$c$ is small, depending on~$\gamma$, then the last term in~\eqref{e.DM.compare} is at most~$\nf12\,f(x)$. Hence~$r^2\rho_r(x)\geq\nf12\,f(x)$, and~(i) follows from~\eqref{e.DM.occupation} if also~$c\leq\nf\gamma{512}$.

\smallskip

(ii) In both cases we bound~$v$ from below on~$K'$ by a positive constant, and~$\gamma$ is the smaller one.

Let first~$\eta d\leq1$. In units of~$d$ the drift is then bounded by one, and the energy estimate bounds~$\nabla v$ in~$L^2(U)$. The inverse of the Laplacian with zero boundary values is bounded from~$L^2(U)$ to~$L^\infty(U)$. Therefore~$v$ differs by at most~$C\eta d$ from the solution of the same problem without the drift. Let~$2\gamma_0$ be the minimum of this solution over the closure of~$K'$, which is positive. Then~$v\geq\gamma_0$ on~$K'$ if~$C\eta d\leq\gamma_0$, and it suffices that~$c\leq\nf{\gamma_0}C$.

Let now~$\cS(R)$ hold and~$1\leq d\leq R$. We follow a chain of disks of radius~$s=\nf d{16}$ from~$K$ to~$K'$. Their centers are the points~$z_i=x+(\nf34+\nf i{32})d\,e_1$ with~$0\leq i\leq104$, so that~$z_0$ is the center of~$K$ and~$z_{104}$ is the center of~$K'$. The distance between consecutive centers is~$\nf s2$, and~$B_{2s}(z_i)\subset U$.

By Proposition~\ref{p.flow}, $\ahom_d\in[\nf12,2]$. Let~$\delta_0$ be the constant of Proposition~\ref{p.EX.exit}. By Lemma~\ref{l.EX.probability}, if~$\eta_0$ is small, then with probability at least~$1-Cg_d^P$ all the squares with side~$d$ and centers~$z_i$ are~$\delta_0$-good at the length~$d$. We show that on this event~$v$ is bounded from below on~$K'$.

The function~$d^2v$ is nonnegative, and~$\cL(d^2v)=1$ in~$K=B_{4s}(z_0)$. By the maximum principle in~$K$ and Proposition~\ref{p.EX.exit}~(ii), $d^2v\geq cs^2$ in~$B_s(z_0)$. Since~$s=\nf d{16}$, this is a positive lower bound for~$v$ in this disk.

Suppose next that~$v\geq m>0$ in~$B_{\nf s2}(z_i)$ for some~$i$. In the annulus~$B_{2s}(z_i)\setminus\overline B_{\nf s2}(z_i)$ we compare~$v$ with~$m$ times the solution in Proposition~\ref{p.EX.exit}~(iii). This multiple is equal to~$m$ on the inner circle and to zero on the outer one, so that it is at most~$v$ on both, and it is at least~$\nf m4$ on~$\partial B_s(z_i)$. Since~$\cL v\geq0$ in~$U$, the maximum principle in the annulus and in~$B_s(z_i)$ gives
\begin{equation*}
v\geq\frac m4\quad\mbox{on}\ \partial B_s(z_i)\,,
\qquad\mbox{and then}\qquad
v\geq\frac m4\quad\mbox{in}\ B_s(z_i)\,.
\end{equation*}
For~$i<104$ this disk contains~$B_{\nf s2}(z_{i+1})$, and we can repeat the argument there with~$\nf m4$ in place of~$m$. In this way we obtain a positive lower bound for~$v$ in the last disk~$B_s(z_{104})$, which is~$K'$.
\end{proof}

\subsection{Moments of the density}
\label{ss.DM.density}

From now on~$\mathcal W_d(x)$ is the event with the number~$\gamma$ of Lemma~\ref{l.DM.lower}. We bound the moments of the density and of its inverse at a point. The upper bound uses the oscillation of positive solutions, and the lower bound the events~$\mathcal W_d(x)$.

\begin{lemma}[Moments of the density]
\label{l.DM.density}
Assume~$\cS(R)$ and let~$1\leq p<\infty$. If~$P$ is large enough, depending on~$p$, then for every~$1\leq r\leq2R$ and~$x\in\R^2$,
\begin{equation*}
\E\bigl[\rho_r(x)^p+\rho_r(x)^{-p}\bigr]\leq g_r^{-B}\,.
\end{equation*}
\end{lemma}

\begin{proof}
We may assume that~$R\leq r\leq2R$, because~$\cS(R)$ contains~$\cS(R')$ for~$1\leq R'\leq R$. We choose~$d$ so that~$3d$ is the largest length up to~$r$ at which Proposition~\ref{p.density} is available,
\begin{equation*}
3d=\min\bigl(r,\max(\eta^{-1},g_R^5R)\bigr)\,,
\qquad\mbox{so that}\qquad
\frac rd\leq6g_r^{-5}\,.
\end{equation*}
By~\eqref{e.DM.Theta.moments}, each moment of~$\Theta_s(x)$ with~$0<s\leq3d$ is at most~$g_r^{-B}$, where~$B$ depends on its order.

\smallskip

\emph{Step 1.} We prove the upper bound, by comparison with a positive solution in the disk~$\Omega=B_{3d}(x)$. We first show that, for every realization of~$\b$,
\begin{equation}
\label{e.DM.upper}
\rho_r(x)\leq Cg_r^{-10}\,\Theta_d(x)\,\Theta_{3d}(x)^2\Bigl(1+\,\fint_{B_r(x)}\rho_r\Bigr)\,.
\end{equation}
Then we bound the moments of the last factor and apply H\"older's inequality to the four factors.

Let~$w$ be the solution of~$\cL^*w=0$ in~$\Omega$ with~$w=\rho_r$ on~$\partial\Omega$. By Lemma~\ref{l.EX.comparison} it is nonnegative, and by the classical Harnack inequality it is positive. Let~$\mathsf G$ be the inverse of~$\cL$ in~$\Omega$ with zero boundary values. Since~$\cL^*\rho_r=r^{-2}(1-\rho_r)$, we have
\begin{equation*}
\rho_r-w=r^{-2}\,\mathsf G^*(1-\rho_r)
\qquad\mbox{in}\ \Omega\,.
\end{equation*}
In particular~$w\leq\rho_r+r^{-2}\mathsf G^*\rho_r$. Since~$3d\leq r$, Lemma~\ref{l.DM.moser} in the disk~$\Omega$ bounds~$r^{-2}\mathsf G1$ by~$C\Theta_{3d}(x)^2$. By~\eqref{e.DM.mean} and duality,
\begin{equation*}
w(x)\leq9\,\Theta_d(x)\;\fint_\Omega w
\leq9\,\Theta_d(x)\;\fint_\Omega\rho_r\,\bigl(1+r^{-2}\,\mathsf G1\bigr)
\leq C\,\Theta_d(x)\,\Theta_{3d}(x)^2\;\fint_\Omega\rho_r\,.
\end{equation*}
We also have~$\rho_r\leq w+r^{-2}\mathsf G^*1$, and by the same lemma~$r^{-2}\mathsf G^*1(x)\leq C\Theta_{3d}(x)$. Since~$\Omega\subseteq B_r(x)$ and~$|B_r(x)|\leq Cg_r^{-10}|\Omega|$, this proves~\eqref{e.DM.upper}.

It remains to bound the average. Let~$\cu$ range over a partition of the plane into squares of side~$r$, and let~$Z_\cu\leq1$ be the supremum of~$\bfP^y[X_{T_r}\in B_r(x)]$ over~$y\in\cu$. By duality,
\begin{equation*}
\int_{B_r(x)}\rho_r=\int_{\R^2}\bfP^y\bigl[X_{T_r}\in B_r(x)\bigr]\,dy\leq r^2\sum_\cu Z_\cu\,.
\end{equation*}
If the distance of~$\cu$ from~$B_r(x)$ is at least~$nr$ with~$n\geq1$, then~$\E[Z_\cu^{4p}]\leq\E[Z_\cu]\leq Ce^{-cn}$ by Proposition~\ref{p.displacement}. At most~$C(n+1)$ squares have a distance between~$nr$ and~$(n+1)r$. By Minkowski's inequality, the average of~$\rho_r$ over~$B_r(x)$ has a bounded moment of order~$4p$. For the other factors in~\eqref{e.DM.upper} the moments of this order are at most~$g_r^{-B}$, and the upper bound follows.

\smallskip

\emph{Step 2.} We prove the lower bound. We apply Lemma~\ref{l.DM.lower} at a decreasing sequence of distances, until its hypotheses hold for the first time. The bound becomes worse at each distance, but the probability that all the previous distances have failed decreases faster.

We first choose the distances. As we have seen in Subsection~\ref{ss.DM.disk}, there is a constant~$C$ such that~$\Theta_s(x)\leq C$ for every realization of~$\b$ if~$\eta s\leq1$. With this constant and the constant~$c$ of Lemma~\ref{l.DM.lower}, let~$d_0\leq\nf d8$ be a multiple of~$d$ which is so small that~$C^4\leq c(d/d_0)^2$. For~$i\geq0$ let
\begin{equation*}
d_i=32^{-i}d_0
\qqand
\Theta_i=\max\bigl(\Theta_{d_i}(x),\Theta_{8d_i}(x)\bigr)\,.
\end{equation*}
We say that the index~$i$ \emph{succeeds} if
\begin{equation*}
\mathcal W_{d_i}(x)\ \mbox{holds}
\qqand
\Theta_i^4\leq c\Bigl(\frac r{d_i}\Bigr)^{\!2}\,.
\end{equation*}
For such an index~$\Theta_i\leq C(r/d_i)^{\nf12}$, and since~$r\geq d_i$ the lemma gives
\begin{equation}
\label{e.DM.success}
\rho_r(x)^{-1}\leq C\Bigl(\frac r{d_i}\Bigr)^{\!2}\,\Theta_i\leq C\Bigl(\frac r{d_i}\Bigr)^{\!3}\leq C\bigl(32^i\,g_r^{-5}\bigr)^3\,.
\end{equation}

Let~$I$ be the first index for which~$8\eta d_I\leq c$. This index succeeds for every realization of~$\b$. Indeed, $\mathcal W_{d_I}(x)$ holds by Lemma~\ref{l.DM.lower}~(ii), and~$\Theta_I^4\leq c(d/d_0)^2\leq c(r/d_I)^2$ by the choice of~$d_0$.

The ratio~$32$ keeps the rectangles of the indices~$i<I$ apart. If~$i<i'<I$, then~$6d_{i'}\leq\nf{3d_i}{16}$, and the distance between the two rectangles is at least
\begin{equation*}
\frac{d_i}4-\frac{3d_i}{16}=\frac{d_i}{16}>\frac c{128\,\eta}\geq1\,,
\end{equation*}
because~$8\eta d_i>c$ and~$\eta_0$ is small. By~(P2) the events~$\mathcal W_{d_i}(x)$ with~$i<I$ are independent. Each of them fails with probability at most~$Cg_0^P$, because~$1\leq d_i\leq R$. If~$\eta_0$ is small, then this probability is at most~$32^{-8p}$.

Let~$1\leq j\leq I$ and suppose that~$j$ is the first index which succeeds. There are at least~$\nf{(j-1)}2$ indices~$i$ with~$\nf j2\leq i<j$. Either~$\mathcal W_{d_i}(x)$ fails for all of them, or~$\Theta_i^4>c(r/d_i)^2$ for one of them. In the second case we use Markov's inequality with the moment of order~$16p$ of~$\Theta_i$. Since~$d_i\leq32^{-i}r$,
\begin{align*}
\P\bigl[j\ \mbox{is the first index which succeeds}\bigr]
&\leq\bigl(32^{-8p}\bigr)^{\nf{(j-1)}2}+C\sum_{i\geq\nf j2}\Bigl(\frac{d_i}r\Bigr)^{\!8p}\,\E\bigl[\Theta_i^{16p}\bigr]
\\
&\leq32^{-4p(j-1)}+g_r^{-B}\,32^{-4pj}
\leq g_r^{-B}\,32^{-4pj}\,.
\end{align*}
The last bound holds also for~$j=0$, because a probability is at most one. We take the power~$p$ of~\eqref{e.DM.success} and sum over the values~$j$ of the first index which succeeds,
\begin{equation*}
\E\bigl[\rho_r(x)^{-p}\bigr]\leq C\sum_{j\geq0}\bigl(32^j\,g_r^{-5}\bigr)^{3p}\,g_r^{-B}\,32^{-4pj}\leq Cg_r^{-B-15p}\,.
\end{equation*}
This is the lower bound, with a larger~$B$.
\end{proof}

\subsection{Averages of the weighted drift}
\label{ss.DM.averages}

We have to bound integrals of~$\eta\rho_S\b$ against smooth fields which are supported in a square of side~$r\leq S$. The density depends on the drift everywhere, but we need quantities which are independent in distant squares. We therefore take the supremum over all solutions, near the square, of a family of equations which contains the equation for~$\rho_S$. For~$\theta\in[0,1]$ and~$\lambda\in\R$ we consider
\begin{equation}
\label{e.DM.family}
(\theta r^{-2}+\cL^*)u=\theta\lambda r^{-2}\,.
\end{equation}
The density~$\rho_S$ solves this equation with~$\theta=(r/S)^2$ and~$\lambda=1$. We allow every real~$\lambda$, so that the multiples of a solution belong to the same family.

We call a field~$\psi\in C^2_c(\cu_1(0);\R^2)$ \emph{admissible} if~$\|\psi\|_{C^2}\leq1$. For~$r>0$ and~$z\in\R^2$ let~$\mathsf M_r(z)$ be the least number such that
\begin{equation}
\label{e.DM.X}
\frac1r\,\biggl|\int\psi\Bigl(\frac{y-z}r\Bigr)\cdot\eta\b(y)\,u(y)\,dy\biggr|\leq\mathsf M_r(z)\Bigl(\|u\|_{\L^4(\cu_{3r}(z))}+|\lambda|\Bigr)
\end{equation}
for every admissible~$\psi$, all~$\theta\in[0,1]$ and~$\lambda\in\R$, and every solution~$u\in H^1(\cu_{3r}(z))$ of~\eqref{e.DM.family} in~$\cu_{3r}(z)$. This random variable depends only on the restriction of~$\b$ to~$\cu_{3r}(z)$. Since~$|\b|\leq1$, the left side of~\eqref{e.DM.X} is at most~$C\eta r$ times the norm of~$u$, and therefore
\begin{equation}
\label{e.DM.trivial}
\mathsf M_r(z)\leq C\eta r\,.
\end{equation}
This bound does not see the cancellations in the drift, and it grows with~$r$. The next lemma replaces it by a power of~$g_r^{-1}$.

\begin{lemma}[Averages of the weighted drift]
\label{l.DM.averages}
Assume~$\cS(R)$ and let~$1\leq p<\infty$. If~$P$ is large enough, depending on~$p$, then for every~$0<r\leq R$ and~$z\in\R^2$,
\begin{equation*}
\E\bigl[\mathsf M_r(z)^p\bigr]\leq g_r^{-B}\,.
\end{equation*}
\end{lemma}

\begin{proof}
In a good square the bound follows from Corollary~\ref{c.TK.drift} and the moments of~$\rho_r^{-1}$. We divide a bad square into~$N^2$ parts, where~$N$ is a large integer which depends on~$p$. If the variable is large only in parts which are close to each other, then these contribute little, because their area is small and~$u$ is measured in~$L^4$. If it is large in two distant parts, we use their independence. The moment of order~$2p$ of the smaller of the two values is at most the square of a moment of order~$p$. The sum over the parts loses a power of~$N$, but the probability that the original square is bad is much smaller. The result is a recursion for the moments.

\smallskip

\emph{Step 1.} We estimate~$\mathsf M_r(z)$ by the same variables at the length~$s=\nf rN$. The constants~$C$ in this step do not depend on~$N$. By a partition of unity, there are at most~$CN^2$ points~$z_i$ in the closure of~$\cu_r(z)$ such that every admissible~$\psi$ can be written as
\begin{equation*}
\psi\Bigl(\frac{\cdot-z}r\Bigr)=C\sum_i\psi_i\Bigl(\frac{\cdot-z_i}s\Bigr)
\end{equation*}
with admissible~$\psi_i$. The squares~$\cu_{3s}(z_i)$ are contained in~$\cu_{3r}(z)$ and cover each point at most~$C$ times. Let
\begin{equation*}
\mathsf M'=\max_{|z_i-z_j|\geq10s}\min\bigl(\mathsf M_s(z_i),\mathsf M_s(z_j)\bigr)\,,
\end{equation*}
and let~$\mathsf M'=0$ if there is no such pair of points. This number is large only if~$\mathsf M_s$ is large at two distant points. We show that
\begin{equation}
\label{e.DM.subdivision}
\mathsf M_r(z)\leq CN^{-\nf12}\,\max_i\mathsf M_s(z_i)+CN\,\mathsf M'\,.
\end{equation}

Let~$u$ be a solution of~\eqref{e.DM.family} in~$\cu_{3r}(z)$. In~$\cu_{3s}(z_i)$ it solves the same equation at the length~$s$, with~$N^{-2}\theta$ in place of~$\theta$ and the same~$\lambda$. We normalize~$u$ and~$\lambda$ so that the parenthesis in~\eqref{e.DM.X} is one. Let~$D_i$ be the same quantity for the square~$\cu_s(z_i)$. Since the squares~$\cu_{3s}(z_i)$ cover each point at most~$C$ times,
\begin{equation*}
D_i=\|u\|_{\L^4(\cu_{3s}(z_i))}+|\lambda|
\qquad\mbox{satisfies}\qquad
\sum_iD_i^4\leq CN^2\,.
\end{equation*}
By the definition of the variables~$\mathsf M_s(z_i)$, the left side of~\eqref{e.DM.X} is at most
\begin{equation*}
\frac CN\sum_i\mathsf M_s(z_i)\,D_i\,.
\end{equation*}

Let~$z_j$ be one of the points at which~$\mathsf M_s$ is largest. At most~$C$ of the points~$z_i$ have a distance less than~$10s$ from~$z_j$. For these we use~$D_i\leq CN^{\nf12}$, and obtain the first term in~\eqref{e.DM.subdivision}. For all others~$\mathsf M_s(z_i)\leq\mathsf M'$, and since~$\sum_iD_i\leq CN^2$ by H\"older's inequality, we obtain the second term.

\smallskip

\emph{Step 2.} We show that, for~$1\leq r\leq R$ and~$z\in\R^2$,
\begin{equation}
\label{e.DM.good}
\P\bigl[\mathsf M_r(z)>g_r^{-B}\bigr]\leq Cg_r\,.
\end{equation}
By Lemma~\ref{l.EX.probability}, the square~$\cu_{3r}(z)$ is~$\delta$-good at the length~$r$ with probability at least~$1-Cg_r^P$, for any fixed~$\delta>0$ if~$\eta_0$ is small. In a~$\delta$-good square with small~$\delta$, the hypotheses of Corollary~\ref{c.TK.drift} hold for~$\cu_r(z)$. Indeed, $\ahom_r\in[\nf12,2]$ by Proposition~\ref{p.flow}, the residual is small by the definition of a good square, and Lemma~\ref{l.TK.squares}~(iii) bounds the excess. By the corollary and the Cauchy--Schwarz inequality for~$u/\rho_r$,
\begin{equation*}
\mathsf M_r(z)\leq C\Bigl(1+\bigl\|\rho_r^{-1}\bigr\|_{\L^4(\cu_{3r}(z))}\Bigr)\,.
\end{equation*}
By Lemma~\ref{l.DM.density} with the order~$4$ and Markov's inequality, the right side is at most~$g_r^{-B}$ with probability at least~$1-g_r$, if~$B$ is large. This proves~\eqref{e.DM.good}.

\smallskip

\emph{Step 3.} We derive and solve a recursion for the moments~$\mu_r=\sup_z\E[\mathsf M_r(z)^p]$. By Jensen's inequality we may assume that~$p\geq6$. Let~$N\leq r\leq R$, so that~$s\geq1$. If~$|z_i-z_j|\geq10s$, then~$\cu_{3s}(z_i)$ and~$\cu_{3s}(z_j)$ are at a distance of at least one, and the variables~$\mathsf M_s(z_i)$ and~$\mathsf M_s(z_j)$ are independent. The square of the smaller of two nonnegative numbers is at most their product. Hence
\begin{equation*}
\E\bigl[(\mathsf M')^{2p}\bigr]\leq\sum_{|z_i-z_j|\geq10s}\E\bigl[\mathsf M_s(z_i)^p\bigr]\,\E\bigl[\mathsf M_s(z_j)^p\bigr]\leq CN^4\mu_s^2\,.
\end{equation*}

If~$\mathsf M_r(z)\leq g_r^{-B}$, we use this bound, and otherwise~\eqref{e.DM.subdivision}. The power~$p$ of the maximum in~\eqref{e.DM.subdivision} is at most the sum of the powers, so the first term there contributes at most~$CN^{-\nf p2}\cdot N^2\mu_s$ to the moment of order~$p$. By the Cauchy--Schwarz inequality, \eqref{e.DM.good} and the bound for~$\mathsf M'$, the second one contributes at most~$CN^pg_r^{\nf12}\cdot N^2\mu_s$. These bounds hold for every~$z$, and so
\begin{equation*}
\mu_r\leq g_r^{-Bp}+C\Bigl(N^{2-\nf p2}+N^{p+2}g_r^{\nf12}\Bigr)\mu_s
\leq g_r^{-Bp}+\frac12\,\mu_{\nf rN}\,.
\end{equation*}
For the last inequality we choose~$N$ large, depending on~$p$, which is possible because~$2-\nf p2<0$, and then~$\eta_0$ small, depending on~$N$. If~$r\leq N$, then~$\mu_r\leq(C\eta N)^p\leq1$ by~\eqref{e.DM.trivial}. Since~$g_{\nf rN}^{-1}\leq g_r^{-1}$, an iteration gives~$\mu_r\leq2g_r^{-Bp}+1$ for~$N\leq r\leq R$.
\end{proof}

\subsection{Moments of the gauge}
\label{ss.DM.gauge}

\begin{proof}[Proof of Proposition~\ref{p.moments}]
Lemma~\ref{l.DM.density} bounds the density. We decompose~$r\ee_r$ and~$k_r$ into averages of~$\eta\rho_r\b$ over the dyadic scales, and apply Lemma~\ref{l.DM.averages} at each scale. By Jensen's inequality we may assume that~$p\geq200$.

The kernel of~$(1-r^2\Delta)^{-1}$ is~$(2\pi r^2)^{-1}K_0(|\cdot|/r)$, where~$K_0$ is the modified Bessel function. By~\eqref{e.gauge.def}, the components of~$r\ee_r(x)$ and~$k_r(x)$ are therefore integrals
\begin{equation*}
\int\mathcal K(x-y)\cdot\eta\b(y)\,\rho_r(y)\,dy
\qquad\mbox{with}\qquad
|\nabla^j\mathcal K(y)|\leq C|y|^{-1-j}e^{-|y|/(2r)}\,,\quad j\in\{0,1,2\}\,.
\end{equation*}
By a smooth partition of unity we divide the domain of integration into the annuli~$\{\nf s2<|x-y|<2s\}$, where~$s$ ranges over the powers of two.

We fix~$s$ and let~$s'=\nf12\min(s,r)$. Then~$s'\leq R$, as Lemma~\ref{l.DM.averages} requires, and~$s'\leq r$. By a partition of unity into functions supported in squares of side~$s'$, the kernel in the annulus is a sum of at most~$C(1+s/r)^2$ functions of the form
\begin{equation*}
\frac Cs\,e^{-s/(4r)}\,\psi_i\Bigl(\frac{\cdot-z_i}{s'}\Bigr)
\end{equation*}
with admissible~$\psi_i$. The density~$\rho_r$ solves~\eqref{e.DM.family} at the length~$s'$, with~$\theta=(s'/r)^2\leq1$ and~$\lambda=1$. By the definition of~$\mathsf M_{s'}(z_i)$, the annulus contributes at most
\begin{equation*}
Ce^{-s/(4r)}\sum_i\mathsf M_{s'}(z_i)\Bigl(1+\|\rho_r\|_{\L^4(\cu_{3s'}(z_i))}\Bigr)\,.
\end{equation*}
By the inequalities of Cauchy--Schwarz and Minkowski, and by Lemmas~\ref{l.DM.density} and~\ref{l.DM.averages} with the order~$2p$, the norm of each summand in~$L^p(\P)$ is at most~$g_r^{-B}$. For~$s<1$ we use~\eqref{e.DM.trivial} in place of Lemma~\ref{l.DM.averages}, and the norm is at most~$s\,g_r^{-B}$.

We sum over~$i$ and~$s$. There are at most~$C(1+\log r)\leq Cg_r^{-1}$ annuli with~$1\leq s\leq r$. In the following sum, the terms with~$s<1$ and those with~$s>r$ contribute at most a constant. Hence
\begin{equation*}
\|r\ee_r(x)\|_{L^p(\P)}+\|k_r(x)\|_{L^p(\P)}
\leq Cg_r^{-B}\sum_s\min(1,s)\Bigl(1+\frac sr\Bigr)^{\!2}e^{-s/(4r)}
\leq Cg_r^{-B-1}\,.
\end{equation*}

It remains to estimate the H\"older norm of~$r\ee_r$. We write~$\ee$, $\rho$ and~$k$ for~$r\ee_r$, $\rho_r$ and~$k_r$ in units of~$r$. By~\eqref{e.divergence} and~\eqref{e.gauge.def}, the divergence of~$\ee$ is~$\rho-1$ and its curl is~$k$. Hence~$\Delta\ee=\nabla(\rho-1)+J\nabla k$. By the Calder\'on--Zygmund estimate for the second derivatives of Newtonian potentials~\cite[Theorem~9.9]{GilbargTrudinger}, applied in the interior, and Morrey's inequality, and since~$1-\nf2p\geq.99$,
\begin{equation*}
\|\ee\|_{\underline C^{.99}(\cu)}\leq C\|\ee\|_{W^{1,p}(\cu)}
\leq C\bigl(\|\ee\|_{L^p(2\cu)}+\|\rho-1\|_{L^p(2\cu)}+\|k\|_{L^p(2\cu)}\bigr)\,.
\end{equation*}
By Fubini's theorem and the bounds at a point, the moment of order~$p$ of the right side is at most~$g_r^{-B}$.
\end{proof}

The bounds at a point imply a bound for all subsquares of a square at once. If the side of the subsquare is~$h$ times that of the square, then the loss is a small power~$h^{-\eps}$. The exponent~$B$ depends also on~$\eps$.

\begin{corollary}[All subsquares]
\label{c.DM.squares}
Assume~$\cS(R)$, and let~$1\leq p<\infty$ and~$\eps>0$. If~$P$ is large enough, depending on~$p$ and~$\eps$, then for every~$1\leq r\leq2R$ and every square~$V$ there is a random variable~$Y$ with~$\E[Y^p]\leq g_r^{-B}$ such that, for every~$0<h\leq1$ and every square~$\cu\subseteq V$ whose side is~$h$ times that of~$V$,
\begin{equation*}
\bigl|\bfA(\cu;\a_r)\bigr|+\bigl\|\rho_r+\rho_r^{-1}+|k_r|+|r\ee_r|\bigr\|_{\L^4(\cu)}\leq h^{-\eps}\,Y\,.
\end{equation*}
\end{corollary}

\begin{proof}
By Jensen's inequality we may assume that~$p\geq2$ and~$p\geq\nf2\eps$. Let
\begin{equation*}
\Phi=\rho_r+\rho_r^{-1}+|k_r|+|r\ee_r|
\qqand
Y=4\,\|\Phi\|_{\L^{3p}(V)}^3\,.
\end{equation*}
Then~$\Phi\geq2$. We bound the matrix by an average of~$\Phi^3$. Let~$F$ and~$G$ be constant vectors with~$|F|^2+|G|^2=1$. As constant fields they are admissible in~\eqref{e.A}, with~$F$ and~$G$ themselves as the data, and the integrand is at most~$3\Phi^3$. Hence~$|\bfA(\cu;\a_r)|$ is at most three times the average of~$\Phi^3$ over~$\cu$. By H\"older's inequality, and since~$3p\geq4$ and~$\nf2p\leq\eps$,
\begin{equation*}
\bigl|\bfA(\cu;\a_r)\bigr|+\|\Phi\|_{\L^4(\cu)}
\leq4\,\|\Phi\|_{\L^{3p}(\cu)}^3\leq4h^{-\nf2p}\,\|\Phi\|_{\L^{3p}(V)}^3\leq h^{-\eps}\,Y\,.
\end{equation*}
Since~$Y^p$ is~$4^p$ times the average of~$\Phi^{3p}$ over~$V$, Fubini's theorem and Proposition~\ref{p.moments} with the order~$3p$ give~$\E[Y^p]\leq g_r^{-B}$.
\end{proof}
\section{The residual at the next scale}
\label{s.residual}

This section proves Proposition~\ref{p.residual}. We use the flow, the displacement and the moments, the estimates of Section~\ref{s.elliptic} in good squares, and Lemma~\ref{l.BC.series} at bounded lengths. Section~\ref{s.excess} uses, besides the proposition, Definition~\ref{d.CU.good}, Lemma~\ref{l.CU.good} and Proposition~\ref{p.CU.small}.

The residual at the length~$r$ solves an equation with constant coefficients. We compute the integrals of the right side against smooth functions with the gauge at a shorter length~$s$. In a good square of side~$s$ the error contains the quality~$\delta$ of the square as a factor. At scales close to~$r$ it contains a second small factor, because there~$\rho_r/\rho_s$ is close to one. At these scales we use the one length~$r_0\approx g_r^{\nf1{10}}r$, and Bernstein's inequality for a sum of local terms gives the Gaussian tail. At much smaller scales we lose logarithms and powers of~$C_*$, but the norm of~$C^{.99}$ leaves a small power of the scale to absorb them. The comparison needs averages of~$\rho_r$, and these are determined by the residual at the length~$r$, which is the unknown. We therefore bound the right side at all scales at once, by one linear inequality in which the unknown appears again with a factor smaller than one.

\subsection{Change of the length}
\label{ss.CU.length}

Let~$\sigma\in[\nf12,2]$, and for every length~$r$ let~$\mathbf{f}_r=\eta\rho_r\b-(\sigma-1)\nabla\rho_r$. In Subsection~\ref{ss.CU.leading} we take for~$\sigma$ the running diffusivity at a shorter length. The next lemma says that the residual solves an equation with constant coefficients and the right side~$\mathbf{f}_r$, and it compares~$\mathbf{f}_r$ at two lengths.

\begin{lemma}[Change of the length]
\label{l.CU.identity}
Let~$r,s>0$ and let~$\chi=\rho_r/\rho_s$. Then
\begin{gather}
\label{e.CU.flux}
(1-r^2\Delta)\ee_r-(\sigma-1)r^2\nabla\nabla\cdot\ee_r=\mathbf{f}_r=\ee_r-\sigma\nabla\rho_r-J\nabla k_r\,,
\\
\label{e.CU.identity}
\mathbf{f}_r-\mathbf{f}_s=(\chi-1)\,\ee_s+(\a_s^t-\sigma)\nabla\chi-\sigma\nabla\bigl((\chi-1)(\rho_s-1)\bigr)-J\nabla\bigl((\chi-1)k_s\bigr)\,.
\end{gather}
\end{lemma}

\begin{proof}
Both equalities in~\eqref{e.CU.flux} follow from~\eqref{e.current} and~\eqref{e.divergence}. We multiply~\eqref{e.current} at the length~$s$ by~$\chi$ and subtract~$(\sigma-1)\nabla\rho_r$. As in~\eqref{e.flux}, this shows that~$\mathbf{f}_r$ is equal to the right side of~\eqref{e.CU.identity} with~$\chi$ in the place of~$\chi-1$. This expression is linear in~$\chi$, and for~$\chi=1$ it is equal to~$\mathbf{f}_s$. The difference of the two is the right side of~\eqref{e.CU.identity}.
\end{proof}

If~$\sigma$ is close to~$\ahom_s$, then in a good square of side~$s$ each term on the right side of~\eqref{e.CU.identity} contains~$\chi-1$ or~$\nabla\chi$ and a second factor which is small in a weak sense. This is why we subtract~$(\sigma-1)\nabla\rho_r$. The drift enters the proof of~\eqref{e.CU.identity} only through~\eqref{e.current}. The identity therefore also holds if~$\rho_s$, $k_s$, $\ee_s$ and~$\mathbf{f}_s$ belong to another drift, in every open set where the two drifts agree.

From now on we fix the length~$r$ and use units of~$r$. We write
\begin{equation}
\label{e.CU.f}
\rho=\rho_r(r\,\cdot)\,,\quad k=k_r(r\,\cdot)\,,\quad\ee=r\ee_r(r\,\cdot)
\quad\mbox{and}\quad
\mathbf{f}=r\,\mathbf{f}_r(r\,\cdot)=\ee-\sigma\nabla\rho-J\nabla k\,.
\end{equation}
With the operator~$\mathcal{B}\varphi=\varphi-\Delta\varphi-(\sigma-1)\nabla\nabla\cdot\varphi$, the first equality in~\eqref{e.CU.flux} is~$\mathcal{B}\ee=\mathbf{f}$.

We measure~$\mathbf{f}$ by its integrals against smooth functions. For~$x\in\R^2$ and~$\ell>0$ let~$\mathcal{T}_\ell(x)$ be the set of~$\varphi\in C_c^\infty(B_\ell(x))$, with values in~$\R$ or~$\R^2$, such that~$\ell^j|\nabla^j\varphi|\leq1$ for~$j\leq10$. In this section~$t$ stands for a dyadic number~$1,\nf12,\nf14,\ldots$, also in sums and suprema. For a vector field~$\mathbf{h}$ let
\begin{equation}
\label{e.CU.seminorm}
[\mathbf{h}]_t=\sup_{x\in\R^2}\,e^{-\iota|x|}\sup_{\varphi\in\mathcal{T}_t(x)}\,\Bigl|\int\mathbf{h}\cdot\varphi\Bigr|\,.
\end{equation}
Here~$\iota\in(0,1]$ is the constant of the next lemma, which is smaller than the decay rate of the kernel of~$\mathcal{B}^{-1}$. The lemma bounds the residual, and the averages of~$\rho-1$, by these seminorms.

\begin{lemma}[Regularity from tests]
\label{l.CU.tests}
There are universal constants~$\iota\in(0,1]$ and~$C<\infty$ with the following properties.
\begin{enumerate}
\item[\textup{(i)}] For~$|x|,|y|\leq1$,
\begin{equation*}
|\ee(x)|\leq C\sum_{t\leq1}[\mathbf{f}]_t
\qquad\mbox{and}\qquad
|\ee(x)-\ee(y)|\leq C\sum_{t\leq1}\min\Bigl\{1,\frac{|x-y|}t\Bigr\}[\mathbf{f}]_t\,.
\end{equation*}
\item[\textup{(ii)}] For~$0<\tau\leq1$, $x\in\R^2$ and~$\varphi\in\mathcal{T}_\tau(x)$,
\begin{equation*}
\Bigl|\int(\rho-1)\varphi\Bigr|\leq C\tau^2e^{\iota|x|}\sum_{\tau\leq t\leq1}t^{-1}[\mathbf{f}]_t\,.
\end{equation*}
\end{enumerate}
\end{lemma}

\begin{proof}
We decompose the kernel of~$\mathcal{B}^{-1}$ into smooth functions which live at the scales~$t\leq1$. The operator~$\mathcal{B}$ is~$1-\sigma\Delta$ on gradients and~$1-\Delta$ on divergence-free fields. In terms of the heat semigroup, therefore, $\mathcal{B}^{-1}$ is the sum over~$t$ of the operators
\begin{equation*}
\int_{t^2}^{4t^2}e^{-\lambda}\Bigl(e^{\lambda\Delta}+\nabla\nabla\cdot\int_\lambda^{\sigma\lambda}e^{\lambda'\Delta}\,d\lambda'\Bigr)\,d\lambda\,,
\end{equation*}
where for~$t=1$ the integral is over~$\lambda\geq1$. Indeed, on gradients the second term in the parentheses is~$e^{\sigma\lambda\Delta}-e^{\lambda\Delta}$. The kernel~$G^{(t)}$ of this operator satisfies~$|\nabla^jG^{(t)}(x)|\leq Ct^{-j}e^{-c|x|/t}$ for~$j\leq11$. By a partition of unity at the scale~$t$, each row of~$G^{(t)}(x-\cdot)$ is a sum over~$z\in\Z^2$ of elements of~$Ce^{-c|z|}\mathcal{T}_t(x+\nf{tz}2)$. If~$\iota$ is small, this gives
\begin{equation}
\label{e.CU.slice}
\Bigl|\int G^{(t)}(x-\cdot)\,\mathbf{f}\Bigr|\leq C\sum_{z\in\Z^2}e^{-c|z|}e^{\iota(|x|+|z|)}[\mathbf{f}]_t\leq Ce^{\iota|x|}[\mathbf{f}]_t\,.
\end{equation}
For each realization~$\ee$ is bounded, and so are the norms of~$\mathbf{f}$ in~$L^2$ of the unit disks. Since the kernels decay exponentially and~$\mathcal{B}\mathbf u=0$ has no bounded solution except zero, the sum of these integrals over~$t$ is~$\ee(x)$. This proves the first bound in~(i). For the second we use that~$G^{(t)}(x-\cdot)-G^{(t)}(y-\cdot)$ satisfies the same bounds with the additional factor~$|x-y|/t$ if~$|x-y|\leq t$, and we estimate the two terms separately if~$|x-y|>t$.

For~(ii) we may assume that~$\tau$ is dyadic. Otherwise we round~$\tau$ up to a dyadic number~$\tau'<2\tau$, which is permitted since~$\mathcal{T}_\tau(x)\subseteq2^{10}\mathcal{T}_{\tau'}(x)$. Since~$\nabla\cdot\ee=\rho-1$, the integral is equal to~$-\int\ee\cdot\nabla\varphi$, and we insert the decomposition of~$\ee$. In the terms with~$t\geq\tau$ we integrate by parts again. The derivative on~$G^{(t)}$ gives the additional factor~$t^{-1}$ in~\eqref{e.CU.slice}, and~$\int|\varphi|\leq C\tau^2$.

The terms with~$t<\tau$ together are the part~$\lambda<\tau^2$ of the integral for~$\mathcal{B}^{-1}$. We let this operator act on~$\nabla\varphi$, and put at most ten derivatives on~$\varphi$ and the others on the heat kernels, which leaves an integrable singularity at~$\lambda=0$. The result is~$C\tau$ times a sum of functions at the scale~$\tau$ of the same form as for~$G^{(\tau)}(x-\cdot)$. As in~\eqref{e.CU.slice}, its integral against~$\mathbf{f}$ is at most~$C\tau e^{\iota|x|}[\mathbf{f}]_\tau$, which is the term~$t=\tau$ of the sum.
\end{proof}

\subsection{Locally good squares}
\label{ss.CU.good}

A gauge depends on the drift in the whole plane. To obtain independence, we call a square locally good if, given the drift near it, its gauge is good with conditional probability close to one. This property is determined by the drift near the square.

\begin{definition}[Locally good squares]
\label{d.CU.good}
Let~$N\geq3$ be an odd integer and~$\delta\in(0,1]$. The \emph{halo} of a square~$\cu$ of side~$s\geq1$ is the concentric square~$N\cu$ of side~$Ns$. We partition it into~$N^2$ squares~$\cu'$ of side~$s$, and let~$\mathcal{G}(\cu)$ be the event that
\begin{equation*}
Ns\,\|\ee_s\|_{\underline{C}^{.99}(N\cu)}\leq\delta\,,\qquad
\max_{\cu'}\cE_s(\cu')\leq\delta
\qqand
\|\rho_s\|_{\L^4(N\cu)}+\|\rho_s^{-1}\|_{\L^4(N\cu)}\leq g_s^{-P}\,.
\end{equation*}
We say that~$\cu$ is \emph{locally good} if
\begin{equation*}
\P\bigl[\mathcal{G}(\cu)\,\big|\,\b|_{N\cu}\bigr]\geq1-g_s^2\,.
\end{equation*}
A \emph{completion} of~$\cu$ is a drift which is equal to~$\b$ in~$N\cu$ and for which~$\mathcal{G}(\cu)$ holds.
\end{definition}

Let countably many squares be given. Almost surely, each of them which is locally good has a completion, because~$\mathcal{G}(\cu)$ has positive probability under the conditional law of the drift given~$\b|_{N\cu}$. In the only place where we need more squares, $\b$ itself is a completion. The next lemma says that most squares are locally good, and that a set of squares contains few exceptions, since distant squares are independent.

\begin{lemma}[Squares which are not locally good]
\label{l.CU.good}
Assume~$\cS(R)$. Let~$1\leq s\leq R$, $N\leq g_s^{-1}$ and~$\delta\geq CC_*N^2(Pg_s)^{\nf12}\log g_s^{-1}$.
\begin{enumerate}
\item[\textup{(i)}] For every square~$\cu$ of side~$s$, each of the two events that~$\mathcal{G}(\cu)$ holds and that~$\cu$ is locally good has probability at least~$1-g_s^{\nf{9P}{10}}$.
\item[\textup{(ii)}] Let~$m\in\N$, and let~$\mathcal{Q}$ be a finite set of squares of this side, with centers in a translate of~$\nf s4\,\Z^2$. The probability that more than~$CmN^2$ of them are not locally good is at most~$\bigl(|\mathcal{Q}|\,g_s^{\nf{9P}{10}}\bigr)^{m+1}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Two points of~$N\cu$ at distance at most~$s$ are joined by a path through at most three of the squares~$\cu'$. For points at a larger distance we bound the increment by the supremum. Therefore
\begin{equation*}
Ns\,\|\ee_s\|_{\underline{C}^{.99}(N\cu)}\leq CN^2\max_{\cu'}\|s\ee_s\|_{\underline{C}^{.99}(\cu')}\,.
\end{equation*}
We apply clause~(R) with~$q=2P\log g_s^{-1}$ and clause~(E) in the~$N^2$ squares~$\cu'$. By the choice of~$\delta$, the first two conditions in~$\mathcal{G}(\cu)$ fail with probability at most~$2N^2g_s^P$. By Proposition~\ref{p.moments} with~$p=4$ and Markov's inequality the third one fails with probability at most~$Cg_s^{4P-B}$. Since~$N\leq g_s^{-1}$ and~$P$ is large, $\mathcal{G}(\cu)$ fails with probability at most~$g_s^{\nf{19P}{20}}$. By Markov's inequality again, its conditional probability is less than~$1-g_s^2$ with probability at most~$g_s^{\nf{19P}{20}-2}\leq g_s^{\nf{9P}{10}}$.

For~(ii) we call two of the squares far apart if the distance of their centers in the maximum norm is at least~$(N+1)s$. For each square, at most~$CN^2$ of the others are not far from it. If more than~$CmN^2$ squares are not locally good, we can therefore choose~$m+1$ of them, one after the other, which are pairwise far apart. Their halos have distance at least~$s\geq1$ from each other. By~(P2) and~(i), the probability that~$m+1$ given squares of this kind are all not locally good is at most~$(g_s^{\nf{9P}{10}})^{m+1}$, and there are at most~$|\mathcal{Q}|^{m+1}$ choices.
\end{proof}

\subsection{Comparison with a shorter length}
\label{ss.CU.comparison}

Let~$\cu$ be a square of side~$s\geq1$ with~$\ahom_s\in[\nf12,2]$, and let~$\b^\sharp$ be a drift for which~$\mathcal{G}(\cu)$ holds. In units of~$s$ and with the origin in the center of~$\cu$, let~$\rho^\sharp$, $k^\sharp$ and~$\ee^\sharp$ be its density, stream function and residual at the length~$s$, and let~$\a^\sharp=\rho^\sharp\Id-k^\sharp J$.

In the same units, let~$\rho$ be the density at a length~$r\geq s$ of a second drift, which is equal to~$\b^\sharp$ in the halo~$N\cu$. Let~$\chi=\rho/\rho^\sharp$ and~$\theta=(s/r)^2$.

The next lemma is the only place in this section where we use the estimates of Section~\ref{s.elliptic}. It bounds~$\chi-1$ in a unit square~$V$ by its norm in~$3V$ and the size of the residual. It also says that~$\chi-1$ is nearly equal to its averages, and that its products with the small fields of the first gauge are small in a weak sense. Let~$y$ be the center of~$V$, let~$3V\subseteq(-\nf N2,\nf N2)^2$, and let~$W=\|\chi-1\|_{L^2(3V)}+(1-\theta)\delta$.

\begin{lemma}[Quotient of two densities]
\label{l.CU.quotient}
Let~$\delta$ be smaller than a universal constant.
\begin{enumerate}
\item[\textup{(i)}] There is a nonnegative function~$\Phi\in C\mathcal{T}_1(y)$, with~$\int\Phi\leq1-2c$ if~$\theta=1$, such that
\begin{equation*}
\sup_{2V}|\chi-1|\leq CW
\quad\mbox{and}\quad
\Bigl|\chi(y)-1-\int(\chi-1)\Phi\Bigr|\leq C\delta\bigl(\|\chi-1\|_{L^2(3V)}+1-\theta\bigr)\,.
\end{equation*}
\item[\textup{(ii)}] For every~$\psi\in C_c^1(2V)$,
\begin{equation*}
\Bigl|\int(\chi-1)(\rho^\sharp-1)\psi\Bigr|+\Bigl|\int(\chi-1)k^\sharp\psi\Bigr|\leq C\delta W\|\psi\|_{C^1}\,.
\end{equation*}
\item[\textup{(iii)}] For every~$\sigma\in[\nf12,2]$ and~$\varphi\in C_c^2(2V;\R^2)$, the integral of~$\varphi$ against the right side of~\eqref{e.CU.identity}, with~$\rho^\sharp$, $k^\sharp$, $\ee^\sharp$, $\a^\sharp$ in the place of~$\rho_s$, $k_s$, $\ee_s$, $\a_s$, is at most~$C(\delta+|\ahom_s-\sigma|)W\|\varphi\|_{C^2}$ in absolute value.
\end{enumerate}
\end{lemma}

\begin{proof}
By Definition~\ref{d.CU.good} and Lemma~\ref{l.TK.squares}~(iii), the excess~$\cE(3V;\a^\sharp,\ahom_s)$ and the norm of~$\ee^\sharp$ in~$C^{\nf18}(3V)$ are at most~$C\delta$. The function~$\rho=\rho^\sharp\chi$ solves~$(\theta+s^2\cL^*)\rho=\theta$ in~$3V$. We apply~\eqref{e.TK.ratio} to the gauge at the length~$s$ in units of~$s$, with~$\lambda=1$, and write~$\chi=1+(\chi-1)$ on the right side. This gives
\begin{equation*}
-\nabla\cdot\bigl((\a^\sharp)^t\nabla\chi\bigr)=(1-\theta)\nabla\cdot\bigl((\chi-1)\ee^\sharp\bigr)+\theta\,\ee^\sharp\cdot\nabla\chi-\theta(\chi-1)+(1-\theta)\nabla\cdot\ee^\sharp\,.
\end{equation*}
So~$\chi-1$ solves an equation of the form~\eqref{e.TK.equation} with~$\mathbf g=(1-\theta)\ee^\sharp$. Proposition~\ref{p.TK.interior} gives the first bound in~(i) and
\begin{equation}
\label{e.CU.matched}
\|\nabla\chi\|_{H^{-\nf1{10}}(2V)}\leq CW\,,\qquad
\bigl\|\bigl((\a^\sharp)^t-\ahom_s\bigr)\nabla\chi\bigr\|_{H^{-\nf1{10}}(2V)}\leq C\delta W\,.
\end{equation}

By Proposition~\ref{p.TK.harmonic} there is a solution~$v$ of~$\ahom_s\Delta v=\theta v$ in~$2V$ whose distance from~$\chi-1$ is at most the right side of the second bound in~(i). Its average over a circle with center~$y$ and radius~$\ell<1$ is
\begin{equation*}
I_0\bigl((\theta/\ahom_s)^{\nf12}\ell\bigr)\,v(y)\,,
\end{equation*}
where~$I_0\geq1$ is the modified Bessel function. We divide by this factor, average over the radii between~$\nf12$ and~$1$ with a smooth weight, and obtain~$v(y)=\int v\Phi$ with~$\Phi$ as in~(i). For~$\theta=1$ the factor exceeds one by a fixed amount at these radii, and so~$\int\Phi\leq1-2c$. We replace~$v$ by~$\chi-1$.

For~(ii) we use that~$\rho^\sharp-1=\nabla\cdot\ee^\sharp$. An integration by parts gives
\begin{equation*}
\int(\chi-1)(\rho^\sharp-1)\psi=-\int\psi\,\ee^\sharp\cdot\nabla\chi-\int(\chi-1)\,\ee^\sharp\cdot\nabla\psi\,.
\end{equation*}
The norm of~$\psi\ee^\sharp$ in~$H^{\nf1{10}}(2V)$ is at most~$C\delta\|\psi\|_{C^1}$, and~\eqref{e.CU.matched} applies to the first integral. The second one is bounded by~(i). The argument for~$k^\sharp=\curl\ee^\sharp$ is the same.

In~(iii) the first term is bounded by~(i). In the second we write~$(\a^\sharp)^t-\sigma=((\a^\sharp)^t-\ahom_s)+(\ahom_s-\sigma)$, use~\eqref{e.CU.matched} for the first part and integrate by parts in the second. The last two terms are of the form~(ii), with derivatives of~$\varphi$ in the place of~$\psi$.
\end{proof}

We return to the length~$r$ of Subsection~\ref{ss.CU.length} and to the units of~$r$. For a square~$\cu$ with center~$rx$ and side~$s=\tau r$ let
\begin{equation*}
D=\tau^{-2}\sup_{|y-x|\leq N\tau}\,\sup_{\varphi\in\mathcal{T}_\tau(y)}\,\Bigl|\int(\rho-1)\varphi\Bigr|+e^{-\nf N{16}}\Bigl(1+\|\rho_r\|_{\L^4(N\cu)}\Bigr)\,.
\end{equation*}
The first term measures the averages of~$\rho-1$ near the square, at its scale. By Lemma~\ref{l.CU.tests}~(ii) it is bounded by the seminorms of~$\mathbf{f}$. The second term will be very small.

The next lemma says that in a locally good square, in units of its side~$s$, the right side~$\mathbf{f}$ is~$\mathcal{B}$ applied to the residual at the length~$s$ of any completion. Tested with smooth functions in these units, the error is of order~$\delta(D+\delta)$.

\begin{lemma}[Comparison with a shorter length]
\label{l.CU.comparison}
There are universal constants~$\delta_0>0$ and~$C<\infty$ with the following property. Let~$\cu$ be a locally good square with center~$rx$ and side~$s=\tau r\in[1,r]$, with~$\delta\leq\delta_0$ and~$N\geq CP\log g_s^{-1}$. Assume~$\ahom_s\in[\nf12,2]$ and~$|\ahom_s-\sigma|\leq\delta$. Let~$\rho^\sharp$ and~$\ee^\sharp$ be the density and the residual at this length of a completion, in units of~$s$ and with the origin at~$rx$.
\begin{enumerate}
\item[\textup{(i)}] For every~$\varphi\in\mathcal{T}_2(0)$,
\begin{equation}
\label{e.CU.comparison}
\Bigl|\tau\int\mathbf{f}(x+\tau\,\cdot)\cdot\varphi-\int\ee^\sharp\cdot\mathcal{B}\varphi\Bigr|\leq C\delta(D+\delta)\,.
\end{equation}
\item[\textup{(ii)}] For every~$\varphi\in\mathcal{T}_{2\tau}(x)$ we have~$\bigl|\int\mathbf{f}\cdot\varphi\bigr|\leq C\tau\delta(1+D)$.
\item[\textup{(iii)}] In the square~$(-1,1)^2$ we have~$\rho(x+\tau\,\cdot)\leq C(1+D)\,\rho^\sharp$.
\end{enumerate}
\end{lemma}

\begin{proof}
In units of~$s$ and with the origin at~$rx$, the density at the length~$r$ is~$\rho(x+\tau\,\cdot)$, and Lemma~\ref{l.CU.quotient} applies with~$\chi=\rho(x+\tau\,\cdot)/\rho^\sharp$ and~$\theta=\tau^2$. We first show that~$\chi-1$ is of order~$D+\delta$ near the origin. By Lemma~\ref{l.CU.quotient}~(i), the value of~$\chi-1$ at a point is close to an average of~$\chi-1$. The averages of~$\rho(x+\tau\,\cdot)-1$ are bounded by~$D$, and those of~$\rho^\sharp-1$ by~$\delta$. To use this we write
\begin{equation}
\label{e.CU.w}
\chi-1=\bigl(\rho(x+\tau\,\cdot)-1\bigr)-(\rho^\sharp-1)\chi\,.
\end{equation}
The errors contain the supremum of~$|\chi-1|$ in a larger square, with the small factor~$\delta$. We therefore iterate over about~$\nf N8$ concentric squares, and each step multiplies the crude bound for~$\chi-1$ in the halo by at most~$\nf12$.

Let~$\alpha_j=\sup_{(-j,j)^2}|\chi-1|$. For~$1\leq j\leq\nf N2-2$ and~$y\in(-j,j)^2$, Lemma~\ref{l.CU.quotient}~(i) and~\eqref{e.CU.w} give
\begin{equation*}
|\chi(y)-1|\leq\Bigl|\int\bigl(\rho(x+\tau\,\cdot)-1\bigr)\Phi\Bigr|+\Bigl|\int(\rho^\sharp-1)\chi\Phi\Bigr|+C\delta(1+\alpha_{j+2})\,.
\end{equation*}
By a change of variables the first integral is at most~$CD$. In the second one we write~$\chi=1+(\chi-1)$. By~$\rho^\sharp-1=\nabla\cdot\ee^\sharp$ and Lemma~\ref{l.CU.quotient}~(ii) it is at most~$C\delta(1+\alpha_{j+2})$. Since~$\delta_0$ is small, it follows that~$\alpha_j\leq\nf12\,\alpha_{j+2}+C(D+\delta)$.

We apply this for~$j=4,6,\ldots$, in all~$\lfloor\nf N8\rfloor$ times. In the last square we use Lemma~\ref{l.CU.quotient}~(i), the Cauchy--Schwarz inequality and the third condition in~$\mathcal{G}(\cu)$, and obtain
\begin{equation*}
\alpha_4\leq C(D+\delta)+2^{-\lfloor\nf N8\rfloor}\,CN\Bigl(1+\|\rho_r\|_{\L^4(N\cu)}\,g_s^{-P}\Bigr)\leq C(D+\delta)\,,
\end{equation*}
because~$2^{-\nf18}<e^{-\nf1{16}}$ and~$N\geq CP\log g_s^{-1}$. Since~$\rho(x+\tau\,\cdot)=\rho^\sharp\chi$, this proves~(iii).

By~\eqref{e.CU.flux} at the length~$s$, the field~$s\mathbf{f}_s$ of the completion is~$\mathcal{B}\ee^\sharp$ in units of~$s$. Therefore~\eqref{e.CU.identity}, multiplied by~$s$, says that~$\tau\mathbf{f}(x+\tau\,\cdot)-\mathcal{B}\ee^\sharp$ is the field in Lemma~\ref{l.CU.quotient}~(iii). We divide~$\varphi\in\mathcal{T}_2(0)$ by a partition of unity into functions supported in squares~$2V$ with~$3V\subset(-4,4)^2$. Since~$W\leq C(\alpha_4+\delta)$ and~$|\ahom_s-\sigma|\leq\delta$, the lemma gives~(i).

For~(ii) we apply~\eqref{e.CU.comparison} to~$\varphi(x+\tau\,\cdot)\in\mathcal{T}_2(0)$, use~$|\ee^\sharp|\leq\delta$, and change variables.
\end{proof}

\subsection{The leading field}
\label{ss.CU.leading}

In the rest of the section we assume~$\cS(R)$ with~$R\geq\eta^{-\nf25}$, fix~$r\in[R,2R]$, and write~$g=g_r$. We use the moments of the gauge of the orders~$4$ and~$\nf6\eps$, where~$\eps$ is a universal number with~$0<2\eps<\nf1{400}$. Subsection~\ref{ss.CU.scales} explains this condition. The number~$P$ is large, depending on~$\eps$ and on the exponents in Proposition~\ref{p.moments} for these orders. The constants~$C$ and~$c$ depend neither on~$P$ nor on~$C_*$.

Let~$N$ be an odd integer between~$CP\log g^{-1}$ and~$CP\log g^{-1}+2$, and let
\begin{equation*}
\delta=CC_*N^2(Pg)^{\nf12}\log g^{-1}\,,\qquad
r_0=\lfloor g^{\nf1{10}}r\rfloor\,,\qquad
h=\frac{r_0}r
\qqand
\sigma=\ahom_{r_0}\,.
\end{equation*}
The constants in~$N$ and then in~$\delta$ are large, depending on the law of~$\b$. In this and the next subsection, locally good squares are those with this~$N$ and this~$\delta$.

We compute the leading part of the residual with the gauge at the length~$r_0$, for test functions at the scales~$t\geq g^{\nf1{40}}$. Such a function extends over many squares of side~$r_0$. This gives concentration, and it makes the contribution of a single bad square small. The main condition on the exponents is~$\nf1{40}+\nf2{100}<\nf1{10}$, where~$g^{-\nf1{100}}$ is the side of the blocks in Lemma~\ref{l.CU.variance}. Since~$r\geq\eta^{-\nf25}$, we have~$g^{-1}=g_0^{-1}+\log r\leq Cr^5$, so that~$g^{\nf1{10}}r\geq cr^{\nf12}$ is large and~$\nf12\,g^{\nf1{10}}\leq h\leq g^{\nf1{10}}$.

We write~$\Lambda$ for a number which is at most a constant times a power of~$\log g^{-1}$. In contrast to Section~\ref{s.flow}, the constant may depend on~$P$ and~$C_*$, and the power is universal. Since~$\eta\leq\eta_0$, we have~$\Lambda g^c\leq1$ for each of the finitely many exponents~$c>0$ which occur below.

We apply Lemmas~\ref{l.CU.good} and~\ref{l.CU.comparison} only at lengths~$s$ with
\begin{equation*}
\max\bigl\{1,g^{\nf P4}r\bigr\}\leq s\leq g^{\nf1{40}}r\leq R\,.
\end{equation*}
For these, $g^{-1}-\nf P4\log g^{-1}\leq g_s^{-1}\leq g^{-1}$, and hence~$g\leq g_s\leq2g$ and~$g_s^P\leq2g^P$. By Proposition~\ref{p.flow}, $\ahom_s\in[\nf12,2]$ and~$|\ahom_s-\sigma|\leq Cg^{\nf35}\leq\delta$. Since~$\delta\leq\Lambda g^{\nf12}$ is small, both lemmas apply.

Let~$\cu_z$ be the square with center~$r_0z$ and side~$r_0$, and let~$\tilde\ee=r_0\ee_{r_0}(r_0\,\cdot)$. The \emph{local residual} is
\begin{equation*}
\hat\ee_z(y)=\E\bigl[\indc_{\mathcal{G}(\cu_z)}\,\tilde\ee(y)\,\big|\,\b|_{N\cu_z}\bigr]\,,\qquad z\in\Z^2\,,\quad y\in z+(-2,2)^2\,.
\end{equation*}
It is determined by the drift in the halo of~$\cu_z$, and~$|\hat\ee_z|\leq\delta$ because~$|\tilde\ee|\leq\delta$ there if~$\mathcal{G}(\cu_z)$ holds. The next lemma says that~$\mathcal{B}\hat\ee_z$, tested with smooth functions, differs very little from~$\mathcal{B}\tilde\ee$ in mean square.

\begin{lemma}[Local residual]
\label{l.CU.local}
For every~$z\in\Z^2$ and~$\varphi\in C_c^2(z+(-2,2)^2;\R^2)$,
\begin{equation*}
\E\biggl[\Bigl|\int(\hat\ee_z-\tilde\ee)\cdot\mathcal{B}\varphi\Bigr|^2\biggr]^{\nf12}\leq g^{\nf P5}\|\varphi\|_{C^2}\,.
\end{equation*}
\end{lemma}

\begin{proof}
By~(P1) we may assume that~$z=0$. We first show that the drift in the halo determines the residual near the center of a good square, up to a very small error. Suppose that~$\mathcal{G}(\cu_0)$ holds, and let~$\ee^\sharp$ be the residual at the length~$r_0$, in units of~$r_0$, of a completion~$\b^\sharp$ of~$\cu_0$. We claim that
\begin{equation}
\label{e.CU.unique}
\Bigl|\int(\tilde\ee-\ee^\sharp)\cdot\mathcal{B}\varphi\Bigr|\leq g^P\|\varphi\|_{C^2}\,.
\end{equation}
We apply Lemma~\ref{l.CU.quotient} to~$\b^\sharp$ and~$\b$ with two equal lengths, so that~$\theta=1$ and~$\chi$ is the quotient of the densities of~$\b$ and~$\b^\sharp$ at the length~$r_0$. By part~(i) the numbers~$\alpha_j=\sup_{(-j,j)^2}|\chi-1|$ satisfy
\begin{equation*}
\alpha_j\leq(1-2c)\,\alpha_{j+2}+C\delta\alpha_{j+2}\leq(1-c)\,\alpha_{j+2}\,,\qquad1\leq j\leq\nf N2-2\,.
\end{equation*}
We iterate this~$\lfloor\nf N8\rfloor$ times. With the~$L^4$ bounds in~$\mathcal{G}(\cu_0)$, which hold for both drifts, we obtain~$\alpha_4\leq Ce^{-cN}Ng^{-2P}\leq g^P$, since the constant in~$N$ is large. By~\eqref{e.CU.flux} and~\eqref{e.CU.identity} with two equal lengths, $\mathcal{B}(\tilde\ee-\ee^\sharp)$ is the field in Lemma~\ref{l.CU.quotient}~(iii), and a partition of unity gives the claim.

If~$\mathcal{G}(\cu_0)$ holds, we average~\eqref{e.CU.unique} over~$\b^\sharp$, with the conditional law of the drift given~$\b|_{N\cu_0}$, restricted to~$\mathcal{G}(\cu_0)$. Since~$|\tilde\ee|\leq\delta$ in~$(-2,2)^2$, this gives
\begin{equation*}
\Bigl|\int(\hat\ee_0-\tilde\ee)\cdot\mathcal{B}\varphi\Bigr|\leq\Bigl(g^P+C\delta\,\P\bigl[\mathcal{G}(\cu_0)^c\,\big|\,\b|_{N\cu_0}\bigr]\Bigr)\|\varphi\|_{C^2}\,.
\end{equation*}
The second moment of the conditional probability is at most its expectation, which is at most~$g_{r_0}^{\nf{9P}{10}}$ by Lemma~\ref{l.CU.good}~(i). If~$\mathcal{G}(\cu_0)$ does not hold, we use~$|\hat\ee_0|\leq\delta$ and, for~$\tilde\ee$, H\"older's inequality and Proposition~\ref{p.moments} with~$p=4$. This event contributes at most~$Cg^{\nf{9P}{40}-\nf B4}\|\varphi\|_{C^2}$ to the left side of the lemma. Since~$\nf9{40}>\nf15$ and~$P$ is large, the lemma follows.
\end{proof}

Let~$\omega\in C_c^\infty((-1,1)^2)$ be nonnegative with~$\sum_{z\in\Z^2}\omega(\cdot-z)=1$, and let~$\omega_z=\omega(\cdot-z)$. We now consider the sum of the local residuals over a block of~$n^2$ squares, where~$n=\lceil g^{-\nf1{100}}\rceil$. Its variance is at most that of~$n^2$ independent terms of size~$g^{\nf12}$, up to a constant which does not depend on~$C_*$.

\begin{lemma}[Variance of the local residual]
\label{l.CU.variance}
Let~$Z\subset\Z^2$ be a square of~$n^2$ points and let~$p\in\R^2$ with~$|p|=1$. Then
\begin{equation*}
\var\biggl[\,\sum_{z\in Z}\int\hat\ee_z\cdot\mathcal{B}(\omega_zp)\biggr]\leq Cn^2g\,.
\end{equation*}
\end{lemma}

\begin{proof}
The constant must not depend on~$C_*$, so the bound~$|\hat\ee_z|\leq\delta$ is not sufficient. We replace~$\hat\ee_z$ by the true residual~$\tilde\ee$. By stationarity, the variance per square is then at most the sum of all covariances of~$\tilde\ee$, up to small errors. Lemma~\ref{l.covariance} expresses this sum by~$Q_{r_0}$, which the flow bounds.

\smallskip

\emph{Step 1.} We reduce the lemma to the true residual. Let~$\hat\xi_z=\int\hat\ee_z\cdot\mathcal{B}(\omega_zp)$, and let~$\tilde\xi_z$ be the same integral with~$\tilde\ee$ in the place of~$\hat\ee_z$. We have~$|\hat\xi_z|\leq C\delta$, and by~(P2) the covariance of~$\hat\xi_0$ and~$\hat\xi_z$ vanishes for~$|z|_\infty>N$. In~$Z$ there are between~$n^2-2n|z|_\infty$ and~$n^2$ pairs with difference~$z$. By~(P1),
\begin{equation*}
\var\biggl[\,\sum_{z\in Z}\hat\xi_z\biggr]\leq n^2\sum_{z\in\Z^2}\cov\bigl[\hat\xi_0,\hat\xi_z\bigr]+CnN^3\delta^2\,.
\end{equation*}
Since~$N^3\delta^2\leq\Lambda g\leq ng$, we have to bound the sum of the covariances by~$Cg$. In the terms with~$|z|\leq g^{-3}$, which are the only ones, we replace~$\hat\xi_0$ and~$\hat\xi_z$ by~$\tilde\xi_0$ and~$\tilde\xi_z$. By Lemma~\ref{l.CU.local} this changes each term by at most~$Cg^{\nf P5}$, and hence
\begin{equation}
\label{e.CU.sumgamma}
\biggl|\sum_{z\in\Z^2}\cov\bigl[\hat\xi_0,\hat\xi_z\bigr]-\sum_{z\in\Z^2}\cov\bigl[\tilde\xi_0,\tilde\xi_z\bigr]\biggr|\leq\sum_{|z|>g^{-3}}\bigl|\cov\bigl[\tilde\xi_0,\tilde\xi_z\bigr]\bigr|+Cg^{\nf P5-6}\,.
\end{equation}

\smallskip

\emph{Step 2.} We compute the second sum on the left of~\eqref{e.CU.sumgamma}. Let~$\beta(y)$ be the integral of~$\cov[\tilde\ee(y),\tilde\ee(y')]$ over~$y'\in\R^2$. By Lemma~\ref{l.covariance} the~$\Z^2$-periodic function~$\beta(\cdot/r_0)$ has the mean~$\eta^2Q_{r_0}\Id$ over a period. Since~$r_0$ is an integer, $\beta$ is also~$\Z^2$-periodic, with the same mean.

We use twice that~$\sum_z\mathcal{B}(\omega_zp)=\mathcal{B}p=p$. This first carries out the sum over~$z$. Then, since~$\beta$ is periodic, it turns the integral over the plane into one over a period. With Proposition~\ref{p.flow} we obtain
\begin{equation*}
\sum_{z\in\Z^2}\cov\bigl[\tilde\xi_0,\tilde\xi_z\bigr]
=\int_{\R^2}\mathcal{B}(\omega p)\cdot\beta p
=\int_{[0,1)^2}p\cdot\beta p
=\eta^2Q_{r_0}
=4\pi\,\ahom_{r_0}^2\,\hat g_{r_0}\leq Cg\,.
\end{equation*}

\smallskip

\emph{Step 3.} We show that the sum on the right of~\eqref{e.CU.sumgamma} is at most~$g^2$. We use units of~$r_0$ also for the process~$X$, so that the time~$T_{r_0}$ has mean one. By the definition of~$\ee_{r_0}$ and by duality,
\begin{equation*}
\tilde\xi_z=\int\bfE^y\bigl[F_z(X_{T_{r_0}})\bigr]\,dy\,,\qquad F_z=r_0\eta\,\b(r_0\,\cdot)\cdot(1-\Delta)^{-1}\mathcal{B}(\omega_zp)\,,
\end{equation*}
and~$|F_z(y)|\leq Cr_0e^{-c|y-z|}$. We localize as in the proof of Lemma~\ref{l.covariance}. Let~$|z|>g^{-3}$. For~$z'\in\{0,z\}$ let~$\xi_{z'}$ be defined like~$\tilde\xi_{z'}$, but with starting points in the disk~$B_{\nf{|z|}3}(z')$ and with the expectation restricted to paths which stay in this disk up to the time~$T_{r_0}$. By~(P2), $\xi_0$ and~$\xi_z$ are independent.

A path from~$y$ which has been omitted in~$\xi_{z'}$ either travels at least the distance~$\nf1{12}(|z|+|y-z'|)$, or it ends at a distance of at least~$c(|z|+|y-z'|)$ from~$z'$, where~$F_{z'}$ is exponentially small. To see this, one distinguishes whether~$|y-z'|$ is smaller or larger than~$\nf{|z|}5$.

By Proposition~\ref{p.displacement} and Minkowski's inequality, the norm of~$\tilde\xi_{z'}-\xi_{z'}$ in~$L^2(\P)$ is therefore at most~$Cr_0e^{-c|z|}$. The covariance of the two independent variables vanishes, and by the Cauchy--Schwarz inequality that of~$\tilde\xi_0$ and~$\tilde\xi_z$ is at most~$Cr_0^2e^{-c|z|}$ in absolute value. Since~$\log r_0\leq g^{-1}$, this sum is at most~$C\exp(2g^{-1}-cg^{-3})\leq g^2$.
\end{proof}

By~\eqref{e.CU.comparison} with~$\tau=h$, the field~$h\mathbf{f}(h\,\cdot)$ is close to~$\mathcal{B}\hat\ee_z$ near~$z$ if~$\cu_z$ is locally good. This suggests replacing~$\mathbf{f}$ by the sum of the local fields over all squares, good or not. The \emph{leading field}~$\hat{\mathbf{f}}$ is the distribution, in units of~$r$, given by
\begin{equation}
\label{e.CU.fhat}
\int\hat{\mathbf{f}}\cdot\varphi=h\sum_{z\in\Z^2}\int\hat\ee_z\cdot\mathcal{B}\bigl(\omega_z\,\varphi(h\,\cdot)\bigr)\,,\qquad\varphi\in C_c^\infty(\R^2;\R^2)\,.
\end{equation}
The next lemma is the source of the Gaussian tail in Proposition~\ref{p.residual}.

\begin{lemma}[Gaussian bound]
\label{l.CU.gauss}
For every~$T\geq1$, with probability at least~$1-Ce^{-cT^2}-g^{4P}$,
\begin{equation*}
[\hat{\mathbf{f}}]_t\leq C\bigl(T+|\log t|\bigr)g^{\nf12}t\qquad\mbox{for every }t\geq g^{\nf1{40}}\,.
\end{equation*}
\end{lemma}

\begin{proof}
For one test function the expectation is small by symmetry, and Lemma~\ref{l.CU.variance} and Bernstein's inequality bound the fluctuations. The logarithm comes from the number of test functions.

\smallskip

\emph{Step 1.} We bound one integral. Let~$g^{\nf1{40}}\leq t\leq1$, and let~$\varphi$ be supported in a disk of radius~$2t$ with~$t^j|\nabla^j\varphi|\leq1$ for~$j\leq4$. We claim that, for every~$\lambda\geq1$,
\begin{equation}
\label{e.CU.bernstein}
\P\biggl[\Bigl|\int\hat{\mathbf{f}}\cdot\varphi\Bigr|>\lambda g^{\nf12}t\biggr]\leq C\exp\Bigl(-c\min\bigl\{\lambda^2,g^{-\nf1{20}}\lambda\bigr\}\Bigr)\,.
\end{equation}
The derivatives of~$\varphi(h\,\cdot)$ of order~$j\leq4$ are at most~$(h/t)^j$. Its support has area at most~$C(t/h)^2$.

In the expectation of the integral we may replace~$\hat\ee_z$ by~$\tilde\ee$. By Lemma~\ref{l.CU.local} the error is at most~$g$, and since~$\sum_z\omega_z=1$ the result is~$h\int\E[\tilde\ee]\cdot\mathcal{B}(\varphi(h\,\cdot))$. The field~$\E[\tilde\ee]$ is~$\Z^2$-periodic by~(P1). It is odd by~(P3), so that its mean over a period vanishes, and by clause~(R) it is at most~$(C_*g_{r_0})^{\nf12}\leq\delta$. It is therefore the Laplacian of a periodic field which is at most~$C\delta$. We move the Laplacian to the test function and obtain
\begin{equation*}
h\,\Bigl|\int\E[\tilde\ee]\cdot\mathcal{B}\bigl(\varphi(h\,\cdot)\bigr)\Bigr|\leq Ch\delta\int\bigl|\Delta\mathcal{B}\bigl(\varphi(h\,\cdot)\bigr)\bigr|\leq Ch\delta\leq\Lambda g^{\nf1{10}+\nf12}\leq\frac14\,g^{\nf12}t\,.
\end{equation*}

For the fluctuations we divide~$\Z^2$ into squares~$Z$ of~$n^2$ points. The integral is the sum of
\begin{equation*}
\Xi_Z=h\sum_{z\in Z}\int\hat\ee_z\cdot\mathcal{B}\bigl(\omega_z\,\varphi(h\,\cdot)\bigr)\,,\qquad|\Xi_Z|\leq Chn^2\delta\leq g^{\nf1{20}}g^{\nf12}t\,,
\end{equation*}
because~$\nf1{10}-\nf2{100}-\nf1{40}>\nf1{20}$. At most~$C(t/(hn))^2$ of them are different from zero. If we replace~$\varphi(h\,\cdot)$ in~$\Xi_Z$ by its value at one point, then the error is at most~$Chn^2\delta\cdot hn/t$, and Lemma~\ref{l.CU.variance} applies to what remains. Hence
\begin{equation*}
\sum_Z\var[\Xi_Z]\leq C\Bigl(\frac t{hn}\Bigr)^2\Bigl(h^2n^2g+\frac{h^4n^6\delta^2}{t^2}\Bigr)=Ct^2g+C\bigl(hn^2\delta\bigr)^2\leq Ct^2g\,.
\end{equation*}
We divide the squares~$Z$ into four classes, in which the distances are larger than~$n>N$. By~(P2) the variables of one class are independent, and Bernstein's inequality gives~\eqref{e.CU.bernstein}.

\smallskip

\emph{Step 2.} We pass to all test functions. Let~$\varphi\in\mathcal{T}_t(x)$ and let~$x'$ be a nearest point of~$\nf t4\,\Z^2$. We expand~$\varphi$ in a Fourier series in the square with center~$x'$ and side~$4t$, and multiply by a cutoff function with support in~$B_{2t}(x')$. This gives a sum over~$m\in\Z^2$ of functions determined by~$x'$, $t$ and~$m$, with coefficients at most~$C(1+|m|)^{-10}$. Up to a factor~$C(1+|m|)^4$ they are as in Step~1.

We apply~\eqref{e.CU.bernstein} to them with~$\lambda=C(T+|\log t|+|x'|+|m|)$, where the constant is large and depends on the law of~$\b$. The sum of the probabilities over~$m$, $x'$ and~$t$ is at most~$Ce^{-cT^2}+g^{4P}$, where the second term comes from the~$\lambda$ which are larger than~$g^{-\nf1{20}}$. Outside these events
\begin{equation*}
\Bigl|\int\hat{\mathbf{f}}\cdot\varphi\Bigr|\leq C\sum_{m\in\Z^2}(1+|m|)^{-6}\,\lambda\,g^{\nf12}t\leq C\bigl(T+|\log t|+|x'|\bigr)g^{\nf12}t\,,
\end{equation*}
and the weight~$e^{-\iota|x|}$ in~\eqref{e.CU.seminorm} absorbs~$|x'|$.
\end{proof}

\subsection{All scales together}
\label{ss.CU.scales}

At small scales we would like to bound~$[\mathbf{f}]_t$ by a multiple of~$t$. At the smallest scales we know only the moments of the gauge, and they give a bound of order~$g^{-\eps P}t^{1-\eps}$. So we use the weight
\begin{equation*}
\mu(t)=t^{\nf{49}{50}}\max\bigl\{t,g^{\nf P8}\bigr\}^{\nf1{50}}\,.
\end{equation*}
It is equal to~$t$ for~$t\geq g^{\nf P8}$, and the quotient~$\mu(t)/t$ is nonincreasing. Since~$\mu(t)\geq t^{\nf{49}{50}}g^{\nf P{400}}$,
\begin{equation}
\label{e.CU.weight}
g^{-\eps P}t^{1-\eps}\leq g^{-\eps P-\nf P{400}}\,t^{\nf1{50}-\eps}\,\mu(t)\qquad\mbox{for every }t\leq1\,.
\end{equation}
At~$t=g^{\nf P4}$ the factor of~$\mu(t)$ is~$g^{(\nf1{400}-\nf{5\eps}4)P}$. It is small since~$2\eps<\nf1{400}$, so the moments suffice.

\begin{lemma}[The right side at all scales]
\label{l.CU.scales}
There is an event of probability at least~$1-\nf12\,g^{3P}$ on which, for every~$t\leq1$,
\begin{equation}
\label{e.CU.scales}
[\mathbf{f}]_t\leq\Lambda g^{\nf12}\mu(t)
\qquad\mbox{and}\qquad
[\mathbf{f}]_t\leq Cg^{-\eps P}t^{1-\eps}\,,
\end{equation}
and~$[\mathbf{f}]_t\leq[\hat{\mathbf{f}}]_t+\Lambda g^{\nf35}$ if~$t\geq g^{\nf1{40}}$.
\end{lemma}

\begin{proof}
Let~$A$ be the least number such that~$[\mathbf{f}]_t\leq A\mu(t)$ for all~$t\leq1$. On the event of Step~1 we show that~$A\leq\Lambda g^{\nf12}+\nf12\,A$. At scales close to one we compare~$\mathbf{f}$ with~$\hat{\mathbf{f}}$. At a smaller scale we divide the support of the test function into much smaller squares. The good ones contribute little, by Lemma~\ref{l.CU.comparison}. In the few bad ones we use the definition of~$A$ at their scale, where~$\mu$ is much smaller. At the smallest scales the moments suffice, unless~$r$ is so small that every square is good.

\smallskip

\emph{Step 1.} We define the event. By Minkowski's inequality and Proposition~\ref{p.moments}, the variable
\begin{equation*}
Y=\biggl(\int_{\R^2}\Bigl(e^{-\nf{\iota|x|}2}\bigl(\rho+|k|+|\ee|\bigr)(x)\Bigr)^{\nf2\eps}dx\biggr)^{\nf\eps2}
\end{equation*}
satisfies~$\E[Y^{\nf6\eps}]\leq Cg^{-B}$. By~\eqref{e.CU.f}, an integration by parts and H\"older's inequality, for all~$x\in\R^2$, $t\leq1$ and~$\varphi\in\mathcal{T}_t(x)$,
\begin{equation}
\label{e.CU.crude}
\Bigl|\int\mathbf{f}\cdot\varphi\Bigr|\leq\frac Ct\int_{B_t(x)}\bigl(\rho+|k|+|\ee|\bigr)\leq Ct^{1-\eps}e^{\nf{\iota|x|}2}\,Y\,.
\end{equation}

The number of bad squares will be bounded by~$M=CN^2$ with a large constant. We shall divide squares of side~$tr$ into squares of side~$tr/K$, where~$K$ is the power of two in~$[M^2,2M^2)$. The shortest length which we use is~$\tau_*r$, where~$\tau_*$ is the dyadic number with~$1\leq\tau_*/\max\{g^{\nf P4},r^{-1}\}<2$.

We consider the event that
\begin{enumerate}
\item[\textup{(a)}] $Y\leq g^{-\eps P}$;

\item[\textup{(b)}] for every~$t\in[K\tau_*,g^{\nf1{40}}]$ and~$x\in\nf t4\,\Z^2\cap B_{2N}$, at most~$M$ of the squares with center~$rx'$ and side~$\tau r$, where~$\tau=t/K$ and~$x'\in\nf\tau4\,\Z^2\cap B_{3t}(x)$, are not locally good;

\item[\textup{(c)}] at most~$M$ of the squares~$\cu_z$ with~$hz\in B_{2N}$ are not locally good;

\item[\textup{(d)}] $[\hat{\mathbf{f}}]_t\leq\Lambda g^{\nf12}t$ for~$t\geq g^{\nf1{40}}$.
\end{enumerate}
By Markov's inequality for~$Y^{\nf6\eps}$, (a) fails with probability at most~$Cg^{6P-B}$. In~(b) there are at most~$\Lambda\tau_*^{-2}\leq\Lambda g^{-\nf P2}$ pairs~$(t,x)$, with at most~$CK^2$ squares each, and in~(c) there are at most~$g^{-1}$ squares. By Lemma~\ref{l.CU.good}~(ii) with~$m=4$, the probability that~(b) or~(c) fails is at most
\begin{equation*}
\Lambda g^{-\nf P2}\bigl(CK^2g^{\nf{9P}{10}}\bigr)^5+\bigl(Cg^{-1}g^{\nf{9P}{10}}\bigr)^5\leq\Lambda g^{4P}\,.
\end{equation*}
For~(d) we apply Lemma~\ref{l.CU.gauss} with~$T^2=CP\log g^{-1}$. So the event has probability at least~$1-\nf12\,g^{3P}$.

We argue on this event. The second bound in~\eqref{e.CU.scales} follows from~\eqref{e.CU.crude}, and then~$A<\infty$ by~\eqref{e.CU.weight}. If~$|x|\geq N$ in~\eqref{e.CU.crude}, then~$e^{-\nf{\iota|x|}2}\leq g^P$, since the constant in~$N$ is large. By~\eqref{e.CU.weight} such points contribute at most~$g\mu(t)$ to~$[\mathbf{f}]_t$. In Steps~3 to~5 we therefore let~$|x|\leq N$ and~$\varphi\in\mathcal{T}_t(x)$.

\smallskip

\emph{Step 2.} We bound the integrals in locally good squares. Let~$\cu$ be a locally good square with center~$rx$ and side~$\tau r$, where~$\tau_*\leq\tau\leq g^{\nf1{40}}$, and let~$D$ be as in Lemma~\ref{l.CU.comparison}. We claim that
\begin{equation}
\label{e.CU.Dbound}
D\leq\Lambda e^{\iota|x|}\Bigl(A\,\frac{\mu(\tau)}\tau+g\Bigr)
\qquad\mbox{and}\qquad
\Bigl|\int\mathbf{f}\cdot\varphi\Bigr|\leq\Lambda\delta(1+A)\,e^{\iota|x|}\mu(\tau)\quad\mbox{for }\varphi\in\mathcal{T}_{2\tau}(x)\,.
\end{equation}
Since~$N\tau\leq1$, Lemma~\ref{l.CU.tests}~(ii) gives, for~$|y-x|\leq N\tau$ and~$\varphi\in\mathcal{T}_\tau(y)$,
\begin{equation*}
\tau^{-2}\Bigl|\int(\rho-1)\varphi\Bigr|\leq Ce^{\iota|x|}\sum_{\tau\leq t\leq1}t^{-1}A\mu(t)\leq\Lambda e^{\iota|x|}A\,\frac{\mu(\tau)}\tau\,,
\end{equation*}
because~$\mu(t)/t$ is nonincreasing and there are at most~$\Lambda$ dyadic scales above~$\tau_*$. By H\"older's inequality and~(a), the norm of~$\rho_r$ in~$\L^4(N\cu)$ is at most~$C\tau^{-\eps}e^{\nf{\iota|x|}2}\,Y\leq g^{-P}e^{\iota|x|}$, and~$e^{-\nf N{16}}\leq g^{P+1}$. This proves the first bound. The second one follows from it by Lemma~\ref{l.CU.comparison}~(ii), since~$\tau\leq\mu(\tau)$.

\smallskip

\emph{Step 3.} For~$K\tau_*\leq t\leq g^{\nf1{40}}$ we subdivide. Let~$\tau=t/K$. By a partition of unity~$\varphi$ is a sum of at most~$CK^2$ functions in~$C\mathcal{T}_\tau(x')$, where~$x'\in\nf\tau4\,\Z^2\cap B_{2t}(x)$. If the square with center~$rx'$ and side~$\tau r$ is locally good, we use~\eqref{e.CU.Dbound}. By~(b), at the point of~$\nf t4\,\Z^2$ nearest to~$x$, there are at most~$M$ others. For them we use~$[\mathbf{f}]_\tau\leq A\mu(\tau)\leq AK^{-\nf{49}{50}}\mu(t)$. Since~$K\geq M^2$ and~$M$ is large,
\begin{equation*}
e^{-\iota|x|}\Bigl|\int\mathbf{f}\cdot\varphi\Bigr|\leq\Bigl(\Lambda\delta(1+A)+CMK^{-\nf{49}{50}}A\Bigr)\mu(t)\leq\Bigl(\Lambda\delta(1+A)+\frac A4\Bigr)\mu(t)\,.
\end{equation*}

\smallskip

\emph{Step 4.} We treat the scales~$t\leq K\tau_*$. If~$r\geq g^{-\nf P4}$, then~$\tau_*\leq2g^{\nf P4}$, and by the second bound in~\eqref{e.CU.scales}, which we have proved in Step~1, and by~\eqref{e.CU.weight}
\begin{equation*}
\frac{[\mathbf{f}]_t}{\mu(t)}\leq Cg^{-\eps P-\nf P{400}}\,t^{\nf1{50}-\eps}\leq\Lambda g^{(\nf1{400}-\nf{5\eps}4)P}\leq g\,.
\end{equation*}
If~$r<g^{-\nf P4}$, then~$g_0\leq2g$, and therefore~$\eta$ and~$|\sigma-1|\leq Cg_0^{\nf35}$ are at most~$Cg^{\nf12}$. By Lemma~\ref{l.BC.series}, $\mathcal{G}(\cu)$ holds for every drift and every square~$\cu$ of side~$s=\tau_*r\in[1,2)$, if the constant in~$\delta$ is large.

So~$\b$ is a completion of each of these squares, and its density at the length~$s$ is at most~$2$. Let~$y\in B_t(x)$. By Lemma~\ref{l.CU.comparison}~(iii) and~\eqref{e.CU.Dbound} for the square with center~$ry$ and side~$\tau_*r$,
\begin{equation*}
\rho(y)\leq\Lambda e^{\iota|y|}\Bigl(1+A\,\frac{\mu(\tau_*)}{\tau_*}\Bigr)\leq\Lambda e^{\iota|x|}(1+A)\,\frac{\mu(t)}t\,,
\end{equation*}
because~$t\leq K\tau_*$. Since~$\mathbf{f}=r\eta\rho\,\b(r\,\cdot)-(\sigma-1)\nabla\rho$ and~$rt\leq2K$,
\begin{equation*}
\Bigl|\int\mathbf{f}\cdot\varphi\Bigr|\leq C\bigl(r\eta t^2+|\sigma-1|t\bigr)\sup_{B_t(x)}\rho\leq\Lambda g^{\nf12}(1+A)e^{\iota|x|}\mu(t)\,.
\end{equation*}

\smallskip

\emph{Step 5.} We compare with the leading field. For~$g^{\nf1{40}}\leq t\leq1$ we claim that
\begin{equation}
\label{e.CU.large}
[\mathbf{f}]_t\leq[\hat{\mathbf{f}}]_t+\Lambda g^{\nf35}+\Lambda g^{\nf1{10}}A\,.
\end{equation}
By Step~1 the points~$x$ with~$|x|\geq N$ contribute at most~$g$ to the left side. Let~$|x|\leq N$. The functions~$\varphi_z=\omega_z\varphi(h\,\cdot)$ belong to~$C\mathcal{T}_2(z)$, at most~$Ch^{-2}$ of them do not vanish, and by~\eqref{e.CU.fhat}
\begin{equation*}
\int(\mathbf{f}-\hat{\mathbf{f}})\cdot\varphi=h\sum_z\biggl(\int h\mathbf{f}(h\,\cdot)\cdot\varphi_z-\int\hat\ee_z\cdot\mathcal{B}\varphi_z\biggr)\,.
\end{equation*}

Let~$\cu_z$ be locally good. We apply Lemma~\ref{l.CU.comparison} with~$hz$ in the place of~$x$ and with~$\tau=h$, and average~\eqref{e.CU.comparison} over the completions of~$\cu_z$ with the conditional law of the drift given~$\b|_{N\cu_z}$. The completions have probability at least~$1-g_{r_0}^2$, and by part~(ii) of the lemma the first integral is at most~$C\delta(1+D)$. The difference in the parentheses is therefore at most~$C\delta(D+\delta)$, and by~\eqref{e.CU.Dbound} at most~$\Lambda e^{\iota|x|}(\delta A+g)$. The sum over these~$z$, multiplied by~$h$, is at most~$\Lambda e^{\iota|x|}(g^{\nf25}A+g^{\nf9{10}})$.

By~(c) there are at most~$M$ other points~$z$. There we use the definition of~$A$ at the dyadic scale in~$[2h,4h)$, and~$|\hat\ee_z|\leq\delta$. They contribute at most~$\Lambda he^{\iota|x|}(A+\delta)$, and since~$h\leq g^{\nf1{10}}$ and~$\delta\leq\Lambda g^{\nf12}$, this proves~\eqref{e.CU.large}.

\smallskip

\emph{Step 6.} We conclude. For~$t\geq g^{\nf1{40}}$ we have~$\mu(t)=t\geq g^{\nf1{40}}$, and by~\eqref{e.CU.large} and~(d) the quotient~$[\mathbf{f}]_t/\mu(t)$ is at most~$\Lambda g^{\nf12}+\Lambda g^{\nf3{40}}A$. With Steps~3 and~4 we obtain
\begin{equation*}
A\leq\Lambda g^{\nf12}+\tfrac14\,A+\Lambda\bigl(\delta+g^{\nf3{40}}\bigr)A\,.
\end{equation*}
Since~$A<\infty$, we obtain~$A\leq\Lambda g^{\nf12}$, that is~\eqref{e.CU.scales}, and with~\eqref{e.CU.large} the last assertion.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{p.residual}]
Only the leading field is of order~$g^{\nf12}$, and Lemma~\ref{l.CU.gauss} bounds it with a constant independent of~$C_*$. All other terms are smaller by a power of~$g$, which absorbs~$\Lambda$.

By~(P1) we may assume that~$\cu$, in units of~$r$, is contained in~$B_1$. Since the sum of~$\min\{1,\ell/t\}t^{.99}$ over~$t$ is at most~$C\ell^{.99}$ for~$\ell\leq2$, Lemma~\ref{l.CU.tests}~(i) gives
\begin{equation*}
\|r\ee_r\|_{\underline{C}^{.99}(\cu)}\leq C\sup_{t\leq1}\,t^{-.99}[\mathbf{f}]_t\,.
\end{equation*}
Let~$T\geq1$. We show that, within the event of Lemma~\ref{l.CU.scales}, the right side is at most~$CTg^{\nf12}$ except with probability at most~$Ce^{-cT^2}+g^{4P}$. For~$t\geq g^{\nf1{40}}$, Lemmas~\ref{l.CU.scales} and~\ref{l.CU.gauss} give
\begin{equation*}
t^{-.99}[\mathbf{f}]_t\leq C\bigl(T+|\log t|\bigr)t^{.01}g^{\nf12}+\Lambda g^{\nf35-\nf1{40}}\leq CTg^{\nf12}\,.
\end{equation*}
For~$g^{\nf P8}\leq t\leq g^{\nf1{40}}$ we have~$t^{-.99}[\mathbf{f}]_t\leq\Lambda g^{\nf12}t^{.01}\leq g^{\nf12}$ by~\eqref{e.CU.scales}. For~$t\leq g^{\nf P8}$ we take a geometric mean of the two bounds with a positive power of~$t$. Since~$2\eps<\nf1{400}$ and~$P$ is large,
\begin{equation*}
t^{-.99}[\mathbf{f}]_t\leq\Bigl(\Lambda g^{\nf12+\nf P{400}}\,t^{-.01}\Bigr)^{\nf13}\Bigl(Cg^{-\eps P}\,t^{.01-\eps}\Bigr)^{\nf23}\leq\Lambda g^{\nf13(\nf1{400}-2\eps)P}\leq g\,.
\end{equation*}

The exceptional events have probability at most~$Ce^{-cT^2}+g^{4P}+\nf12\,g^{3P}\leq Ce^{-cT^2}+g^{3P}$. This is the estimate of the proposition with~$CT$ in the place of~$T$, and the constant in~$CT$ does not depend on~$C_*$. We replace~$T$ by~$T/C$, which proves the proposition for~$T\geq C$. For~$T<C$ its right side is larger than one, if the constant in front of the exponential is large.
\end{proof}

Section~\ref{s.excess} also needs the increments of the residual. At distances larger than~$g_r^{\nf P8}r$ they are bounded by a multiple of the distance.

\begin{proposition}[Increments of the residual]
\label{p.CU.small}
Assume~$\cS(R)$ with~$R\geq\eta^{-\nf25}$ and let~$R\leq r\leq2R$. There is a number~$\Lambda\leq C(P,C_*)(\log g_r^{-1})^C$ such that, for every square~$\cu$ of side~$r$, with probability at least~$1-g_r^{3P}$,
\begin{equation*}
r\,\bigl|\ee_r(x)-\ee_r(y)\bigr|\leq\Lambda g_r^{\nf12}\,\Bigl(\frac{|x-y|}r\Bigr)^{\nf{49}{50}}\max\Bigl\{\frac{|x-y|}r,\,g_r^{\nf P8}\Bigr\}^{\nf1{50}}\qquad\mbox{for all }x,y\in\cu\,.
\end{equation*}
\end{proposition}

\begin{proof}
As in the last proof we may assume that~$\cu$, in units of~$r$, is contained in~$B_1$. On the event of Lemma~\ref{l.CU.scales}, the increment of~$\ee$ between two points at distance~$\ell$ is by Lemma~\ref{l.CU.tests}~(i) at most
\begin{equation*}
\Lambda g^{\nf12}\sum_{t\leq1}\min\Bigl\{1,\frac\ell t\Bigr\}\mu(t)\leq\Lambda g^{\nf12}\mu(\ell)\,.
\end{equation*}
Indeed, the sum over~$t\leq\ell$ is geometric, and so is the sum over~$\ell<t\leq g^{\nf P8}$. At most~$\Lambda$ terms remain, and each of them is at most~$\mu(\ell)$, since~$\mu(t)/t$ is nonincreasing.
\end{proof}
\section{The excess at the next scale}
\label{s.excess}

In this section we prove Proposition~\ref{p.excess}. We show that, for a square~$\cu$ of side~$r\in[R,2R]$ and outside an event of probability~$g_r^{P+1}$,
\begin{equation}
\label{e.MX.goal}
\cE_r(\cu)\leq C\Bigl(g_r^{\nf12}+\|r\ee_r\|_{\underline{C}^{.99}(\cu)}\Bigr)\,.
\end{equation}
The residual at the same length is estimated in Proposition~\ref{p.residual}, and the excess at shorter lengths does not appear on the right side. We use the flow, the elliptic estimates, the moments, the locally good squares, the bounds for the residual, and Lemma~\ref{l.BC.series} in small squares. The proposition serves in Section~\ref{s.outline} for the induction and for Theorem~\ref{t.A}.

As described in Subsection~\ref{ss.outline.renewal}, we divide~$\cu$ into tiles, which are triadic subsquares. Their sides are at most~$\max(1,g_rr)$ and at least a power of~$g_r$ times~$r$. Lemma~\ref{l.MX.transfer} transfers the bound for the defect of a tile from the gauge at the length of the tile to the gauge at the length~$r$. This bound contains a logarithm, which we have to remove. The flux defect is additive up to quadratic errors (Lemma~\ref{l.MX.properties}). We correct it, compute it in the gauge at the length of the tile, and set it to zero on the rare event that the residual or the excess at this length is not small near the tile. Its mean is then very small (Lemma~\ref{l.MX.mean}). Next we take the conditional expectation given the drift near the tile. The resulting matrices are independent for distant tiles, so that they average out. A comparison with harmonic functions bounds the defects by the flux defects (Lemma~\ref{l.MX.contraction}).

\subsection{The flux defect}
\label{ss.MX.flux}

In this and the next two subsections, which are deterministic, the constants~$C$ are universal. Let~$\sigma\in[\nf12,2]$, and let~$\a=\rho\,\Id-kJ$ with~$\rho>0$, where~$\rho$, $\rho^{-1}$ and~$k$ are bounded. As long as~$\a$ and~$\sigma$ are fixed, we write~$\cE_0(U)$ and~$\cE(U)$ for the defect and the excess of a square~$U$.

A function~$v\in H^1(U)$ is called~$\a$-harmonic in~$U$ if~$\nabla\cdot(\a\nabla v)=0$. We write
\begin{equation*}
Z_U(v)=\Bigl(\fint_U\rho|\nabla v|^2\Bigr)^{\!\nf12}
\end{equation*}
for the square root of its energy. By~\eqref{e.fluxgradient}, the average of~$(\a-\sigma)\nabla v$ over~$U$ has a norm of at most~$\sigma^{\nf12}\cE_0(U)Z_U(v)$ for every~$\a$-harmonic function~$v$.

We also need this average itself, for one function. For~$p\in\R^2$ let~$u$ and~$w$ be the functions given by Lemma~\ref{l.TK.pairs} for~$\mathbf m=\a^t$. We call~$(u,w)$ the pair of~$U$ and~$p$. Thus~$u$ is~$\a$-harmonic, $w$ is~$\a^t$-harmonic, $\varphi=u+w-p\cdot x$ belongs to~$H^1_0(U)$, and~$Z_U(u)^2=\sigma|p|^2+Z_U(w)^2$.

The average of~$(\a-\sigma)\nabla u$ is linear in~$p$. We shall see that it is the mixed term of the quadratic form whose values at the data~$(p,\pm\sigma p)$ give the defect. We therefore define the \emph{flux defect} of~$U$ as the matrix~$\mathsf F(U;\a,\sigma)$ with
\begin{equation}
\label{e.MX.F}
q\cdot\mathsf F(U;\a,\sigma)p=\frac12\binom p{\sigma p}\cdot\bfA(U;\a)\binom q{-\sigma q}\,,\qquad p,q\in\R^2\,,
\end{equation}
and we write~$\mathsf F(U)$ if~$\a$ and~$\sigma$ are fixed. If we replace~$G$ by~$-G$ in~\eqref{e.A}, we see that
\begin{equation}
\label{e.MX.transpose}
\cE_0(U;\a^t,\sigma)=\cE_0(U;\a,\sigma)
\qquad\mbox{and}\qquad
\mathsf F(U;\a^t,\sigma)=\mathsf F(U;\a,\sigma)^t\,.
\end{equation}

We need two facts about energies. For~$v\in H^1(U)$ we expand the square of~$\nabla(v-u)$ and insert the second identity in Lemma~\ref{l.TK.pairs}. The result is
\begin{equation}
\label{e.MX.energy}
Z_U(v-u)^2=Z_U(v)^2-p\cdot\fint_U(\a+\sigma)\nabla v-\fint_U\a\nabla v\cdot\nabla\varphi+\sigma|p|^2+Z_U(w)^2\,.
\end{equation}
If~$v$ is~$\a$-harmonic, then the third term on the right vanishes, and the distance of~$v$ and~$u$ in energy can be computed from the energy of~$v$ and the averages of its gradient and its flux. The second fact is that, if~$v$ is~$\a$-harmonic, $v^*$ is~$\a^t$-harmonic and~$v=v^*$ on~$\partial U$, then
\begin{equation}
\label{e.MX.same}
Z_U(v)^2=\fint_U\a\nabla v\cdot\nabla v^*=\fint_U\nabla v\cdot\a^t\nabla v^*=Z_U(v^*)^2\,.
\end{equation}

For~$j\geq0$ let~$\mathcal Q_j(U)$ be the set of the~$9^j$ squares with side~$3^{-j}$ times that of~$U$ which partition~$U$. The next lemma collects what we need about the flux defect. The errors in~(ii)--(iv) are quadratic.

\begin{lemma}[Properties of the flux defect]
\label{l.MX.properties}
Let~$|p|=1$, and let~$(u,w)$ be the pair of~$U$ and~$p$.
\begin{enumerate}
\item[\textup{(i)}] $\displaystyle\mathsf F(U)p=\fint_U(\a-\sigma)\nabla u\,,\quad|\mathsf F(U)|\leq2\bigl(1+\cE_0(U)\bigr)\cE_0(U)\quad\mbox{and}\quad Z_U(w)\leq\nf12\,\sigma^{\nf12}\cE_0(U)\,.$
\item[\textup{(ii)}] If~$\psi$ is~$\a$-harmonic in~$U$ and~$\psi=p\cdot x$ on~$\partial U$, then~$\bigl|\fint_U(\a-\sigma)\nabla\psi-\mathsf F(U)p\bigr|\leq\cE_0(U)^2$.
\item[\textup{(iii)}] For~$\sigma'\in[\nf12,2]$,
\begin{align*}
\cE_0(U;\a,\sigma')&\leq C\bigl(\cE_0(U)+|\sigma-\sigma'|\bigr)\,,
\\
\bigl|\mathsf F(U;\a,\sigma')-\mathsf F(U)-(\sigma-\sigma')\Id\bigr|&\leq C\bigl(\cE_0(U)+|\sigma-\sigma'|\bigr)^2\,.
\end{align*}
\item[\textup{(iv)}] For every~$j\geq0$,
\begin{equation*}
\Bigl|\mathsf F(U)-9^{-j}\sum_{V\in\mathcal Q_j(U)}\mathsf F(V)\Bigr|\leq9^{-j}\sum_{V\in\mathcal Q_j(U)}\cE_0(V)^2\,.
\end{equation*}
\end{enumerate}
\end{lemma}

\begin{proof}
(i) By Lemma~\ref{l.TK.pairs} the minimizers in~\eqref{e.A} for the data~$(p,\sigma p)$ are~$F=\nabla u+\nabla w$ and~$G=\a\nabla u-\a^t\nabla w$. For~$q\in\R^2$ let~$F'$ and~$G'$ be admissible for the data~$(q,-\sigma q)$. Since~$F$ and~$G$ are minimizers, the bilinear form~$\bfA(U;\a)$ can be computed with these fields, and~\eqref{e.MX.F} gives
\begin{align*}
2q\cdot\mathsf F(U)p&=\fint_U\Bigl(\rho F\cdot F'+\frac1\rho\,(G+kJF)\cdot(G'+kJF')\Bigr)
\\
&=\fint_U\bigl((\a\nabla u+\a^t\nabla w)\cdot F'+\nabla(u-w)\cdot G'\bigr)
\\
&=q\cdot\fint_U(\a\nabla u+\a^t\nabla w)-\sigma q\cdot\fint_U\nabla(u-w)\,.
\end{align*}
The second equality holds pointwise, since~$G+kJF=\rho\nabla(u-w)$. In the third one we use that the field~$\a\nabla u+\a^t\nabla w$ is divergence free and that~$G'+\sigma q$ is orthogonal to gradients. We conclude that
\begin{equation*}
2q\cdot\mathsf F(U)p=q\cdot\fint_U(\a-\sigma)\nabla u+q\cdot\fint_U(\a^t+\sigma)\nabla w\,.
\end{equation*}
The two terms on the right are equal, because~$\fint_UG=\sigma p=\sigma\fint_UF$. This is the formula for~$\mathsf F(U)$.

By the first identity in Lemma~\ref{l.TK.pairs} with~$v=w$, and by~\eqref{e.fluxgradient},
\begin{equation*}
2Z_U(w)^2=p\cdot\fint_U(\a^t-\sigma)\nabla w\leq\sigma^{\nf12}\cE_0(U)Z_U(w)\,.
\end{equation*}
This bounds~$Z_U(w)$, and hence~$Z_U(u)^2\leq2+\cE_0(U)^2$. Now~\eqref{e.fluxgradient} for~$u$ gives the bound for~$\mathsf F(U)$.

(ii) The function~$\psi-u$ is~$\a$-harmonic and equal to~$w$ on~$\partial U$, so that~$Z_U(\psi-u)=Z_U(w)$ by~\eqref{e.MX.same}. By~(i) and~\eqref{e.fluxgradient}, the left side of the claim is
\begin{equation*}
\Bigl|\fint_U(\a-\sigma)\nabla(\psi-u)\Bigr|\leq\sigma^{\nf12}\cE_0(U)Z_U(w)\leq\frac\sigma2\,\cE_0(U)^2\leq\cE_0(U)^2\,.
\end{equation*}

(iii) Let~$v$ be~$\a$-harmonic. By the second identity in Lemma~\ref{l.TK.pairs}, (i) and~\eqref{e.fluxgradient},
\begin{equation*}
2\sigma p\cdot\fint_U\nabla v=2\fint_U\rho\nabla v\cdot\nabla u-p\cdot\fint_U(\a-\sigma)\nabla v\leq C\bigl(1+\cE_0(U)\bigr)Z_U(v)\,.
\end{equation*}
Hence~$|\fint_U(\a-\sigma')\nabla v|\leq C(\cE_0(U)+|\sigma-\sigma'|)Z_U(v)$. By~\eqref{e.MX.transpose} the same is true for~$\a^t$, and Lemma~\ref{l.TK.squares}~(i) gives the first claim. The function~$\psi$ in~(ii) does not depend on~$\sigma$, and~$\fint_U\nabla\psi=p$. The second claim therefore follows from~(ii) for~$\sigma$ and for~$\sigma'$.

(iv) By the subadditivity of the coarse-grained matrices, see the end of Subsection~\ref{ss.excess}, the matrix
\begin{equation*}
\mathsf D=9^{-j}\sum_{V\in\mathcal Q_j(U)}\bfA(V;\a)-\bfA(U;\a)
\end{equation*}
is nonnegative. Let~$|q|=1$, $\mathbf p=(p,\sigma p)$ and~$\mathbf q=(q,-\sigma q)$. By~\eqref{e.square} and the same inequality for~$\a^t$, the values of the form~$\bfA(U;\a)$ at~$\mathbf p$ and~$\mathbf q$ are at least~$2\sigma$. Those of~$\bfA(V;\a)$ are at most~$2\sigma+\sigma\cE_0(V)^2$, by the definition of the defect. Hence the values of~$\mathsf D$ at these two vectors are at most~$\sigma$ times the average of the squares of the defects. By the Cauchy--Schwarz inequality for the form~$\mathsf D$, the same is true for~$|\mathbf p\cdot\mathsf D\mathbf q|$. By~\eqref{e.MX.F},
\begin{equation*}
\mathbf p\cdot\mathsf D\mathbf q=2q\cdot\Bigl(9^{-j}\sum_{V\in\mathcal Q_j(U)}\mathsf F(V)-\mathsf F(U)\Bigr)p\,,
\end{equation*}
and the claim follows, since~$\sigma\leq2$.
\end{proof}

\subsection{Contraction}
\label{ss.MX.contraction}

We now bound the defect of a square by the flux defects of the square and of its parts, up to a small multiple of the defects of small squares. As before, $\a$ and~$\sigma$ are fixed.

\begin{lemma}[Contraction]
\label{l.MX.contraction}
There are universal~$m\in\N$, $\delta>0$ and~$C<\infty$ with the following property. Let~$n\in m\N$ and~$M\geq0$, and suppose that~$3^{\nf n{96}}\cE(U)\leq\delta$ and
\begin{equation*}
|\mathsf F(V)|\leq3^{\nf j{96}}M\qquad\mbox{for }0\leq j\leq n\mbox{ and }V\in\mathcal Q_j(U)\,.
\end{equation*}
Then
\begin{equation*}
\cE_0(U)\leq3^{-\nf n{30}}\max_{V\in\mathcal Q_n(U)}\cE_0(V)+CM\,.
\end{equation*}
\end{lemma}

In a weak norm, an~$\a$-harmonic function~$v$ in~$U$ is close to a harmonic function, whose gradient is almost constant in a small square~$V$. We compare~$v$ in~$V$ with the first function of the pair of~$V$ and~$p$, where~$p$ is the average of~$\nabla v$. By Lemma~\ref{l.MX.properties}~(i) the average of~$(\a-\sigma)\nabla v$ over~$V$ is~$\mathsf F(V)p$, up to the product of the defect and the distance of the two functions in energy. This distance is the small factor in the lemma, and we compute it by~\eqref{e.MX.energy}. After summation over the small squares, the comparison with the harmonic function shows that the large terms cancel.

\begin{proof}
We first descend~$m$ generations, for a number~$m$ which is fixed only at the end. Until then the constants~$C$ do not depend on~$m$. Let~$h=3^{-m}$ with~$m\geq2$, and let~$U$ be a square of side one with~$\cE(U)\leq h^3$. We claim that
\begin{equation}
\label{e.MX.block}
\cE_0(U)\leq Ch^{\nf1{20}}\max_{V\in\mathcal Q_m(U)}\cE_0(V)+C\max_{V\in\mathcal Q_m(U)}|\mathsf F(V)|\,.
\end{equation}
By Lemma~\ref{l.TK.squares}~(i) and~\eqref{e.MX.transpose} it suffices to bound~$|\fint_U(\a-\sigma)\nabla v|$ by the right side, for every~$\a$-harmonic function~$v$ with~$Z_U(v)=1$ and~$\fint_Uv=0$.

\smallskip

\emph{Step 1.} We compare~$v$ with the harmonic function~$H$ which is equal to~$v$ on~$\partial U$. By Proposition~\ref{p.TK.dual}, $v$ is bounded in~$H^{\nf9{10}}(U)$, and~$(\a-\sigma)\nabla v$ is at most~$Ch^3$ in~$H^{-\nf1{10}}(U)$. Since~$-\sigma\Delta(v-H)=\nabla\cdot((\a-\sigma)\nabla v)$, Lemma~\ref{l.TK.norms} gives
\begin{equation*}
\|v-H\|_{H^{\nf9{10}}(U)}+\|\nabla v-\nabla H\|_{H^{-\nf1{10}}(U)}\leq Ch^3\,.
\end{equation*}
Let~$t=h^{\nf1{10}}$, and let~$0\leq\vartheta\leq1$ be a cutoff function which vanishes at distance less than~$t$ from~$\partial U$ and is one at distance more than~$2t$, with~$|\nabla^i\vartheta|\leq Ct^{-i}$. At distance more than~$\nf t2$ from~$\partial U$, interior estimates give~$|\nabla^iH|\leq Ct^{-1-i}$ for~$i\in\{1,2\}$, since~$H$ is bounded in~$L^2(U)$. We claim that
\begin{equation}
\label{e.MX.energies}
\Bigl|\int_U\vartheta\rho|\nabla v|^2-\sigma\int_U\vartheta|\nabla H|^2\Bigr|\leq Ch\,.
\end{equation}
We test the equation for~$v$ with~$\vartheta v$ and the equation for~$H$ with~$\vartheta H$, and find
\begin{equation*}
\int_U\vartheta\rho|\nabla v|^2=\frac\sigma2\int_Uv^2\Delta\vartheta-\int_Uv\nabla\vartheta\cdot(\a-\sigma)\nabla v
\qquad\mbox{and}\qquad
\sigma\int_U\vartheta|\nabla H|^2=\frac\sigma2\int_UH^2\Delta\vartheta\,.
\end{equation*}
The norm of~$v\nabla\vartheta$ in~$H^{\nf1{10}}(U)$ is at most~$Ct^{-2}$, and~$|\Delta\vartheta|\leq Ct^{-2}$. The bounds for~$(\a-\sigma)\nabla v$ and for~$v-H$ therefore show that the two left sides differ by at most~$Ct^{-2}h^3\leq Ch$.

\smallskip

\emph{Step 2.} For~$V\in\mathcal Q_m(U)$ let~$x_V$ be the center of~$V$, and let~$p_V$ be the average of~$\nabla v$ over~$V$. Let~$u_V$ be the first function of the pair of~$V$ and~$p_V$. We show that
\begin{equation}
\label{e.MX.close}
\sum_V|V|\,\vartheta(x_V)\,Z_V(v-u_V)^2\leq Ch^{\nf12}\,.
\end{equation}
We have~$\cE_0(V)\leq\cE(V)\leq3^{\nf m{96}}h^3\leq h$, and hence~$|p_V|\leq CZ_V(v)$, as in the proof of Lemma~\ref{l.MX.properties}~(iii). By~\eqref{e.MX.energy}, \eqref{e.fluxgradient} and Lemma~\ref{l.MX.properties}~(i),
\begin{equation*}
Z_V(v-u_V)^2\leq Z_V(v)^2-\sigma|p_V|^2+2\cE_0(V)|p_V|Z_V(v)+\cE_0(V)^2|p_V|^2\leq(1+Ch)Z_V(v)^2-\sigma|p_V|^2\,.
\end{equation*}
We multiply by~$|V|\vartheta(x_V)$ and sum over~$V$. By~\eqref{e.MX.energies} the main terms cancel, because
\begin{align*}
\sum_V|V|\,\vartheta(x_V)\,Z_V(v)^2&=\int_U\vartheta\rho|\nabla v|^2+O(ht^{-1})\,,\\
\sum_V|V|\,\vartheta(x_V)\,|p_V|^2&=\int_U\vartheta|\nabla H|^2+O(ht^{-5})\,,
\end{align*}
and~$ht^{-5}=h^{\nf12}$. The first formula holds since~$|\nabla\vartheta|\leq Ct^{-1}$ and~$Z_U(v)=1$.

For the second one we note that the averages of~$\nabla v$ and~$\nabla H$ over~$V$ differ by at most~$C|V|^{-1}h^3=Ch$, because the indicator function of~$V$ is bounded in~$H^{\nf1{10}}(U)$. If~$\vartheta$ does not vanish in~$V$, then the bounds for the derivatives of~$H$ give~$|p_V-\nabla H|\leq Cht^{-3}$ and~$|\nabla H|\leq Ct^{-2}$ in~$V$. So their squares differ by at most~$Cht^{-5}$, and the variation of~$\vartheta$ gives an error of this order.

\smallskip

\emph{Step 3.} We prove~\eqref{e.MX.block} and iterate it. If~$\vartheta(x_V)\geq\nf12$, then by Lemma~\ref{l.MX.properties}~(i) and~\eqref{e.fluxgradient},
\begin{equation*}
\Bigl|\fint_V(\a-\sigma)\nabla v\Bigr|
=\Bigl|\mathsf F(V)p_V+\fint_V(\a-\sigma)\nabla(v-u_V)\Bigr|
\leq|\mathsf F(V)|\,|p_V|+2\cE_0(V)Z_V(v-u_V)\,.
\end{equation*}
Since~$|p_V|\leq CZ_V(v)$, the Cauchy--Schwarz inequality and~\eqref{e.MX.close} show that these squares contribute to~$|\fint_U(\a-\sigma)\nabla v|$ at most
\begin{equation*}
C\max_V|\mathsf F(V)|+Ch^{\nf14}\max_V\cE_0(V)\,.
\end{equation*}
The other squares lie within distance~$3t$ of~$\partial U$, so their total area is at most~$Ct$. In them we use~$|\fint_V(\a-\sigma)\nabla v|\leq2\cE_0(V)Z_V(v)$. By the Cauchy--Schwarz inequality they contribute at most~$Ct^{\nf12}\max_V\cE_0(V)$. This proves~\eqref{e.MX.block}, since~$t^{\nf12}=h^{\nf1{20}}$.

We fix~$m$ so large that~$Ch^{\nf1{20}}\leq3^{-\nf m{30}}$ in~\eqref{e.MX.block}, and let~$\delta=h^3$. If~$V\in\mathcal Q_j(U)$ with~$j\leq n$, then~$\cE(V)\leq3^{\nf j{96}}\cE(U)\leq\delta$, and~\eqref{e.MX.block} holds in~$V$. For~$j=0,m,2m,\ldots$ with~$j<n$ we obtain
\begin{equation*}
\max_{V\in\mathcal Q_j(U)}\cE_0(V)\leq3^{-\nf m{30}}\max_{V\in\mathcal Q_{j+m}(U)}\cE_0(V)+C3^{\nf{(j+m)}{96}}M\,.
\end{equation*}
We iterate from~$j=0$ to~$j=n$. The factors~$3^{-\nf m{30}}$ multiply to~$3^{-\nf n{30}}$. The terms with~$M$ contribute at most~$C(m)M$, because~$\nf1{96}<\nf1{30}$, and~$m$ is universal.
\end{proof}

\subsection{Change of the gauge}
\label{ss.MX.transfer}

By~\eqref{e.twogauges}, a change of the gauge replaces~$\a$ by~$\chi\a-\kappa J$. If~$\chi-1$, $\kappa$, the defect and the residuals are small, then the flux defect changes, to first order, by the average of~$\sigma(\chi-1)\Id-\kappa J$. We therefore subtract the averages of the density and of the stream function, and call
\begin{equation}
\label{e.MX.corrected}
\widetilde{\mathsf F}(U;\a,\sigma)=\mathsf F(U;\a,\sigma)-\sigma\fint_U(\rho-1)\,\Id+\fint_Uk\,J
\end{equation}
the \emph{corrected flux defect}.

The next lemma compares the gauge at the length~$r$ with the gauge at a shorter length~$s$, in a square~$I$ of side~$s$. The latter may belong to another drift~$\b^\sharp$, with~$|\b^\sharp|\leq1$, which is equal to~$\b$ near~$I$. Its gauge is denoted by~$\rho_s^\sharp$, $k_s^\sharp$, $\ee_s^\sharp$ and~$\a_s^\sharp$.

If the excess in~$3I$ and the residual are small in this gauge, the residual at the length~$r$ is small, and the quotient of the densities is not too large, then the defect of~$I$ is small in the first gauge, and the two corrected flux defects are equal up to a quadratic error.

\begin{lemma}[Change of the gauge]
\label{l.MX.transfer}
There is~$C<\infty$, and for every~$K\in\N$ there is~$\eps_0(K)>0$, such that the following holds for~$0<\eps\leq\eps_0(K)$ and~$0<s\leq r$. Let~$I$ be a square with side~$s$ and center~$x$, and let~$\b^\sharp=\b$ in~$3I$. Suppose that~$\cE(3I;\a_s^\sharp,\sigma)\leq\eps$, $\|\rho_r/\rho_s^\sharp\|_{\L^2(3I)}\leq\eps^{-K}$ and
\begin{equation}
\label{e.MX.size}
\|s\ee_s^\sharp\|_{\underline C^{\nf9{10}}(3I)}+s|\ee_r(x)|+\frac{r^2}s\,\|\ee_r-\ee_r(x)\|_{\underline C^{\nf9{10}}(3I)}\leq\eps\,.
\end{equation}
Then
\begin{equation*}
\cE_0(I;\a_r,\sigma)+\bigl|\widetilde{\mathsf F}(I;\a_s^\sharp,\sigma)\bigr|\leq C\eps
\qquad\mbox{and}\qquad
\bigl|\widetilde{\mathsf F}(I;\a_r,\sigma)-\widetilde{\mathsf F}(I;\a_s^\sharp,\sigma)\bigr|\leq C\eps^2\,.
\end{equation*}
\end{lemma}

The last term in~\eqref{e.MX.size} measures the gauge at the length~$r$ in units of~$s$, since~$\rho_r-1$ and~$k_r$ are the divergence and the curl of~$r^2(\ee_r-\ee_r(x))$.

The first step of the proof shows that the quotient of the two densities is close to one. An interior estimate improves the bound~$\eps^{-K}$ by a factor~$\eps$ in a slightly smaller square, and we use it~$K+1$ times. The second step bounds the defect. In the third step the difference of the flux defects is, up to~$C\eps^2$, the average of~$(\a_r-\a_s^\sharp)\nabla\psi$, where~$\psi$ is~$\a_r$-harmonic with affine boundary values. In a weak norm~$\nabla\psi$ is constant up to~$C\eps$, and therefore only the averages of the density and of the stream function remain at first order.

In this subsection and the next we use the following bounds for products of two functions in a square, with constants which depend on its side:
\begin{equation}
\label{e.MX.norms}
\|f_1f_2\|_{H^{\nf1{10}}}\leq C\min\bigl\{\|f_1\|_{C^{\nf9{10}}}\|f_2\|_{H^{\nf1{10}}},\,\|f_1\|_{H^{\nf9{10}}}\|f_2\|_{H^{\nf9{10}}}\bigr\}\,.
\end{equation}
The first follows from the definition of the norm, the second from the H\"older and Sobolev inequalities.

\begin{proof}[Proof of Lemma~\ref{l.MX.transfer}]
We use units of~$s$, so that~$I$ has side one, and assume that its center is the origin. We write~$\rho$, $k$, $\a$ and~$\ee=s\ee_r$ for the gauge of~$\b$ at the length~$r$, and~$\rho^\sharp$, $k^\sharp$, $\a^\sharp$ and~$\ee^\sharp=s\ee_s^\sharp$ for the gauge of~$\b^\sharp$ at the length~$s$. By~\eqref{e.gauge.def} and~\eqref{e.divergence}, in these units,
\begin{equation*}
\rho=1+\Bigl(\frac rs\Bigr)^{\!2}\,\nabla\cdot\ee\,,\qquad
k=\Bigl(\frac rs\Bigr)^{\!2}\curl\ee\,,\qquad
\rho^\sharp=1+\nabla\cdot\ee^\sharp\,,\qquad
k^\sharp=\curl\ee^\sharp\,.
\end{equation*}
The first two identities do not change if we subtract a constant from~$\ee$. The field
\begin{equation*}
\mathbf d=\Bigl(\frac rs\Bigr)^{\!2}\bigl(\ee-\ee(0)\bigr)-\ee^\sharp
\end{equation*}
therefore satisfies~$\rho-\rho^\sharp=\nabla\cdot\mathbf d$ and~$k-k^\sharp=\curl\mathbf d$. By~\eqref{e.MX.size} the fields~$\ee$, $\ee^\sharp$ and~$\mathbf d$ are at most~$C\eps$ in~$C^{\nf9{10}}(3I)$.

Let~$\chi=\rho/\rho^\sharp$ and~$\kappa=k-\chi k^\sharp$. The argument for~\eqref{e.twogauges} is local, so that in~$3I$
\begin{equation}
\label{e.MX.two}
\a=\chi\a^\sharp-\kappa J
\qquad\mbox{and}\qquad
\ee=(\a^\sharp)^t\nabla\chi+\chi\ee^\sharp+J\nabla\kappa\,.
\end{equation}
We take the divergence of the second equation and find
\begin{equation}
\label{e.MX.f}
-\nabla\cdot\bigl((\a^\sharp)^t\nabla\chi\bigr)=\nabla\cdot\bigl((\chi-1)\ee^\sharp\bigr)+\nabla\cdot(\ee^\sharp-\ee)\,.
\end{equation}
Since~$\rho^\sharp(\chi-1)=\rho-\rho^\sharp$ and~$\kappa=k-k^\sharp-(\chi-1)k^\sharp$, we also have
\begin{equation}
\label{e.MX.fk}
\chi-1=\nabla\cdot\mathbf d-(\chi-1)\nabla\cdot\ee^\sharp
\qquad\mbox{and}\qquad
\kappa=\curl\mathbf d-(\chi-1)\curl\ee^\sharp\,.
\end{equation}

\smallskip

\emph{Step 1.} We show that
\begin{equation}
\label{e.MX.ratio}
\sup_{\nf32\,I}|\chi-1|+\|\chi-1\|_{H^{\nf9{10}}(I)}+\|\kappa\|_{H^{\nf9{10}}(I)}\leq C\eps\,.
\end{equation}
Let~$0<\ell\leq1$ and let~$\cu$ be a square with side~$\ell$ and center~$y$ such that~$3\cu\subseteq3I$. We claim that, if~$\eps$ is small depending on~$\ell$,
\begin{equation}
\label{e.MX.onestep}
|\chi(y)-1|\leq C(\ell)\,\eps\bigl(1+\|\chi-1\|_{L^2(3\cu)}\bigr)\,.
\end{equation}
By Lemma~\ref{l.TK.squares}~(iii), $\cE(3\cu;\a^\sharp,\sigma)\leq C(\ell)\eps$. In units of~$\ell$, the equation~\eqref{e.MX.f} for~$\chi-1$ is of the form~\eqref{e.TK.equation} with~$\mathbf m=(\a^\sharp)^t$, $c_1=1$ and~$c_2=c_3=0$. Proposition~\ref{p.TK.harmonic} gives a harmonic function~$H$ in~$2\cu$ whose distance from~$\chi-1$ is at most the right side of~\eqref{e.MX.onestep}.

It remains to bound~$H(y)$, and here we use that~$\chi-1$ is small in a negative norm, by the first identity in~\eqref{e.MX.fk}. Let~$\vartheta\in C_c^\infty(\cu)$ be nonnegative and radial about~$y$, with integral one. By the mean value property and~\eqref{e.MX.fk},
\begin{align*}
H(y)&=\int\vartheta(\chi-1)+\int\vartheta\bigl(H-(\chi-1)\bigr)\,,
\\
\int\vartheta(\chi-1)&=-\int\mathbf d\cdot\nabla\vartheta+\int\ee^\sharp\cdot\nabla\bigl(\vartheta(\chi-1)\bigr)\,.
\end{align*}
In the second formula the integral with~$\mathbf d$ is at most~$C(\ell)\eps$. By Lemma~\ref{l.TK.norms} the integral with~$\ee^\sharp$ is at most~$C(\ell)\eps$ times the norm of~$\chi-1$ in~$H^{\nf9{10}}(2\cu)$, and by Proposition~\ref{p.TK.interior} this norm is at most~$C(\ell)({\|\chi-1\|}_{L^2(3\cu)}+\eps)$. This proves~\eqref{e.MX.onestep}.

We apply~\eqref{e.MX.onestep} with~$\ell=\nf1{(3K+3)}$, so that~$3\cu$ has the side~$\nf1{(K+1)}$. For~$2<\tau\leq3$ it gives
\begin{equation*}
\|\chi-1\|_{L^2((\tau-\nf1{(K+1)})I)}\leq C(K)\,\eps\bigl(1+\|\chi-1\|_{L^2(\tau I)}\bigr)\,.
\end{equation*}
By assumption~${\|\chi-1\|}_{L^2(3I)}\leq C\eps^{-K}$. After~$K+1$ steps we arrive at the square~$2I$. There the norm of~$\chi-1$ is at most~$C(K)\eps$, and this is at most one if~$\eps_0(K)$ is small. We use~\eqref{e.MX.onestep} once more, now with~$\ell=\nf16$. This gives~$|\chi-1|\leq C\eps$ in~$\nf32\,I$, and here~$C$ does not depend on~$K$. Proposition~\ref{p.TK.interior}, applied with~$\nf12\,I$ in place of~$\cu$, shows that
\begin{equation*}
\|\chi-1\|_{H^{\nf9{10}}(I)}+\|\nabla\chi\|_{H^{-\nf1{10}}(I)}+\|((\a^\sharp)^t-\sigma)\nabla\chi\|_{H^{-\nf1{10}}(I)}\leq C\eps\,.
\end{equation*}
By~\eqref{e.MX.two}, $J\nabla\kappa=\ee-\chi\ee^\sharp-((\a^\sharp)^t-\sigma)\nabla\chi-\sigma\nabla\chi$, so the norm of~$\nabla\kappa$ in~$H^{-\nf1{10}}(I)$ is at most~$C\eps$. For a fixed function~$\vartheta\in C_c^\infty(I)$ with integral one, the second identity in~\eqref{e.MX.fk}, treated like the first one, gives~$|\int\vartheta\kappa|\leq C\eps$. With Lemma~\ref{l.TK.norms} we obtain the bound for~$\kappa$.

\smallskip

\emph{Step 2.} We show that~$\cE_0(I;\a,\sigma)\leq C\eps$. Let~$Z(v)$ be~$Z_I(v)$ with the weight~$\rho$. By Step~1 the weight~$\rho^\sharp=\rho/\chi$ gives the same number up to a factor two, so that we can use~$Z$ also for~$\a^\sharp$.

Let~$v$ be~$\a$-harmonic in~$I$. We test its equation with~$\phi/\chi$, $\phi\in C_c^\infty(I)$, which is allowed because the densities and the stream functions belong locally to~$W^{1,4}$ and the densities are positive. By~\eqref{e.MX.two} and~$\nabla\cdot(J\nabla v)=0$, this gives
\begin{equation*}
\nabla\cdot(\a^\sharp\nabla v)=(\ee^\sharp-\chi^{-1}\ee)\cdot\nabla v\,.
\end{equation*}
By~\eqref{e.MX.ratio} and~\eqref{e.MX.norms}, the multiplication by~$\ee^\sharp-\chi^{-1}\ee$ maps~$H^{\nf9{10}}_0(I)$ into~$H^{\nf1{10}}(I)$ with norm at most~$C\eps$. So the right side is at most~$C\eps\|\nabla v\|_{H^{-\nf1{10}}(I)}$ in~$H^{-\nf9{10}}(I)$. We insert this into Proposition~\ref{p.TK.dual}, where~$\cE(I;\a^\sharp,\sigma)\leq C\eps$. The term with~$\nabla v$ on the right is absorbed, and we find~$\|\nabla v\|_{H^{-\nf1{10}}(I)}\leq CZ(v)$ and
\begin{equation}
\label{e.MX.v}
\|\nabla\cdot(\a^\sharp\nabla v)\|_{H^{-\nf9{10}}(I)}+\|(\a^\sharp-\sigma)\nabla v\|_{H^{-\nf1{10}}(I)}\leq C\eps Z(v)\,.
\end{equation}
Since~$\a-\sigma=(\a^\sharp-\sigma)+(\chi-1)\a^\sharp-\kappa J$, it follows with~\eqref{e.MX.ratio} that
\begin{equation}
\label{e.MX.vflux}
\Bigl|\fint_I(\a-\sigma)\nabla v\Bigr|\leq C\eps Z(v)\,.
\end{equation}
By Lemma~\ref{l.TK.squares}~(i) this is one half of the claim.

For an~$\a^t$-harmonic function~$v^*$ this argument fails. The two gradients in~\eqref{e.MX.two} do not combine into~$\ee$, and the remaining term with~$\nabla\chi\cdot\nabla v^*$ is bounded only in~$L^1(I)$. Instead we express the average flux of~$v^*$ by~$\a$-harmonic functions, and compare them with~$\a^\sharp$-harmonic ones.

Let~$v$ be~$\a$-harmonic and~$v^\sharp$ be~$\a^\sharp$-harmonic, both with the boundary values of~$v^*$. For~$|p|=1$ let~$\psi$ be~$\a$-harmonic and~$\psi^\sharp$ be~$\a^\sharp$-harmonic, both with the boundary values~$p\cdot x$. We integrate by parts with~$\psi-p\cdot x$ and~$v^*-v$, which vanish on~$\partial I$, and find
\begin{equation}
\label{e.MX.adjoint}
p\cdot\fint_I\a^t\nabla v^*+p\cdot\fint_I\a\nabla v=\fint_I\a\nabla\psi\cdot\nabla v+\fint_I\nabla\psi\cdot\a\nabla v=2\fint_I\rho\nabla\psi\cdot\nabla v\,.
\end{equation}
The same identity holds for~$\a^\sharp$. If~$v^{\sharp*}$ is~$(\a^\sharp)^t$-harmonic with the boundary values of~$v^*$, then
\begin{equation}
\label{e.MX.adjoint.sharp}
p\cdot\fint_I(\a^\sharp)^t\nabla v^{\sharp*}+p\cdot\fint_I\a^\sharp\nabla v^\sharp=2\fint_I\rho^\sharp\nabla\psi^\sharp\cdot\nabla v^\sharp\,.
\end{equation}

We show that the right sides of the two identities are almost equal. By~\eqref{e.MX.vflux}, $Z(\psi)^2=p\cdot\fint_I\a\nabla\psi\leq2+C\eps Z(\psi)$, so~$Z(\psi)\leq C$. By~\eqref{e.MX.v} and Proposition~\ref{p.TK.dual} for functions in~$H^1_0(I)$,
\begin{equation}
\label{e.MX.psi}
Z(v-v^\sharp)\leq C\eps Z(v)
\qquad\mbox{and}\qquad
Z(\psi-\psi^\sharp)\leq C\eps\,.
\end{equation}
Since also~$|\rho-\rho^\sharp|\leq C\eps\rho^\sharp$, the right sides of~\eqref{e.MX.adjoint} and~\eqref{e.MX.adjoint.sharp} differ by at most~$C\eps Z(v)$.

The left side of~\eqref{e.MX.adjoint.sharp} is~$2\sigma p\cdot\fint_I\nabla v$, up to~$C\eps Z(v)$. Indeed, the functions~$v^{\sharp*}$, $v^\sharp$ and~$v$ have the same boundary values, and therefore the same average gradient. By~\eqref{e.MX.same} for~$\a^\sharp$ and~\eqref{e.MX.psi}, the numbers~$Z(v^{\sharp*})$ and~$Z(v^\sharp)$ are at most~$CZ(v)$. We apply~\eqref{e.fluxgradient} to both, with~$\cE_0(I;\a^\sharp,\sigma)\leq C\eps$.

Hence the left side of~\eqref{e.MX.adjoint} is also~$2\sigma p\cdot\fint_I\nabla v$, up to~$C\eps Z(v)$. Its second term is~$\sigma p\cdot\fint_I\nabla v$ up to the same error, by~\eqref{e.MX.vflux}. Since~$v$ and~$v^*$ have the same average gradient, the average of~$(\a^t-\sigma)\nabla v^*$ is at most~$C\eps Z(v)$. By~\eqref{e.MX.same} this is~$C\eps Z(v^*)$, and Lemma~\ref{l.TK.squares}~(i) gives the other half of the claim.

\smallskip

\emph{Step 3.} We compute the flux defects up to errors of order~$\eps^2$. By Lemma~\ref{l.MX.properties}~(ii) and Step~2,
\begin{equation*}
\bigl(\mathsf F(I;\a,\sigma)-\mathsf F(I;\a^\sharp,\sigma)\bigr)p=\fint_I(\a-\a^\sharp)\nabla\psi+\fint_I(\a^\sharp-\sigma)\nabla(\psi-\psi^\sharp)+O(\eps^2)\,.
\end{equation*}
The last integral is of order~$\eps^2$. Indeed, $\psi-\psi^\sharp$ has small energy by~\eqref{e.MX.psi}, and since~$\psi^\sharp$ is~$\a^\sharp$-harmonic, \eqref{e.MX.v} bounds~$\nabla\cdot(\a^\sharp\nabla(\psi-\psi^\sharp))$. Proposition~\ref{p.TK.dual} multiplies both by~$C\cE(I;\a^\sharp,\sigma)\leq C\eps$.

In the first integral~$\a-\a^\sharp=(\chi-1)\a^\sharp-\kappa J$, and we show that~$\nabla\psi$ and~$\a^\sharp\nabla\psi$ are close to constants. We have
\begin{equation*}
-\sigma\Delta(\psi-p\cdot x)=\nabla\cdot\bigl((\a^\sharp-\sigma)\nabla\psi\bigr)-\nabla\cdot(\a^\sharp\nabla\psi)\,.
\end{equation*}
By~\eqref{e.MX.v} and Lemma~\ref{l.TK.norms}~(iii), the right side is the divergence of a field which is at most~$C\eps$ in~$H^{-\nf1{10}}(I)$. Part~(ii) of the same lemma and~\eqref{e.MX.v} show that~$\nabla\psi-p$ and~$\a^\sharp\nabla\psi-\sigma p$ are at most~$C\eps$ in~$H^{-\nf1{10}}(I)$. By~\eqref{e.MX.ratio},
\begin{equation*}
\fint_I(\a-\a^\sharp)\nabla\psi=\sigma\fint_I(\chi-1)\,p-\fint_I\kappa\,Jp+O(\eps^2)\,.
\end{equation*}

Finally, we replace~$\chi-1$ by~$\rho-\rho^\sharp$ and~$\kappa$ by~$k-k^\sharp$. By~\eqref{e.MX.fk} the differences are~$(\chi-1)\nabla\cdot\ee^\sharp$ and~$(\chi-1)\curl\ee^\sharp$. An integration by parts gives
\begin{equation*}
\Bigl|\int_I(\chi-1)\nabla\cdot\ee^\sharp\Bigr|\leq\int_{\partial I}|\chi-1|\,|\ee^\sharp|+\Bigl|\int_I\ee^\sharp\cdot\nabla\chi\Bigr|\leq C\eps^2\,,
\end{equation*}
and the integral of the other difference is estimated in the same way. By~\eqref{e.MX.corrected} this proves the second claim of the lemma. The bound for~$\widetilde{\mathsf F}(I;\a^\sharp,\sigma)$ follows from Lemma~\ref{l.MX.properties}~(i), since the averages of~$\nabla\cdot\ee^\sharp$ and~$\curl\ee^\sharp$ are integrals of~$\ee^\sharp$ over~$\partial I$.
\end{proof}

\subsection{The mean of the flux defect}
\label{ss.MX.mean}

In a good square the flux defect is at most of the order of the defect. The mean of the corrected flux defect is quadratic, because~$\ahom_r$ is defined by the mean square displacement of the diffusion. Near the boundary of the square, and on the event that it is not good, we use the moments
\begin{equation}
\label{e.MX.moments}
\mathsf m_r=\sup_{x\in\R^2}\E\Bigl[1+\rho_r(x)^8+\rho_r(x)^{-8}+|k_r(x)|^8+|r\ee_r(x)|^8\Bigr]\,.
\end{equation}
In the proof of the proposition we bound them by a power of~$g_r^{-1}$, by Proposition~\ref{p.moments}.

\begin{lemma}[The mean is of second order]
\label{l.MX.mean}
There is~$\eps_0>0$ such that the following holds for~$0<\eps\leq\eps_0$ and~$r\geq1$ with~$\nf12\leq\ahom_r\leq2$. Let~$I$ be a square of side~$r$ and let~$\mathcal G$ be an event on which~$\cE(I;\a_r,\ahom_r)+\|r\ee_r\|_{\underline C^{\nf9{10}}(I)}\leq\eps$. Then
\begin{equation*}
\Bigl|\E\bigl[\indc_{\mathcal G}\,\widetilde{\mathsf F}(I;\a_r,\ahom_r)\bigr]\Bigr|\leq C\eps^2+C\Bigl(\frac1r+\P\bigl[\mathcal G^c\bigr]^{\nf14}\Bigr)\mathsf m_r\,.
\end{equation*}
\end{lemma}

The proof uses the function~$\Phi(x)=\bfE^x[p\cdot X_{T_r}]$, which is almost~$\a_r$-harmonic. We compare it in~$I$ with the first function of the pair of~$I$ and~$p$, which gives the flux defect by Lemma~\ref{l.MX.properties}~(i). By~\eqref{e.MX.energy}, their distance in energy is determined, up to small terms, by the energy of~$\Phi$ and the averages of its gradient and its flux. The means of these can be computed exactly, and the terms of order one cancel. What remains contains the mean of~$-\nf12\,\xi^2$, where~$\xi=\Phi-p\cdot x$. This negative term is the crux, because it also bounds~$\xi$, for which we have no other small bound.

\begin{proof}
We use units of~$r$. We write~$\rho$, $k$ and~$\a$ for the gauge at the length~$r$, and~$\ee=r\ee_r$ and~$\sigma=\ahom_r$. The operator and the process in these units are again denoted by~$\cL$ and~$X$, and~$T_1$ is exponential with mean one. The law of the drift is invariant under translations in~$r^{-1}\Z^2$. For a random field~$f$ which is stationary under these translations let~$\langle f\rangle$ be the expectation of its average over a period cell~$[0,r^{-1})^2$.

For~$|p|=1$ let
\begin{equation*}
\xi(x)=\bfE^x\bigl[p\cdot(X_{T_1}-x)\bigr]
\qquad\mbox{and}\qquad
\Phi(x)=p\cdot x+\xi(x)\,.
\end{equation*}
Then~$(1+\cL)\Phi=p\cdot x$, that is, $\cL\Phi=-\xi$.

\smallskip

\emph{Step 1.} We prove the three identities
\begin{align}
\label{e.MX.Phi}
\nabla\cdot(\a\nabla\Phi)&=\xi+\ee\cdot p+\nabla\cdot(\xi\ee)\,,\\
\label{e.MX.meanenergy}
\langle\rho|\nabla\Phi|^2\rangle&=\sigma-\tfrac12\langle(1+\rho)\xi^2\rangle\,,\\
\label{e.MX.meanflux}
\langle\a\nabla\Phi\rangle&=\sigma p+\langle\xi\ee\rangle\,.
\end{align}
By~\eqref{e.gauge}, $\nabla\cdot(\a\nabla\Phi)=\rho\xi+\ee\cdot p+\ee\cdot\nabla\xi$. With~$\rho=1+\nabla\cdot\ee$, which is~\eqref{e.divergence}, this is the first identity.

For the second we fix~$x$ and let~$\Phi_x(y)=\Phi(y)-p\cdot x=p\cdot(y-x)+\xi(y)$. Since~$\cL\Phi_x=-\xi$,
\begin{equation*}
(1+\cL)\Phi_x^2=\Phi_x^2-2\Phi_x\xi-2|\nabla\Phi|^2=(\Phi_x-\xi)^2-\xi^2-2|\nabla\Phi|^2\,.
\end{equation*}
We apply~$(1+\cL)^{-1}$ and evaluate at~$x$, where~$\Phi_x=\xi$. This gives
\begin{equation*}
\bfE^x\bigl[(p\cdot(X_{T_1}-x))^2\bigr]=\xi(x)^2+(1+\cL)^{-1}\bigl(\xi^2+2|\nabla\Phi|^2\bigr)(x)\,.
\end{equation*}
We average over~$x$ and the drift. By~\eqref{e.running} and~(P3) the left side gives~$2\sigma$. On the right we use that
\begin{equation*}
\langle(1+\cL)^{-1}f\rangle=\langle\rho f\rangle\qquad\mbox{for stationary }f\geq0\,.
\end{equation*}
Indeed, let~$G(x,y)$ be the kernel of~$(1+\cL)^{-1}$, so that~$\int G(x,y)\,dx=\rho(y)$. We divide the integral over~$y$ into the translates of the period cell. By stationarity the expectation does not change if we translate~$x$ instead of~$y$. This proves~\eqref{e.MX.meanenergy}.

For the third identity we integrate by parts, using that~$\langle\nabla\cdot F\rangle=0$ for stationary~$F$. By~\eqref{e.MX.Phi},
\begin{equation*}
\langle\rho|\nabla\Phi|^2\rangle
=p\cdot\langle\a\nabla\Phi\rangle-\langle\xi\,\nabla\cdot(\a\nabla\Phi)\rangle
=p\cdot\langle\a\nabla\Phi\rangle-\langle\xi^2\rangle-\langle\xi\ee\cdot p\rangle-\tfrac12\langle\xi^2\,\nabla\cdot\ee\rangle\,.
\end{equation*}
Since~$\nabla\cdot\ee=\rho-1$, a comparison with~\eqref{e.MX.meanenergy} shows that~$p\cdot\langle\a\nabla\Phi-\xi\ee\rangle=\sigma$. The map~$p\mapsto\langle\a\nabla\Phi-\xi\ee\rangle$ is linear, and by~(P3) it commutes with the symmetries of the square. It is therefore a multiple of the identity, which proves~\eqref{e.MX.meanflux}.

\smallskip

\emph{Step 2.} We pass from the means~$\langle f\rangle$ to averages over~$I$ on the event~$\mathcal G$. Let~$\gamma=(r^{-1}+\P[\mathcal G^c]^{\nf14})\,\mathsf m_r$. We show that
\begin{equation}
\label{e.MX.restrict}
\E\Bigl[\indc_{\mathcal G}\fint_If\Bigr]=\langle f\rangle+O(\gamma)
\qquad\mbox{for}\quad f\in\{\a\nabla\Phi,\,\nabla\Phi,\,\xi\ee,\,\rho-1,\,k\}\,.
\end{equation}
The expectation of~$f(x)$ is a periodic function of~$x$, and~$I$ consists of complete period cells, up to a set which is covered by~$Cr$ cells of area~$r^{-2}$. Hence, for every stationary field,
\begin{equation*}
\Bigl|\E\Bigl[\fint_If\Bigr]-\langle f\rangle\Bigr|\leq\frac Cr\,\langle|f|\rangle\,.
\end{equation*}
Let~$\mu=1+\rho+\rho^{-1}+k^2\rho^{-1}+|\ee|^2$. Since~$|\a\nabla\Phi|^2=(\rho+k^2\rho^{-1})\,\rho|\nabla\Phi|^2$, the five fields satisfy
\begin{equation*}
|f|\leq C\mu^{\nf12}\bigl(\rho^{\nf12}|\nabla\Phi|+|\xi|\bigr)+C\mu\,.
\end{equation*}
By~\eqref{e.MX.meanenergy}, $\langle\rho|\nabla\Phi|^2+\xi^2\rangle\leq6$, and~$\langle\mu^2\rangle\leq C\mathsf m_r$, since~$k^4\rho^{-2}\leq k^8+\rho^{-4}$. It follows that~$\langle|f|\rangle\leq C\mathsf m_r$. By H\"older's inequality with the exponents~$4$, $4$ and~$2$,
\begin{equation*}
\E\Bigl[\indc_{\mathcal G^c}\fint_I|f|\Bigr]
\leq C\,\P[\mathcal G^c]^{\nf14}\,\langle\mu^2\rangle^{\nf14}\,\langle\rho|\nabla\Phi|^2+\xi^2\rangle^{\nf12}+C\,\P[\mathcal G^c]^{\nf12}\,\langle\mu^2\rangle^{\nf12}
\leq C\gamma\,.
\end{equation*}
This proves~\eqref{e.MX.restrict}. Similarly, the expectation of~$\fint_I\rho|\nabla\Phi|^2$ is at most~$\langle\rho|\nabla\Phi|^2\rangle+Cr^{-1}$. Finally, $\langle\nabla\Phi\rangle=p$ and~$\langle\rho-1\rangle=\langle k\rangle=0$, because~$\nabla\xi$, $\rho-1$ and~$k$ are derivatives of stationary fields.

\smallskip

\emph{Step 3.} We compare~$\Phi$ with~$u$, where~$(u,w)$ is the pair of~$I$ and~$p$. Let~$\varphi=u+w-p\cdot x$ and~$Z=Z_I$, and let~$D$ be the norm of~$\nabla\cdot(\a\nabla\Phi)$ in~$H^{-\nf9{10}}(I)$. On~$\mathcal G$ we have, by~\eqref{e.MX.Phi}, \eqref{e.MX.norms} and Proposition~\ref{p.TK.dual},
\begin{align*}
D&\leq C\|\xi\|_{L^2(I)}+C\eps\bigl(1+\|\xi\|_{H^{\nf9{10}}(I)}\bigr)\,,\\
\|\xi\|_{H^{\nf9{10}}(I)}&\leq C\bigl(1+\|\xi\|_{L^2(I)}+Z(\Phi)+\eps D\bigr)\,.
\end{align*}
If~$\eps_0$ is small, we conclude that
\begin{equation}
\label{e.MX.D}
D\leq C\|\xi\|_{L^2(I)}+C\eps\bigl(1+Z(\Phi)\bigr)\,.
\end{equation}
Since~$-\sigma\Delta\varphi=\nabla\cdot((\a-\sigma)\nabla u)+\nabla\cdot((\a^t-\sigma)\nabla w)$, Proposition~\ref{p.TK.dual} and Lemma~\ref{l.TK.norms} give~$\|\varphi\|_{H^{\nf9{10}}(I)}\leq C\eps$. By~\eqref{e.MX.energy} with~$v=\Phi$ and Lemma~\ref{l.MX.properties}~(i),
\begin{equation*}
Z(\Phi-u)^2\leq Z(\Phi)^2-p\cdot\fint_I(\a+\sigma)\nabla\Phi+\sigma+C\eps D+\eps^2\,.
\end{equation*}
We multiply by~$\indc_{\mathcal G}$ and take the expectation. By Steps~1 and~2,
\begin{align*}
\E\bigl[\indc_{\mathcal G}Z(\Phi-u)^2\bigr]
&\leq\Bigl(\sigma-\tfrac12\langle(1+\rho)\xi^2\rangle\Bigr)-\bigl(2\sigma+\langle\xi\ee\cdot p\rangle\bigr)+\sigma+C\eps\,\E[\indc_{\mathcal G}D]+C(\eps^2+\gamma)
\\
&\leq-\tfrac12\langle\xi^2\rangle-\langle\xi\ee\cdot p\rangle+C\eps\,\E[\indc_{\mathcal G}D]+C(\eps^2+\gamma)\,.
\end{align*}
Since~$|\ee|\leq\eps$ on~$\mathcal G$, \eqref{e.MX.restrict} gives~$|\langle\xi\ee\rangle|\leq C\eps\langle\xi^2\rangle^{\nf12}+C\gamma$. By~\eqref{e.MX.D}, $\E[\indc_{\mathcal G}D^2]\leq C\langle\xi^2\rangle+C\eps^2$. The negative term absorbs both contributions, and
\begin{equation}
\label{e.MX.Phiu}
\langle\xi^2\rangle+\E\bigl[\indc_{\mathcal G}Z(\Phi-u)^2\bigr]+\E\bigl[\indc_{\mathcal G}D^2\bigr]\leq C(\eps^2+\gamma)\,.
\end{equation}

By Lemma~\ref{l.MX.properties}~(i) and Proposition~\ref{p.TK.dual}, on~$\mathcal G$
\begin{equation*}
\Bigl|\fint_I(\a-\sigma)\nabla\Phi-\mathsf F(I;\a,\sigma)p\Bigr|=\Bigl|\fint_I(\a-\sigma)\nabla(\Phi-u)\Bigr|\leq C\eps\bigl(Z(\Phi-u)+D\bigr)\,.
\end{equation*}
By~\eqref{e.MX.Phiu} the expectation of the right side on~$\mathcal G$ is at most~$C(\eps^2+\gamma)$. By~\eqref{e.MX.restrict} and~\eqref{e.MX.meanflux} the first integral on the left has the expectation~$\langle\xi\ee\rangle+O(\gamma)$ on~$\mathcal G$, and this is also~$O(\eps^2+\gamma)$, by~\eqref{e.MX.Phiu}. Finally, the averages of~$\rho-1$ and~$k$ in~\eqref{e.MX.corrected} contribute~$O(\gamma)$. This proves the lemma.
\end{proof}

\subsection{The tiles}
\label{ss.MX.tiles}

We now assume~$\cS(R)$ with~$R\geq\eta^{-\nf25}$. In squares about which we know nothing else we use Corollary~\ref{c.DM.squares}, with the factor~$h^{-\nf1{96}}$ for a square of relative side~$h$, and for moments of the order~$2n_0$. Here~$n_0>16\cdot96$ is a universal integer. This condition is used in~\eqref{e.MX.preliminary}, where the weight in the definition of the excess has to compensate the moments in small squares.

Let~$B$ be the exponent in this corollary or the one in Proposition~\ref{p.moments} for the order~$8$, whichever is larger. We take~$P$ large depending on~$B$, and then~$\eta$ small depending on~$P$ and~$C_*$. By Proposition~\ref{p.flow}, $\ahom_s\in[\nf34,\nf43]$ for all~$1\leq s\leq2R$.

We fix~$R\leq r\leq2R$ and a square~$\cu$ of side~$r$, and write~$g=g_r$ and~$\eps=g^{.499}$. The exponent is smaller than~$\nf12$, so that~$\eps$ is larger than~$g^{\nf12}$ times any power of the logarithm, while~$\eps^2$ is much smaller than~$g^{\nf12}$. It is close to~$\nf12$, because at the end of the proof we gain only a small power of~$g$.

A \emph{tile} is a square~$I\in\mathcal Q_j(\cu)$, $j\geq0$, whose side~$s=3^{-j}r$ satisfies
\begin{equation*}
g^{\nf P8}r\leq s\leq\max(1,gr)\,.
\end{equation*}

For tiles of side~$s>1$ we use Definition~\ref{d.CU.good} with~$N=3$ and with~$\eps$ in place of~$\delta$. The corrected flux defect of a tile depends on the drift in the whole plane. To obtain matrices which are independent for distant tiles, we shall replace it by
\begin{equation*}
\mathsf F_I^\circ=\E\Bigl[\indc_{\mathcal G(I)}\,\widetilde{\mathsf F}(I;\a_s,\ahom_s)\,\Big|\,\b|_{3I}\Bigr]\,,
\end{equation*}
which is determined by the drift in~$3I$. On~$\mathcal G(I)$ the defect of~$I$ and the residual in~$I$ are at most~$\eps$. The averages of~$\rho_s-1$ and~$k_s$ are integrals of the residual over the boundary, as in~\eqref{e.density.average}, and with Lemma~\ref{l.MX.properties}~(i) we obtain~$|\mathsf F_I^\circ|\leq C\eps$. Tiles of side~$s\leq1$ occur only if~$r\leq g^{-\nf P8}$. In them the drift is a small perturbation, the corrected flux defect is at most~$Cg^{\nf12}$, and we let~$\mathsf F_I^\circ=0$.

The next lemma collects, on one event, what we shall use about the tiles: a crude bound in all squares, the number of tiles which are not locally good, and the estimates for the others.

\begin{lemma}[Tiles]
\label{l.MX.tiles}
With probability at least~$1-g^{P+2}$, the following holds.
\begin{enumerate}
\item[\textup{(i)}] $|\bfA(V;\a_r)|+\|\rho_r\|_{\L^4(V)}\leq h^{-\nf1{96}}g^{-\nf P{n_0}}$ for every square~$V\subseteq3\cu$ with side~$hr$.
\item[\textup{(ii)}] For each~$s>1$, at most~$C$ tiles of side~$s$ are not locally good.
\item[\textup{(iii)}] If~$I$ is a tile of side~$s$, then~$\bigl|\fint_I(\rho_r-1)\bigr|+\bigl|\fint_Ik_r\bigr|\leq C\eps$. If in addition~$s\leq1$ or~$I$ is locally good, then
\begin{equation*}
\cE_0(I;\a_r,\ahom_r)\leq C\eps
\qquad\mbox{and}\qquad
\bigl|\widetilde{\mathsf F}(I;\a_r,\ahom_r)-\mathsf F_I^\circ\bigr|\leq Cg^{\nf12}\,.
\end{equation*}
\end{enumerate}
\end{lemma}

\begin{proof}
The crux is the last estimate. By Lemma~\ref{l.MX.transfer} the corrected flux defect is the same, up to~$Cg^{\nf12}$, for all completions of~$I$. It can therefore be averaged over the drift outside~$3I$.

\smallskip

\emph{Step 1.} We describe the event and estimate its probability. The coupling and the diffusivity hardly change between the length of a tile and the length~$r$. Indeed, if~$\max(1,g^{\nf P8}r)\leq s\leq r$, then~$g_s^{-1}\geq g^{-1}-\nf P8\,\log g^{-1}$. Since~$\eta$ is small, $g\leq g_s\leq2g$ and~$g_s^P\leq2g^P$. By Proposition~\ref{p.flow},
\begin{equation}
\label{e.MX.flow}
|\ahom_s-\ahom_r|\leq Cg_s^{\nf35}\leq g^{\nf12}\,.
\end{equation}

For~(i) we use Corollary~\ref{c.DM.squares} in~$3\cu$ for moments of the order~$2n_0$. A square of side~$hr$ has the relative side~$\nf h3$ in~$3\cu$, so that~(i) holds if the random variable~$Y$ of the corollary is at most~$3^{-\nf1{96}}g^{-\nf P{n_0}}$. By Markov's inequality this fails with probability at most~$Cg^{2P-B}$.

For the residual we apply Proposition~\ref{p.residual} in the nine squares of~$\mathcal Q_1(3\cu)$, with~$Tg^{\nf12}=\eps$. Then~$T$ is a negative power of~$g$. In a tile of side~$s$ the norm of~$C^{.99}$ would lose a factor~$(\nf rs)^{\nf1{100}}$, which can be as large as~$g^{-\nf P{(8\cdot100)}}$. We therefore also apply Proposition~\ref{p.CU.small} in the nine squares. With probability at least~$1-g^{2P}$ we have~$|r\ee_r|\leq\eps$ in~$3\cu$ and, for every tile~$I$ of side~$s$ and all~$y,z\in3I$,
\begin{equation}
\label{e.MX.tileincrement}
\frac{r^2}s|\ee_r(y)-\ee_r(z)|\leq C\eps\,\frac rs\Bigl(\frac{|y-z|}r\Bigr)^{\!\nf{49}{50}}\Bigl(\frac{5s}r\Bigr)^{\!\nf1{50}}\leq C\eps\Bigl(\frac{|y-z|}s\Bigr)^{\!\nf{49}{50}}\,.
\end{equation}
Indeed, $|y-z|\leq5s$ and~$g^{\nf P8}r\leq s$. If~$y$ and~$z$ belong to different squares of~$\mathcal Q_1(3\cu)$, we divide the segment between them at the boundaries. Hence the gauge at the length~$r$ satisfies~\eqref{e.MX.size} in every tile, with~$C\eps$ on the right side.

The averages of~$\rho_r-1$ and~$k_r$ over~$I$ are integrals of components of~$r^2(\ee_r-\ee_r(x))$ over~$\partial I$, divided by~$s^2$, where~$x$ is the center of~$I$. By~\eqref{e.MX.tileincrement} they are at most~$C\eps$, as claimed in~(iii).

For~(ii) let~$s>1$. There are~$(\nf rs)^2\leq g^{-\nf P4}$ tiles of side~$s$. The condition on the threshold in Lemma~\ref{l.CU.good} holds, since~$\eta$ is small. By part~(ii) of that lemma with~$m=1$, more than~$C$ of the tiles are not locally good with probability at most
\begin{equation*}
\bigl(g^{-\nf P4}g_s^{\nf{9P}{10}}\bigr)^2\leq4g^{\nf{13P}{10}}\,.
\end{equation*}
There are at most~$CP\log g^{-1}$ values of~$s$. The three parts of this step together exclude an event of probability at most
\begin{equation*}
Cg^{2P-B}+g^{2P}+CP\log(g^{-1})\,g^{\nf{13P}{10}}\leq g^{P+2}\,.
\end{equation*}

\smallskip

\emph{Step 2.} We prove~(iii) for a locally good tile~$I$ of side~$s>1$. Let~$\b^\sharp$ be a completion of~$I$, with the gauge~$\a_s^\sharp$ at the length~$s$. We check the assumptions of Lemma~\ref{l.MX.transfer} for~$\sigma=\ahom_r$, with~$C\eps$ in place of~$\eps$. By the definition of a completion and Lemma~\ref{l.TK.squares}~(iii),
\begin{equation*}
\|s\ee_s^\sharp\|_{\underline C^{\nf9{10}}(3I)}+\cE(3I;\a_s^\sharp,\ahom_s)\leq C\eps\,,
\end{equation*}
and by Lemma~\ref{l.MX.properties}~(iii) and~\eqref{e.MX.flow} we may replace~$\ahom_s$ by~$\ahom_r$. The gauge at the length~$r$ was considered in Step~1. By~(i) and Definition~\ref{d.CU.good}, the quotient of the densities satisfies
\begin{equation*}
\Bigl\|\frac{\rho_r}{\rho_s^\sharp}\Bigr\|_{\L^2(3I)}\leq\|\rho_r\|_{\L^4(3I)}\,\|(\rho_s^\sharp)^{-1}\|_{\L^4(3I)}\leq g^{-P}g_s^{-P}\leq g^{-2P}\,.
\end{equation*}
This is at most~$(C\eps)^{-K}$ for~$K=\lceil5P\rceil$, and~$C\eps\leq\eps_0(K)$, since~$\eta$ is small depending on~$P$. The lemma bounds~$\cE_0(I;\a_r,\ahom_r)$ by~$C\eps$ with a constant which does not depend on~$P$. It also shows that~$\widetilde{\mathsf F}(I;\a_r,\ahom_r)$ is at most~$C\eps$, and that it differs from~$\widetilde{\mathsf F}(I;\a_s^\sharp,\ahom_r)$ by at most~$C\eps^2$. With Lemma~\ref{l.MX.properties}~(iii) and~\eqref{e.MX.flow} we obtain
\begin{equation*}
\bigl|\widetilde{\mathsf F}(I;\a_r,\ahom_r)-\widetilde{\mathsf F}(I;\a_s^\sharp,\ahom_s)\bigr|\leq Cg^{\nf12}\,.
\end{equation*}

The first matrix belongs to~$\b$, and it is the same for every completion~$\b^\sharp$. Under the conditional law of the drift given its restriction to~$3I$, almost every sample in the event~$\mathcal G(I)$ is a completion. We integrate over these samples and find
\begin{equation*}
\Bigl|\P\bigl[\mathcal G(I)\,\big|\,\b|_{3I}\bigr]\,\widetilde{\mathsf F}(I;\a_r,\ahom_r)-\mathsf F_I^\circ\Bigr|\leq Cg^{\nf12}\,.
\end{equation*}
Since~$I$ is locally good, the probability is at least~$1-g_s^2$. This proves the last estimate in~(iii).

\smallskip

\emph{Step 3.} We prove~(iii) for a tile of side~$s\leq1$. Now~$g^{\nf P8}r\leq1$, and therefore~$g_0\leq2g$ and~$\eta\leq Cg^{\nf12}$. By Proposition~\ref{p.flow}, $|\ahom_r-1|\leq Cg_0^{\nf35}\leq g^{\nf12}$. Since~$\ahom_r\in[\nf34,\nf43]$, Lemma~\ref{l.BC.series} at the length~$s$ gives
\begin{equation*}
\|\a_s-\ahom_r\Id\|_{L^\infty(3I)}+\|s\ee_s\|_{\underline C^{\nf9{10}}(3I)}+\cE(3I;\a_s,\ahom_r)\leq Cg^{\nf12}\,.
\end{equation*}
In particular~$\rho_s\geq\nf12$, and by~(i) the quotient~$\rho_r/\rho_s$ is bounded as in Step~2. The assumptions of Lemma~\ref{l.MX.transfer} therefore hold for~$\b^\sharp=\b$ and~$\sigma=\ahom_r$. We obtain~$\cE_0(I;\a_r,\ahom_r)\leq C\eps$, and~$\widetilde{\mathsf F}(I;\a_r,\ahom_r)$ differs by at most~$C\eps^2\leq Cg^{\nf12}$ from~$\widetilde{\mathsf F}(I;\a_s,\ahom_r)$. The latter is at most~$Cg^{\nf12}$, by Lemma~\ref{l.MX.properties}~(i) and the bounds for~$\rho_s-1$ and~$k_s$ in Lemma~\ref{l.BC.series}.
\end{proof}

\subsection{Proof of the proposition}
\label{ss.MX.proof}

By Lemma~\ref{l.MX.tiles} the defects of most tiles are at most~$C\eps$. In Step~1 we extend this bound to all squares which are not too small. In Step~2 we average the corrected flux defects of the tiles. In Step~3 the contraction gains a power of~$g$, which suffices to pass from~$\eps$ to~$g^{\nf12}$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.32]
\fill[black!30] (2,5) rectangle (3,6);
\fill[black!30] (6,2) rectangle (7,3);
\draw[black!55] (0,0) grid (9,9);
\draw[thick] (0,0) rectangle (9,9);
\node[left] at (0,4.5) {$U$};
\begin{scope}[shift={(12,2.25)},scale=1.5]
\fill[black!30] (1,2) rectangle (2,3);
\draw[black!55] (0,0) grid (3,3);
\draw[thick] (0,0) rectangle (3,3);
\end{scope}
\begin{scope}[shift={(19.5,2.25)},scale=1.5]
\fill[black] (2,0) rectangle (3,1);
\draw[black!55] (0,0) grid (3,3);
\draw[thick] (0,0) rectangle (3,3);
\end{scope}
\draw[densely dotted] (3,6)--(12,6.75) (3,5)--(12,2.25);
\draw[densely dotted] (15,6.75)--(19.5,6.75) (15,5.25)--(19.5,2.25);
\end{tikzpicture}
\caption{The tiles in Step~1. The white tiles are locally good or have side at most one. The gray ones, at most~$C$ in each generation, are cut into nine. The last ones (black) cover a very small area.}
\label{f.MX.tiles}
\end{figure}

\begin{proof}[Proof of Proposition~\ref{p.excess}]
We work on the event of Lemma~\ref{l.MX.tiles}. The constants~$C$ depend neither on~$P$ nor on~$C_*$, because this is true for the constants in the lemmas. Let~$Y$ be the norm of the residual in~\eqref{e.MX.goal}. All defects and flux defects in this proof are those of~$\a_r$ relative to~$\ahom_r$, and we write~$\cE_0(U)$, $\cE(U)$, $\mathsf F(U)$ and~$\widetilde{\mathsf F}(U)$. The letter~$h$ denotes the relative side~$3^{-j}$ of a square~$U\in\mathcal Q_j(\cu)$.

\smallskip

\emph{Step 1.} We show that
\begin{equation}
\label{e.MX.preliminary}
\cE_0(U)\leq C\eps\quad\mbox{if }h\geq g^{\nf P{16}}
\qquad\mbox{and}\qquad
h^{\nf1{96}}\cE_0(U)\leq g\quad\mbox{if }h<g^{\nf P{16}}\,.
\end{equation}
By Definition~\ref{d.excess}, $\cE_0(U)^2\leq C|\bfA(U;\a_r)|$. If~$h<g^{\nf P{16}}$, then Lemma~\ref{l.MX.tiles}~(i) gives
\begin{equation*}
h^{\nf2{96}}\cE_0(U)^2\leq Ch^{\nf1{96}}g^{-\nf P{n_0}}\leq Cg^{\nf P{(16\cdot96)}-\nf P{n_0}}\leq g^2\,,
\end{equation*}
since~$n_0>16\cdot96$ and~$P$ is large, depending on the difference of the two numbers. Let~$h\geq g^{\nf P{16}}$. We cut~$U$ into the largest tiles which it contains. A tile of side~$s>1$ which is not locally good is cut into nine, as long as the parts are tiles, see Figure~\ref{f.MX.tiles}. By Lemma~\ref{l.MX.tiles}~(iii) the tiles which we keep have defects of at most~$C\eps$. By part~(ii) at most~$C$ others remain, of relative side between~$g^{\nf P8}$ and~$3g^{\nf P8}$, and for them we use part~(i). By Lemma~\ref{l.TK.squares}~(ii),
\begin{equation*}
\cE_0(U)^2\leq C\eps^2+C\Bigl(\frac{g^{\nf P8}}h\Bigr)^{\!2}g^{-\nf P{(8\cdot96)}-\nf P{n_0}}\leq C\eps^2+Cg^{\nf P8-\nf P{(8\cdot96)}-\nf P{n_0}}\,.
\end{equation*}
Since~$n_0>16\cdot96$, the last exponent is larger than~$\nf P{16}$, and so the last term is at most~$C\eps^2$.

\smallskip

\emph{Step 2.} We show that, outside a further event of probability~$g^{P+2}$, for all~$U$ with~$h\geq g^{\nf12}$,
\begin{equation}
\label{e.MX.fluxes}
|\mathsf F(U)|\leq C\bigl(g^{\nf12}+Yh^{-\nf1{100}}\bigr)\,.
\end{equation}
Let~$U$ be partitioned into~$n^2$ tiles~$I$ of side~$s\geq g^{\nf P{16}}r$. By Lemma~\ref{l.MX.properties}~(iv), \eqref{e.MX.preliminary} and~\eqref{e.MX.corrected},
\begin{equation*}
\mathsf F(U)=\frac1{n^2}\sum_{I\subseteq U}\widetilde{\mathsf F}(I)+\ahom_r\fint_U(\rho_r-1)\,\Id-\fint_Uk_r\,J+O(\eps^2)\,.
\end{equation*}
Since~$\rho_r-1$ and~$k_r$ are the divergence and the curl of~$r^2\ee_r$, the two averages over~$U$ are at most
\begin{equation*}
\frac C{hr}\,\osc_U\bigl(r^2\ee_r\bigr)\leq\frac Ch\,Yh^{\nf{99}{100}}=CYh^{-\nf1{100}}\,.
\end{equation*}
It remains to bound the average of the matrices~$\widetilde{\mathsf F}(I)$ by~$Cg^{\nf12}$. If~$r\leq g^{-\nf P{20}}$, we take for~$s$ the largest number~$3^{-i}r$ which is at most one and at most~$hr$. Then~$s\geq g^{\nf P{16}}r$, and by Lemma~\ref{l.MX.tiles}~(iii) every term is at most~$Cg^{\nf12}$.

If~$r>g^{-\nf P{20}}$, we take for~$s$ the largest number~$3^{-i}r$ which is at most~$gr$. Then
\begin{equation*}
s\geq\tfrac13\,g^{1-\nf P{20}}
\qquad\mbox{and}\qquad
n^2\geq\Bigl(\frac hg\Bigr)^{\!2}\geq g^{-1}\,.
\end{equation*}
Any exponent below~$\nf P{16}$ and large compared with~$B$ would do in place of~$\nf P{20}$. For all but~$C$ of the tiles, $\widetilde{\mathsf F}(I)$ is equal to~$\mathsf F_I^\circ$ up to~$Cg^{\nf12}$. For the others both matrices are at most~$C\eps$, and they contribute at most~$Cg\eps$. Indeed, for~$\widetilde{\mathsf F}(I)$ this follows from~\eqref{e.MX.preliminary}, Lemma~\ref{l.MX.properties}~(i) and the first bound in Lemma~\ref{l.MX.tiles}~(iii), and for~$\mathsf F_I^\circ$ it holds by definition. So we may replace~$\widetilde{\mathsf F}(I)$ by~$\mathsf F_I^\circ$.

The expectation of~$\mathsf F_I^\circ$ is estimated in Lemma~\ref{l.MX.mean}, at the length~$s$, with~$2\eps$ in place of~$\eps$ and with~$\mathcal G=\mathcal G(I)$. The probability of~$\mathcal G(I)^c$ is at most~$g_s^{\nf{9P}{10}}$ by Lemma~\ref{l.CU.good}~(i), and the moments~$\mathsf m_s$ in~\eqref{e.MX.moments} are at most~$Cg_s^{-B}$ by Proposition~\ref{p.moments}. Hence
\begin{equation*}
\bigl|\E[\mathsf F_I^\circ]\bigr|\leq C\eps^2+C\bigl(s^{-1}+g_s^{\nf{9P}{40}}\bigr)g_s^{-B}\leq Cg^{\nf12}\,.
\end{equation*}
Here it matters that the first term is quadratic, since~$\eps$ itself is larger than~$g^{\nf12}$.

The matrix~$\mathsf F_I^\circ$ depends only on the drift in~$3I$. We sort the tiles into sixteen classes, according to their position modulo four in both directions. For two tiles of one class the squares~$3I$ have distance at least~$s\geq1$, so that the matrices~$\mathsf F_I^\circ$ of one class are independent. They are at most~$C\eps$, and~$n^2g\geq1$. By Hoeffding's inequality~\cite[Theorem~2]{Hoeffding}, applied to each class and each entry,
\begin{equation*}
\P\biggl[\,\Bigl|\frac1{n^2}\sum_{I\subseteq U}\bigl(\mathsf F_I^\circ-\E[\mathsf F_I^\circ]\bigr)\Bigr|>g^{\nf12}\biggr]\leq C\exp\Bigl(-\frac{cn^2g}{\eps^2}\Bigr)\leq C\exp\bigl(-c\,\eps^{-2}\bigr)\,.
\end{equation*}
There are at most~$Cg^{-1}$ squares~$U$ with~$h\geq g^{\nf12}$, and the sum of these probabilities is smaller than~$g^{P+2}$. This proves~\eqref{e.MX.fluxes}.

\smallskip

\emph{Step 3.} We prove~\eqref{e.MX.goal} by showing that~$h^{\nf1{96}}\cE_0(U)\leq C(g^{\nf12}+Y)$ for every~$U$. If~$h<g^{\nf14}$, this follows from~\eqref{e.MX.preliminary}, because the weight~$h^{\nf1{96}}$ is at most~$g^{\nf1{(4\cdot96)}}$, which is smaller than~$\eps^{-1}g^{\nf12}=g^{.001}$.

Let~$h\geq g^{\nf14}$. We apply Lemma~\ref{l.MX.contraction} in~$U$. Let~$i_0$ be the largest multiple of~$m$ with~$3^{-i_0}h\geq g^{\nf12}$, so that~$3^{i_0}\leq g^{-\nf12}$ and~$3^{-i_0}\leq Ch^{-1}g^{\nf12}\leq Cg^{\nf14}$. By~\eqref{e.MX.preliminary} the excess of~$U$ is at most~$C\eps$, since the squares of relative side less than~$g^{\nf P{16}}$ contribute at most~$h^{-\nf1{96}}g\leq\eps$ to it. Hence
\begin{equation*}
3^{\nf{i_0}{96}}\cE(U)\leq Cg^{-\nf1{(2\cdot96)}}\eps\leq\delta\,.
\end{equation*}
The squares~$V\in\mathcal Q_i(U)$ with~$i\leq i_0$ have a relative side~$3^{-i}h\geq g^{\nf12}$. By~\eqref{e.MX.fluxes},
\begin{equation*}
|\mathsf F(V)|\leq C\bigl(g^{\nf12}+Yh^{-\nf1{100}}3^{\nf i{100}}\bigr)\leq3^{\nf i{96}}\,C\bigl(g^{\nf12}+Yh^{-\nf1{100}}\bigr)\,.
\end{equation*}
Here the weight in the definition of the excess absorbs the irregularity of the residual at small scales. For~$V\in\mathcal Q_{i_0}(U)$ we have~$\cE_0(V)\leq C\eps$. The lemma gives
\begin{equation*}
\cE_0(U)\leq C3^{-\nf{i_0}{30}}\eps+C\bigl(g^{\nf12}+Yh^{-\nf1{100}}\bigr)\leq C\bigl(g^{\nf12}+Yh^{-\nf1{100}}\bigr)\,,
\end{equation*}
since~$3^{-\nf{i_0}{30}}\eps\leq Cg^{\nf1{(4\cdot30)}}\eps\leq Cg^{\nf12}$. We multiply by~$h^{\nf1{96}}\leq h^{\nf1{100}}$ and obtain~\eqref{e.MX.goal}.

The events which we have excluded have probability at most~$2g^{P+2}\leq g^{P+1}$. By~\eqref{e.MX.goal} and Proposition~\ref{p.residual}, for every~$T\geq0$,
\begin{equation*}
\P\bigl[\cE_r(\cu)>C(1+T)g^{\nf12}\bigr]\leq\P\bigl[Y>Tg^{\nf12}\bigr]+g^{P+1}\leq Ce^{-cT^2}+2g^{P+1}\,.\qedhere
\end{equation*}
\end{proof}
\section{The sharp rate at all scales}
\label{s.sharp}

This section proves Theorem~\ref{t.C}. We fix~$\eta\in(0,\eta_0]$ and the constant~$P\geq101$ of the proof of Theorem~\ref{t.A}. Then~$\cS(R)$ holds for every~$R\geq1$, and the results of Sections~\ref{s.residual} and~\ref{s.excess} apply at every large length. All limits are for this~$\eta$, and the constants~$C$ and~$c$ may depend on it, on~$P$, and on the domains and functions which are fixed in a statement, but not on the length.

We test the error in the Dirichlet problem at the scale~$r$ with the Laplacian of a smooth function~$\phi$. In the gauge at the shorter length~$r_0\approx g_r^{\nf1{10}}r$, the result is the integral of~$\phi$ times one component of the residual, up to~$o(g_r^{\nf12})$, because the flux defects average out (Lemma~\ref{l.SH.test}). This integral is a sum of local terms. Theorem~\ref{t.B} determines its variance, and for scales which are far apart the integrals are almost independent. The proof of the law of the iterated logarithm then gives the size of the largest ones (Lemma~\ref{l.SH.lil}). In the last subsection we choose~$\phi$.

\subsection{The error tested with a smooth function}
\label{ss.SH.test}

In this and the next subsection~$r$ is a power of two and~$g=g_r$. We use the notation of Subsection~\ref{ss.CU.leading} for this~$r$: the numbers~$N$, $\delta$, $r_0$, $h=\nf{r_0}r$ and~$\sigma=\ahom_{r_0}$, the squares~$\cu_z$ with center~$r_0z$ and side~$r_0$, the residual~$\tilde\ee$ in units of~$r_0$, the local residuals~$\hat\ee_z$, the operator~$\mathcal B$ and the partition of unity~$(\omega_z)$. For large~$r$ we have~$N\leq C\log g^{-1}$, $\delta\leq g^{.499}$ and~$\nf12\,g^{\nf1{10}}\leq h\leq g^{\nf1{10}}$. Let
\begin{equation*}
D_r=\bigl(g\log g^{-1}\bigr)^{\nf12}\,,\qquad p=(1,0)
\end{equation*}
and, for~$\phi\in C_c^\infty(\R^2)$,
\begin{equation}
\label{e.SH.sum}
S_r(\phi)=h\sum_{z\in\Z^2}\phi(hz)\bigl(\xi_z-\E[\xi_z]\bigr)\,,\qquad\xi_z=\int\hat\ee_z\cdot\mathcal B(\omega_zp)\,.
\end{equation}
The number~$\xi_z$ is determined by the drift in the halo~$N\cu_z$, and~$|\xi_z|\leq C\delta$.

We write~$o(g^{\nf12})$ for random variables which, divided by~$g^{\nf12}$, tend to zero almost surely as~$r\to\infty$ along the powers of two. Since~$g^{-1}=g_0^{-1}+\log r$, the sum of~$g^{1+c}$ over the powers of two converges for~$c>0$. By the Borel--Cantelli lemma we may therefore exclude events of probability~$Cg^{1+c}$.

For sums of local terms we use Hoeffding's inequality~\cite{Hoeffding}. Let~$X_z$ be centered random variables, finitely many of which are not zero, such that~$X_z$ is determined by the drift in~$N\cu_z$ and~$|X_z|\leq b_z$. Then
\begin{equation}
\label{e.SH.hoeffding}
\P\biggl[\Bigl|\sum_{z\in\Z^2}X_z\Bigr|>a\biggr]\leq2\exp\Bigl(-\frac{ca^2}{N^2\sum_zb_z^2}\Bigr)\qquad\mbox{for every}\ a>0\,.
\end{equation}
Indeed, if we divide~$\Z^2$ into~$(N+1)^2$ classes modulo~$N+1$, then the halos of one class have mutual distances of at least~$r_0$, so that by~(P2) the variables in it are independent. The classes are combined by H\"older's inequality for the exponential moments. In particular, the sum is~$o(g^{\nf12})$ if~$N^2\sum_zb_z^2\leq Cg^{1+c}$.

\begin{lemma}[The error tested with a smooth function]
\label{l.SH.test}
Let~$V\subset\R^2$ be a bounded open set, let~$\phi\in C_c^\infty(V)$, and let~$M<\infty$. Then
\begin{equation*}
\sigma\int_V(u-x_1)\,\Delta\phi=S_r(\phi)+o(g^{\nf12})\,,
\end{equation*}
uniformly for all solutions~$u\in H^1(V)$ of~$-\Delta u+\eta r\,\b(r\,\cdot)\cdot\nabla u=0$ in~$V$ with~$\|u-x_1\|_{L^2(V)}\leq MD_r$.
\end{lemma}

\begin{proof}
We use units of~$r$ and the gauge at the length~$r_0$. Thus~$\a=\a_{r_0}(r\,\cdot)$, $\rho=\rho_{r_0}(r\,\cdot)$, $k=k_{r_0}(r\,\cdot)$ and~$\ee=r\ee_{r_0}(r\,\cdot)$. The \emph{tiles}~$I_z=r^{-1}\cu_z$ have the side~$h$. Let~$\cu$ be a square with center~$0$ which is formed by tiles, contains a neighborhood of~$\overline V$, and has a side between two constants.

By Lemma~\ref{l.CU.good}~(i) the probability that~$\mathcal G(\cu_z)$ fails, or that~$\cu_z$ is not locally good, for one of the at most~$Ch^{-2}$ tiles in~$\cu$ is at most~$Ch^{-2}g^{\nf{9P}{10}}$. We exclude this event. Then the excess of every tile in~$\cu$ is at most~$\delta$. By Lemma~\ref{l.TK.squares}~(iii) the excess of~$\cu$, and of every square in~$\cu$ whose side is at least a fixed constant, is at most~$C\delta$. For the residual we have~$|\ee|\leq\delta h^{-1}$ in~$\cu$ and
\begin{equation*}
\|\ee\|_{\underline C^{\nf18}(\cu)}\leq C\delta h^{-2}\leq d\,,\qquad d=g^{.29}\,.
\end{equation*}

\smallskip

\emph{Step 1.} We separate the residual from the flux. Let~$w$ be~$\a$-harmonic in~$\cu$ with~$w=x_1$ on~$\partial\cu$. We show that
\begin{equation}
\label{e.SH.split}
\sigma\int_V(u-x_1)\,\Delta\phi=\int\phi\,\ee\cdot p+\int\nabla\phi\cdot(\a-\sigma)\nabla w+O(d^2)\,.
\end{equation}
By~\eqref{e.TK.gauge} the function~$u$ solves~$-\nabla\cdot(\a\nabla u)+\ee\cdot\nabla u=0$ in~$V$. We test this equation with~$\phi$. Since~$x_1$ is harmonic,
\begin{equation*}
\sigma\int_V(u-x_1)\,\Delta\phi=\int\phi\,\ee\cdot\nabla u+\int\nabla\phi\cdot(\a-\sigma)\nabla u\,,
\end{equation*}
and we have to replace~$\nabla u$ by~$p$ in the first integral and by~$\nabla w$ in the second one.

We first compare~$w$ with~$x_1$. With the notation of Subsection~\ref{ss.MX.flux}, we test the equation for~$w$ with~$w-x_1$ and use~\eqref{e.fluxgradient}:
\begin{equation}
\label{e.SH.energy}
Z_\cu(w)^2=p\cdot\fint_\cu\a\nabla w=\sigma+p\cdot\fint_\cu(\a-\sigma)\nabla w\leq\sigma+C\delta Z_\cu(w)\,.
\end{equation}
So~$Z_\cu(w)\leq C$. By Proposition~\ref{p.TK.dual} the norm of~$(\a-\sigma)\nabla w$ in~$H^{-\nf1{10}}(\cu)$ is at most~$C\delta$. Since~$-\sigma\Delta(w-x_1)=\nabla\cdot((\a-\sigma)\nabla w)$, Lemma~\ref{l.TK.norms}~(ii) gives
\begin{equation*}
\|w-x_1\|_{L^2(\cu)}+\|\nabla w-p\|_{H^{-\nf1{10}}(\cu)}\leq C\delta\,.
\end{equation*}

Now we compare~$u$ with~$w$. We cover the support of~$\phi$ by finitely many squares~$B$ with~$9B\subset V$. By Proposition~\ref{p.TK.interior} in~$9B$ the norm of~$\nabla u$ in~$H^{-\nf1{10}}(3B)$ is at most~$C$. As in~\eqref{e.EX.residual}, the multiplication by~$\ee$ gives a factor~$Cd$, so that the right side of
\begin{equation*}
-\nabla\cdot\bigl(\a\nabla(u-w)\bigr)=-\ee\cdot\nabla u
\end{equation*}
is at most~$Cd$ in~$H^{-\nf9{10}}(3B)$. Moreover~$\|u-w\|_{L^2(V)}\leq MD_r+C\delta\leq Cd$. The same proposition in~$3B$ gives
\begin{equation*}
\|\nabla(u-w)\|_{H^{-\nf1{10}}(B)}\leq Cd
\qquad\mbox{and}\qquad
\|(\a-\sigma)\nabla(u-w)\|_{H^{-\nf1{10}}(B)}\leq C\delta d\,.
\end{equation*}
With a partition of unity we obtain~\eqref{e.SH.split}, since~$\delta\leq d$. Here~$d^2=g^{.58}$ is~$o(g^{\nf12})$.

\smallskip

\emph{Step 2.} We show that the second integral on the right side of~\eqref{e.SH.split} is~$o(g^{\nf12})$. The flux defects of the tiles are of order~$\delta$, but they are almost independent, and~$\nabla\phi$ has the mean zero.

For a tile~$I\subset\cu$ let~$(u_I,w_I)$ be the pair of~$I$ and~$p$, as in Subsection~\ref{ss.MX.flux}. We take the average over the tiles of~\eqref{e.MX.energy} with~$v=w$. The term with~$\nabla\varphi$ vanishes, because~$w$ is~$\a$-harmonic. By~\eqref{e.SH.energy}, and since the average of~$\nabla w$ over~$\cu$ is~$p$, the other terms which contain~$w$ add up to~$-\sigma$. Therefore, by Lemma~\ref{l.MX.properties}~(i),
\begin{equation*}
\sum_{I}|I|\,Z_I(w-u_I)^2=\sum_{I}|I|\,Z_I(w_I)^2\leq C\delta^2\,.
\end{equation*}

Let~$q_I$ be the average of~$\nabla\phi$ over~$I$. In units of~$h$ the difference~$\nabla\phi-q_I$ is at most~$Ch$ in~$H^{\nf1{10}}(I)$, so that by Proposition~\ref{p.TK.dual} we may replace~$\nabla\phi$ by~$q_I$ in~$I$, with an error of at most~$C|I|h\delta Z_I(w)$. Then we replace~$w$ by~$u_I$, with an error of at most~$C|I|\delta Z_I(w-u_I)$ by~\eqref{e.fluxgradient}. By Lemma~\ref{l.MX.properties}~(i) and the Cauchy--Schwarz inequality,
\begin{equation*}
\int\nabla\phi\cdot(\a-\sigma)\nabla w=\sum_{I}|I|\,q_I\cdot\mathsf F(I;\a,\sigma)p+O(h\delta+\delta^2)\,.
\end{equation*}

We may replace~$\mathsf F$ by the corrected flux defect~$\widetilde{\mathsf F}$ of~\eqref{e.MX.corrected}. The difference contains the integrals of~$\rho-1=h^2\,\nabla\cdot\ee$ and~$k=h^2\curl\ee$ over the tiles, which are integrals of~$h^2\ee$ over their edges. Each edge in the interior of~$\cu$ belongs to two tiles, whose vectors~$q_I$ differ by at most~$Ch$, and~$q_I=0$ near~$\partial\cu$. The total length of the edges is at most~$Ch^{-1}$, and~$|h^2\ee|\leq h\delta$. So the error is at most~$Ch\delta$.

The corrected flux defects are almost local. Let
\begin{equation*}
\mathsf M_z=\E\Bigl[\indc_{\mathcal G(\cu_z)}\,\widetilde{\mathsf F}(\cu_z;\a_{r_0},\sigma)\,\Big|\,\b|_{N\cu_z}\Bigr]\,.
\end{equation*}
As in Step~2 of the proof of Lemma~\ref{l.MX.tiles}, we apply Lemma~\ref{l.MX.transfer} to~$\b$ and to a completion of~$\cu_z$, here with the length~$r_0$ for both, and average over the completions. The assumptions hold with~$C\delta$ in place of~$\eps$, because~$\mathcal G(\cu_z)$ holds for both drifts. The norm of the quotient of the densities in~$\L^2(3\cu_z)$ is at most~$CNg^{-2P}$, which is smaller than~$(C\delta)^{-K}$ for~$K=\lceil5P\rceil$. Since~$\cu_z$ is locally good, we obtain
\begin{equation*}
\bigl|\widetilde{\mathsf F}(I_z;\a,\sigma)-\mathsf M_z\bigr|\leq C\delta^2
\end{equation*}
for all tiles in~$\cu$. Moreover~$|\mathsf M_z|\leq C\delta$. Since~$r_0$ is an integer, by~(P1) the expectation of~$\mathsf M_z$ does not depend on~$z$, and~$\sum_I|I|q_I=\int\nabla\phi=0$. We may therefore subtract it. The remaining sum is~$o(g^{\nf12})$ by~\eqref{e.SH.hoeffding} with~$b_z=Ch^2\delta$, since
\begin{equation*}
N^2\sum_zb_z^2\leq CN^2h^2\delta^2\leq Cg^{1.19}\,.
\end{equation*}

\smallskip

\emph{Step 3.} We show that the first integral on the right side of~\eqref{e.SH.split} is~$S_r(\phi)+o(g^{\nf12})$. We change to units of~$r_0$ and insert the operator~$\mathcal B$,
\begin{equation*}
\int\phi\,\ee\cdot p=h\int\tilde\ee\cdot\phi(h\,\cdot)\,p=h\int\tilde\ee\cdot\mathcal B\bigl(\phi(h\,\cdot)\,p\bigr)+O(h\delta)\,.
\end{equation*}
Here we have used that~$\mathcal B-1$ contains two derivatives and that~$|\tilde\ee|\leq\delta$ in the relevant squares. By Lemma~\ref{l.CU.local}, applied to the functions~$\omega_z\,\phi(h\,\cdot)\,p$, the last integral, with the factor~$h$, differs from
\begin{equation*}
\int\hat{\mathbf f}\cdot\phi\,p=h\sum_{z\in\Z^2}\int\hat\ee_z\cdot\mathcal B\bigl(\omega_z\,\phi(h\,\cdot)\,p\bigr)
\end{equation*}
by at most~$Ch^{-1}g^{\nf P5}$ in~$L^2(\P)$. Since~$P\geq101$, the difference is~$o(g^{\nf12})$ by Chebyshev's inequality. The expectation of~$\int\hat{\mathbf f}\cdot\phi\,p$ is at most~$C(h\delta+g)$. This follows from Step~1 of the proof of Lemma~\ref{l.CU.gauss}, applied to the terms of a partition of unity. In the centered sum we replace~$\phi(h\,\cdot)$ by~$\phi(hz)$ on the support of~$\omega_z$. This changes each term, with the factor~$h$, by at most~$Ch^2\delta$, and by~\eqref{e.SH.hoeffding} the total change is~$o(g^{\nf12})$, as in Step~2. What remains is~$S_r(\phi)$.
\end{proof}

\subsection{The law of the iterated logarithm}
\label{ss.SH.lil}

\begin{lemma}[Law of the iterated logarithm]
\label{l.SH.lil}
Let~$\phi\in C_c^\infty(\R^2)$. Almost surely, as~$r\to\infty$ along the powers of two,
\begin{equation*}
\limsup_{r\to\infty}\,\frac{|S_r(\phi)|}{D_r}=\sqrt{8\pi}\,\ahom\,\|\phi\|_{L^2(\R^2)}\,.
\end{equation*}
\end{lemma}

\begin{proof}
We may assume that~$\phi\neq0$. We compute the variance and the probability of large values. Then we use that~$S_r(\phi)$ depends essentially on the drift in an annulus of radii comparable to~$r$, if~$\phi$ vanishes near the origin.

\smallskip

\emph{Step 1.} We show that
\begin{equation}
\label{e.SH.variance}
\lim_{r\to\infty}g^{-1}\var\bigl[S_r(\phi)\bigr]=4\pi\ahom^2\int_{\R^2}\phi^2\,.
\end{equation}
By~\eqref{e.CU.sumgamma} and Steps~2 and~3 of the proof of Lemma~\ref{l.CU.variance}, the sum of~$\cov[\xi_0,\xi_z]$ over~$z\in\Z^2$ differs from~$\eta^2Q_{r_0}$ by at most~$Cg^2$. By Theorem~\ref{t.B}, and since~$g_{r_0}/g\to1$,
\begin{equation*}
\eta^2Q_{r_0}=4\pi\,\ahom_{r_0}^2\,\hat g_{r_0}=\bigl(4\pi\ahom^2+o(1)\bigr)g\,.
\end{equation*}
The covariance of~$\xi_y$ and~$\xi_{y+z}$ does not depend on~$y$, is at most~$C\delta^2$, and vanishes if~$|z|_\infty>N$. So we may replace~$\phi(h(y+z))$ by~$\phi(hy)$ in the variance, and
\begin{equation*}
\var\bigl[S_r(\phi)\bigr]=\Bigl(h^2\sum_{y\in\Z^2}\phi(hy)^2\Bigr)\sum_{z\in\Z^2}\cov[\xi_0,\xi_z]+O\bigl(hN^3\delta^2\bigr)\,.
\end{equation*}
The error is~$o(g)$, and the first factor converges to the integral of~$\phi^2$.

\smallskip

\emph{Step 2.} We estimate the probability of large values. As in Lemma~\ref{l.CU.variance} let~$n=\lceil g^{-\nf1{100}}\rceil$. We divide~$\Z^2$ into squares of~$n^2$ points, and omit in~\eqref{e.SH.sum} the points whose distance from the boundary of their square is at most~$N$. These are at most~$Ch^{-2}\nf Nn$ terms of size at most~$Ch\delta$ in the support of~$\phi(h\,\cdot)$. By~\eqref{e.SH.hoeffding} the omitted part is~$o(g^{\nf12})$, and its variance is~$o(g)$, since
\begin{equation*}
N^2\cdot h^{-2}\,\frac Nn\cdot h^2\delta^2\leq N^3g^{\nf1{100}}\delta^2\leq g^{1.005}\,.
\end{equation*}
Let~$S_r'$ be the rest, and let~$Y_r$ be the quotient of~$S_r'$ and the square root of its variance. By~(P2) the parts of~$S_r'$ in different squares are independent. So~$Y_r$ is a sum of independent centered variables, whose variances add up to one, and which are at most
\begin{equation*}
\beta=Chn^2\delta g^{-\nf12}\leq g^{.06}\,.
\end{equation*}

Let~$H(\lambda)=\log\E[e^{\lambda Y_r}]$. Its derivatives are the cumulants of~$Y_r$ under the law with the density~$e^{\lambda Y_r-H(\lambda)}$. Under this law the variables remain independent. If~$|\lambda|\beta\leq1$, then the variance of each of them is at most a constant times the original one, and the third cumulant is at most~$C\beta$ times the variance. So~$|H'''|\leq C\beta$ for these~$\lambda$. For~$0\leq\lambda\leq4(\log g^{-1})^{\nf12}$ it follows that
\begin{equation*}
H(\lambda)=\frac{\lambda^2}2+o(1)\,,\qquad H'(\lambda)=\lambda+o(1)
\qquad\mbox{and}\qquad H''(\lambda)=1+o(1)\,.
\end{equation*}

Let~$\lambda=\alpha(2\log g^{-1})^{\nf12}$ with~$0<\alpha<2$. By Markov's inequality~$\P[Y_r\geq\lambda]\leq\exp(H(\lambda)-\lambda^2)$, and the same argument applies to~$-Y_r$. Hence
\begin{equation}
\label{e.SH.upper}
\P\bigl[|Y_r|\geq\lambda\bigr]\leq Cg^{\alpha^2}\,.
\end{equation}
On the other hand, under the law with the density~$e^{\lambda Y_r-H(\lambda)}$ the event~$|Y_r-\lambda|\leq2$ has probability at least~$\nf12$ for large~$r$, by Chebyshev's inequality. Hence
\begin{equation}
\label{e.SH.lower}
\P\bigl[Y_r\geq\lambda-2\bigr]\geq\frac12\exp\bigl(H(\lambda)-\lambda(\lambda+2)\bigr)\geq cg^{\alpha^2}e^{-2\lambda}\,.
\end{equation}

\smallskip

\emph{Step 3.} We conclude. For~$\alpha>1$ the sum of~\eqref{e.SH.upper} over the powers of two converges, because~$g^{-1}=g_0^{-1}+\log r$. By the Borel--Cantelli lemma the upper limit of~$|Y_r|(2\log g^{-1})^{-\nf12}$ is at most one, and with~\eqref{e.SH.variance} this gives the upper bound of the lemma.

For the lower bound suppose first that~$\phi=0$ near the origin. Then~$S_r'$ is determined by the drift in an annulus~$\{cr<|x|<Cr\}$, if~$r$ is large. If~$m\in\N$ is large, then for the powers of~$2^m$ these annuli have mutual distances of at least one, except for finitely many of them, and the corresponding~$Y_r$ are independent. For~$\alpha<1$ the sum of~\eqref{e.SH.lower} over the powers of~$2^m$ diverges, since~$e^{-2\lambda}$ is larger than every positive power of~$g$. By the second Borel--Cantelli lemma the upper limit is at least~$\alpha$, and we let~$\alpha\to1$.

For general~$\phi$ let~$\phi_i\in C_c^\infty(\R^2\setminus\{0\})$ converge to~$\phi$ in~$L^2(\R^2)$. Since~$S_r$ is linear, the lower bound for~$\phi_i$ and the upper bound for~$\phi-\phi_i$ imply the lower bound for~$\phi$.
\end{proof}

\subsection{Proof of Theorem~\ref{t.C}}
\label{ss.SH.proof}

\begin{proof}
Now~$R$ is any large number and~$D_R=(g_R\log g_R^{-1})^{\nf12}$. Since~$g_R\log R\to1$, we have~$D_R\,(\log R/\log\log R)^{\nf12}\to1$. Let
\begin{equation*}
w_R=\frac{u_R-x_1}{D_R}\in H^1_0(U)\,.
\end{equation*}
By~\eqref{e.goodrate} we have~$\|w_R\|_{H^{\nf34}(U)}\leq C$ for~$R\geq\mathcal X$, if~$R$ is large. We compute the upper limits of the integrals of~$w_R$ against~$\Delta\phi$, then against general functions, and finally the upper limit of the norm.

\smallskip

\emph{Step 1.} Let~$\phi\in C_c^\infty(U)$. We show that almost surely, as~$R\to\infty$ through all real numbers,
\begin{equation}
\label{e.SH.phi}
\limsup_{R\to\infty}\Bigl|\int_Uw_R\,\Delta\phi\Bigr|=\sqrt{8\pi}\,\|\phi\|_{L^2(U)}\,.
\end{equation}
Along the powers of two this is Lemmas~\ref{l.SH.test} and~\ref{l.SH.lil}, because~$\sigma\to\ahom$. It remains to prove the upper bound for all~$R$.

Let~$R=\theta r$ with~$1\leq\theta<2$ and a power~$r$ of two. The function~$u^\theta(y)=\theta u_R(\nf y\theta)$ solves~$-\Delta u^\theta+\eta r\,\b(r\,\cdot)\cdot\nabla u^\theta=0$ in~$\theta U$. With~$\phi^\theta(y)=\phi(\nf y\theta)$ we have
\begin{equation*}
\int_U(u_R-x_1)\,\Delta\phi=\frac1\theta\int_{\theta U}(u^\theta-x_1)\,\Delta\phi^\theta
\qquad\mbox{and}\qquad
\|\phi^\theta\|_{L^2(\R^2)}=\theta\,\|\phi\|_{L^2(U)}\,.
\end{equation*}
Let~$\eps>0$ be small. For~$|\theta-\theta'|\leq\eps$ the support of~$\phi^{\theta'}$ is contained in a fixed open set~$V\subset\theta U$. If we replace~$\phi^\theta$ by~$\phi^{\theta'}$ on the right side, the error is at most~$C\eps D_r$, since the norm of~$u^\theta-x_1$ in~$L^2(\theta U)$ is at most~$CD_r$. We apply the two lemmas to~$\phi^{\theta'}$ and~$V$ for finitely many~$\theta'$, such that every~$\theta$ is within~$\eps$ of one of them. Since~$D_R/D_r\to1$, the upper limit in~\eqref{e.SH.phi} is therefore at most~$\sqrt{8\pi}\,(1+\eps)\|\phi\|_{L^2(U)}+C\eps$, and~$\eps$ is arbitrary.

\smallskip

\emph{Step 2.} Let~$F\in L^2(U)$, and let~$\psi\in H^1_0(U)$ solve~$-\Delta\psi=F$. We show that almost surely
\begin{equation}
\label{e.SH.F}
\limsup_{R\to\infty}\Bigl|\int_Uw_RF\Bigr|=\sqrt{8\pi}\,\|\psi\|_{L^2(U)}\,.
\end{equation}
We extend~$w_R$ and~$\psi$ by zero to the plane. The extension of~$w_R$ is bounded in~$H^{\nf34}(\R^2)$~\cite[Corollary~1.4.4.5]{Grisvard}. We claim that there are~$\phi_i\in C_c^\infty(U)$ which converge to~$\psi$ in~$H^{\nf54}(\R^2)$. Then
\begin{equation*}
\Bigl|\int_Uw_R\,(F+\Delta\phi_i)\Bigr|=\Bigl|\int_{\R^2}\nabla w_R\cdot\nabla(\psi-\phi_i)\Bigr|\leq C\,\|\psi-\phi_i\|_{H^{\nf54}(\R^2)}
\end{equation*}
tends to zero as~$i\to\infty$, uniformly in~$R$, and~\eqref{e.SH.F} follows from~\eqref{e.SH.phi}.

For the claim we repeat the proof of Lemma~\ref{l.EX.laplace} with~$F$ in place of~$\phi$. The last term of the energy identity there is now at most~$\|F\|_{L^2(U)}\|\varphi\|_{L^2(U)}\leq Ch$, where~$h$ is the length of the translation. So the translates of~$\nabla\psi$ by vectors of length~$h$ differ from~$\nabla\psi$ by at most~$Ch^{\nf12}$ in~$L^2(\R^2)$, and~$\psi\in H^{\nf54}(\R^2)$. With a partition of unity we write~$\psi$ as a sum of functions with supports in the disks of that proof. We translate each of them by a small vector of its cone. Since the cone is open, this moves the support to a compact subset of~$U$. Then we mollify the sum. Translations and mollifications are continuous in~$H^{\nf54}(\R^2)$.

\smallskip

\emph{Step 3.} We prove the theorem. If~$F$ is an eigenfunction for~$\lambda_1(U)$ with norm one in~$L^2(U)$, then~$\psi=\lambda_1(U)^{-1}F$, and by~\eqref{e.SH.F} the upper limit of~$\|w_R\|_{L^2(U)}$ is at least~$\sqrt{8\pi}/\lambda_1(U)$.

For the converse we choose a sequence~$R_i\to\infty$ along which the norms converge to their upper limit. Since~$w_R$ is bounded in~$H^{\nf34}(U)$, a subsequence converges in~$L^2(U)$ to some~$w$. We apply~\eqref{e.SH.F} to the functions~$F$ in a countable dense subset of the unit ball of~$L^2(U)$, and obtain
\begin{equation*}
\|w\|_{L^2(U)}=\sup_F\Bigl|\int_UwF\Bigr|\leq\sqrt{8\pi}\,\sup_F\|\psi\|_{L^2(U)}\leq\frac{\sqrt{8\pi}}{\lambda_1(U)}\,,
\end{equation*}
because the solution operator~$F\mapsto\psi$ has the norm~$\lambda_1(U)^{-1}$ in~$L^2(U)$.
\end{proof}
\label{references.start}


\begin{thebibliography}{BCGLD87}
\setlength{\itemsep}{2pt plus 1pt}\setlength{\parskip}{0pt}

\bibitem[ABFKL26]{ABFKL}
S.~Armstrong, A.~Bou-Rabee, B.~Fehrman, T.~Kuusi, and A.~Loher.
\newblock Quantitative homogenization of a diffusion in a small isotropic drift
  in dimensions larger than two, 2026.
\newblock Preprint, \texttt{hexagonmath.org/2612.02474v1}.

\bibitem[ABK24]{ABK.SD}
S.~Armstrong, A.~Bou-Rabee, and T.~Kuusi.
\newblock Superdiffusive central limit theorem for a {B}rownian particle in a
  critically-correlated incompressible random drift.
\newblock {\em Invent. Math.}, published online 5 October 2026.
\newblock arXiv:2404.01115.

\bibitem[ABK26a]{ABK}
S.~Armstrong, A.~Bou-Rabee, and T.~Kuusi.
\newblock Superdiffusion and anomalous regularization in self-similar random
  incompressible flows, 2026.
\newblock arXiv:2601.22142v2.

\bibitem[ABK26b]{ABK.log}
S.~Armstrong, A.~Bou-Rabee, and T.~Kuusi.
\newblock Anomalous scaling limit of a {B}rownian particle in a log-correlated
  potential, 2026.
\newblock arXiv:2610.12335.

\bibitem[AK25]{AK25}
S.~Armstrong and T.~Kuusi.
\newblock Renormalization group and elliptic homogenization in high contrast.
\newblock {\em Invent. Math.}, 242(3):895--1086, 2025.

\bibitem[AKM19]{AKM}
S.~Armstrong, T.~Kuusi, and J.-C.~Mourrat.
\newblock {\em Quantitative Stochastic Homogenization and Large-Scale
  Regularity}, volume 352 of {\em Grundlehren der mathematischen
  Wissenschaften}.
\newblock Springer, Cham, 2019.

\bibitem[AS16]{AS}
S.~Armstrong and C.~Smart.
\newblock Quantitative stochastic homogenization of convex integral
  functionals.
\newblock {\em Ann. Sci. \'Ec. Norm. Sup\'er. (4)}, 49(2):423--481, 2016.

\bibitem[Bau13]{Baur13}
E.~Baur.
\newblock Long-time behavior of random walks in random environment, 2013.
\newblock arXiv:1309.3419.

\bibitem[BB15]{BB}
E.~Baur and E.~Bolthausen.
\newblock Exit laws from large balls of (an)isotropic random walks in random
  environment.
\newblock {\em Ann. Probab.}, 43(6):2859--2948, 2015.

\bibitem[BBS15]{BBS15}
R.~Bauerschmidt, D.~C.~Brydges, and G.~Slade.
\newblock Logarithmic correction for the susceptibility of the 4-dimensional
  weakly self-avoiding walk: a renormalisation group analysis.
\newblock {\em Comm. Math. Phys.}, 337:817--877, 2015.

\bibitem[BCGLD87]{BCGLD87}
J.~P.~Bouchaud, A.~Comtet, A.~Georges, and P.~Le~Doussal.
\newblock Anomalous diffusion in random media of any dimensionality.
\newblock {\em J. Phys. France}, 48(9):1445--1450, 1987.

\bibitem[BG90]{BG90}
J.-P.~Bouchaud and A.~Georges.
\newblock Anomalous diffusion in disordered media: statistical mechanisms,
  models and physical applications.
\newblock {\em Phys. Rep.}, 195(4-5):127--293, 1990.

\bibitem[BK91]{BK91}
J.~Bricmont and A.~Kupiainen.
\newblock Random walks in asymmetric random environments.
\newblock {\em Comm. Math. Phys.}, 142(2):345--420, 1991.

\bibitem[Bol15]{Bolthausen15}
E.~Bolthausen.
\newblock {\em Topics in Random Walks in Random Environments}, volume~14 of
  {\em Lecture Notes in Mathematical Sciences}.
\newblock The University of Tokyo, 2015.

\bibitem[BZ07]{BZ88}
E.~Bolthausen and O.~Zeitouni.
\newblock Multiscale analysis of exit distributions for random walks in random
  environments.
\newblock {\em Probab. Theory Related Fields}, 138(3-4):581--645, 2007.

\bibitem[CHST22]{CHT22}
G.~Cannizzaro, L.~Haunschmid-Sibitz, and F.~Toninelli.
\newblock {$\sqrt{\log t}$}-superdiffusivity for a {B}rownian particle in the
  curl of the 2{D} {GFF}.
\newblock {\em Ann. Probab.}, 50(6):2475--2498, 2022.

\bibitem[CMOW25]{CMOW25}
G.~Chatzigeorgiou, P.~Morfe, F.~Otto, and L.~Wang.
\newblock The {G}aussian free-field as a stream function: asymptotics of
  effective diffusivity in infra-red cut-off.
\newblock {\em Ann. Probab.}, 53(4):1510--1536, 2025.

\bibitem[DL83]{DerridaLuck83}
B.~Derrida and J.~M.~Luck.
\newblock Diffusion on a random lattice: weak-disorder expansion in arbitrary
  dimension.
\newblock {\em Phys. Rev. B}, 28(12):7183--7190, 1983.

\bibitem[Feh17a]{FehrmanEJP}
B.~Fehrman.
\newblock Exit laws of isotropic diffusions in random environment from large
  domains.
\newblock {\em Electron. J. Probab.}, 22:Paper No. 63, 37 pp., 2017.

\bibitem[Feh17b]{Fehrman}
B.~Fehrman.
\newblock On the existence of an invariant measure for isotropic diffusions in
  random environment.
\newblock {\em Probab. Theory Related Fields}, 168(1-2):409--453, 2017.

\bibitem[Feh19]{FehrmanAIHP}
B.~Fehrman.
\newblock On the exit time and stochastic homogenization of isotropic
  diffusions in large domains.
\newblock {\em Ann. Inst. Henri Poincar\'e Probab. Stat.}, 55(2):720--755,
  2019.

\bibitem[FFQSS85]{FFQSS85}
D.~S.~Fisher, D.~Friedan, Z.~Qiu, S.~J.~Shenker, and S.~H.~Shenker.
\newblock Random walks in two-dimensional random environments with constrained
  drift forces.
\newblock {\em Phys. Rev. A}, 31(6):3841--3845, 1985.

\bibitem[Fis84]{Fisher84}
D.~S.~Fisher.
\newblock Random walks in random environments.
\newblock {\em Phys. Rev. A}, 30(2):960--964, 1984.

\bibitem[GK85]{GK85}
K.~Gaw{\char"A6}dzki and A.~Kupiainen.
\newblock Massless lattice {$\varphi^4_4$} theory: rigorous control of a
  renormalizable asymptotically free model.
\newblock {\em Comm. Math. Phys.}, 99(2):197--252, 1985.

\bibitem[Gri11]{Grisvard}
P.~Grisvard.
\newblock {\em Elliptic Problems in Nonsmooth Domains}, volume~69 of {\em
  Classics in Applied Mathematics}.
\newblock Society for Industrial and Applied Mathematics, Philadelphia, 2011.
\newblock Reprint of the 1985 original.

\bibitem[GT01]{GilbargTrudinger}
D.~Gilbarg and N.~S.~Trudinger.
\newblock {\em Elliptic Partial Differential Equations of Second Order}.
\newblock Classics in Mathematics. Springer, Berlin, 2001.

\bibitem[Hoe63]{Hoeffding}
W.~Hoeffding.
\newblock Probability inequalities for sums of bounded random variables.
\newblock {\em J. Amer. Statist. Assoc.}, 58:13--30, 1963.

\bibitem[HPV88]{HPV88}
J.~Honkonen, Yu.~M.~Pis'mak, and A.~N.~Vasil'ev.
\newblock Zero beta function for a model of diffusion in potential random
  field.
\newblock {\em J. Phys. A}, 21(17):L835--L841, 1988.

\bibitem[KLY85]{KLY85}
V.~E.~Kravtsov, I.~V.~Lerner, and V.~I.~Yudson.
\newblock Random walks in media with constrained disorder.
\newblock {\em J. Phys. A}, 18(12):L703--L707, 1985.

\bibitem[KLY86]{KLY86}
V.~E.~Kravtsov, I.~V.~Lerner, and V.~I.~Yudson.
\newblock The {E}instein relation and exact {G}ell-{M}ann--{L}ow function for
  random walks in media with random drifts.
\newblock {\em Phys. Lett. A}, 119(5):203--206, 1986.

\bibitem[Luc83]{Luck83}
J.~M.~Luck.
\newblock Diffusion in a random medium: a renormalization group approach.
\newblock {\em Nuclear Phys. B}, 225(2):169--184, 1983.

\bibitem[Mil02]{Milton}
G.~W.~Milton.
\newblock {\em The Theory of Composites}.
\newblock Cambridge University Press, Cambridge, 2002.

\bibitem[PS25]{PS25}
A.~Perrel and C.~Sabot.
\newblock Invariant measure for the process viewed from the particle for 2{D}
  random walks in {D}irichlet environment, 2025.
\newblock arXiv:2501.06767.

\bibitem[Sav98]{Savare}
G.~Savar\'e.
\newblock Regularity results for elliptic equations in {L}ipschitz domains.
\newblock {\em J. Funct. Anal.}, 152(1):176--201, 1998.

\bibitem[SV06]{SV06}
D.~W.~Stroock and S.~R.~S.~Varadhan.
\newblock {\em Multidimensional diffusion processes}.
\newblock Classics in Mathematics. Springer, Berlin, 2006.

\bibitem[SZ06]{SZ06}
A.-S. Sznitman and O.~Zeitouni.
\newblock An invariance principle for isotropic diffusions in random
  environment.
\newblock {\em Invent. Math.}, 164(3):455--567, 2006.

\bibitem[TV12]{TV12}
B.~T\'oth and B.~Valk\'o.
\newblock Superdiffusive bounds on self-repellent {B}rownian polymers and
  diffusion in the curl of the {G}aussian free field in {$d=2$}.
\newblock {\em J. Stat. Phys.}, 147(1):113--131, 2012.

\end{thebibliography}
\end{document}